\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=23mm,headheight=15pt,headsep=5mm,footskip=10mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor,hyperref}
\newcommand{\paperTitle}{The Lusin Conjecture on \(\mathbb{T}^n\) under Double-Logarithmic Regularity}
\newcommand{\runningTitle}{The Lusin Conjecture on \(\mathbb{T}^n\) under Double-Logarithmic Regularity}
\definecolor{ink}{gray}{0.06}
\definecolor{teal}{gray}{0.08}
\hypersetup{hidelinks,bookmarksnumbered=true,bookmarksopen=false,
pdftitle={The higher-dimensional Lusin conjecture under double logarithmic regularity},pdfauthor={Jiecheng Chen, Dashan Fan, Shengrui Lin},
pdfsubject={Harmonic analysis},pdfkeywords={Luzin conjecture, spherical Fourier sums, flat torus, maximal estimates, almost everywhere convergence}}
\hypersetup{bookmarksdepth=3}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.1ex plus -.3ex minus -.1ex}{1.4ex}{\centering\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.3ex plus -.4ex minus -.1ex}{1ex}{\large\bfseries\raggedright}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{0pt}{-1.9ex plus -.3ex minus -.1ex}{.8ex}{\normalsize\bfseries\raggedright}}
\makeatother
\newcommand{\paperpart}[2]{%
  \refstepcounter{section}%
  \section*{Part \Roman{section}.\texorpdfstring{\quad}{\space}#1}\label{#2}%
  \addcontentsline{toc}{section}{Part \Roman{section}.\texorpdfstring{\quad}{\space}#1}}
\makeatletter
\newcommand{\papercontents}{%
  \par\bigskip
  \pdfbookmark[1]{Contents}{papercontents}%
  \begingroup
  \centerline{\large\bfseries Contents}\par\smallskip
  \normalsize\setlength{\parskip}{0pt}\linespread{1.18}\selectfont
  \renewcommand*\l@section[2]{%
    \par\addvspace{.5em}\noindent{\bfseries ##1}\nobreak\hfill{\bfseries ##2}\par\nobreak}%
  \renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.4em}}%
  \@starttoc{toc}%
  \endgroup}
\makeatother
\makeatletter
\def\ps@paper{\def\@oddhead{\footnotesize\ifodd\value{page}\hfil\runningTitle\hfil\else\hfil J. Chen,\quad D. Fan\quad and\quad S. Lin\hfil\fi}
\def\@oddfoot{\hfil\small\thepage\hfil}
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{statement}{1ex}{1ex}{\normalfont}{}{\bfseries}{.}{.6em}{}
\theoremstyle{statement}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\1}{\mathbf 1}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cD}{\mathcal D}

\newcommand{\wh}{\widehat}
\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\LL}{\mathcal L}
\newcommand{\txt}[1]{\par\smallskip\noindent{\bfseries\color{teal}#1.}\enspace\ignorespaces}
\numberwithin{equation}{section}
\providecommand{\texorpdfstring}[2]{#1}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\parbox{.965\linewidth}{\centering\paperTitle}\par}
\vspace{1.1em}
{\large Jiecheng Chen$^{1}$\qquad Dashan Fan$^{1,2}$\qquad Shengrui Lin$^{1}$\par}
\vspace{.65em}
{\small
$^{1}$School of Mathematical Sciences, Zhejiang Normal University, Jinhua 321004, China\par
$^{2}$Department of Mathematical Sciences, University of Wisconsin--Milwaukee,\\ Milwaukee, WI 53211, USA\par
\vspace{.35em}
J. Chen: \href{mailto:jcchen@zjnu.edu.cn}{\textrm{jcchen@zjnu.edu.cn}}\quad
D. Fan: \href{mailto:fan@uwm.edu}{\textrm{fan@uwm.edu}}\quad
S. Lin: \href{mailto:linshengrui@zjnu.edu.cn}{\textrm{linshengrui@zjnu.edu.cn}}\par}
\end{center}

\begin{abstract}
We study almost everywhere convergence of spherical Fourier partial sums on the standard flat torus $\T^n$ as the radius tends to infinity through all positive real values.
Let $L_1(t)=1+\log(1+t)$ and $L_{j+1}(t)=1+\log L_j(t)$.
Under a reverse square function estimate for spherical caps and a Nikodym maximal estimate for tubes, we prove a strong $L^2$ maximal inequality with weight $L_2^4L_3^{3/2}$ on the squared Fourier coefficients.
We prove both geometric estimates directly in dimension two.
In particular, for every $\alpha>2$, the condition $\sum_{k\in\Z^2}|\wh f(k)|^2 L_2(|k|)^{2\alpha}<\infty$ implies almost everywhere convergence of the disk sums to $f$.
The proof uses a single radial decomposition for all $n\ge2$.
We select truncation endpoints according to local densities, compare averages over tubes of different lengths and directions, and use weighted orthogonality to control cross terms between scales.
The exponents in the weight are independent of the dimension.

\medskip\noindent\textbf{Keywords.} Luzin conjecture, spherical Fourier sums, almost everywhere convergence, double logarithmic regularity, reverse square functions, Nikodym maximal operators.

\smallskip\noindent\textbf{2020 Mathematics Subject Classification.} 42B05, 42B10, 42B25.
\end{abstract}

\papercontents

\paperpart{Introduction and main results}{intro:sec}
\subsection{Almost everywhere convergence of spherical partial sums}
Let $n\ge2$ and equip the standard flat torus $\T^n=(\R/\Z)^n$ with normalized Haar measure.
For $f\in L^2(\T^n)$ write
\[
 \wh f(k)=\int_{\T^n} f(x)e^{-2\pi\mathrm i k\cdot x}\,dx,\qquad
 S_R f(x)=\sum_{\substack{k\in\Z^n\\ |k|\le R}}\wh f(k)e^{2\pi\mathrm i k\cdot x},
 \qquad S_* f(x)=\sup_{R>0}|S_R f(x)|.
\]
Here $|k|$ is the Euclidean norm, so all frequencies on a given sphere enter the sum at the same radius.
Parseval's identity gives $\|S_R f-f\|_2\to0$. We ask which conditions on the Fourier coefficients ensure that
$S_R f(x)\to f(x)$ almost everywhere as $R$ tends to infinity through all positive real values.

The question goes back to Lusin's conjecture for one-dimensional Fourier series~\cite{Lus15}.
In 1966 Carleson~\cite{Car} proved the conjecture for $L^2(\T)$, and Hunt~\cite{Hunt} subsequently extended the result to $1<p<\infty$.
In several variables the shape of the summation region determines how one can apply the one-dimensional theorem.
For example, for the cubic cutoff $\max_i|k_i|\le N$, partition the spectrum into $n$ regions according to the first coordinate at which the maximum is attained.
On the $i$th region it suffices to truncate in $|k_i|$.
In $L^2$ we may therefore apply the one-dimensional theorem and Fubini's theorem separately on each region.
For square sums in the plane and cubic sums in several variables see Tevzadze~\cite{Tev} and Sj\"olin~\cite{Sjo}.
For spherical sums, even on a fixed region of this partition, the upper bound on $k_i^2$ is $R^2-\sum_{j\ne i}k_j^2$, which depends on the other coordinates.
Almost everywhere convergence of spherical partial sums over all radii for general $L^2(\T^n)$ functions remains open.

\txt{Localization and regularity}
In Euclidean space Fefferman's ball multiplier theorem~\cite{Feff} rules out boundedness of a single spherical projection on $L^p$ for $1<p<\infty$, $p\ne2$.
For $p=2$ each truncation is an orthogonal projection, but in the maximal operator the radius may vary with the spatial point.
Carbery and Soria~\cite{CS} studied almost everywhere convergence of Fourier integrals in Sobolev spaces and established an $L^2$ localization principle.
On the torus Ashurov~\cite{Ash} proved that if $f\in L^2(\T^n)$ vanishes almost everywhere on an open set $U$, then $S_R f$ tends to zero almost everywhere on $U$.
Thus local convergence depends only on the values of the function in the region under consideration.
On the whole torus, Sobolev regularity of any positive order suffices for almost everywhere convergence~\cite[Section~4]{AshSurvey}.

\txt{From logarithmic to double logarithmic regularity}
On the standard torus we may group frequencies of equal length into a single term of an orthogonal series. Set
\[
 F_m(x)=\sum_{|k|^2=m}\wh f(k)e^{2\pi\mathrm i k\cdot x},\qquad
 S_R f=\sum_{0\le m\le R^2}F_m .
\]
By the Rademacher--Menshov theorem~\cite{Men,Rad}, the condition
$\sum_{m\ge0}\|F_m\|_2^2\log^2(2+m)<\infty$ implies almost everywhere convergence.
It is equivalent to $\sum_k|\wh f(k)|^2\log^2(2+|k|)<\infty$.
This argument uses only orthogonality between distinct spheres and leaves the angular distribution of the frequencies on each sphere unused.

For spherical Fourier integrals, almost everywhere convergence along dyadic radii holds for all $L^2(\R^n)$ functions.
For second-order lacunary sets of radii, such as $\{2^k(1+2^{-j}):k\in\Z,\ j\ge1\}$, Carbery, Gorges, Marletta and Thiele~\cite{CGMT} gave a sufficient condition with a squared double logarithmic weight.
For all real radii, Carbery~\cite[Theorem~10.1 and the subsequent discussion]{Carb} considered the local condition
\[
 \int_{\R^n}|\wh{\varphi g}(\xi)|^2(1+\log^+|\xi|)^\beta\,d\xi<\infty
 \qquad\bigl(\varphi\in C_c^\infty(\R^n),\ g\in L^2(\R^n)\bigr).
\]
Here $\log^+t=\max(0,\log t)$ and $\log^+0=0$.
He observed that $\beta=2$ suffices and asked whether the exponent could be reduced to $1$.
In the plane Peng, Tang and Zheng~\cite[Theorem~1.1 and Corollary~1.2]{P} obtained the result for every $\beta>1$.
Their key estimate is a strong $L^2$ maximal bound of order $O_\varepsilon((1+J)^{1/2+\varepsilon})$ for the partial sums of $2^J$ equally spaced radial increments on the unit annulus.

\txt{Spherical geometry and radial truncation}
The interactions between caps change as one passes from the plane to higher dimensions. Indeed, for $0<|\zeta|<2r$ the set
\[
 \{\xi:|\xi|=|\zeta-\xi|=r\}
 =\{\xi:|\xi|=r,\ \xi\cdot\zeta=|\zeta|^2/2\}
\]
is an $(n-2)$-dimensional sphere. In the plane it consists of just two points.
For frequencies restricted to a short arc, even allowing radial uncertainty of size $\delta$, only a bounded number of pairs of caps of angular width comparable to $\sqrt\delta$ can contribute to a given sum frequency.
This argument no longer applies when $n\ge3$.

The ordering of the radial endpoints remains one-dimensional in every dimension.
We isolate the geometric input in two estimates.
The first controls sums of functions whose Fourier supports lie in spherical caps.
The second controls averages over long thin tubes in different directions.
At $p=2n/(n-1)$ the identity $(p/2)'=n$ allows us to combine the two estimates by duality.
We prove both estimates directly in the plane.
For $n\ge3$ we state them as hypotheses and explain their relation to the preprints~\cite{Temur,OAI} in Section~\ref{geom}.
\subsection{Main results}
For $t\ge0$ define
\[
 L_1(t)=1+\log(1+t),\qquad L_{j+1}(t)=1+\log L_j(t)\quad(j=1,2),
 \qquad w(t)=L_2(t)^4 L_3(t)^{3/2}.
\]
For $\alpha\ge0$ put
$\|f\|_{X_{2,\alpha}}^2=\sum_{k\in\Z^n}|\wh f(k)|^2 L_2(|k|)^{2\alpha}$,
and let $X_{2,\alpha}(\T^n)$ consist of those $f\in L^2(\T^n)$ for which this norm is finite.
Thus $\alpha$ is the exponent in the norm and the weight on the squared Fourier coefficients has exponent $2\alpha$.
We write $(G_n)$ for the pair of geometric estimates in Section~\ref{geom}, namely the reverse square function estimate~\eqref{hi:rs} and the tube maximal estimate~\eqref{hi:nik}.
All implicit constants may depend on the dimension and on the constants in those two estimates.
They are independent of the grid depth and the truncation radius.

\begin{thm}[Spherical Fourier partial sums]\label{target}
Let $n\ge2$ and assume $(G_n)$. For all $f\in L^2(\T^n)$,
\begin{equation}\label{finaleq}
 \boxed{\displaystyle
 \|S_* f\|_{L^2(\T^n)}^2
 \lesssim_n\sum_{k\in\Z^n}|\wh f(k)|^2 L_2(|k|)^4 L_3(|k|)^{3/2}.}
\end{equation}
If the right-hand side is finite, then $S_R f\to f$ almost everywhere as $R$ tends to infinity through all positive real values.
\end{thm}

\begin{thm}[Disk sums in the plane]\label{plane:thm}
For all $f\in L^2(\T^2)$,
\[
 \|S_* f\|_{L^2(\T^2)}^2
 \lesssim \sum_{k\in\Z^2}|\wh f(k)|^2 w(|k|).
\]
If the right-hand side is finite, then $S_R f\to f$ almost everywhere as $R$ tends to infinity through all positive real values.
In particular, for every $\alpha>2$ and every $f\in X_{2,\alpha}(\T^2)$ we have
$\|S_*f\|_2\lesssim_\alpha\|f\|_{X_{2,\alpha}}$ and $S_R f\to f$ almost everywhere.
\end{thm}

Theorem~\ref{plane:thm} requires no additional geometric hypothesis. We verify $(G_2)$ directly in Section~\ref{plane:geometry}.
Since $L_3(t)^{3/2}\lesssim_\alpha L_2(t)^{2\alpha-4}$ for every $\alpha>2$, Theorem~\ref{target} under $(G_n)$ gives the same sufficient condition involving only the double logarithm.
The factor $L_3^{3/2}$ in~\eqref{finaleq} leaves the endpoint $\alpha=2$ for the pure double logarithmic weight open.

On $\R^n$ we use the Fourier transform with phase $e^{-2\pi\mathrm i x\cdot\xi}$ and take inner products linear in the first variable.
For each positive integer $J$ let $\cD_J=2^{-J}\Z\cap[0,1]$ and set
\[
 P_u F=\cF^{-1}\big(\1_{\{1<|\xi|\le 1+u\}}\wh F\big),\qquad
 M_JF=\max_{u\in\cD_J}|P_u F| .
\]
Throughout, $H=1+J$, $L=1+\log H$, and $\Lambda=\log(2L)$. Logarithms without a subscript are natural.

\begin{thm}[Finite-grid estimate in Euclidean space]\label{gridtheorem}
Let $n\ge2$ and assume $(G_n)$. For every $J\ge1$ and $F\in L^2(\R^n)$,
\begin{equation}\label{sharpgrid}
 \|M_JF\|_{L^2(\R^n)}\lesssim_n L^2\Lambda^{3/4}\|F\|_{L^2(\R^n)} .
\end{equation}
\end{thm}

On $2^m<|k|\le2^{m+1}$ the choice $J=2m+4$ separates all distinct lattice lengths.
Then $L\asymp L_2(|k|)$ and $\Lambda\asymp L_3(|k|)$.
Squaring~\eqref{sharpgrid} and summing over the annuli gives the weight $w$.
Section~\ref{allradii} carries out the transference by localization and a common contraction of frequencies, keeping all lattice points on each sphere together at every cutoff.

\clearpage
\numberwithin{equation}{subsection}
\paperpart{Preliminaries and lemmas}{preliminaries}
We begin with two sets of estimates. Section~\ref{hi:sec} treats spherical caps and thin tubes.
Section~\ref{jumpsec} gives jump counts and bounds for the quadratic variation of one-dimensional Fourier truncations over finitely many intervals.
Sections~\ref{single}--\ref{hs:sec} use these estimates to control lists of radial endpoints and reduce the strong-type bound to an estimate on a single amplitude block.
Sections~\ref{sec:monotonedepth}--\ref{sec:closure} organize the truncations at different depths into a tree.
Sections~\ref{pw:start}--\ref{gain:lightsec} develop the interval decompositions on this tree, the directional marking procedure, and the pairing of two adjacent groups of nodes used in the summation in Part~III.

\subsection{Geometric hypotheses and two sparsity estimates for thin annuli}\label{hi:sec}
Let $1\le k\le J$, $q=2^{k/2}$, $H=1+J$, and $p=2n/(n-1)$.
Let $\cQ_k$ denote the grid of cubes of side length $q$.
Fix $1\le r\le2$ and consider the annulus
\[
 \mathcal A(r,q)=\{\xi\in\R^n:\big||\xi|-r\big|\le C_0 q^{-2}\}.
\]
Choose a maximal $q^{-1}$-separated net $\{v_\theta\}$ on $S^{n-1}$.
Write $\theta$ for the spherical cap consisting of the points in $\mathcal A(r,q)$ whose directions lie within $C/q$ of $v_\theta$, where $C\ge2$ is fixed.
If the annulus contains the origin, we include it in every cap.
This can occur only for bounded $q$.
The constants below may depend on the dimension, $C_0$, and the fixed dilation factors.

\subsubsection{Two geometric estimates and their scope}\label{geom}
Fix $n\ge2$.
The geometric hypothesis $(G_n)$ asserts that the following two estimates hold uniformly for all integers $J\ge k\ge1$.
The constants are independent of $r\in[1,2]$, the separated net, and the dilation parameter $b$ introduced below.
Both estimates are on Euclidean space $\R^n$.

\txt{Reverse square function estimate for the sphere}
If the Fourier support of each $u_\theta\in L^p(\R^n)$ lies in a fixed dilate of the corresponding cap, then
\begin{equation}\label{hi:rs}
 \left\|\sum_\theta u_\theta\right\|_p
 \lesssim H^{5/p}
 \left\|\left(\sum_\theta|u_\theta|^2\right)^{1/2}\right\|_p .
\end{equation}
Temur's preprint \cite[Theorems~1 and~2, Eq.~(1.4)]{Temur} establishes the corresponding estimate for the sphere under the local smoothing and auxiliary energy estimates listed in Section~3 of that paper.
These assumptions come from the OpenAI preprint \cite[Theorem~1.2, Sections~2--5, and Appendix~A]{OAI}.
Indeed, with thickness $\delta=q^{-2}$, the caps have tangential diameter $O(\sqrt\delta)$ and $\log(2/\delta)\lesssim H$.
Rescaling to the unit sphere changes only the fixed dilation factors.
If necessary, we can split the caps into a bounded number of separated subfamilies.
The original estimate is stated for Schwartz functions.
Take a Schwartz function $\psi$ with compact Fourier support and $\psi(0)=1$, and approximate each function by $u_\theta(x)\psi(\varepsilon x)$.
Since each $u_\theta$ has compact Fourier support, all its derivatives are bounded.
The product is therefore a Schwartz function, and its Fourier support expands by only $O(\varepsilon)$.
With $q$ fixed, we may now let $\varepsilon\downarrow0$ in $L^p$.

\txt{Nikodym maximal estimate for tubes}
For a unit vector $v$, let $T_v$ be a box centered at the origin with length $q^2$ along $v$ and side length $q$ in each direction of $v^\perp$.
We allow any transverse orthonormal frame.
For each $b>0$, define
\[
 \mathcal N_{q,b}h(x)=
 \sup_{\substack{x_0,v,T_v\\x\in x_0+bT_v}}
 \frac{1}{|bT_v|}\int_{x_0+bT_v}|h(y)|\,dy .
\]
We require the estimate
\begin{equation}\label{hi:nik}
 \|\mathcal N_{q,b}h\|_n\lesssim H^2\|h\|_n .
\end{equation}
All tubes in the supremum have the same fixed dilation factor $b$.
For the formulation with circular tubes, see \cite[proof of Corollary~9.1 and (9.7) in Section~9.4]{OAI}.
Translate the axis of the box to the parallel line through $x$ and enclose the box in a circular tube of length comparable to $bq^2$ and radius comparable to $bq$.
This increases the volume by at most a dimensional factor.
After a uniform rescaling, the circular tubes have length one and radius comparable to $q^{-1}$.
In the notation of that paper, $A=2/p$, so the logarithmic factor in the tube maximal estimate is $[\log(2+q)]^{2A}$, where $2A=4/p=2-2/n$.
This yields \eqref{hi:nik}.
For bounded $q$, a direct comparison with ball averages suffices.

For $n\ge3$, our only external geometric hypotheses are \eqref{hi:rs} and \eqref{hi:nik}.
The references above explain how these hypotheses relate to the corresponding preprints.
We use the indicated powers of $H$ below to choose the thresholds for removing exceptional sets.
If we know only a loss of $q^\varepsilon$ for a fixed $\varepsilon>0$, this factor becomes $2^{\varepsilon J/2}$ at $k=J$, so the argument below no longer yields a polynomial bound in $H$ for the list length directly.

\subsubsection{Proof of the geometric estimates in dimension two}\label{plane:geometry}
\begin{lem}\label{lemma:plane}
The geometric hypothesis $(G_2)$ holds.
More precisely, in \eqref{hi:rs} with $p=4$ we may omit the factor $H^{5/p}$, and in \eqref{hi:nik} with $n=2$ we may replace $H^2$ by $1+\log q$.
\end{lem}
\begin{proof}
\txt{Overlap of cap pairs}
Take $n=2$, so that $p=4$.
For bounded $q$, the number of caps is bounded and the claim follows from the triangle inequality.
Assume henceforth that $q$ is sufficiently large.
Group the cap centers according to short arcs, using a fixed number of groups so that all directions in the enlarged caps of any one group lie in an arc of angular width less than $\pi/4$.
Within one arc, suppose that two frequencies in the respective caps have polar angles $a,b$ and sum $\zeta$. Then
\[
 \arg\zeta=(a+b)/2+O(q^{-2}),\quad
 |\zeta|=2r\cos((a-b)/2)+O(q^{-2}).
\]
For $0\le s,t\le\pi/3$, we have $|\cos s-\cos t|\gtrsim |s-t|^2$.
Thus the absolute angular difference of the two frequencies is determined up to $O(q^{-1})$, leaving only a bounded number of possibilities for the unordered pair of caps.
Each product $u_\theta u_{\theta'}$ belongs to $L^2$, with Fourier support in the sumset of the two caps.
Since these sumsets have bounded overlap within each group, Plancherel's identity and the Cauchy--Schwarz inequality at each frequency give
\[
 \Big\|\sum_\theta u_\theta\Big\|_4^4
 =\Big\|\sum_{\theta,\theta'}u_\theta u_{\theta'}\Big\|_2^2
 \lesssim\sum_{\theta,\theta'}\|u_\theta u_{\theta'}\|_2^2
 =\int\Big(\sum_\theta |u_\theta|^2\Big)^2 .
\]
Finally, combine the groups by the triangle inequality.

\txt{Rectangular averages in the plane}
To prove \eqref{hi:nik}, fix side lengths $a\ge b$ and let $M_{a,b}$ denote the maximal operator obtained by taking the supremum of centered rectangular averages over all directions.
Put $D(N)=\sup_{1\le a/b\le N}\|M_{a,b}\|_{2\to2}$.
The area of the circumscribed disk is at most $C N$ times that of the rectangle, giving the preliminary bound $D(N)\lesssim N<\infty$.
For a linearization $T$ over finitely many directions, the kernel of $TT^*$ is $|R_x\cap R_y|/(ab)^2$, where $R_x$ is the rectangle chosen at $x$.
Let $\gamma$ denote the absolute value of the sine of the angle between the two long axes, and put $d=b+a\gamma$.
Comparing the area of intersection of the two strips with the area of a rectangle, we see that the overlap has area $\lesssim ab^2/d$.
When the rectangles intersect, the two components of $y-x$ in the coordinate frame of $R_x$ are $O(a),O(d)$, respectively.
Split $d$ into $O(1+\log N)$ dyadic ranges.
In each range the kernel is dominated by an averaging kernel over a rectangle oriented along $R_x$ with side lengths fixed multiples of $a,d$.
For $d>a$, use a square of side length comparable to $a$ instead.
More precisely, round $d$ up to the upper endpoint of its range.
If the result exceeds $a$, replace it by $a$.
Then dilate both sides by the same factor.
The resulting rectangles have eccentricity at most $N$ and fixed side lengths in each range.
It follows that $\|T\|_{2\to2}^2=\|TT^*\|_{2\to2}\lesssim (1+\log N)D(N)$.
Letting the finite direction sets increase to a countable dense set and then taking the supremum of the operator norms over all pairs of side lengths, we obtain
\[
 D(N)^2\lesssim(1+\log N)D(N).
\]
The indicator of a rectangle depends continuously on its direction in $L^2$, so the dense set gives the same supremum for $L^2$ inputs.
Every rectangle containing $x$ lies in a rectangle centered at $x$ with the same orientation and twice the side lengths.
Taking $N=q$ proves the claim.
\end{proof}

Throughout the rest of the paper, we fix a dimension $n\ge2$ satisfying $(G_n)$ and use $\lesssim$ to absorb constants depending on the dimension and the geometric estimates.
By a test function supported on a measurable set $E$ we mean one that vanishes almost everywhere on $E^c$.
Fourier support is understood in the distributional sense.
Spatial cubes are cubes in $\R^n$, and the transverse scale of a cap is measured simultaneously in all $n-1$ tangential coordinates.

\subsubsection{Vector-valued bounds for cap projections}
Let $P_\theta$ be a smooth real multiplier equal to one on $\theta$ and supported in a fixed dilate of the cap.
Specifically, take a rectangular cutoff centered at $r v_\theta$ with radial and tangential half-widths fixed multiples of $q^{-2}$ and $q^{-1}$, respectively, and with derivatives of all orders uniformly bounded in the normalized coordinates.
For sufficiently large $q$, this choice uses the fact that a tangential displacement of $O(q^{-1})$ on the sphere incurs a radial error of $O(q^{-2})$.
The remaining values of $q$ are bounded.
Enlarging the fixed constants, we can cover the entire annulus with a single smooth ball cutoff, since the number of caps is then bounded.
Also take a real multiplier $Q_\theta$ given by a smooth cutoff to the concentric ball of radius $C'/q$, equal to one on $\supp P_\theta$.
We use the same letter for a multiplier and its symbol.
Set
\[
 W_\theta(z)=q^{-n-1}\left(1+q^{-2}|z\cdot v_\theta|
       +q^{-1}|z-(z\cdot v_\theta)v_\theta|\right)^{-D},
 \qquad W_q(z)=q^{-n}(1+|z|/q)^{-D}
\]
where $D$ can be chosen sufficiently large at the outset. Kernel bounds and Cauchy--Schwarz give $|P_\theta h|^2\lesssim W_\theta*|h|^2$.
Decomposing into layers corresponding to $2^l T_{v_\theta}$ and summing by \eqref{hi:nik}, we obtain $\|\sup_\theta W_\theta*|h|\|_n\lesssim H^2\|h\|_n$.
Since $(p/2)'=n$, duality gives
\begin{equation}\label{hi:proj}
 \left\|\left(\sum_\theta|P_\theta h_\theta|^2\right)^{1/2}\right\|_p
 \lesssim H\left\|\left(\sum_\theta|h_\theta|^2\right)^{1/2}\right\|_p .
\end{equation}
Indeed, pair the convolution bound with any nonnegative $L^n$ function, interchange the integrals, majorize the individual angular convolutions by the maximal convolution above, and take square roots.

The isotropic multipliers satisfy the pointwise estimate
\begin{equation}\label{hi:iso}
 \sum_\theta |Q_\theta h(x)|^2\lesssim W_q*|h|^2(x).
\end{equation}
We may take $Q_\theta(\xi)=\chi(q(\xi-rv_\theta))$ with $\chi$ fixed.
After the change of variables $z=(x-y)/q$, the value $Q_\theta h(x)$ is the Fourier transform of $\check\chi(z)h(x-qz)$ evaluated at $-qr v_\theta$.
These sampling points are uniformly separated.
Applying Sobolev embedding on disjoint balls of fixed radius about them, we can bound the left-hand side, for any fixed integer $m>n/2$, by
\[
 C_m\sum_{|\beta|\le m}\int |z^\beta\check\chi(z)h(x-qz)|^2\,dz
\]
which yields \eqref{hi:iso} by the rapid decay of $\check\chi$.

\begin{lem}\label{hi:sparse}
Suppose that $Y$ has density at most $\eta\in(0,1]$ in every $Q\in\cQ_k$, and that $U\in L^2(\R^n)$ satisfies $\supp\wh U\subset\mathcal A(r,q)$. Then
\begin{equation}\label{hi:one}
 \|\1_Y U\|_2\lesssim H^3\eta^{1/(4n)}\|U\|_2 .
\end{equation}
\end{lem}
\begin{proof}
Let $T(h_\theta)=\sum_\theta P_\theta h_\theta$. By \eqref{hi:rs} and \eqref{hi:proj},
\[
 \|\1_Y T\|_{L^p(\ell^2)\to L^p}\lesssim H^{1+5/p}.
\]
We may first take Schwartz functions and then extend by density. On the other hand, $\|W_q*\1_Y\|_\infty\lesssim\eta$.
Since $P_\theta Q_\theta=P_\theta$, for every $g\in L^p$ we obtain from \eqref{hi:proj}, \eqref{hi:iso}, and H\"older's inequality that
\begin{align*}
 \|T^*(\1_Y g)\|_{L^p(\ell^2)}
 &\lesssim H\|(W_q*(\1_Y|g|^2))^{1/2}\|_p\\
 &\lesssim H\|(W_q*\1_Y)^{1/(2n)}(W_q*|g|^p)^{1/p}\|_p
 \lesssim H\eta^{1/(2n)}\|g\|_p .
\end{align*}
By duality, this gives a bound for $\1_Y T$ from $L^{p'}(\ell^2)$ to $L^{p'}$.
Complex interpolation between $p,p'$ with parameter $1/2$ gives
\[
 \|\1_Y T\|_{L^2(\ell^2)\to L^2}\lesssim
 H^{1+5/(2p)}\eta^{1/(4n)}.
\]
Partition $\wh U$ into disjoint pieces subordinate to the caps and take these pieces as $\wh h_\theta$.
Then $T(h_\theta)=U$ and $\sum_\theta\|h_\theta\|_2^2=\|U\|_2^2$.
Since $1+5/(2p)=9/4-5/(4n)<3$, this proves \eqref{hi:one}.
\end{proof}

\subsubsection{Sparsity on tubes meeting the support of the input}
\begin{prop}\label{hi:cross}
Let $U_\nu=p_\nu(D)f$, where $f\in L^2(\R^n)$ is supported on $D_0$ and the $p_\nu$ form a finite family of smooth radial symbols supported in $\{1\le|\xi|\le2\}\cap\mathcal A(r_\nu,q)$, with radial derivatives of order $l$ bounded by $C_l q^{2l}$.
The radii $r_\nu\in[1,2]$ are separated by at least $c_0 q^{-2}$. We also allow a bounded number of such families.
Let $B\ge2$ and $c_n=10(1+\sqrt n)$. Suppose that for every direction $v$ and every translated box $W=x_0+c_n B T_v$ we have
\[
 W\cap D_0\ne\varnothing\quad\Longrightarrow\quad |Y\cap W|\le\delta|W|,
 \qquad 0<\delta\le1 .
\]
Then for each prescribed $N>0$,
\begin{equation}\label{hi:two}
 \left(\sum_\nu\|\1_Y U_\nu\|_2^2\right)^{1/2}
 \lesssim_N
 \left(H^3\delta^{1/(8n)}+B^{n/2}\delta^{1/4}+B^{-N/2}\right)\|f\|_2 .
\end{equation}
\end{prop}
\begin{proof}
Take $\eta=\sqrt\delta$. Let $Z$ denote the union of all $Q\in\cQ_k$ for which $|Y\cap Q|>\eta|Q|$.
On $Y\setminus Z$, apply \eqref{hi:one} and $\sum_\nu\|U_\nu\|_2^2\lesssim\|f\|_2^2$ to obtain the first term in \eqref{hi:two}.
Since $Z$ is a union of whole cubes, we can separate the caps there by local orthogonality.

Take a smooth angular partition of unity $\alpha_\theta$, with each function supported in an angular neighborhood of radius $O(q^{-1})$ about $v_\theta$ and with derivatives of order $l$ bounded by $O_l(q^l)$.
Set
\[
 a_{\nu,\theta}(\xi)=p_\nu(\xi)\alpha_\theta(\xi/|\xi|),\qquad
 U_{\nu,\theta}=a_{\nu,\theta}(D)f.
\]
For each $Q\subset Z$, multiply $U_\nu$ by a Schwartz function adapted to $Q$, of modulus at least one on $Q$, with Fourier support in the ball of radius $O(q^{-1})$ about the origin.
For fixed $\nu$, the Fourier supports corresponding to the different caps have bounded overlap after multiplication.
Applying Plancherel, summing over $Q$, and using $|U_{\nu,\theta}|^2\lesssim W_\theta*|U_{\nu,\theta}|^2$ gives
\begin{equation}\label{hi:local}
 \|\1_Z U_\nu\|_2^2
 \lesssim\sum_\theta \int |U_{\nu,\theta}(x)|^2
          (W_\theta*\1_Z)(x)\,dx .
\end{equation}
Indeed, the sum of the squared moduli of the functions adapted to the cubes is bounded by $C W_q*\1_Z$.
We then use $W_q*W_\theta\lesssim W_\theta$, increasing the decay orders of both kernels on the left beforehand if necessary.

First consider the points $x$ for which $(x+B T_{v_\theta})^\circ$ meets $D_0$.
They form an open set, being a union of translates of the same open box.
Every grid cube that meets $x+B T_{v_\theta}$ lies in $W=x+c_n B T_{v_\theta}$.
By the definition of $Z$,
\[
 |Z\cap(x+B T_{v_\theta})|
 \le \eta^{-1}|Y\cap W|
 \lesssim B^n\sqrt\delta\, |T_{v_\theta}|.
\]
Taking the decay order greater than $n+N$ gives $(W_\theta*\1_Z)(x)\lesssim_N B^n\sqrt\delta+B^{-N}$.
We can sum this part of \eqref{hi:local} over all $\nu$ by bounded overlap in frequency.

It remains to consider the case in which $(x+B T_{v_\theta})^\circ$ misses $D_0$.
Let $L_\theta$ be the symmetric linear map with dilation factor $q^{-2}$ along $v_\theta$ and factor $q^{-1}$ on the orthogonal complement.
Choose a smooth $\chi$ supported in the ball of radius $1/4$ about the origin and identically one near the origin.
At such a point $x$, multiplying the convolution kernel of $a_{\nu,\theta}(D)$ by $1-\chi(L_\theta z/B)$ leaves the convolution unchanged.
The resulting multiplier has symbol
\[
 b_{\nu,\theta}(\xi)=
 \int \wh\chi(y)\big[a_{\nu,\theta}(\xi)
       -a_{\nu,\theta}(\xi-L_\theta y/B)\big]\,dy .
\]
On the cap, first derivatives of the radius in directions in $v_\theta^\perp$ are $O(q^{-1})$, and higher derivatives are bounded.
Thus $\|(L_\theta y\cdot\nabla)^l a_{\nu,\theta}\|_\infty\lesssim_l |y|^l$.
Taylor expansion and the vanishing of the positive-order moments of $\wh\chi$ give $|b_{\nu,\theta}|\lesssim_l B^{-l}$.
Put $d_{\nu,\theta}(\xi)=\inf_{\zeta\in\supp a_{\nu,\theta}}
 |L_\theta^{-1}(\xi-\zeta)|$.
If $d_{\nu,\theta}>1$, the integral also requires $|y|\ge B d_{\nu,\theta}$, so
\[
 |b_{\nu,\theta}(\xi)|\lesssim_l B^{-l}(1+d_{\nu,\theta}(\xi))^{-l}.
\]
For fixed $\xi$ and $A\ge1$, the condition $d_{\nu,\theta}(\xi)\le A$ implies $|\xi-r_\nu v_\theta|\lesssim A/q$ and $\big||\xi|-r_\nu\big|\lesssim A^2/q^2$, the latter by expanding the difference of squares.
Thus there are at most $O(A^{n+1})$ index pairs.
Decomposing into layers according to $1+d_{\nu,\theta}$ and taking $l$ sufficiently large, we obtain $\sup_\xi\sum_{\nu,\theta}|b_{\nu,\theta}(\xi)|^2\lesssim_N B^{-N}$.
Finally, extending the integrals of the far terms to the whole space and applying Plancherel gives the squared integral bound $O_N(B^{-N}\|f\|_2^2)$, completing the proof.
\end{proof}

One choice that works throughout is $\delta=H^{-100n}$, $B=H^2$, and $N=20$.
The three factors in \eqref{hi:two} are then $H^{-19/2},H^{-24n},H^{-20}$, respectively, and their sum is at most $C_n H^{-9}$.
When we use only \eqref{hi:one}, taking $\eta=H^{-20n}$ gives $C_n H^{-2}\|U\|_2$.

\subsection{Jump counts and quadratic variation for Fourier truncations on the line}\label{jumpsec}
In this section we work on the real line. The estimates are independent of the geometric hypothesis $(G_n)$.
We first bound the number of disjoint frequency intervals at a fixed threshold, then sum over amplitudes to obtain Proposition~\ref{var}.
In Section~\ref{single} we apply this proposition along the central direction of each sector.
For $h\in L^2(\R)$, define in $L^2$ the truncation $C_t h=\cF^{-1}(\1_{(-\infty,t]}\wh h)$.
For pointwise increments we use the continuous representative
\[
 (C_b-C_a)h(x)=\int_a^b\wh h(\xi)e^{2\pi\mathrm i x\xi}\,d\xi
 \qquad(-\infty<a<b<\infty).
\]
Given a finite set $\Xi\subset\R$ and $\lambda>0$, let $N_\lambda(h)(x)$ be the largest possible number of pairwise disjoint intervals $(a,b]$ with endpoints in $\Xi$ and satisfying $|(C_b-C_a)h(x)|>\lambda$.
\begin{prop}\label{jump}
Uniformly for all $h\in L^2(\R)$,
\begin{equation}\label{jumpeq}
 \lambda^2\int_{\R}N_\lambda(h)(x)\,dx\lesssim\|h\|_2^2 .
\end{equation}
\end{prop}

In \eqref{jumpeq} we may take the supremum over $\lambda>0$ outside the integral. We keep $\lambda$ fixed throughout the proof.
For any fixed $r>2$, controlling jumps by $r$-variation alone gives $N_\lambda^{1/r}$, which falls short of the required $N_\lambda^{1/2}$.
Following the time-frequency decomposition and tree selection of Oberlin, Seeger, Tao, Thiele, and Wright (hereafter OSTTW) \cite[Sections~3--5]{O}, we estimate the distribution function directly on the product space of spatial points and indices of selected frequency intervals.
For the high-energy part, we first control the contributions of later trees to the same selected interval, then apply a jump estimate for smooth averages to the first tree.
For the low-energy part, the density takes account of all intervals selected at the same point.

\subsubsection{Jumps of smooth dyadic averages}
Let $\psi$ be a Schwartz function of integral one, and set $A_s h=s^{-1}\psi(\cdot/s)*h$, $s\in2^\Z$.
For the sequence $(A_s h)_s$ define $N_\lambda(Ah)$ by replacing the frequency intervals and Fourier truncation differences above by disjoint scale intervals $(s,t]$ and differences $A_t h-A_s h$.
Then
\begin{equation}\label{avgjump}
 \lambda^2\int N_\lambda(Ah)\lesssim_\psi\|h\|_2^2 .
\end{equation}
Indeed, consider dyadic averages $E_s$ over intervals of length $s$. First restrict to finitely many levels and proceed from coarse to fine.
Record the first level, then record a new level whenever the modulus of the difference between the average and the last recorded value first exceeds $\lambda/2$.
At the final level, record that level as well and keep the recorded value constant thereafter.
On any previously recorded interval $I$, the intervals recorded next partition $I$, so the difference between successive recorded averages has integral zero over $I$.
All earlier differences and the initial average are constant on $I$.
Thus the differences and the initial average are pairwise orthogonal.
Their sum equals the final average, so the sum of the squared norms of the differences is at most $\|h\|_2^2$.
Every scale interval of amplitude greater than $\lambda$ contains at least one record at which the difference exceeds $\lambda/2$ in modulus.
Here we include the terminal endpoint and exclude the initial endpoint in the direction of traversal.
Reversing the order of the scales still allows us to count disjoint intervals with this convention.
Thus $E_s$ satisfies \eqref{avgjump}. We also need the square function comparison
\[
 \sum_s\|(A_s-E_s)h\|_2^2\lesssim_\psi\|h\|_2^2 .
\]
We verify this directly.
Put $D_t=E_t-E_{2t}$ and $g=D_t h$.
When $s\ge2t$, we have $E_sg=0$, and $g$ has integral zero on each dyadic cell of length $2t$.
On each cell take the primitive $G$ starting at the left endpoint.
Then $G'=g$ and $\|G\|_2\le2t\|g\|_2$.
Transferring the derivative to the convolution kernel gives $\|A_sg\|_2\lesssim(t/s)\|g\|_2$.
When $s\le t$, we have $E_sg=g$.
Since $g$ is constant on dyadic cells of length $t$, we have $\|g(\cdot-y)-g\|_2\lesssim (|y|/t)^{1/2}\|g\|_2$, and hence $\|(A_s-E_s)g\|_2\lesssim(s/t)^{1/2}\|g\|_2$.
In $L^2$ we have $h=\sum_{t\in2^\Z}D_t h$, since $E_t h$ converges to $h$ as $t\downarrow0$ and to zero as $t\to\infty$.
Both limits follow first for continuous functions of compact support and then in general by $\|E_t\|_{2\to2}\le1$.
Young's inequality for the summable kernel in $\log_2(s/t)$, followed by orthogonality of the differences $D_t$, gives the desired estimate.

Each large jump of the smooth averages is the sum of a dyadic average difference and two endpoint errors.
At least one of the three terms has modulus greater than $\lambda/3$.
Count the first term at threshold $\lambda/3$ and use the preceding square sum for the other two, since each endpoint of disjoint scale intervals occurs at most twice.
Taking a monotone limit over finite ranges of levels proves \eqref{avgjump}.

\subsubsection{From disjoint selected intervals to wave packets with endpoint conditions}

To prove Proposition~\ref{jump}, suppose that $h\ne0$ and $\#\Xi\ge2$, and assume initially that $\Xi$ contains no dyadic rationals.
At each point, measurably select pairwise disjoint intervals $(a_i(x),b_i(x)]$ with endpoints in $\Xi$.
Pad the list with empty intervals given by $a_i=b_i=\min\Xi$ until it has $\#\Xi-1$ entries.
Empty intervals always contribute zero.
Put $\nu(D)=\int_{\R}\sum_i\1_D(x,i)\,dx$.
On this product space we will decompose the Fourier integrals over all selected intervals simultaneously into a bounded number of models, uniformly in all parameters.

\txt{Choice of frequency cells}
Temporarily fix one interval $(a,b]$.
Take the maximal half-open dyadic cells $J=[u,u+w)\subset(a,b)$ satisfying $u-a\ge w$ and $b-u-w\ge w$.
Every interior point belongs to arbitrarily small admissible dyadic cells, so these maximal cells are disjoint and cover the open interval.
Put
\[
 m=\lfloor(u-a)/w\rfloor,\qquad n=\lfloor(b-u-w)/w\rfloor .
\]
Here $m,n$ are positive integer distance parameters local to this section and unrelated to the spatial dimension.
Since the endpoints are not dyadic rationals, the cell $J$ is admissible exactly when $m,n\ge1$.
Recomputing the two distances from the endpoints of the parent shows that the parent is inadmissible exactly under the corresponding condition below.
\[
 \begin{array}{ll}
 J\text{ is a left child} & m=1\ \text{or}\ n\le2,\\
 J\text{ is a right child} & m\le2\ \text{or}\ n=1.
 \end{array}
\]

Let $w_-$ denote the length of the maximal cell immediately to the left of $J$.
If $m=1$, the adjacent cell of length $w$ on the left is inadmissible, whereas the one of length $w/2$ is admissible.
Thus $w_-=w/2$.
If $m\ge2$, the adjacent cell of length $w$ on the left is admissible.
It belongs to an admissible parent disjoint from $J$ of length $2w$ exactly when $J$ is a left child and $m\ge4$.
In that case $b-u<4w$, so the left neighbor has length $2w$ and cannot be enlarged further.
This gives the following mutually exclusive cases. We further fix each finite choice of index in each row.
\[
 \begin{array}{c|c|c|c}
 J\text{ within its parent}&m&n&w_-/w\\ \hline
 \text{Left}&1&\ge1&1/2\\
 \text{Left}&2,3&1,2&1\\
 \text{Left}&\ge4&1,2&2\\
 \text{Right}&1&\ge1&1/2\\
 \text{Right}&2&\ge1&1\\
 \text{Right}&\ge3&1&1
 \end{array}
\]
In particular, the lengths of both neighbors lie between $w/2$ and $2w$.

\txt{Smooth decomposition and time cells}
Take a nondecreasing $C^\infty$ function $\sigma$ such that $\sigma(t)=0$ for $t\le-1/100$ and $\sigma(t)=1$ for $t\ge1/100$.
We may take $\sigma(t)=\sin^2(\pi \chi(t)/2)$, where $\chi$ is a nondecreasing $C^\infty$ function with the same cutoff properties, so that $\sqrt{\sigma}$ and $\sqrt{1-\sigma}$ are also smooth.
Set
\[
 m_J(\xi)=\sigma((\xi-u)/w_-)-\sigma((\xi-u-w)/w).
\]
The two transition functions at each common boundary agree exactly, so $\sum_Jm_J=\1_{(a,b)}$ almost everywhere.
Since the transition intervals at the two ends are disjoint, we have $m_J\ge0$, and $\sqrt{m_J}$ is smooth and supported in $(11/10)J$.
After normalization to unit scale, it has only three possible shapes.

For every dyadic time cell $I$ of length $s=1/(2w)$ let $P=(I,J)$ and set
\[
 \phi_P(x)=s^{1/2}\cF^{-1}[\sqrt{m_J}](x-c(I)),\qquad
 c_P=\ang{h,\phi_P}.
\]
The functions $s^{1/2}e^{-2\pi\mathrm i c(I)\xi}$ form an orthonormal basis on the frequency interval $2J$, since $c(I)=(k+1/2)s$, $k\in\Z$.
Expanding $\sqrt{m_J}\wh h$ in this basis, multiplying by $\sqrt{m_J}$, and taking the inverse Fourier transform gives
\[
 \cF^{-1}(m_J\wh h)=\sum_{I:\,|I|=s} c_P\phi_P .
\]
This identity holds in $L^2$. We first use a common finite truncation for all selected intervals and pass to the limit at the end.

\txt{Endpoint conditions}
When the two indices $m,n$ are fixed, the conditions are equivalent to $a\in J-(m+1)w$ and $b\in J+(n+1)w$.
If the only restriction on $n$ is $n\ge n_0$, replace the latter condition by $b\ge u+(n_0+1)w$.
If $m$ has only a lower bound, set $\mathcal R h(x)=h(-x)$, replace $J$ by $[-u-w,-u)$, and take the new interval $(-b_i(-x),-a_i(-x)]$ at $x$.
The two distance parameters are interchanged, so the left index is fixed and the right index has only a lower bound.
The new multiplier is $m_J(-\xi)$, and the new wave packet is the reflection of the original packet.
Since $\mathcal R(C_b-C_a)h=(C_{-a}-C_{-b})\mathcal R h$, reflecting back recovers the original contribution.
This transformation preserves disjointness, $\nu$-measure, and the input norm.
Since the endpoints avoid the dyadic rationals, reflection preserves cell membership.
For each model we now fix one row of the table and the finite distance parameters in that row, again writing $m,n$ for the lower bounds.
We further sort $\log_2 w$ modulo $5$ and the cell index $u/w$ modulo $13$.
Once a model is fixed, the original cell $J$ (before reflection) must satisfy the left or right child condition specified in the table, and $w_-/w$ is fixed.
Thus the multiplier and wave packets for a given cell do not depend on the selected interval. The total number of models is independent of $\Xi$.

Within one fixed model, write $I_P=I$, $\omega_u(P)=J$, $s_P=|I_P|$, $w_P=|\omega_u(P)|=1/(2s_P)$, and $d_P=c(\omega_u(P))$. Set
\[
 \begin{aligned}
 \omega_l(P)&=\omega_u(P)-(m+1)w_P,\\
 \omega_h(P)&=\omega_u(P)+(n+1)w_P
     \quad\text{or}\quad [\inf\omega_u(P)+(n+1)w_P,\infty),
 \end{aligned}
\]
where $1\le m,n\le4$. For any finite collection of tiles $\cP$, let
\[
 F_i(x)=\sum_{P\in\cP}\varepsilon_{P,i}(x)c_P\phi_P(x),\qquad
 \varepsilon_{P,i}(x)=\1_{\{a_i(x)\in\omega_l(P),\,b_i(x)\in\omega_h(P)\}} .
\]
For an empty interval set $\varepsilon_{P,i}$ equal to zero. If $\varepsilon_{P,i}(x)=1$, we say that $P$ is active at $(x,i)$. We will prove that
\begin{equation}\label{modeljump}
 \nu\{(x,i):|F_i(x)|>\lambda\}\lesssim\lambda^{-2}\|h\|_2^2 .
\end{equation}

We record the wave packet properties needed in the proof.
Distinct scales differ by a factor of at least $32$, and the twelvefold dilates of distinct $\omega_u$ at the same scale are disjoint.
Write $B_P=(11/10)\omega_u(P)$ and let $D_P$ be the convex hull of $2\omega_l(P)$ and $2\omega_u(P)$.
All intervals and their dilates are taken closed on the left and open on the right.
If $P$ is active at $(x,i)$, the interior of $2\omega_u(P)$ lies in $(a_i,b_i)$.
Thus at a given $x$ each tile is active for at most one index.
In a fixed model each pair $(I_P,\omega_u(P))$ is counted only once.
Moreover, $\supp\wh\phi_P\subset B_P$. By scaling and integration by parts, for $j=0,1$ and every $N$ we have
\begin{equation}\label{jumppack}
 \left|\frac{d^j}{dx^j}\big(e^{-2\pi\mathrm i d_Px}\phi_P(x)\big)\right|
 \lesssim_N s_P^{-1/2-j}(1+|x-c(I_P)|/s_P)^{-N}.
\end{equation}

\subsubsection{Two summation estimates}
Write $\gamma_P=|c_P|/\sqrt{s_P}$. We first give an almost-orthogonality estimate of the same form as (23)--(27) of OSTTW.
Suppose a collection of tiles is partitioned into disjoint subcollections $\mathcal S_T$, with $I_P\subset I_T$ for each $P\in\mathcal S_T$.
Within a subcollection there is at most one tile for each time cell.
Assume that whenever two tiles $P,P'$ have intersecting intervals $B_P,B_{P'}$ and satisfy $s_{P'}<s_P$ and $P\in\mathcal S_T$, we have $I_{P'}\cap I_T=\varnothing$.
If $\gamma_P\le L$, put
\[
 A=\sum_T\sum_{P\in\mathcal S_T}|c_P|^2,\qquad U=\sum_T|I_T|.
\]
Then
\begin{equation}\label{orthjump}
 A^2\lesssim\|h\|_2^2(A+L\sqrt{AU}).
\end{equation}
Indeed, since $A=\ang{\sum_P c_P\phi_P,h}$, it suffices to estimate the squared norm of the wave packet sum in the inner product.
The same-scale terms contribute $O(A)$ by frequency separation and decay in time.
More precisely, the inner product vanishes for distinct frequency cells, and for identical frequency cells it is bounded in modulus by $C(1+|c(I_P)-c(I_{P'})|/s_P)^{-4}$.
Fixing one tile, we can sum this bound over the other and then use $2|c_Pc_{P'}|\le |c_P|^2+|c_{P'}|^2$. Put $W_I(x)=|I|^{-1}(1+|x-c(I)|/|I|)^{-6}$.
When $s_{P'}<s_P$, decay gives
\[
 |\ang{\phi_P,\phi_{P'}}|\lesssim
       (s_P/s_{P'})^{1/2}\int_{I_{P'}}W_{I_P}.
\]
Fix $P$ and multiply the bound for the inner product by $|c_{P'}|\le L\sqrt{s_{P'}}$.
After factoring out $CL\sqrt{s_P}$, we need only sum the corresponding integrals over $P'$.
Each wider interval $B_{P'}$ meeting $B_P$ must cover a portion of $B_P$ adjacent to its left or right endpoint.
Split the intervals accordingly into two groups.
In each group the intervals intersect pairwise, so their time cells are pairwise disjoint and lie outside $I_T$.
Here we have used the separation assumption above and frequency separation at a common scale.
Thus the contribution from different scales is at most
\[
 CL\sqrt A\left(\sum_T\sum_{P\in\mathcal S_T}
 s_P\left(\int_{I_T^c}W_{I_P}\right)^2\right)^{1/2}
 \lesssim L\sqrt{AU}.
\]
In the last step, summing over cells of each fixed length $s$ according to their distance from the boundary of $I_T$ gives $O(s)$, and we sum geometrically over $s\le|I_T|$.
In particular, if $L^2 U\lesssim A$, then $A\lesssim\|h\|_2^2$.

We will also use the following boundary estimate repeatedly.
Fix a dyadic interval $I$.
Suppose that the number of tiles per time cell of length $s\le |I|$ is uniformly bounded and that $\gamma_P\le L$.
Then
\begin{equation}\label{bdjump}
 \sum_{I_P\subset I}\int_{I^c}|c_P\phi_P|
   +\sum_{\substack{I_P\cap I=\varnothing\\s_P\le |I|}}\int_I|c_P\phi_P|
 \lesssim L|I| .
\end{equation}
The first sum is also restricted to $s_P\le|I|$.
For fixed $s$, both sums are bounded by $CLs\sum_{j\ge0}(1+j)^{-4}$, where $j$ is the integer part of the distance to the boundary in units of $s$.
Since each tile is active for at most one index at each point, this estimate also bounds the integrals of the absolute values on the product space with the factors $\varepsilon_{P,i}$ inserted.

\subsubsection{Large coefficients and the selection of high-energy trees}
For each $d\ge0$, consider separately the tiles with $2^d\lambda<\gamma_P\le2^{d+1}\lambda$.
Select tops $Q$ in decreasing order of time length, removing at each step all tiles with $I_P\subset I_Q$ and $B_P\cap B_Q\ne\varnothing$.
If two tops have intersecting frequency intervals $B_Q$ and intersecting time cells, the time cell of the later top must be contained in that of the earlier one, so the later tile would already have been removed at the earlier selection.
Thus the selected single-tile tops satisfy the hypotheses of \eqref{orthjump}.
Taking $L=2^{d+1}\lambda$ and using $L^2U\le4A$ gives
\[
 \sum_Q |I_Q|\lesssim (2^d\lambda)^{-2}\|h\|_2^2.
\]
Every tile removed by $Q$ satisfies $d_Q\in (2\omega_u(P))^\circ$, by same-scale separation and the scale ratio of at least $32$.
For $x\in I_Q$, discard the selected interval containing $d_Q$, if any.
At most one interval is discarded.
The remaining contributions occur only for $x\notin I_Q$.
For each $Q$, the number of removed tiles per time cell is bounded.
By \eqref{bdjump} the integral of their absolute values outside the top is at most $C2^d\lambda|I_Q|$.
Summing over $d$, we find that the $\nu$-measure discarded and the exterior integral are $O(\lambda^{-2}\|h\|_2^2)$ and $O(\lambda^{-1}\|h\|_2^2)$, respectively.

\txt{Admissible tops and two tile removal rules}
The remaining tiles all satisfy $\gamma_P\le\lambda$. If none remain, we skip the following steps.
We first fix the range of admissible top data for the entire procedure.
Let $M_\circ$ be the smallest integer such that all $I_P\times\omega_u(P)$ in the initial finite collection lie in $[-2^{M_\circ},2^{M_\circ}]^2$.
Restrict the top time cells to $[-2^{M_\circ},2^{M_\circ})$ and the top frequencies to the grid given by $|\xi_T|\le12\cdot 2^{M_\circ+10}$ with spacing $2^{-M_\circ-10}$.
The tile collection can only shrink during the procedure, and the admissible top data remain unchanged.
Write $\omega_T=[\xi_T-1/(4|I_T|),\xi_T+1/(4|I_T|))$.
Given a dyadic top time interval $I_T$ and an admissible top frequency $\xi_T$, we call a nonempty collection of tiles a regular tree if each tile satisfies $I_P\subset I_T$ and $\omega_T\subset D_P$.
The tiles that also satisfy $\xi_T\in 2\omega_l(P)$ form its left-overlapping part.
Thus the conditions on a nonempty left-overlapping regular tree $\mathcal S$ used to define energy are
\[
 I_P\subset I_T,\qquad \xi_T\in 2\omega_l(P),\qquad
 [\xi_T-1/(4|I_T|),\xi_T+1/(4|I_T|))\subset D_P.
\]
The energy of a tile collection is the supremum of $(|I_T|^{-1}\sum_{P\in\mathcal S}|c_P|^2)^{1/2}$ over all its left-overlapping regular subtrees and their associated top data.
The empty collection has energy zero.
There are only finitely many possible time tops, since their lengths are at least the shortest time-cell length in the collection.
The top frequency $c(\omega_l(P))$ needed for a single tile is an admissible grid point.
Indeed, a dyadic time cell cannot straddle the origin, so $s_P\le 2^{M_\circ}$, the number $w_P/2$ is an integer multiple of the grid spacing, and $|c(\omega_l(P))|\le 2^{M_\circ}+5w_P\le11\cdot2^{M_\circ}$.
While the remaining collection has energy greater than $\lambda$, choose among the above trees exceeding the threshold one with largest $\xi_T$.
Every single tile forms a left-overlapping tree with $I_T=I_P$ and $\xi_T=c(\omega_l(P))$, so each $\gamma_P$ is at most the energy of the remaining collection.
The collection actually removed contains the witnessing tree and is given by
\[
 \mathcal T=\{P\text{ still present}: I_P\subset I_T,\ \xi_T\in D_P\},\qquad
 \mathcal S_T=\{P\in\mathcal T:\xi_T\in 2\omega_l(P)\}.
\]
Here $\mathcal T$ may be larger than the maximal regular tree with the same top.
Removal tests only the top point $\xi_T$, without requiring containment of the entire interval $\omega_T$.
Since the set of possible witnessing trees can only shrink, the selected top frequencies are nonincreasing.
Moreover, $\sum_{P\in\mathcal S_T}|c_P|^2>\lambda^2|I_T|$.

The full collections $\mathcal S_T$ satisfy the hypotheses of \eqref{orthjump}.
Indeed, if $P\in\mathcal S_T$, $P'\in\mathcal S_{T'}$, $B_P\cap B_{P'}\ne\varnothing$, and $s_{P'}<s_P$, then
\[
 |\xi_T-d_{P'}|\le6w_P+0.55(w_P+w_{P'})<0.76w_{P'},\qquad
 \xi_{T'}\le d_{P'}-w_{P'} .
\]
Thus $T$ strictly precedes $T'$. In fact we have a slightly stronger inclusion.
The half-length of the top frequency interval is at most $w_P/2\le w_{P'}/64$, so the entire top frequency interval lies in $2\omega_u(P')$.
If $I_{P'}$ met $I_T$, we would have $I_{P'}\subset I_T$.
Since $\xi_T\in 2\omega_u(P')$, the tile $P'$ would already have been removed at the selection of $T$, a contradiction.
This also rules out such a pair of tiles within a single $T$. Uniqueness for a fixed time cell within a collection follows from same-scale separation.
We record the inclusion of the entire interval $\omega_T$ for the selection of regular trees in the low-energy argument below.
Applying \eqref{orthjump} with $L=\lambda$ gives
\begin{equation}\label{fullenergy}
 \lambda^2\sum_T|I_T|\le \sum_T\sum_{P\in\mathcal S_T}|c_P|^2\lesssim\|h\|_2^2 .
\end{equation}
This argument uses an upper bound only for the individual coefficients, allowing the full $\mathcal S_T$ to have energy above the threshold.

\subsubsection{Contributions of several trees to one selected interval}
For fixed $\mathcal T$, there is at most one tile per time cell, since tiles with intersecting intervals $D_P$ at the same scale must have the same frequency cell.
By \eqref{bdjump} and \eqref{fullenergy}, the integrals of the absolute values outside the respective $I_T$ sum to at most $C\lambda^{-1}\|h\|_2^2$ over all trees.
We now consider only $x\in I_T$. Discard all selected intervals satisfying
\begin{equation}\label{nearjump}
 b_i-a_i\ge(2|I_T|)^{-1},\qquad
 \dist(\xi_T,[a_i,b_i])\le 10/|I_T|
\end{equation}
With $r=(2|I_T|)^{-1}$, every such interval meets $[\xi_T-20r,\xi_T+20r]$ and has length at least $r$.
Apart from at most one interval at each end, all these intervals are contained in this range.
Thus for each $T$ we discard only a bounded number at each point, and the total $\nu$-measure discarded is $\lesssim\lambda^{-2}\|h\|_2^2$.
If $P\in\mathcal T$ is active at $(x,i)$, then $b_i-a_i\ge w_P\ge (2|I_T|)^{-1}$ and $\xi_T<b_i$.
If $P\notin\mathcal S_T$, we also have $\xi_T>a_i$, so the interval has already been discarded.
For an active tile on a surviving interval the only possibility is
\begin{equation}\label{edgejump}
 P\in\mathcal S_T,\qquad
 10/|I_T|<a_i-\xi_T\le \tfrac32 w_P .
\end{equation}

Take the union of all sets of pairs $(x,i)$ discarded above and fix a pair $(x,i)$ outside this union.
Consider all trees for which $x\in I_T$ and which have an active tile.
If the list is empty, there is nothing to do.
Otherwise, we call the earliest tree in the selection order the first tree.
Denote it by $T_1$. If a later tree $T_2$ has an active tile $P_2$, then
\[
 \xi_{T_2}\le\xi_{T_1}<a_i,\qquad
 10/|I_{T_1}|<a_i-\xi_{T_1}\le a_i-\xi_{T_2}\le\tfrac32 w_{P_2}.
\]
Thus $s_{P_2}<|I_{T_1}|$. Also, $\xi_{T_2},a_i\in 2\omega_l(P_2)$, so $\xi_{T_1}\in 2\omega_l(P_2)$.
If $I_{P_2}$ met $I_{T_1}$, we would have $I_{P_2}\subset I_{T_1}$ and the tile $P_2$ would already have been removed at the selection of $T_1$.
Hence $I_{P_2}\cap I_{T_1}=\varnothing$.
For fixed $T_1$, even when we consider all such later trees, the number of possible tiles per time cell is bounded, since $\xi_{T_1}\in2\omega_l(P_2)$.
Using the second term of \eqref{bdjump} to integrate all these later contributions over $I_{T_1}$ gives a bound of $C\lambda|I_{T_1}|$.
Summing over $T_1$, the total integral of the absolute values of these additional contributions is at most $C\lambda^{-1}\|h\|_2^2$.
We need no assumption that the wave packets are compactly supported on their respective time cells.

\subsubsection{Jump estimate for the first tree}
Split each $\mathcal S_T$ according to $\xi_T\in\omega_l(P)+j w_P$ into at most three subcollections, with $j\in\{-1,0,1\}$.
Denote one such subcollection by $\mathcal S$ and set
\[
 H_{\mathcal S}(x)=e^{-2\pi\mathrm i \xi_T x}\sum_{P\in\mathcal S} c_P\phi_P(x).
\]
The intervals $B_P$ at different scales are disjoint, and at the same scale we can sum by wave packet decay. Thus for arbitrary complex $b_P$,
\[
 \left\|\sum_{P\in\mathcal S}b_P\phi_P\right\|_2^2
 \lesssim\sum_{P\in\mathcal S}|b_P|^2 .
\]
In particular, $\|H_{\mathcal S}\|_2^2\lesssim\sum_{P\in\mathcal S}|c_P|^2$. We will also use the dual form of this synthesis estimate.

Fix $x$ and $i$, and list the scales that actually occur in $\mathcal S$ in increasing order.
The scales on which tiles are active form a single consecutive block, possibly empty.
To check this, note that $\omega_u$ is unique at each scale. For $j=0$, the intervals $\omega_l$ are nested.
For $j=1$, each $\omega_l$ is the left neighbor of the dyadic interval containing $\xi_T$.
If the left endpoint of the smaller original interval lies strictly to the right of that of the larger one, the shift is at least the length of the smaller interval.
Its left neighbor then lies inside the larger interval and is disjoint from the latter's left neighbor.
Thus, if a point $a_i$ belongs to the left neighbors at two scales, the original intervals have the same left endpoint.
All intervening original intervals have this same left endpoint, so their left neighbors also contain $a_i$.
The argument for the right neighbors when $j=-1$ is analogous.
For the condition on $b_i$, if $\omega_h$ is a right half-line, its left endpoint increases with $w_P$.
In the bounded case, the intervals $\omega_h$ at distinct scales are disjoint.
Both assertions follow because the finite endpoints of $\omega_h$ lie in $[\xi_T+2w_P,\xi_T+12w_P]$ and the ratio between scales is at least $32$.
This proves the consecutive block property.
These blocks are disjoint for distinct $i$, since at any given scale the frequency conditions hold for at most one $i$.

For $P\in\mathcal S$ and $\zeta\in B_P$, we have $0.225\le s_P|\zeta-\xi_T|\le3.275$.
In \eqref{avgjump}, choose $\wh\psi$ smooth, equal to one on $[-4,4]$ and supported in $[-6,6]$.
Since the scale ratio is at least $32$, the average $A_s H_{\mathcal S}$ is exactly the sum of the demodulated packets with $s_P\ge s$.
Here $s$ ranges over the scales that occur, with one extra scale at the end large enough to make the sum zero.
Indeed, the multiplier is one when $s_P\ge s$, whereas for $s_P<s$ we have $s|\zeta-\xi_T|\ge32\cdot0.225>6$, so it vanishes.
Thus the demodulated sum over a nonempty block equals the average at the first scale minus the average at the scale immediately following the last one.
For fixed $x$, the half-open scale intervals used in these differences are disjoint, by disjointness of the blocks.
By \eqref{avgjump},
\[
 \lambda^2\int\sum_i
 \1_{\{|\sum_{P\in\mathcal S}\varepsilon_{P,i}(x)c_P\phi_P(x)|>c\lambda\}}\,dx
 \lesssim_c \sum_{P\in\mathcal S}|c_P|^2
\]
for any fixed $c>0$. This first bounds the contribution of the subcollection over all $(x,i)$.
Restricting to the set on which $T$ is the first tree can only decrease the count.
Combining at most three subcollections per tree and summing over the trees by \eqref{fullenergy} gives the desired bound for the first tree.

\subsubsection{The low-energy remainder}
Let $\cP_0$ be the collection left after tree selection, of energy at most $\lambda$, and let $R_i$ be its output.
Given $0<M=\nu(D)<\infty$, choose $|z_i(x)|=\1_D(x,i)$ so that $R_i(x)z_i(x)=|R_i(x)|\1_D(x,i)$. Thus $\int\sum_i|z_i|^{3/2}=M$.
Here $D$ may include previously discarded intervals. We will prove
\begin{equation}\label{lowjump}
 \int_D |R_i(x)|\,d\nu(x,i)
 \lesssim \lambda^{1/3} M^{2/3}\|h\|_2^{2/3}.
\end{equation}
We give the selection arguments of OSTTW, Propositions~4.3 and~4.4, in the form needed here, and prove a single-tree bound for the product measure following their Proposition~5.1.
To specify the constants, define the density by
\[
 \sup_T\left(\frac1{|I_T|}\int
 \left(1+\frac{|x-c(I_T)|}{|I_T|}\right)^{-4}
 \sum_{i:a_i(x)\in\omega_T}|z_i(x)|^{3/2}\,dx\right)^{2/3},
\]
where the supremum runs over all nonempty regular trees in the remaining collection.
The empty collection has density zero. Both energy and density are monotone under inclusion of collections. We need three estimates.

\smallskip
\noindent (i) We can reduce the energy bound $a$ to $a/2$ by extracting trees whose top intervals have total length $\lesssim a^{-2}\|h\|_2^2$.
Again select witnessing trees of energy greater than $a/2$ in decreasing order of top frequency.
This time remove only the maximal regular tree with the same top data, checking the full inclusion $\omega_T\subset D_P$.
Since we proved $\omega_T\subset 2\omega_u(P')$ above, the separation argument still applies.
The left-overlapping tiles in all the removed trees satisfy $A>(a/2)^2 U$ whenever the removed collection is nonempty, and $\gamma_P\le a$.
Taking $L=a$ in \eqref{orthjump} gives the desired bound on the total length of the top intervals.

\smallskip
\noindent (ii) We can reduce the density bound $\mu$ to $\mu/2$ by extracting trees whose top intervals have total length $\lesssim \mu^{-3/2}M$.
At each step, among the witnessing tops for which the density expression exceeds $\mu/2$, choose one with longest time interval.
Remove the maximal regular tree with this top, then shift the top frequency left and right by $|\omega_T|$ and successively remove the corresponding maximal regular trees, ignoring empty trees.
All three tops have admissible grid frequencies, since $|\omega_T|$ is an integer multiple of the grid spacing and the original top interval lies in some $D_P$, well away from the outer boundary of the grid.

The unshifted witnessing rectangles $I_T\times\omega_T$ are pairwise disjoint.
Otherwise a later witnessing top would have $I_{T'}\subset I_T$ and $\omega_{T'}$ meeting $\omega_T$.
For every tile in that tree, $D_P$ contains $\omega_{T'}$ and has length at least $4|\omega_T|$, so it contains either $\omega_T$ or one of its two full-length neighbors.
Indeed, an interval of length at least $4|\omega_T|$ meeting $\omega_T$ without containing it must extend past one endpoint and cover the entire neighbor on that side.
The tile would therefore have been removed at the earlier step.
Decomposing the decaying weight into distance layers and using $\sum_{\ell\ge1}2^{-\ell}=1$, we can choose for each witnessing top an $\ell\ge1$ such that
\[
 |I_T|\lesssim 2^{-3\ell}\mu^{-3/2}
 \int_{2^\ell I_T}\sum_{i:a_i(x)\in\omega_T}|z_i(x)|^{3/2}\,dx .
\]
For fixed $\ell$, proceed greedily in decreasing order of top time length to select representatives with pairwise disjoint rectangles $2^\ell I_T\times\omega_T$.
Assign each remaining top to the first representative whose rectangle meets its own.
The original time intervals assigned to $T$ all lie in $3\cdot2^\ell I_T$, and their frequency intervals have length at least $|\omega_T|$ and meet $\omega_T$.
Split them into two groups according to whether they cover a portion of $\omega_T$ adjacent to its left or right endpoint.
The frequency intervals in each group intersect pairwise, so the original time intervals are pairwise disjoint.
Thus the sum of the top lengths assigned to this representative is at most $C2^\ell|I_T|$.
Applying the last display to the representatives counts each $(x,a_i(x))$ at most once.
The total top length in this layer is therefore at most $C2^{-2\ell}\mu^{-3/2}M$. Summing and including the shifted tops proves the claim.

\smallskip
\noindent (iii) Each regular tree extracted under the current energy bound $a$ and density bound $\mu$ satisfies
\[
 \int_\R\left|\sum_{P\in T}c_P\phi_P(x)
 \sum_i\varepsilon_{P,i}(x)z_i(x)\right|dx\lesssim a\mu|I_T|.
\]
We verify (iii) directly, without any further pointwise normalization of the test coefficients.
Split $T$ into the three left-overlapping subcollections indexed as before by $j=-1,0,1$, and one further subcollection with $\xi_T\notin2\omega_l(P)$.
We argue separately for each nonempty subcollection, keeping the same top.
Write $\mathcal B_P(x)=c_P\phi_P(x)\sum_i\varepsilon_{P,i}(x)z_i(x)$.
For a single tile, take the top $(I_P,c(\omega_l(P)))$.
Thus $\gamma_P\le a$, and the frequency interval in the density definition is precisely $\omega_l(P)$.
Since each tile is active for at most one index at each point, H\"older's inequality and wave packet decay give, for $d\ge0$,
\[
 \int_{\dist(x,I_P)\ge d}|\mathcal B_P(x)|\,dx
 \lesssim a\mu s_P(1+d/s_P)^{-10}.
\]
Outside $3I_T$, summation over $s_P$ gives the desired bound.
Time cells at the same scale are disjoint, since $\xi_T\in D_P$ and same-scale separation force uniqueness of the frequency band.

Inside $3I_T$, take maximal dyadic cells $J\subset 3I_T$ such that $3J$ contains none of the $I_P$ in this subcollection.
These cells partition $3I_T$. For $s_P\le |J|$, the interval $I_P$ must be disjoint from $3J$, hence at distance at least $|J|$ from $J$.
Summing the last estimate by distance at a fixed scale gives $O(a\mu s_P)$. We sum by distance in the same way for $|J|<s_P<128|J|$.
Thus on $J$ the total contribution from $s_P<128|J|$ is at most $Ca\mu |J|$.

If $s_P\ge128|J|$ for some tile, then $|J|\le |I_T|/128$, so the dyadic parent still lies in $3I_T$.
Let $\Omega_J$ be the union of the $\omega_l(P)$ for these tiles.
By maximality of $J$, there is a tile $P_*$ in this subcollection with $I_{P_*}\subset3\operatorname{par}(J)$, where $\operatorname{par}(J)$ denotes the dyadic parent.
Since $|I_{P_*}|\le6|J|$ and both lengths are powers of two, take the dyadic cell $J'$ containing $I_{P_*}$ of length $\max(s_{P_*},|J|)$.
Then $J'\subset I_T$, $|J'|\le4|J|$, and $\dist(J,J')\lesssim |J|$.
Form a regular tree with the single tile $P_*$, take $J'$ as the time top, and write $h'=1/(4|J'|)$.
For the two subcollections $j=0,1$ take top frequency $\xi_T$.
For the subcollection $j=-1$ take $\xi_T+h'$, and for the subcollection without left overlap take $\xi_T-h'$.
All are admissible grid points.
Normalizing $\omega_l(P_*)$ to $[0,1)$ gives $D_{P_*}=[-1/2,m+5/2)$.
In the three cases above the original top $\xi_T$ lies in $[0,3/2)$, $[-1/2,0)$, and $[3/2,m+5/2)$, respectively.
Since $2h'\le w_{P_*}$, the shifted top frequency interval of half-length $h'$ still lies in $D_{P_*}$.
It also covers $\Omega_J$, since every point of each $\omega_l(P)$ is at distance at most $7/(256|J|)<1/(16|J|)\le h'$ from $\xi_T$, and in the last two cases the intervals lie entirely to the right and left of $\xi_T$, respectively.
Set
\[
 Z_J(x)=\left(\sum_{i:a_i(x)\in\Omega_J}|z_i(x)|^{3/2}\right)^{2/3}
 .
\]
Since the density weight for $J'$ has a positive lower bound on $J$, we have $\int_J Z_J^{3/2}\lesssim \mu^{3/2}|J'|$, and H\"older's inequality gives $\int_J Z_J\lesssim\mu |J|$.

In the subcollection without left overlap, every active interval contains $\xi_T$ in its interior, so at fixed $x$ there is at most one active index $i$.
The intervals $\omega_l(P)$ at different scales are disjoint, since their points have distances from $\xi_T$ in $[w_P/2,7w_P]$.
Thus only one scale occurs, and the sum of the absolute values of its wave packets weighted by the corresponding coefficients is at most $CaZ_J(x)$.
In a left-overlapping subcollection $\mathcal S$, let $V=V^3(A_sH_{\mathcal S}:s\in 2^\Z)$ be the cubic variation with the initial value omitted.
That is, take the supremum over finite increasing scale sequences of the cube root of the sum of the cubed moduli of successive increments.
Here $H_{\mathcal S}$ and $A_s$ are as in the first-tree argument.
By \eqref{avgjump}, $\|V\|_{2,\infty}\lesssim\|H_{\mathcal S}\|_2\lesssim a|I_T|^{1/2}$.
Indeed, first exclude the set where some single jump exceeds $t$. Its measure is at most $Ct^{-2}\|H_{\mathcal S}\|_2^2$.
At the remaining points, $V^3$ (here the cube of $V$) is bounded by $8\sum_{\lambda\in2^\Z,\lambda\le t}\lambda^3N_\lambda(AH_{\mathcal S})$.
Integrating and applying Chebyshev's inequality gives the claim.

Fix $x\in J$ and list the scales occurring in this subcollection in increasing order, appending $32s_{\max}$.
Keeping only $s_P\ge128|J|$ amounts to taking a final segment of this sequence, so the active scales for each $i$ still form a consecutive block.
For a nonempty block, denote its first scale and the scale immediately after its last by $s_i,t_i$, respectively.
Keep the intervals selected at $x$ fixed. By the representation as a difference of averages in the first-tree argument, for any $y\in J$ we have
\[
 e^{-2\pi\mathrm i\xi_T y}
 \sum_{\substack{P\in\mathcal S\\s_P\ge128|J|}}
 \varepsilon_{P,i}(x)c_P\phi_P(y)
 =(A_{s_i}-A_{t_i})H_{\mathcal S}(y).
\]
The $(s_i,t_i]$ are pairwise disjoint and the corresponding endpoints $a_i(x)$ all lie in $\Omega_J$.
Multiplying by $z_i(x)$ and summing over $i$, we see by H\"older's inequality with exponents $3/2,3$ that the modulus of the sum is at most $Z_J(x)V(y)$.
At scale $s$, the sum of the absolute values of the derivatives of the demodulated $c_P\phi_P$ is at most $Ca/s$, by $\gamma_P\le a$, $|d_P-\xi_T|\le6w_P$, and \eqref{jumppack}.
Since each tile is active at most once, the error in changing the point of evaluation is at most $CaZ_J(x)\sum_{s\ge128|J|}|J|/s\lesssim a Z_J(x)$, where we sum over powers of two.
Averaging over $y\in J$ and then integrating in $x$ gives a contribution of at most $C\mu(a|J|+\int_J V)$.
The intervals $J$ are disjoint, and $\int_{3I_T} V\lesssim |I_T|^{1/2}\|V\|_{2,\infty}\lesssim a|I_T|$.
This proves (iii).

\smallskip
Starting with a sufficiently negative integer $j$, successively lower the energy and density bounds to
\[
 a_j=\min(\lambda,\,2^{-j/2}M^{-1/2}\|h\|_2),\qquad \mu_j=2^{-2j/3}.
\]
There is a finite initial bound for the density because there are only finitely many indices.
In passing from $j$ to $j+1$, first use (ii) to reduce the density to at most $\mu_j/2\le\mu_{j+1}$.
Only if $a_{j+1}<a_j$ do we use (i) to reduce the energy to at most $a_j/2\le a_{j+1}$. In that case $a_j^{-2}\|h\|_2^2\lesssim 2^jM$.
The top intervals of the trees extracted by (i) and (ii) have total length $\lesssim 2^j M$, and every extracted tree satisfies both current bounds.
Decompose $\int_D |R_i|\,d\nu=\int\sum_i R_i(x)z_i(x)\,dx$ according to the collections of removed tiles.
Applying (iii) tree by tree bounds the total contribution by
\[
 CM\sum_{j\in\Z} 2^{j/3}\min(\lambda,\,2^{-j/2}M^{-1/2}\|h\|_2)
 \lesssim \lambda^{1/3}M^{2/3}\|h\|_2^{2/3}.
\]
For the last step, split at $2^j\asymp\|h\|_2^2/(\lambda^2 M)$. Both sides are geometric series.
Since the collection is finite, the argument ends as the remaining energy tends to zero.
This proves \eqref{lowjump}.
Taking any subset of $\{|R_i|>c\lambda\}$ of finite measure as $D$ gives $\nu\{|R_i|>c\lambda\}\lesssim_c\lambda^{-2}\|h\|_2^2$.

\txt{Combining the estimates and using a common truncation}
Let $\mathcal E$ be the union of the sets of point-interval pairs $(x,i)$ discarded in the large-coefficient step and in \eqref{nearjump}.
On $\mathcal E^c$ write $F_i=U_i+V_i+R_i$, where $U_i$ collects the contributions outside the top time intervals and the contributions of all trees after the first on a given interval, and $V_i$ is the first-tree contribution, taken to be zero when there is no first tree.
The preceding estimates give
\[
 \nu(\mathcal E)+\lambda^{-1}\int_{\mathcal E^c}|U_i|\,d\nu
 +\nu\big(\mathcal E^c\cap\{|V_i|>\lambda/3\}\big)
 +\nu\{|R_i|>\lambda/3\}
 \lesssim\lambda^{-2}\|h\|_2^2 .
\]
Applying Chebyshev's inequality to $U_i$ proves \eqref{modeljump}.

In each model, first restrict the frequency cells by $2^{-N}\le w_P\le2^N$ and $|d_P|\le2^N$, then the time cells by $|c(I_P)|\le B$.
The truncation is independent of $(x,i)$.
For a fixed endpoint pair $(a,b)$, first let $B\to\infty$. The orthogonal expansion on each frequency cell yields a finite sum of multipliers.
Next let $N\to\infty$.
By $0\le\sum_{J\text{ chosen}}m_J\le1$ and dominated convergence, the sum over all models converges in $L^2$ to $(C_b-C_a)h$.
Here the reflected models have been reflected back to the original variable.
Since the endpoint pairs are finite in number, we may pass to a common diagonal subsequence along which the truncations converge almost everywhere simultaneously for all pairs.
If the total number of models is $B_0$, apply \eqref{modeljump} to each model at threshold $\lambda/B_0$ and take the union before passing to the limit.
Fatou's lemma preserves the estimate for strict superlevel sets.
For an arbitrary finite $\Xi$, select at each point the first family of disjoint intervals in a fixed ordering that realizes $N_\lambda$.
The selection is measurable since it involves only finitely many comparisons.
Approximate the identity on $\Xi$ by a sequence of strictly order-preserving maps whose images avoid the dyadic rationals.
Moving both endpoints of every selected interval to their images preserves shared endpoints and disjointness.
Local integrability of $\wh h$ makes the interval integrals continuous in their endpoints, so every increment originally above the threshold eventually remains above it.
Another application of Fatou's lemma proves Proposition~\ref{jump}.\hfill$\square$

\subsubsection{Maximal bounds at both exponents from the same tree estimates}

To avoid invoking a separate one-dimensional maximal theorem in the summation below, we deduce the two bounds we need from the preceding energy and density estimates.
Write $T_\Xi h=\max_{a<b,\ a,b\in\Xi}|(C_b-C_a)h|$, with the convention that the value is zero if $\#\Xi<2$. If $|h|\le\1_F$ and $|F|<\infty$, then
\begin{equation}\label{jumpweak}
 |\{T_\Xi h>v\}|\lesssim_p v^{-p}|F|,\qquad
 p=3\ \text{or}\ p=12/7,\quad v>0 .
\end{equation}
It suffices to prove this for one model and any finite tile collection.
We now select just one interval at each point, so the measure of a test set is its spatial measure.
Fix $0<|E|<\infty$, put $\rho=|F|/|E|$, and consider only $\rho>0$.
We choose $E'\subset E$ with $|E'|\ge |E|/2$ and bound the integral of the absolute value of the model output over $E'$ by
\[
 C|E|\min\{\rho^{1/3},\rho^{7/12}\}.
\]
Taking $E$ to be an arbitrary subset of finite measure of the superlevel set gives both distributional estimates.
In the single-tree estimates below we use a test function supported on $E'$ and of modulus one there, chosen to cancel the phase of the entire model output.
We keep this same test function throughout the grouping and tree selection, so $M$ in the density selection equals $|E'|\le |E|$.

\txt{A local energy bound}
Suppose that for some $\sigma>0$ every $I_P$ contains a point where $M_{\rm HL}\1_F\le\sigma$, where we use the one-dimensional uncentered Hardy--Littlewood maximal function.
Then the energy of the collection is $\lesssim\sigma$.
Indeed, take any left-overlapping regular tree and decompose $e^{-2\pi\mathrm i\xi_Tx}h(x)$ as follows.
Put $\Omega=\{M_{\rm HL}\1_F>\sigma\}$ and partition $\Omega$ into maximal dyadic cells $Q$ satisfying $3Q\subset\Omega$.
Each $3\operatorname{par}(Q)$ contains a point of the complement, so $\int_Q|h|\lesssim\sigma|Q|$.
Averaging on each $Q$ gives a good part $g$ and mean-zero remainders $b_Q$ on the respective $Q$, with $\|g\|_\infty\lesssim\sigma$ and $\|b_Q\|_1\lesssim\sigma|Q|$.
In what follows, demodulate all wave packets by the same frequency.
For $\1_{3I_T}g$, the wave packet synthesis bound in the first-tree argument and duality give a sum of squared coefficients $\lesssim\sigma^2|I_T|$.
For $g$ outside $3I_T$, each coefficient has modulus at most $C\sigma\sqrt{s_P}(s_P/|I_T|)^2$, and summing over scales gives the same bound.

Write $s=s_P$ and $q=|Q|$. If $q>s$, then $I_P$ meets $\Omega^c$ and $3Q\subset\Omega$, so $\dist(I_P,Q)\ge q-s\ge q/2$.
By the mean-zero property of $b_Q$ and the derivative estimate \eqref{jumppack} after demodulation, the modulus of each coefficient is at most
\[
 C\sigma\sqrt{s}\,u_{P,Q},\qquad
 u_{P,Q}=(q/s)^2(1+\dist(I_P,Q)/s)^{-10}.
\]
For fixed $P$, we have $\sum_Q u_{P,Q}\lesssim1$.
Indeed, when $q\le s$, we can bound each term by $Cs^{-1}\int_Q(1+\dist(y,I_P)/s)^{-8}dy$, and for $q>s$ the lower bound on distance above gives the same estimate.
Conversely, for fixed $Q,s$, the intervals $I_P$ at this scale are disjoint. Thus writing $d_Q=\dist(I_T,Q)$ gives
\[
 \sum_{P:s_P=s}s\,u_{P,Q}
 \lesssim \frac{q^2}{s}(1+d_Q/|I_T|)^{-3}(1+q/s)^{-2}.
\]
Here we first factor out the two decay terms and then sum by distance using the remaining fifth power of decay.
Summing over $s$ in the two ranges $s\le q$ and $s>q$ gives $Cq(1+d_Q/|I_T|)^{-3}$.
Since $I_T$ also meets $\Omega^c$, we have $q\le d_Q+|I_T|$, so the sum over $Q$ is at most $C\int_{\R}(1+\dist(y,I_T)/|I_T|)^{-3}dy\lesssim |I_T|$.
Thus the sum of squared coefficients for the bad part is at most $C\sigma^2\sum_{P,Q}s_Pu_{P,Q}\lesssim\sigma^2|I_T|$, proving the energy bound.

\txt{Tree selection by distance from the test set}
If $\rho\ge1$, take $E'=E$ and estimate the energy with $\sigma=1$.
If $\rho<1$, the weak $(1,1)$ bound for the one-dimensional maximal function allows us to take $E'=E\cap\{M_{\rm HL}\1_F\le C_0\rho\}$, where $C_0$ is a sufficiently large absolute constant.
Group the tiles according to the smallest power of two $D\ge1$ for which $D I_P$ meets $E'$.
The energy of group $D$ is at most $CD\rho$.
Indeed, any interval of length at least $s_P$ meeting $I_P$ contains the above test point after dilation by a factor of $O(D)$.
Thus its original average of $\1_F$ is at most $CD\rho$.
For intervals shorter than $s_P$ containing a point of $I_P$, we need consider only $\1_{F\cap3I_P}$.
Since $|F\cap3I_P|\lesssim D\rho s_P$, a second application of the weak $(1,1)$ bound gives a point of $I_P$ where $M_{\rm HL}\1_F\le C'D\rho$, so the preceding local energy bound applies.

For a tree in group $D$ with energy bounded by $a$ and density bounded by $\mu$, the single-tree integral is at most
\[
 Ca|I_T|\min(\mu,D^{-10}).
\]
The first term is (iii). For tests with one interval the density always has an absolute bound, giving the second term as well when $D<8$.
For $D\ge8$ we have $\dist(y,E')\asymp Ds_P$ whenever $y\in I_P$.
Thus each point lies in only a bounded number of time cells of this tree, since only a bounded number of scales are possible and the time cells at any one scale are disjoint.
Consequently, $\sum_{P\in T}s_P\lesssim |I_T|$.
Integrating directly over $E'$ using $\gamma_P\le a$ and \eqref{jumppack}, then summing, gives the second term.

\txt{Summation over the trees}
As in (i)--(iii) after \eqref{lowjump}, take the energy and density bounds to be
\[
 a_j=C\min(B,\,2^{-j/2}\sqrt\rho),\qquad
 \mu_j=C\min(1,2^{-2j/3}),\qquad j\in\Z .
\]
For $\rho\ge1$ take $B=1$, and for group $D$ when $\rho<1$ take $B=D\rho$.
Perform each selection only when the corresponding bound decreases.
Thus at each step the top intervals of the extracted trees have total length $\lesssim 2^j|E|$.
For $\rho\ge1$, applying (iii) and dividing the total integral by $|E|$ gives the upper bound
\[
 C\sum_j2^j a_j\mu_j\lesssim\rho^{1/3},
\]
where we sum over the ranges $2^j\le1$, $1<2^j\le\rho$, and $2^j>\rho$.
For $\rho<1$, use $\min(\mu_j,D^{-10})\le\mu_j^{7/8}D^{-5/4}$. The integral for group $D$ divided by $|E|$ is then at most
\[
 CD^{-5/4}\sum_j 2^{5j/12}\min(D\rho,2^{-j/2}\sqrt\rho)
 \lesssim D^{-5/4+1/6}\rho^{7/12}.
\]
This follows by splitting the sum at $2^j\asymp (D^2\rho)^{-1}$. Summing over dyadic $D$ gives the required integral estimate.

At each point select a pair of endpoints attaining the maximum.
Using the common truncation and endpoint approximation at the end of the proof of Proposition~\ref{jump}, first estimate the superlevel set for each model at threshold $v/B_0$, then take the union and apply Fatou's lemma.
Since truncation affects only the tile collection, $|h|\le\1_F$ holds throughout. This gives \eqref{jumpweak}.

\subsubsection{Logarithmic order of the quadratic variation with finitely many increments}
For a positive integer $K$ and a finite endpoint set $\Xi$, let
\[
 W_K h=\sup_{\substack{t_0<\cdots<t_d,\ t_i\in\Xi\\1\le d\le K}}
 \left(\sum_{i=1}^d|C_{t_i}h-C_{t_{i-1}}h|^2\right)^{1/2}.
\]
An empty supremum is taken to be zero.
\begin{prop}\label{var}
For every $K\ge1$, we have the uniform estimate
\begin{equation}\label{varbound}
 \|W_K h\|_2\lesssim\sqrt{L_1(K)}\,\|h\|_2 .
\end{equation}
The same bound holds for any family of at most $K$ pairwise disjoint intervals, with no requirement that successive intervals share an endpoint.
The constant is independent of the endpoint set.
\end{prop}
\begin{proof}
For each nonzero increment, let $\mu$ be the largest power of two strictly less than its modulus. The modulus is then at most $2\mu$.
Even for an arbitrary family of at most $K$ pairwise disjoint intervals, the sum of squared increments is at most $4\sum_{\mu\in2^\Z}\mu^2\min\{K,N_\mu(h)\}$.
We prove that
\begin{equation}\label{middlejump}
 \sum_{\mu\in2^\Z}\mu^2\int_\R\min\{K,N_\mu(h)\}\,dx
 \lesssim L_1(K)\|h\|_2^2 .
\end{equation}
For each $\mu$, split $h$ into three terms according to $|h|<\mu/K^2$, $\mu/K^2\le|h|\le K^4\mu$, and $|h|>K^4\mu$.
Every jump larger than $\mu$ has at least one term whose increment has modulus greater than $\mu/3$, so the truncated count is bounded by the sum of the corresponding truncated counts of the three terms at threshold $\mu/3$.
For the middle term use \eqref{jumpeq}.
Each nonzero value belongs to only $O(L_1(K))$ middle amplitude ranges, giving a total contribution at most $CL_1(K)\|h\|_2^2$.

For either remaining term $g$, we have $\min(K,N_{\mu/3}(g))\le K\1_{\{T_\Xi g>\mu/3\}}$. Write $F_d=\{2^d\le |h|<2^{d+1}\}$ and $g_d=g\1_{F_d}$.
If $T_\Xi g>\mu/3$, then for some $d$ we have
\[
 T_\Xi g_d>c\mu\min(2^d/\mu,\mu/2^d)^{1/48}
\]
where $c$ is an absolute constant small enough that the right-hand side sums over $d$ to at most $\mu/3$.
We may first take finitely many $d$ and then pass to the limit by $L^2$ convergence, since $\|(C_b-C_a)u\|_\infty\le(b-a)^{1/2}\|u\|_2$ and there are only finitely many candidate intervals.
When $2^d\le\mu$, the $p=3$ bound in \eqref{jumpweak} shows that the set in the last display has measure at most $C(2^d/\mu)^{5/2}|F_d|$, since $3(1-1/48)>5/2$.
When $2^d\ge\mu$, use $p=12/7$. Since $(12/7)(1+1/48)=7/4$, we obtain $C(2^d/\mu)^{7/4}|F_d|$.
The small-amplitude term can occur only for $\mu>K^2 2^d$, and the large-amplitude term only for $\mu<2^{d+1}/K^4$.
In the latter case, since $\mu$ is dyadic, we have $2^d\ge\mu$.
For each $d$, the two corresponding coefficient sums satisfy
\[
 K\!\sum_{\mu>K^2 2^d}\!\mu^2(2^d/\mu)^{5/2}
 +K\!\sum_{\mu<2^{d+1}/K^4}\!\mu^2(2^d/\mu)^{7/4}\lesssim 2^{2d}.
\]
Thus the total contribution of the two tails is at most $C\sum_d 2^{2d}|F_d|\lesssim\|h\|_2^2$.
This proves \eqref{middlejump} and hence \eqref{varbound}.
By taking an increasing sequence of finite sets, we can allow endpoints in any fixed countable set.
If $\wh h$ is locally integrable, the increments can be defined by Fourier integrals and depend continuously on the finite endpoints.
Simultaneously approximating the distinct endpoints of disjoint intervals in an order-preserving way allows all real endpoints.
In particular, $L^2$ inputs already satisfy this local integrability condition by Cauchy--Schwarz.
\end{proof}

\txt{Sharpness of the dependence on the number of intervals}
Let $\wh h=\1_{[0,1]}$. For $1\le x\le K/2$, take $t_i=i/(2x)$, $0\le i\le\lfloor2x\rfloor$.
Each successive difference has modulus $1/(\pi x)$.
Fix $\Xi_K=[0,1]\cap (100K)^{-1}\Z$ and round each endpoint down to a point of $\Xi_K$.
This changes each difference by at most $2/(100K)$.
Since the original step size satisfies $1/(2x)\ge 1/K$, the rounded endpoints are still strictly increasing.
Using this $\Xi_K$ to define $W_K$ gives
\[
 \|W_Kh\|_2^2\gtrsim\int_1^{K/2}\frac{\lfloor 2x\rfloor}{x^2}\,dx
 \gtrsim\log K\qquad (K\ge4).
\]
Since $\|h\|_2=1$, the dependence in \eqref{varbound} on the number of intervals is already sharp in one dimension.
This example tests the one-dimensional variation constant and gives no lower bound on the regularity required for the spherical maximal operator.

\subsection{From one-dimensional variation to single-level endpoint lists}\label{single}
We return to the fixed spatial dimension $n\ge2$ and retain the notation $C_t$ and $W_K$ of Section~\ref{jumpsec}. Let
\[
 \mathcal W(K)=1+\sup_{\Xi\subset\R,\ \#\Xi<\infty}\|W_K\|_{2\to2}.
\]
By Proposition~\ref{var}, $\mathcal W(K)\lesssim L_1(K)^{1/2}$. Thus for every fixed $r>2$ we have
\begin{equation}\label{vrfix}
 \mathcal W(K)\lesssim_r K^{1/2-1/r}.
\end{equation}
On $\R^n$ let $t(\xi)=|\xi|-1$. For $0\le u\le1$ write $P_u F=\cF^{-1}(\1_{\{0<t\le u\}}\wh F)$, $\cD_j=[0,1]\cap 2^{-j}\Z$.
Let $\cQ_j$ be the grid of half-open cubes of side length $2^{j/2}$, and let $Q_j(x)$ denote the cube containing $x$.
Write
\[
 \cP(v,h)=\sum_a P_a(\1_{\{v=a\}}h)
\]
for the adjoint operator associated with a measurable finite-valued selection $v$.
Where $h=0$, we may take $v=0$.
Writing $P_vF(x)=P_{v(x)}F(x)$ for the corresponding linearization, we have $P_v^*h=\cP(v,h)$.
Write $\|g\|_{2,\infty}=\sup_{\lambda>0}\lambda|\{|g|>\lambda\}|^{1/2}$.
\begin{lem}\label{list}
Suppose that on each $Q\in\cQ_j$, the function $v$ takes at most $K$ values in $\cD_j$ on the set where $h\ne0$. Then
\begin{equation}\label{li}
 \|\cP(v,h)\|_2\lesssim L_1(K)\mathcal W(4K)\,\|h\|_2 .
\end{equation}
\end{lem}
\begin{proof}
By duality we estimate $\langle P_v F,h\rangle$. We may first restrict $h$ to a finite union of cubes.
Since $v$ takes values in a finite grid, $\cP(v,\cdot)$ is a finite sum of bounded operators, so we may pass to an $L^2$ limit at the end.
Take $w=2^{-j}$ and $q=w^{-1/2}$. We may first restrict the Fourier support of $F$ to $1<|\xi|\le2$.
Following the sector decomposition in \cite[Section~2]{P}, take a maximal $(100q)^{-1}$-separated net $\{v_\theta\}$ on the unit sphere and assign each frequency to the nearest net point in direction, breaking ties in a fixed order.
Denote the functions corresponding to these sectors by $F_\theta$. Then $\sum_\theta\|F_\theta\|_2^2=\|F\|_2^2$.
Within each sector we have $0\le |\xi|-\xi\cdot v_\theta<w$, so replacing the upper cutoff by $\xi\cdot v_\theta\le1+u$ produces errors $E_u$ whose frequency bands are pairwise disjoint for distinct grid points.
For any family of at most $N$ ordered disjoint increments, the square root of the sum of the squared errors is at most $2(\sum_u|E_u|^2)^{1/2}$.
For the flat cutoffs, apply the definition of $\mathcal W$ along $v_\theta$ and then integrate in the transverse variables.
Once the gaps between $N$ disjoint intervals are filled, there are at most $2N$ successive differences in all. Consequently,
\begin{equation}\label{sector}
 \left\|\sup_{(a_i,b_i]}\left(\sum_{i=1}^N|(P_{b_i}-P_{a_i})F_\theta|^2\right)^{1/2}\right\|_2
 \lesssim \mathcal W(2N)\,\|F_\theta\|_2 ,
\end{equation}
where the supremum is over disjoint intervals with endpoints in $\cD_j$, allowing empty intervals.
We can choose intervals pointwise because we first take the maximum over the finite endpoint set along each line and then integrate.
Later we also use \eqref{sector} on a fixed compact annulus for the sharp projections onto $t(\xi)\in(a_i,b_i]$.
Provided all endpoints belong to the same translated grid of spacing $w$ and the sector is narrow enough that $|\xi|-\xi\cdot v_\theta<w$, the error bands remain pairwise disjoint and the proof is unchanged.

Fix an integer $d_0>n/2$.
Choose smooth real multipliers $M_\theta$ equal to one on the corresponding sectors, with bounded overlap of their supports and, for $|\beta|\le d_0$, symbol derivatives of order $\beta$ bounded by $O_\beta(q^{|\beta|})$.
For example, use a fixed smooth radial cutoff and a smooth cutoff on the sphere centered at $v_\theta$ with inner and outer radii $(100q)^{-1}$ and $(50q)^{-1}$, respectively.
Let $\omega_Q=1+|x-c(Q)|^{2d_0}/q^{2d_0}$. Translating to the cube center and applying Plancherel and the product rule gives
\[
 \sum_\theta\int\omega_Q|M_\theta b|^2\lesssim\|b\|_2^2
 \quad(b=\1_Q b),\qquad \sup_x\sum_Q\omega_Q(x)^{-1}\lesssim1 .
\]
Omit cubes on which the test function vanishes identically.
On each remaining cube, extend the ordered list to length $2^p$ by repeating its last value, where $p=\lceil\log_2 K\rceil$, and prepend zero.
Decompose each selected prefix into aligned dyadic blocks, at most one of each length.
For a fixed length $2^l$, let $I$ denote a block of indices, $\Delta_{Q,I}$ the difference between the truncations at its endpoints, and $h_{Q,I}$ the part of $h$ in $Q$ that uses this block.
Thus $\sum_{Q,I}\|h_{Q,I}\|_2^2\le\|h\|_2^2$. Moving $M_\theta$ onto the test function and applying weighted Cauchy--Schwarz gives
\[
 \abs{\sum_{\theta,Q,I}\ang{\Delta_{Q,I}F_\theta,M_\theta h_{Q,I}}}
 \lesssim \|h\|_2
 \left(\sum_{\theta,Q}\int\omega_Q^{-1}\sum_I|\Delta_{Q,I}F_\theta|^2\right)^{1/2}.
\]
Let $N=2^{p-l}$. By \eqref{sector} and summability of the weights, the right-hand side is at most $C \mathcal W(2N)\|F\|_2\|h\|_2$.
Summing over $0\le l\le p$ proves \eqref{li}.
\end{proof}

\subsection{A preliminary estimate for the full grid and a stopping rule}\label{full}
We first prove a weak-type bound.
In Section~\ref{sec:monotonedepth} we will use the marking procedure and cross-term estimate from its proof at several depths for the same test function.
Take $J\ge1$ and $H=1+J$. Put
\[
 a_n=100n^2+2n+6,\qquad K_H=\lceil C_n H^{a_n}\rceil,\qquad
 \mathcal B(H)= L_1(H)^2\mathcal W(4K_H),
\]
where $C_n$ is fixed and sufficiently large. By \eqref{vrfix}, for every $\varepsilon>0$ we have
\begin{equation}\label{bsmall}
 \mathcal B(H)\lesssim_{n,\varepsilon} H^\varepsilon .
\end{equation}
Indeed, first fix $r>2$ so that $a_n(1/2-1/r)<\varepsilon/2$, then use $L_1(H)^2\lesssim_\varepsilon H^{\varepsilon/2}$.
Proposition~\ref{var} also gives
\begin{equation}\label{bquant}
 \mathcal B(H)\lesssim_n L_1(H)^{5/2}.
\end{equation}

On each $Q\in\cQ_j$ suppose we are given a nonempty list $\LL_{Q,j}\subset\cD_j$ with $\#\LL_{Q,j}\le H^{20n}$. Write
\[
 M_{\LL,J}F(x)=\max_{1\le j\le J}\max_{u\in\LL_{Q_j(x),j}}|P_uF(x)|,\qquad
 M_JF(x)=\max_{u\in\cD_J}|P_uF(x)|.
\]
\begin{prop}[Weak-type estimate for the grid maximal operator]\label{meshthm}
Uniformly for all $F\in L^2(\R^n)$,
\begin{equation}\label{mesh}
 \|M_{\LL,J}F\|_{2,\infty}+\|M_J F\|_{2,\infty}
 \lesssim \mathcal B(H)\,\|F\|_2 .
\end{equation}
\end{prop}
\subsubsection{A common test set and cross terms}
Take $\delta=H^{-100n}$ and $B_*=H^2$. Fix a set $E$ of finite measure and choose $1\le j(x)\le J$ and $u(x)\in\LL_{Q_{j(x)}(x),j(x)}$ on it.
Successively bisect the integer interval $[1,J]$ down to singletons, with the lengths of the two children differing by at most one.
At each internal node, split the interval at $m$ into a left and a right part.
The subsets of $E$ on which $j(x)$ lies in these two parts are denoted by $E_L,E_R$.
Consider all dyadic intervals $I$ in $[0,1)$ at levels $0$ through $m$, and set $Y_I=\{x\in E_R:u(x)\in I\}$.
If for some $m<s\le J$ and the corresponding $q=2^{s/2}$ a box $W=x_0+c_n B_* T_v$ meets $Q\in\cQ_m$ and satisfies $|Y_I\cap W|>\delta|W|$, mark $I$ on $Q$.

Let $N(x)$ be the number of marks at this node on $Q_m(x)$. Since $Q\subset 2W$, we have $\mathcal N_{q,2c_n B_*}\1_{Y_I}>2^{-n}\delta$ throughout the cube.
By \eqref{hi:nik} and the disjointness of the $Y_I$ at each level, summing first over $s$ and then over $I$ gives
\[
 \int N\lesssim_n H^{2n+1}\delta^{-n}\sum_I|Y_I|
 \lesssim_n H^{2n+2+100n^2}|E_R|.
\]
Remove the sets $\{N>C_0 H^{2n+5+100n^2}\}$ for all internal nodes of the tree at once.
There are fewer than $H$ internal nodes, so taking $C_0$ sufficiently large leaves $E'\subset E$ with $|E'|\ge|E|/2$.
For each node and each retained cube, the endpoints of the marked intervals together with $0,1$ form a set $L_Q\subset\cD_m$ of cardinality at most $K_H$.
For $x\in E_L\cap E'$, put
\[
 u'(x)=\max\{a\in L_{Q_m(x)}:a\le u(x)\}.
\]
Since $u(x)\in\cD_m$, the interval $[u',u)$ is a union of coarse cells at level $m$.
None of the dyadic intervals under consideration that lie in this union can be marked.
The right endpoint of any such marked interval would contradict the maximality of $u'$.

Let $f,g\in L^2(\R^n)$ be supported on $E_L\cap E'$ and $E_R\cap E'$, respectively. Put
\[
 A=\cP(u,f),\quad A'=\cP(u',f),\quad B=\cP(u,g),\quad
 B_0=\cP(u_m,g),\quad u_s=2^{-s}\lfloor 2^s u\rfloor .
\]
Each $Q\in\cQ_m$ meets at most $2^n$ cubes of any one higher-level grid, so $u_m$ takes at most $2^n JH^{20n}$ values on it.
Applying Lemma~\ref{list} and writing $\Lambda_0=C_n L_1(H)\mathcal W(4K_H)\ge1$ temporarily in this and the next subsection, we obtain
\begin{equation}\label{compress}
 \|A'\|_2\le\Lambda_0\|f\|_2,\qquad \|B_0\|_2\le\Lambda_0\|g\|_2.
\end{equation}

\txt{A smooth decomposition inside each coarse cell}
When $u=1$, the corresponding term of $B-B_0$ vanishes. Otherwise let $C=[a,a+2^{-m})$ be the coarse cell containing $u$.
Choose a smooth real function $\Phi$ equal to zero on $(-\infty,0]$ and to one on $[1/4,\infty)$. Let
\[
 w_s=2^{-s},\quad d_s=a+w_s/2,\quad z_s=\max(u_s,d_s),\quad
 H_{s,z}(t)=\Phi((z-t)/w_s),\quad b_s=H_{s,z_s}-H_{s,d_s}.
\]
Then $b_m=0$. Split $b_s-b_{s-1}$ into $H_{s,z_s}-H_{s-1,z_{s-1}}$ and $H_{s-1,d_{s-1}}-H_{s,d_s}$.
Since adjacent centers differ by at most $w_s$, each term has width $O(w_s)$, is supported in $[a+w_s/4,a+2^{-m}-w_s]\subset C^\circ$, and satisfies the derivative bounds in Proposition~\ref{hi:cross}.
Group the first family by $u_s$ and the second by coarse cell.
In terms of the actual radius, use centers $1+u_s$ for the first family and $1+a$ for the second.
Within each family the spacing is at least $w_s$.
When $u>a$, we have $u\ge a+w_J$, so $z_J=u$. The final error is
\[
 \1_{(a,u]}(t)-b_J(t)
 =\big(\1_{\{t\le u\}}-H_{J,u}(t)\big)
  -\big(\1_{\{t\le a\}}-H_{J,d_J}(t)\big).
\]
The two terms are supported in $[u-w_J/4,u]$ and $[a,a+w_J/2]$, respectively, and each depends on only one endpoint.
After grouping by $u$ and $a$, respectively, both the frequency bands and the corresponding test sets are pairwise disjoint within each family.
When $u=a$, the error vanishes. Plancherel's theorem gives
\[
 B=B_0+G+e,\qquad G=\sum_{s=m+1}^{J}\sum_\nu T_{s,\nu} g_{s,\nu},
 \qquad \|e\|_2\lesssim\|g\|_2 .
\]
Here $T_{s,\nu}$ are the smooth real multipliers above, each with symbol supported entirely inside its coarse cell $C_{s,\nu}$, and $g_{s,\nu}$ is the restriction of $g$ to a subset of $\{u\in C_{s,\nu}\}$.
The restrictions in each family are disjoint.

\txt{Pairing on the difference intervals}
Since $u,u'$ are both coarse grid points on the left, grouping first by these two values and then commuting the fixed Fourier multipliers gives
\[
 T_{s,\nu}(A-A')=T_{s,\nu}\big(f\1_{\{C_{s,\nu}\subset[u',u)\}}\big).
\]
Partition each $[u',u)$ into the maximal dyadic intervals it contains and let $D_I$ be the set of points that use $I$.
Each coarse cell contained in the difference interval belongs to exactly one of these maximal intervals. Thus
\[
 \ang{A-A',G}
 =\sum_{s=m+1}^J\sum_I\sum_{\nu:C_{s,\nu}\subset I}
        \ang{T_{s,\nu}(\1_{D_I}f),g_{s,\nu}} .
\]
If $W=x_0+c_n B_*T_v$ at scale $q=2^{s/2}$ meets $D_I$, then $|Y_I\cap W|\le\delta|W|$ since the cube containing the intersection point has no mark for $I$.
In the inner sum, $g_{s,\nu}$ is supported on $Y_I$, and the restrictions in each family are disjoint, so $\sum_{\nu:C_{s,\nu}\subset I}\|g_{s,\nu}\|_2^2\le2\|\1_{Y_I}g\|_2^2$.
By \eqref{hi:two} with $B=B_*$ and $N=20$, and by Cauchy--Schwarz, the inner sum for fixed $s,I$ is bounded in absolute value by $CH^{-9}\|\1_{D_I} f\|_2\|\1_{Y_I}g\|_2$.
At a given depth the sets $Y_I$ are disjoint, and the sets $D_I$ overlap at most twice, since the parent of a maximal interval must extend past an endpoint of the difference interval.
Finally, sum over $s$ and the depth of $I$. There are at most $H^2$ such pairs of indices, so
\begin{equation}\label{cross}
 |\ang{A-A',G}|\lesssim H^{-7}\|f\|_2\|g\|_2 .
\end{equation}

\subsubsection{Iteration in depth and the full grid}
By $\ang{A,B}=\ang{A,B_0+e}+\ang{A',G}+\ang{A-A',G}$, \eqref{compress}, and \eqref{cross},
\begin{equation}\label{iter}
 |\ang{A,B}|\lesssim \Lambda_0(\|A\|_2\|g\|_2+\|B\|_2\|f\|_2)+
 \Lambda_0^2\|f\|_2\|g\|_2 .
\end{equation}
Take any function $h$ of modulus one on the same $E'$ and extend it by zero.
For each node $V$ at level $d$ let $h_V=h\1_{\{j(x)\in V\}}$ and $X_d^2=\sum_V\|\cP(u,h_V)\|_2^2$.
If a branch reaches a leaf early, carry it unchanged to the next level.
For the other nodes, apply \eqref{iter} to their two children. Using $\sum_V\|h_V\|_2^2=\|h\|_2^2$ and Cauchy--Schwarz gives
\[
 X_d^2\le X_{d+1}^2+C\Lambda_0 X_{d+1}\|h\|_2+C\Lambda_0^2\|h\|_2^2
 \le (X_{d+1}+C'\Lambda_0\|h\|_2)^2 .
\]
The last level is controlled by \eqref{li}. The height of the tree is $\lceil\log_2 J\rceil$, so
\[
 \|\cP(u,h)\|_2\lesssim \mathcal B(H)\|h\|_2 .
\]
Given $\lambda>0$, on $E=\{M_{\LL,J}F>\lambda\}$ choose $j,u$ attaining the maximum, breaking ties by a fixed ordering.
The grid is finite, so the selection is measurable and $|E|<\infty$.
The result is immediate if $|E|=0$, so assume $|E|>0$.
On $E'$ let $h(x)$ be the unit phase of $P_{u(x)}F(x)$, and set $h=0$ elsewhere. Then
\[
 \lambda|E'|\le |\ang{F,\cP(u,h)}|
 \lesssim \mathcal B(H)\,\|F\|_2 |E'|^{1/2}.
\]
Using $|E|\le2|E'|$ proves the weak-type estimate for the lists.

\subsubsection{Stopping at the first failure of the density condition}\label{stops}
From this point on we use the spatial grids
\[
 \cQ_j=\big\{2^{\lfloor j/2\rfloor}(k+[0,1)^n): k\in\Z^n\big\}.
\]
Thus $Q_i(x)\subseteq Q_j(x)$ for $i\le j$, and consecutive levels may have identical grids.
Each cube of the original grid meets at most $3^n$ new cubes, and a new cube has volume at most that of an original cube.
Consequently, a density bound of $\eta$ on every new cube gives a density bound of $3^n\eta$ on each original cube.
The weighted estimate in Lemma~\ref{list} requires only that the side length be comparable to $2^{j/2}$.
In the cross-term estimate we still have $Q\subset 2W$, and in the new grids $Q_m$ has a unique ancestor at every higher level.
Thus the preceding estimates continue to hold.

Let $v_J$ be any measurable function with values in $\cD_J\setminus\{1\}$, and set $v_j=2^{-j}\lfloor2^j v_J\rfloor$.
On each $Q\in\cQ_j$, list all values satisfying
\[
 |Q\cap\{v_j=z\}|\ge\delta_0|Q|,\qquad \delta_0=H^{-20n}
\]
where $z$ denotes the value being tested. Add zero to an empty list only for the purpose of taking the maximum.
Let $b(x)$ be one less than the first level at which the actual density falls below the threshold, and set $b=J$ if the test never fails.
Then $v_b$ is zero or belongs to the corresponding list, and all its prefixes of positive depth have passed the test.
The key point is that low density persists on all larger spatial cubes.
Fix $Q\in\cQ_j$ and $z$. For $1\le i\le j$, consider the cubes contained in $Q$ on which the test fails for the value $\lfloor 2^i z\rfloor 2^{-i}$.
Keep the maximal cubes under inclusion, retaining only one failing level for any repeated cube.
These cubes are pairwise disjoint and cover $\{b<j,v_j=z\}\cap Q$.
On each such cube, $v_j=z$ implies the corresponding prefix equality, so the density of this set in $Q$ is at most $\delta_0$.
Since $v_0=0$,
\[
 P_{v_J}F=P_{v_b}F+\sum_{j=1}^J\1_{\{b<j\}}(P_{v_j}-P_{v_{j-1}})F .
\]
An increment can be nonzero only when $v_j=(2i+1)2^{-j}$.

Write $\Delta_{i,j}=P_{(2i+1)2^{-j}}-P_{2i2^{-j}}$ for the corresponding increment.
By \eqref{hi:one}, disjointness of the output sets at the same level, and Plancherel,
\[
 \|\1_{\{b<j\}}(P_{v_j}-P_{v_{j-1}})F\|_2^2
 \lesssim H^{-4}\sum_i\|\Delta_{i,j}F\|_2^2\le C H^{-4}\|F\|_2^2 .
\]
Summing the $L^2$ norms over $j$ gives, for every measurable selection $v_J\in\cD_J\setminus\{1\}$,
\begin{equation}\label{laststop}
 \|(P_{v_J}-P_{v_b})F\|_2\lesssim H^{-1}\|F\|_2 .
\end{equation}
Take a selection attaining $M_JF$.
On the set where the selected value is $1$, apply Plancherel directly.
To treat the remaining part, change the selected value on that set to zero.
The stopped term is bounded in modulus pointwise by the list maximal function above, so \eqref{laststop} and the weak-type estimate for the lists prove Proposition~\ref{meshthm}.

\subsection{Strong-type estimates from the ratio of set measures}\label{hs:sec}
In this section we reduce the strong-type estimate to bounds for test functions whose amplitudes differ by a factor of at most a fixed power of $H$.
We first estimate the adjoint sum for several annuli of the same thickness acting on disjoint test sets.
As before, $p=2n/(n-1)$, $q=2^{k/2}$, $H=1+J$, and $1\le k\le J$.
The cap decomposition, the weights $W_\theta,W_q$, and the isotropic projections are as in Section~\ref{hi:sec}.
In $W_\theta$ fix $D$ sufficiently large, for instance $D=100(n+1)$.
Write $|z|_{T_v}=q^{-2}|z\cdot v|+q^{-1}|z-(z\cdot v)v|$ for length in tube coordinates.
Given the symbols $p_\nu$ in Proposition~\ref{hi:cross}, write $T_\nu f=\cF^{-1}(p_\nu\wh f)$.
We may enlarge the fixed annulus supporting the symbols to $1/2\le|\xi|\le3$.
The proof in Section~\ref{hi:sec} is unchanged in this case.
For simplicity, we write the argument for a single family of symbols with the required separation.
\begin{prop}\label{hs:rw}
Let $E,F\subset\R^n$ have finite positive measure, and suppose that $F=\coprod_\nu F_\nu$, $|g_\nu|\le\1_{F_\nu}$, and $|f|\le\1_E$.
There exist $\kappa_n>0$ and $C_n<\infty$ such that
\begin{equation}\label{hs:both}
 \left|\left\langle f,\sum_\nu T_\nu g_\nu\right\rangle\right|
 \lesssim H^{C_n}(|E||F|)^{1/2}
 \min\left\{\frac{|E|}{|F|},\frac{|F|}{|E|}\right\}^{\kappa_n}.
\end{equation}
\end{prop}

\begin{proof}
We first restrict each input to cubes of sufficiently high density, then multiply each cap projection by an indicator function, and finally project back onto the same enlarged cap.
We control the last step by negative powers of the density on tubes, obtaining both an $L^1$ estimate and an $L^t$ estimate for some $t>2$.

\txt{First restriction}
For this step alone we use an auxiliary grid of side length exactly $q$, so that \eqref{hi:one} applies directly.
Given $0<\delta\le1$, let $Z_\nu$ be the union of all cubes in this grid satisfying $|F_\nu\cap Q|>\delta |Q|$, and set $g'_\nu=\1_{Z_\nu}g_\nu$.
Then $\sum_\nu|Z_\nu|\le\delta^{-1}|F|$. By the dual of \eqref{hi:one} and bounded overlap of the annuli,
\[
 \left\|\sum_\nu T_\nu(g_\nu-g'_\nu)\right\|_2
 \lesssim H^3\delta^{1/(4n)}|F|^{1/2}.
\]
We omit indices for which $Z_\nu$ is empty.
If all $Z_\nu$ are empty (in particular, if $\delta=1$), take $V=0$.
The last display already gives \eqref{hs:s}, and we may proceed directly to the pairing with $f$ at the end of the proof.
We now assume at least one $Z_\nu$ is nonempty.
Decompose $T_\nu$ smoothly into cap multipliers $A_{\nu\theta}$, and write $U_{\nu\theta}=A_{\nu\theta}g'_\nu$.
Take the two smooth multipliers $P_{\nu\theta},Q_{\nu\theta}$ of Section~\ref{hi:sec}, equal to one on the Fourier supports of $A_{\nu\theta}$ and $P_{\nu\theta}$, respectively.
Use the same net of directions for all $\nu$.
The enlarged caps of $P_{\nu\theta}$ have bounded overlap over $(\nu,\theta)$, since their radial thickness is still $O(q^{-2})$.
For the isotropic multipliers $Q_{\nu\theta}$, we take the angular square sum only for fixed $\nu$.
By \eqref{hi:proj} and \eqref{hi:iso},
\begin{equation}\label{hs:vec}
 \left\|\left(\sum_{\nu,\theta}|U_{\nu\theta}|^2\right)^{1/2}\right\|_p
 \lesssim H|F|^{1/p},\qquad
 \sum_{\nu,\theta}\|U_{\nu\theta}\|_2^2\lesssim |F|.
\end{equation}
For the first estimate, apply $A_{\nu\theta}$ to $Q_{\nu\theta}g'_\nu$.
The tube kernel estimates are independent of the radius, so \eqref{hi:proj} applies simultaneously to all $(\nu,\theta)$.
Then use $\sum_\nu |g'_\nu|^2\le\1_F$.
The second estimate follows directly from Plancherel.

\txt{Reciprocal density on tubes}
Write $w_{\nu\theta}=W_\theta*\1_{Z_\nu}$ and let $d_\nu(x)=1+\dist(x,Z_\nu)/q$. We first prove
\begin{equation}\label{dual:weight}
 \sum_{\nu,\theta}\int\frac{|U_{\nu\theta}(x)|^2}{w_{\nu\theta}(x)}\,dx
 \lesssim |F|.
\end{equation}
Choose $M>D+n$. Then
\[
  (W_\theta*d_\nu^{-M})(x)\lesssim w_{\nu\theta}(x).
\]
Since $Z_\nu$ is a union of whole cubes, integrating over the cube nearest the given point yields $d_\nu^{-M}\lesssim W_q*\1_{Z_\nu}$, where we take the decay order of $W_q$ to be $M$.
Also, $W_\theta(x-y)\le W_\theta(x)(1+2|y|/q)^D$, so $W_\theta*W_q\lesssim W_\theta$.
Cauchy--Schwarz in the convolution defining $A_{\nu\theta}(Q_{\nu\theta}g'_\nu)$ gives
\[
 |U_{\nu\theta}|^2\lesssim
 w_{\nu\theta}\,\big(W_\theta*(d_\nu^M|Q_{\nu\theta}g'_\nu|^2)\big).
\]
Divide by the weight, integrate, and sum over $\theta$.
By \eqref{hi:iso} with decay order $M+n+2$, and since $d_\nu(x)\le1+|x-y|/q$ when $y\in Z_\nu$, the resulting integral on the right is at most $C\|g'_\nu\|_2^2$.
Summing over $\nu$ proves \eqref{dual:weight}.

\txt{Second restriction and reprojection}
Put
\[
 V_{\nu\theta}=P_{\nu\theta}(\1_{\{w_{\nu\theta}>\delta\}}U_{\nu\theta}),
 \quad V_\nu=\sum_\theta V_{\nu\theta},\quad
 V=\sum_\nu V_\nu,\qquad \Omega_\nu=\max_\theta w_{\nu\theta}.
\]
By $P_{\nu\theta}U_{\nu\theta}=U_{\nu\theta}$, bounded overlap of the enlarged caps, and \eqref{dual:weight}, the $L^2$ error from the second restriction is at most $C\delta^{1/2}|F|^{1/2}$.
Combining this with the first restriction gives
\begin{equation}\label{hs:s}
 \left\|\sum_\nu T_\nu g_\nu-V\right\|_2
 \lesssim H^3\delta^{1/(4n)}|F|^{1/2}.
\end{equation}
The next two estimates follow, respectively, from the convolution form of \eqref{hi:nik} obtained by decomposition into layers and from \eqref{hi:rs}, \eqref{hi:proj}, and \eqref{hs:vec}.
\begin{equation}\label{dual:positive}
 \sum_\nu\int\Omega_\nu^n\lesssim H^{2n}\delta^{-1}|F|,\qquad
 \sum_\nu\int |V_\nu|^p\lesssim H^{5+2p}|F|.
\end{equation}
For the second bound, apply the reverse square function estimate for each $\nu$, then use $\ell^2$ to control $\ell^p$ and apply the vector-valued estimate to all indices together.

For any fixed $m>0$, we also have
\begin{equation}\label{dual:negative}
 \sum_\nu\int |V_\nu|^2\Omega_\nu^{-m}\lesssim_m\delta^{-m}|F|.
\end{equation}
First fix $\nu$.
On each cube of side length $q$ multiply by a Schwartz function adapted to that cube, with modulus at least one there and Fourier support in a ball of radius $O(1/q)$.
After multiplication, the caps still have bounded angular overlap.
Since $\Omega_\nu(x)/\Omega_\nu(y)\le(1+2|x-y|/q)^D$, we can weight the local Plancherel inequality by the value of $\Omega_\nu^{-m}$ at each cube center and sum using rapid decay of the Schwartz functions.
This gives
\[
 \int |V_\nu|^2\Omega_\nu^{-m}
 \lesssim_m \sum_\theta\int |V_{\nu\theta}|^2\Omega_\nu^{-m}
 \le C_m \sum_\theta\int |V_{\nu\theta}|^2 w_{\nu\theta}^{-m}.
\]
For each cap, the ratio $w_{\nu\theta}(y)/w_{\nu\theta}(x)$ is at most $(1+|x-y|_{T_{v_\theta}})^D$.
Moving $w_{\nu\theta}^{-m/2}$ inside the convolution for $P_{\nu\theta}$ introduces a polynomial factor in the kernel, whose $L^1$ norm remains uniformly bounded.
By Young's inequality, the last expression in the preceding display is bounded by $C_m\delta^{-m}\sum_\theta\|U_{\nu\theta}\|_2^2$.
Summing over $\nu$ gives \eqref{dual:negative}.

\txt{Gains in both ranges of the measure ratio}
Take $r=(p+2)/2$. First apply Cauchy--Schwarz using \eqref{dual:positive} and \eqref{dual:negative} with $m=n$ to get
\[
 \|V\|_1\le\sum_\nu\int |V_\nu|
 \lesssim H^n\delta^{-(n+1)/2}|F|.
\]
Next let $m=2n(r-1)$. Applying Cauchy--Schwarz jointly in $(x,\nu)$ gives
\[
 \sum_\nu\int |V_\nu|^r\Omega_\nu^{-n(r-1)}
 \le\left(\sum_\nu\int |V_\nu|^p\right)^{1/2}
    \left(\sum_\nu\int |V_\nu|^2\Omega_\nu^{-m}\right)^{1/2}.
\]
Let $A=\sum_\nu\Omega_\nu^n$. Since $W_\theta$ is everywhere positive and at least one $Z_\nu$ is nonempty, we have $A>0$.
Applying weighted H\"older in $\nu$ at each point and then using the preceding bound gives
\[
 \int |V|^r A^{1-r}
 \le\sum_\nu\int |V_\nu|^r\Omega_\nu^{-n(r-1)}
 \lesssim H^{(5+2p)/2}\delta^{-n(r-1)}|F|.
\]
To eliminate $A$, we also need an estimate with a positive power of this weight.
Since the sets $F_\nu$ are disjoint, any cube of side length $q$ occurs in at most $\delta^{-1}$ of the $Z_\nu$, so $\sum_\nu w_{\nu\theta}\lesssim\delta^{-1}$ holds in each direction.
In the local Plancherel argument for \eqref{dual:negative}, use the weight $A^{1/n}$ and first combine all radii for a given direction.
The Fourier supports after multiplication still have bounded overlap in direction, and $A^{1/n}$ satisfies the same translation comparison as $\Omega_\nu$.
Thus
\begin{align*}
 \int |V|^2 A^{1/n}
 &\lesssim\int A^{1/n}\sum_\theta
                 \left|\sum_\nu V_{\nu\theta}\right|^2
 \lesssim\delta^{-1}\int A^{1/n}\sum_{\nu,\theta}
                 \frac{|V_{\nu\theta}|^2}{w_{\nu\theta}}\\
 &\lesssim\delta^{-2}\int A^{1/n}\sum_{\nu,\theta}
                         W_\theta*|U_{\nu\theta}|^2
 \lesssim H^6\delta^{-2-1/n}|F|.
\end{align*}
For the third step, move $w_{\nu\theta}^{-1/2}$ inside the convolution.
On the retained set this factor is at most $\delta^{-1/2}$, and rapid decay of the kernel absorbs the polynomial factor arising from translation.
Cauchy--Schwarz and $\|W_\theta\|_1\lesssim1$ give
\[
 \frac{|V_{\nu\theta}|^2}{w_{\nu\theta}}
 \lesssim\delta^{-1}\big(W_\theta*|U_{\nu\theta}|^2\big).
\]
For the last step, transfer the convolution to the weight and use $1/n+2/p=1$ and the convolution form of \eqref{hi:nik} to obtain
\[
 \int A^{1/n}\sum_{\nu,\theta} W_\theta*|U_{\nu\theta}|^2
 \lesssim H^2\|A^{1/n}\|_n
           \left\|\left(\sum_{\nu,\theta}|U_{\nu\theta}|^2\right)^{1/2}\right\|_p^2 .
\]
Substituting \eqref{dual:positive} and \eqref{hs:vec} gives the asserted bound.

Let $\beta=(1+n(r-1))^{-1}$ and $t=2+\beta(r-2)>2$.
Applying H\"older's inequality to the two weighted estimates and using $\beta(1-r)+(1-\beta)/n=0$, we get
\[
 \int |V|^t
 \le \left(\int |V|^r A^{1-r}\right)^\beta
      \left(\int |V|^2 A^{1/n}\right)^{1-\beta}
 \lesssim H^{C_n}\delta^{-C_n}|F|.
\]
In the pairing with $f$, use the $L^1$ bound when $|F|\le |E|$ and the $L^t$ bound when $|F|>|E|$.
Write $s=\min\{|E|/|F|,|F|/|E|\}$ and $a=1/2-1/t>0$.
After division by $(|E||F|)^{1/2}$, the factor $|F|$ in the first case gives $s^{1/2}\le s^a$, while the factor $|E|^{1-1/t}|F|^{1/t}$ in the second case gives $s^a$.
Using \eqref{hs:s} to control the error and fixing $C_n\ge1$ sufficiently large, we obtain
\[
 \left|\left\langle f,\sum_\nu T_\nu g_\nu\right\rangle\right|
 \lesssim H^{C_n}(|E||F|)^{1/2}
       \left(\delta^{1/(4n)}+\delta^{-C_n}s^a\right).
\]
Taking $\delta=s^{a/(2C_n)}$ gives \eqref{hs:both}, with $\kappa_n=a/(8nC_n)$.
\end{proof}

\begin{prop}[A strong-type criterion for a single amplitude block]\label{hs:strong}
Let $A(H)\ge1$.
Suppose that for each fixed $D_1>0$, every measurable selection $v(x)\in\cD_J$, and every test function supported on a set of finite measure and having nonzero values in the range $b\le |h|\le H^{D_1}b$, we have $\|P_v^* h\|_2\lesssim_{n,D_1} A(H)\|h\|_2$, with $b>0$ arbitrary.
Then, under the geometric estimates of Section~\ref{hi:sec},
\[
 \|M_J F\|_2\lesssim A(H)\|F\|_2 .
\]
\end{prop}
\begin{proof}
Take any measurable selection $v(x)\in\cD_J$.
First replace $P_v$ by a linearization $S_v$ whose symbol is smooth in the radius.
With $\Phi$ as in Section~\ref{full}, let $H_{s,z}(t)=\Phi(2^s(z-t))$ and take the symbol of the multiplier $S_z$ to be
\[
  \phi(|\xi|)\big(H_{J,z}(t)-H_{J,0}(t)\big),\qquad t=|\xi|-1 ,
\]
where $\phi$ is smooth, supported in $(1/2,3)$, and equal to one on $[3/4,2]$.
Thus $P_z-S_z$ consists of a common lower-endpoint error and an error supported in $[z-2^{-J}/4,z]$.
For $z=0$ we may take the two errors to be negatives of one another.
The latter errors have disjoint Fourier supports as $z\in\cD_J$ varies, so a square sum estimate gives $\|P_v-S_v\|_{2\to2}\lesssim1$, where the subscript $v$ denotes pointwise selection in the output variable.

\txt{Amplitudes within a bounded factor}
Fix $D_1>0$. Suppose that $h$ satisfies $b\le|h|\le H^{D_1}b$ on its nonzero set $F$, with $b>0$ and $|F|<\infty$. Then
\begin{equation}\label{hs:near}
 \|S_v^*h\|_2\lesssim_{n,D_1} A(H)\|h\|_2 .
\end{equation}
This follows from the assumed adjoint bound and the $O(1)$ error above.

\txt{Widely separated amplitude levels}
Let $v_s=2^{-s}\lfloor 2^s v\rfloor$.
Expand $H_{J,v}$ as the sum of $H_{0,v_0}$ and the differences $H_{s,v_s}-H_{s-1,v_{s-1}}$.
Use the same expansion for $H_{J,0}$.
At each level first treat the common lower-endpoint difference $H_{s,0}-H_{s-1,0}$ as a separate family centered at $1$.
After grouping the upper endpoints by $v_s$, the difference symbols with the cutoff $\phi$ satisfy the hypotheses of Proposition~\ref{hs:rw} with $k=s$ and centers $1+v_s$.
Specifically, on $\{v_s=z\}$ we have $v_{s-1}=\lfloor z\rfloor_{s-1}$, where $\lfloor z\rfloor_i=2^{-i}\lfloor2^i z\rfloor$.
Thus after taking adjoints, the input to each difference multiplier is precisely $g_z=h\1_{\{v_s=z\}}$, and the corresponding test sets $F\cap\{v_s=z\}$ are pairwise disjoint.
The conjugated symbols satisfy the same support and derivative conditions.
At level zero there are only finitely many fixed smooth multipliers. Their uniform boundedness on $L^1$ and $L^\infty$ suffices.
Consequently, for $E,F$ of finite positive measure, if $|f|\le\1_E$ and $|h|\le\1_F$, then
\begin{equation}\label{hs:off}
 |\langle S_v f,h\rangle|
 \lesssim H^{C_n+1}(|E||F|)^{1/2}
 \min\{|E|/|F|,|F|/|E|\}^{\kappa_n}.
\end{equation}

First normalize the two functions separately so that $\|f\|_2=\|h\|_2=1$, then decompose them into amplitude levels.
For now assume both functions have only finitely many nonempty levels.
Let $E_j=\{2^j\le|f|<2^{j+1}\}$, $f_j=\1_{E_j}f$, and $a_j=2^j|E_j|^{1/2}$.
Define $F_i,h_i,b_i$ analogously.
If $j>i$, using the factor $|E_j|/|F_i|$ in \eqref{hs:off} gives
\[
 |\langle S_v f_j,h_i\rangle|
 \lesssim H^{C_n+1}2^{-2\kappa_n(j-i)}a_j^{1+2\kappa_n} b_i^{1-2\kappa_n}.
\]
For $i>j$, interchange the exponents on the two factors.
Fix $t=j-i>0$. The discrete H\"older inequality gives $\sum_i a_{i+t}^{1+2\kappa_n}b_i^{1-2\kappa_n}
\le\|a\|_{\ell^2}^{1+2\kappa_n}\|b\|_{\ell^2}^{1-2\kappa_n}\le1$.
The same argument applies to negative differences.
Since $\|a\|_{\ell^2}\le\|f\|_2$ and $\|b\|_{\ell^2}\le\|h\|_2$, taking $d=\lceil (C_n+2)\log_2 H/(2\kappa_n)\rceil$ gives
\[
 \sum_{|i-j|\ge d}|\langle S_v f_j,h_i\rangle|
 \lesssim_n\|f\|_2\|h\|_2 .
\]

\txt{Two averages over amplitude levels}
For a positive integer $k$, partition $\Z$ into consecutive blocks of length $k$ and average over all $k$ translates. Define
\[
 \mathcal A_k=\frac1k\sum_{a=0}^{k-1}\sum_{B\in\mathcal B_{k,a}}
 \left\langle S_v\sum_{j\in B}f_j,\sum_{i\in B}h_i\right\rangle,\qquad
 \mathcal B_{k,a}=\{[a+\ell k,a+(\ell+1)k)\cap\Z:\ell\in\Z\}.
\]
For $k=d,2d$, the amplitude ratio in each output block is at most $2^{2d}\le H^{D_1}$, with $D_1=(C_n+2)/\kappa_n+2$.
Applying \eqref{hs:near} and then Cauchy--Schwarz across blocks gives $|\mathcal A_k|\lesssim_n A(H)\|f\|_2\|h\|_2$.
The coefficient of each pair $(i,j)$ in $\mathcal A_k$ is $(1-|i-j|/k)_+$.
Thus in $2\mathcal A_{2d}-\mathcal A_d$, the coefficient is exactly one for $|i-j|\le d$, and all other coefficients lie between zero and one.
The bound already proved for the sum of absolute values over distant levels controls the remainder by a constant.
Restoring the norms of the two inputs and using density, the smoothing error estimate, and linearization completes the proof.

\end{proof}

In Proposition~\ref{hs:strong} take $A(H)=L^2\Lambda^{3/4}$.
Thus to prove Theorem~\ref{gridtheorem}, it suffices to establish, for each fixed $D_1>0$, the corresponding adjoint bound for a single test function of amplitude ratio at most $H^{D_1}$.
We use the same selection in the linearization throughout what follows.

\subsection{A square-sum criterion for monotone truncations across depths}\label{sec:monotonedepth}
In what follows we fix $n\ge2$ and assume \eqref{hi:rs} and \eqref{hi:nik}.
Set $H=1+J$, $L=1+\log H$, and $\Lambda=\log(2L)$.
A finite sum suffices for bounded $H$, so we may assume that $H$ is sufficiently large.
Constants and polynomial degrees may depend on $n$, the fixed amplitude parameter $D_1$, and the constants in the two geometric estimates.

\txt{A single amplitude block and the stopping level}
As in Proposition~\ref{hs:strong}, fix $D_1>0$, a measurable selection $v_J\in\cD_J$, and a function $h_0$ supported on a set of finite measure.
Assume that its nonzero values satisfy $\beta\le |h_0|\le H^{D_1}\beta$ for some $\beta>0$.
First use Plancherel's theorem to treat the part where $v_J=1$ separately, and set the selection to zero at these points.
For the modified selection, test the density at each level as in Section~\ref{stops}.
Let $j(x)$ be one less than the first level at which the test fails, with $j(x)=J$ if every test succeeds.
Set $u(x)=v_{j(x)}(x)$ and $E=F_0=\{h_0\ne0,\ u>0\}$.
Taking adjoints in \eqref{laststop} gives
\begin{equation}\label{ndreview:block}
 \|P_{v_J}^*h_0\|_2\le \|\cP(u,\1_{F_0}h_0)\|_2+C\|h_0\|_2 ,
\end{equation}
where the left-hand side uses the original selection.
If $|F_0|=0$, the desired estimate follows from \eqref{ndreview:block}.
Henceforth assume $|F_0|>0$.
On $F_0$ we have $1\le j(x)\le J$ and $0<u(x)<1$, and $u(x)$ belongs to a list of length at most $H^{20n}$ on the corresponding cube $Q_{j(x)}(x)$.
We retain the nested grids of Section~\ref{stops}, in which the cubes of $\cQ_j$ have side length $2^{\lfloor j/2\rfloor}$.

\txt{The time tree and the first round of marking}
Starting with the root $[1,J]\cap\Z$, repeatedly split each interval of consecutive integers into two intervals whose lengths differ by at most one, stopping at singletons.
We call the integer $j$ a time index and refer to a node's level in the tree as its generation, with the root in generation zero.
An interval $[l+1,r]$ denotes a set of integers whenever it represents a tree node.
Each $1\le m<J$ occurs exactly once as a split point.
Apply the marking rule of Section~\ref{full} on all of $F_0$ with $\delta=H^{-100n}$ and $B=H^2$.
For each split point $m$, the integral of the number of marks is at most $C_n H^{2n+2+100n^2}|F_0|$.
In $Q\in\cQ_m$ form $L^0_{m,Q}$ from both endpoints of every marked cell together with $0,1$.
If the number of marks in the cube exceeds $C_n' H^{2n+9+100n^2+2D_1}$, retain only $0,1$ and add the cube to the first exceptional set.
Choosing $C_n'$ sufficiently large, we remove a set of measure at most $H^{-2D_1-5}|F_0|$ after summing over all $m$.

Let $E'=F'$ be any measurable subset of $F_0$ disjoint from the first exceptional set.
Once the second round of marking is complete and the directional masses have been determined, we will apply the following estimates to a common retained set.
Write
\[
 h=\1_{F'}h_0,\qquad d\mu=|h|^2\,dx .
\]
We always use Lebesgue measure for densities in tubes and for geometric exceptional sets.
We use $\mu$ for densities, entropies, and sums of squares on test sets.
The lists $L_m,L_m^+$ obtained from the two rounds of marking and the sets of depths used to compute directional masses below are all fixed before these densities are computed.
The lists subsequently compiled from the actual values on the retained set serve only to prove estimates and play no role in determining the geometric exceptional sets.

\txt{Inherited endpoints and monotone lower endpoints}
Write $\lfloor z\rfloor_d,\lceil z\rceil_d$ for rounding down and up, respectively, to $\cD_d$.
From this section onward, $L_m(x)$ denotes a finite set of endpoints.
Its argument, a spatial point or a cube, distinguishes it from the iterated logarithm $L_j(t)$ of the introduction.
The predecessor of a number relative to a list is the largest element of the list that does not exceed that number.
For $1\le m<J$, set
\[
 L_m(x)=\bigcup_{m\le k<J}\bigcup_{0\le d\le m}
 \{\lceil z\rceil_d:z\in L^0_{k,Q_k(x)}\},\quad
 \pi_m(v)=\max\{z\in L_m(x):z\le v\},\quad p_m=\pi_m(u).
\]
We adopt the conventions $L_J=\{0\}$, $p_J=\pi_J(v)=0$, and $u_d=\lfloor u\rfloor_d$, with $u_0=0$.
By nesting, $L_m$ is fixed on each $Q_m$ and has length at most $H^{O(1)}$.
The identity $\lceil\lceil z\rceil_d\rceil_a=\lceil z\rceil_{\min(d,a)}$ shows that the list is closed under rounding up at every depth $a\le m$.
If $v\in\cD_j$ and $j\le m$, then $\pi_m(v)\in\cD_j$, since $\lceil\pi_m(v)\rceil_j$ still belongs to the list and does not exceed $v$.
If $m\le r$, then $L_r\cap\cD_m\subseteq L_m$, so $p_r\le p_m$ whenever $j(x)\le m$.

For a node $V=[l+1,r]$, write $E_V=E'\cap\{j\in V\}$ and set, on $E_V$,
\[
 A_V=\max(u_l,p_r).
\]
At the root we have $A_V=0$. If $V$ has split point $m$, its children satisfy
\[
 A_{V_L}=\max(u_l,p_m),\qquad A_{V_R}=\max(u_m,p_r).
\]
For the left child, $j\le m$ and the rounding rule above give $A_{V_L}\ge A_V$.
For the right child, $u_m\ge u_l$ gives $A_{V_R}\ge A_V$.
Define $\overline A_V$ on the two children by the respective values $A_{V_L},A_{V_R}$, and set $\overline A_V=u$ on leaves.
Thus at each $x$, along the nodes containing $j(x)$, we have
\[
  (0,u(x)]=\coprod_{V:j(x)\in V}(A_V(x),\overline A_V(x)].
\]
Empty intervals contribute no increment.

Set $h_V=\1_{E_V}h$ and let $D_V$ denote the adjoint sum of the increments over these intervals, namely
\begin{equation}\label{monosquare}
 D_V=\cP(\overline A_V,h_V)-\cP(A_V,h_V).
\end{equation}
We next give a recursion that also applies to the lower endpoints we will use later.

\begin{prop}[Recursion in depth]\label{deep:rec}
Choose measurable lower endpoints $A_V\le c_V\le u$ that are nondecreasing along each descending chain, with $c_V=0$ at the root.
For each node $V$ with split point $m$, require $c_{V_L}\in\cD_m$ on the left child.
All endpoints take values in $\cD_J$.
Write
\[
 R_V=\cP(u,h_V)-\cP(c_V,h_V),\quad G_V=R_V-R_{V_L}-R_{V_R},
\]
taking both child terms to be zero at a leaf. Then
\begin{equation}\label{monoreduce}
 \|\cP(u,h)\|_2\lesssim L\|h\|_2+
 \sqrt L\left(\sum_V\|G_V\|_2^2\right)^{1/2}.
\end{equation}
\end{prop}

\begin{proof}
For every internal node we have
\[
 |\langle R_{V_L},R_{V_R}\rangle|\lesssim
 \|R_{V_L}\|_2\|h_{V_R}\|_2+
 H^{-7}\|h_{V_L}\|_2\|h_{V_R}\|_2 .
\]
Indeed, $c_{V_L}\ge p_m$ and the left child's lower endpoint belongs to $\cD_m$.
Hence no dyadic cell of levels $0$ through $m$ contained in $[c_{V_L},u)$ was marked in the first round.
Otherwise its right endpoint would belong to $L_m$, strictly exceed $p_m$, and be at most $u$, contradicting the definition of the predecessor.
On the right child we have $u_m\le c_{V_R}\le u<u_m+2^{-m}$.
Thus $R_{V_R}$ is the increment from the left endpoint of the coarse cell to $u$ minus the increment from the same endpoint to $c_{V_R}$.
For each of $\zeta=u,c_{V_R}$ use the smooth expansion in the proof of \eqref{cross}, writing $g_{s,\nu}^{(\zeta)}$ and $e^{(\zeta)}$ for the test functions and terminal error, respectively.
If the corresponding coarse cell satisfies $C_{s,\nu}\subset I$, the original endpoint $u$ also lies in $I$, so this test function is still supported on the set $Y_I$ used in marking.
Disjointness within each of the two families of test functions and Plancherel's theorem for the terminal terms give
\[
 \sum_{\nu:C_{s,\nu}\subset I}\|g_{s,\nu}^{(\zeta)}\|_2^2
 \le 2\|\1_{Y_I}h_{V_R}\|_2^2,\qquad
 \|e^{(\zeta)}\|_2\lesssim\|h_{V_R}\|_2 .
\]
On the left, decompose $[c_{V_L},u)$ into maximal dyadic intervals.
Applying the estimate in \eqref{cross} to each smooth term and pairing the two terminal errors directly with $R_{V_L}$ gives the desired inequality.

Let $X_d,Z_d$ be the Euclidean norms of the sequences $\|R_V\|_2,\|G_V\|_2$, respectively, over generation $d$, with value zero for an empty generation.
Expand $\|R_{V_L}+R_{V_R}\|_2^2$ at each internal node.
Summing the preceding bound and applying Cauchy--Schwarz, using disjointness of the sets $E_V$ in each generation, we obtain
\[
 \sum_{V\text{ internal, generation }d}\|R_{V_L}+R_{V_R}\|_2^2
 \le X_{d+1}^2+C X_{d+1}\|h\|_2+C H^{-7}\|h\|_2^2
 \le (X_{d+1}+C'\|h\|_2)^2 .
\]
By the triangle inequality, $X_d\le Z_d+X_{d+1}+C'\|h\|_2$. Summing over $O(L)$ generations and applying Cauchy--Schwarz to $Z_d$ gives \eqref{monoreduce}.
\end{proof}

When $c_V=A_V$, we have $G_V=D_V$.
For each $A_V$, split the adjoint sum according to which term attains the maximum.
The term $p_r$ belongs to the level-$r$ list.
On each level-$l$ cube, $u_l$ comes from the projections of at most $H$ lists at levels $j>l$.
For $\overline A_V$, treat the two children of each internal node separately and use the original list at each leaf.
The single-level list estimate gives $\|D_V\|_2\lesssim L^{3/2}\|h_V\|_2$, hence $\sum_V\|D_V\|_2^2\lesssim L^4\|h\|_2^2$.
We next exploit the fact that the nodes share the same test function to sharpen the estimate for the right increments.
We will introduce a separate truncation on the left.

\subsubsection{An entropy estimate for right-child increments}
In the preceding sum of squares we can treat the left and right sides separately.
Denote by $D_{V,R}$ the part of $D_V$ obtained by restricting the test function to $E_{V_R}$, and define $D_{V,L}$ analogously.
We will prove
\begin{equation}\label{rightmono}
 \sum_{V\text{ internal}}\|D_{V,R}\|_2^2\lesssim L^3 \mu(E') .
\end{equation}
Direct application of the single-level list estimate gives only $L^4\mu(E')$. We require no fixed ratio between the scales of consecutive split points.

\txt{Coding by frequency intervals}
We first record a list estimate with a length factor.
In each cube $Q$ at level $m$, suppose there are at most $C H^A$ admissible intervals with endpoints in $\cD_m$.
Group them by their left endpoints, and assume that intervals from different groups have disjoint interiors.
In each group assign each admissible right endpoint $z$ a positive weight $w_z$ so that the weights in the group sum to at most one and $w_z\ge cH^{-A'}$, where $A,A'$ are fixed.
Write $z(x)$ for the right endpoint of a nonempty selected interval, $T^* h$ for the adjoint sum over these intervals, and $Y$ for the set of points where the selected interval is nonempty.
For the test function restricted to $Y$ we have
\begin{equation}\label{rankentropy}
 \|T^*h\|_2^2\lesssim L^2\int_Y(1+\log(1/w_{z(x)}))\,d\mu .
\end{equation}
Indeed, within each group, place intervals of lengths $w_z$ consecutively in $[0,1)$ in order of increasing right endpoint.
In each interval choose a dyadic subinterval of length at least $w_z/4$.
These subintervals and all their ancestors form an ordered binary tree in which a node may have just one child.
Each leaf has depth $O(1+\log(1/w_z))=O(L)$.
Decompose a prefix of the group into the left subtrees skipped along the path to the target leaf and the target leaf itself.
This gives at most two blocks per level.
A block represents the frequency increment from the predecessor of the first endpoint in the block to the last endpoint in the block.
The predecessor of the first endpoint in the group is the common left endpoint.
At any one level the nonempty blocks across all groups are disjoint.
Denote by $h_{Q,I,k}$ the test function for block $I$ at tree level $k$ in cube $Q$.
Then
\[
 \sum_{Q,I,k}\|h_{Q,I,k}\|_2^2\lesssim
 \int_Y(1+\log(1/w_{z(x)}))\,d\mu .
\]
For a fixed tree level $k$, the weighted Cauchy--Schwarz estimate over sectors used for a single block length in the proof of Lemma~\ref{list} still applies, since it requires only disjointness of frequency blocks at the same level.
Each $Q$ contains at most $CH^A$ blocks per level, so the norm of the adjoint sum at that level is bounded by $C\sqrt L(\sum_{Q,I}\|h_{Q,I,k}\|_2^2)^{1/2}$.
Applying Cauchy--Schwarz once more over at most $O(L)$ levels gives \eqref{rankentropy}.

\txt{Coding the right increments}
On the right child of $V=[l+1,r]$, write $b=u_m$ and $a=u_l$, and set $Z=L_r(x)$.
If the interval for $D_{V,R}$ is nonempty, then $p_r<b$ and $a<b$.
Since $b\le u$, we have
\[
 p_r=\pi_r(b)\in\cD_m .
\]
Here we used that $Z$ is closed under rounding up at level $m$.
The same conclusion holds when $r=J$, since then $Z=\{0\}$.
Thus both endpoints of the full increment $(\max(a,p_r),b]$ belong to $\cD_m$.
On a given $Q_m$, both $Q_r$ and $Z$ are fixed, and $a=\lfloor b\rfloor_l$, so $b$ determines the increment.
For fixed $a$, group the values of $b$ by their predecessors in $Z$.
Intervals in the same group have the same left endpoint.
Given two distinct predecessors $p<p'$, each $b$ in the first group is less than $p'$, so intervals in the two groups have disjoint interiors.
Intervals corresponding to different values of $a$ are also disjoint.
Set
\[
 \pi_V(x)=\frac{\mu(\{y\in E_{V_R}\cap Q_m(x):u_m(y)=u_m(x)\})}
 {\mu(\{y\in E_{V_R}\cap Q_m(x):u_l(y)=u_l(x)\})}.
\]
We may disregard null sets.
For a fixed $Q_m$, each $j>m$ determines a unique $Q_j$, so there are at most $H^{20n+1}$ possible values of $b$.
Within each group, the values of $\pi_V$ corresponding to distinct $b$ sum to at most one.
Take $w_b=(\pi_V+c_0H^{-20n-3})/2$ with $c_0>0$ sufficiently small.
By \eqref{rankentropy}, the quantity $\|D_{V,R}\|_2^2$ is bounded by
\[
 C L^2\left(\mu(E_{V_R})+\int_{E_{V_R}}\log(1/\pi_V)\,d\mu\right).
\]
\txt{Counting over all split points at once}
For a measurable function $w$ taking finitely many values, a set $B$ of finite measure, and a grid $\mathcal Q$ of cubes, set
\[
 \mathcal H(B,w;\mathcal Q)=\sum_{Q\in\mathcal Q}\sum_z
 \mu(B\cap Q\cap\{w=z\})\log\frac{\mu(B\cap Q)}{\mu(B\cap Q\cap\{w=z\})},
\]
with zero summands interpreted as zero.
This is the unnormalized conditional entropy.
By concavity of $-t\log t$, merging cubes can only increase it.
Also, if $B=B_1\dot\cup B_2$, then
\[
 \mathcal H(B,w;\mathcal Q)\le
 \mathcal H(B_1,w;\mathcal Q)+\mathcal H(B_2,w;\mathcal Q)+\mu(B)\log2.
\]
This follows by first dividing into two groups and then grouping by the values of $w$, using the bound $\log2$ for binary entropy.

Complete the nested grid by taking $\cQ_0$ to be its level of unit cubes. Set $H_V=\mathcal H(E_V,u_l;\cQ_l)$. Since $u_l$ is a function of $u_m$,
\begin{align*}
 \int_{E_{V_R}}\log(1/\pi_V)\,d\mu
 &=H_{V_R}-\mathcal H(E_{V_R},u_l;\cQ_m)\\
 &\le H_{V_R}-\mathcal H(E_{V_R},u_l;\cQ_l)\\
 &\le H_{V_R}+H_{V_L}-H_V+\mu(E_V)\log2 .
\end{align*}
Sum over all internal nodes.
The root term vanishes.
At a leaf $V=\{j\}$, the function $u_{j-1}$ takes at most $C H^{20n}$ values on each $Q_{j-1}$, so $\sum_{V\text{ a leaf}} H_V\lesssim L\mu(E')$.
Since $\sum_V\mu(E_V)\lesssim L\mu(E')$, we obtain
\[
 \sum_{V\text{ internal}}\int_{E_{V_R}}\log(1/\pi_V)\,d\mu\lesssim L\mu(E') .
\]
Substituting this into the coding estimates for the individual nodes proves \eqref{rightmono}.

\subsection{A refined estimate for left increments using descendant cubes}\label{sec:delay}
We keep the endpoint lists and time tree of Section~\ref{sec:monotonedepth}.
To compare predecessors at different nodes, first note the following identity.
For $1\le m\le r\le J$ and $0\le d\le a\le m$,
\begin{equation}\label{dl:proj}
 \pi_r(u_d)=\pi_r\big(\lfloor\pi_m(u_a)\rfloor_d\big).
\end{equation}
Indeed, closure under rounding up implies that $\pi_r(u_d)$ belongs to $\cD_d$, and it also belongs to $L_m$.
Thus $\pi_r(u_d)\le\lfloor\pi_m(u_a)\rfloor_d\le u_d$.

For a node $V=[l+1,r]$ we continue to denote the test set by $E_V$. If $V$ splits at $m$, the increment for the left child $U=V_L$ is
\[
 (\max(u_l,p_r),p_m]\quad (x\in E_U)
\]
where an interval with reversed endpoints is understood to be empty.
Denote the corresponding adjoint sum by $D_{V,L}$.
We call this left turn from $V$ to $U$ an entry.
Fix an integer $b\ge0$ and extend each leaf by a chain of $b$ generations of single children, keeping the same depth index $j$.
Each added node $W$ inherits its test set $E_W$ from the original leaf.
Set $a_W=l_W$ for an internal node $W=[l_W+1,r_W]$ of the original tree and $a_W=j$ for an original leaf or an added node.
Thus $a_W$ is nondecreasing along descending chains and $a_W\le j(x)$ on $E_W$.
For each left child $U$, let $\mathcal W_b(U)$ consist of all its descendants exactly $b$ generations below it.
When $b=0$ take only $U$ itself.
For $x\in E_U$, denote by $W$ the unique such node containing $j(x)$.
Write $D^{\rm e}_{V}$ for the part of $D_{V,L}$ where $p_m\le u_{a_W}$.
We will treat the remaining part simultaneously over a family of descendants.

\subsection{Combining delayed intervals by orthogonality}\label{sec:closure}
Fix an integer $1\le b\le L$.
At any point where $p_m>u_{a_W}$, perform all truncations needed over the next $b$ generations in one step.
The starting times may vary from point to point, but each internal node still requires just one pairing of the left and right sides.

\subsubsection{The second round of marking}
The lists $L_m$ obtained by inheritance after the first round are already fixed throughout space.
When the mark count exceeds the cap, we replace only the initial list $L^0_{m,Q}$ on that cube by $\{0,1\}$.
The cube still inherits endpoints from larger cubes as before.
The integral bound for the first-round mark count and the definition of $L_m$ give, for some fixed $a$,
\[
 \sup_{m<J}\int_{\R^n}\#(L_m(x)\setminus\{0,1\})\,dx\lesssim H^a|F_0| .
\]
Indeed, each original mark contributes two endpoints.
Inheritance and rounding each introduce at most $H$ copies, and rounding the constant endpoints produces no new values.
For each $m<J$ and each half-open dyadic cell $I$ of levels $0$ through $m$, set
\[
 Y_{m,I}=\{x:(L_m(x)\setminus\{0,1\})\cap I\ne\varnothing\}.
\]
These sets are unions of level-$m$ spatial cubes.
Each nontrivial label lies in just one cell per level, so $\sum_I|Y_{m,I}|\lesssim H^{a+1}|F_0|$.
Again take $\delta=H^{-100n}$ and $B=H^2$.
If at some scale $q=2^{k/2}$, $1\le k\le J$, a tube $T=x_0+c_nBT_v$ meets $Q_m$ and satisfies $|Y_{m,I}\cap T|>\delta|T|$, mark $I$ on $Q_m$ in the second round.
Here we also allow $k<m$.

Write $D$ for the side length of $Q_m$ and $A_1,\dots,A_n$ for the side lengths of the tube.
Enlarge the tube concentrically to $T'$ with side lengths $A_i+10\sqrt nD$.
If $T$ meets $Q_m$, then $T'$ contains $Q_m$.
For $Y=Y_{m,I}$, since $Y$ is a union of whole cubes, we have almost everywhere
\[
 \1_Y(y)\le D^{-n}\int_{[-D,D]^n}\1_Y(y+z)\,dz .
\]
Integrate over $y\in T$ and change the order of integration.
Along each coordinate direction of $T$, the projection of any translate of $[-D,D]^n$ has length at most $2\sqrt nD$.
Hence
\[
 |Y\cap T|\le D^{-n}\prod_{i=1}^n\min(A_i,2\sqrt nD)\,|Y\cap T'|
 \lesssim_n (|T|/|T'|)\,|Y\cap T'|.
\]
Thus through every point of a marked cube passes an enlarged tube of density at least $c\delta$.
For fixed $m,k$, the $n-1$ short sides of $T'$ have equal lengths, and its aspect ratio has a fixed value in $[1,2^{k/2}]$.
Keeping the short sides unchanged, round the aspect ratio up to some $2^{i/2}$, $1\le i\le k$, increasing the volume by a factor of at most $\sqrt2$.
By \eqref{hi:nik} and Chebyshev's inequality, the marked cubes for each $m,k,I$ have total volume at most $C_n H^{2n+100n^2}|Y_{m,I}|$.
Summing over $I$, at most $H$ tube scales, and at most $H$ values of $m$, we bound the integral of the total number of second-round marks by
\[
 C H^{a+3+2n+100n^2}|F_0| .
\]
Increase the exponent in this bound by $2D_1+5$ and multiply the resulting power by a sufficiently large constant to set the cap on the number of marks per cube.
The second exceptional set then has measure at most $H^{-2D_1-5}|F_0|$.
Henceforth we take $F'$ disjoint from this exceptional set as well.

First discard all new marks on cubes where the count exceeds the cap.
Add both endpoints of each remaining second-round marked cell to the initial list and repeat the inheritance and rounding procedure of Section~\ref{sec:monotonedepth} to obtain $L_m^+(x)\supset L_m(x)$.
Write $p_m^+=\max\{z\in L_m^+(x):z\le u\}$ and $p_J^+=0$.
These lists are fixed on each $Q_m$, and their lengths are still bounded by a constant times a fixed power of $H$.
In particular, if $j(x)\le m\le r$, then $p_r^+\le p_m^+$ and both predecessors belong to $\cD_{j(x)}$.

\subsubsection{An orthogonality estimate for a fixed entry}
Fix an internal node $V$ with left child $U$ and $r_U=m$.
Take any measurable subset $S\subset E_U$ such that for each $x\in S$ we have $p_m(x)>u_{a_W}(x)$, where $W\in\mathcal W_b(U)$ is the corresponding descendant.
In particular, $W$ can be neither an original leaf nor an added node.
Set $S_W=S\cap E_W$.
On $S_W$ take the frequency interval
\[
 (p_m^+,p_{r_W}]\qquad\text{(empty if the endpoints are reversed)}
\]
and denote the corresponding adjoint sum with test function $\1_{S_W}h$ by $J_W$. Then
\begin{equation}\label{cl:jump}
 \Big\|\sum_{W\in\mathcal W_b(U)}J_W\Big\|_2
 \lesssim (L^{3/2}+b)\mu(S)^{1/2}.
\end{equation}
For each $W$, both endpoints of every nonempty interval belong to $\cD_{r_W}$, and the number of possible values on each $Q_{r_W}$ is bounded by a fixed power of $H$.
Thus $\|J_W\|_2\lesssim L^{3/2}\mu(S_W)^{1/2}$.

For any internal node $P$ between $U$ and these descendants, write $s$ for its split point and $J_{P_L},J_{P_R}$ for the sums of all $J_W$ below its two children.
On the left the endpoints belong to $\cD_{j(x)}\subset\cD_s$.
Consider a dyadic cell of levels $0$ through $s$ contained in $[p_m^+,p_{r_W})$.
Since $s\le m$, if this cell were marked in the second round on $Q_m(x)$, its right endpoint would belong to $L_m^+$ and lie in $(p_m^+,u]$, which is impossible.
On the right, $a_W\ge s$, so on nonempty intervals
\[
 u_s<p_m\le p_m^+<p_{r_W}\le u<u_s+2^{-s}.
\]
Thus every dyadic cell $I$ containing this coarse cell contains the nontrivial element $p_m$ of $L_m$, and the corresponding test point belongs to $Y_{m,I}$.
As in the proof of \eqref{cross}, take smooth expansions from the left endpoint of the coarse cell to each of the two endpoints on the right and subtract the expansions.
The sparsity ensured by the second round of marking gives
\[
 |\langle J_{P_L},J_{P_R}\rangle|
 \lesssim \|J_{P_L}\|_2 \mu(S\cap E_{P_R})^{1/2}
 +H^{-7}\mu(S\cap E_{P_L})^{1/2}\mu(S\cap E_{P_R})^{1/2}.
\]
Here the sets $Y_{m,I}$ at a given level need not be disjoint.
After applying \eqref{hi:two} we take the test function norms only on $S\cap E_{P_R}\cap\{u\in I\}$, and these restrictions have disjoint supports at each level.
Proceeding up the tree, the square root of the sum of squares increases by at most $C\mu(S)^{1/2}$ per level, proving \eqref{cl:jump}.

\subsubsection{Choosing the truncation times pointwise}
For each original node $V=[l+1,r]$, denote the usual lower endpoint by $A_V=\max(u_l,p_r)$ and the actual lower endpoint by $c_V$.
Both are zero at the root.
For each point, proceed along its descending chain as follows.

\begin{enumerate}
\item If no previous choice covers the step and the next step leads to the left child $U$, test whether $p_m>u_{a_W}$.
If so, from the entry $U$ through $W$, inclusive, set
\[
 c_Z=\max(p_m^+,p_{r_W})\qquad (U\supseteq Z\supseteq W).
\]
Resume testing at the step from $W$ to its children.
We call this a multilevel truncation and count it once even if the actual lower endpoint does not change in passing from $V$ to $U$.

\item In every other uncovered step from $V$ to either child $U$, set
$c_U=\max(c_V,A_U)$.

\item At a leaf take $u$ as the final upper endpoint.
\end{enumerate}

At the start of an uncovered step, $c_V$ is the maximum of $A_V$ and the value $p_z^+$ from the most recent multilevel truncation, or simply $A_V$ if there has been none.
Indeed, at the last node $W$ of a multilevel truncation we have $u_{l_W}<p_m\le p_m^+$, and subsequent ordinary steps only take maxima.
At the entry of a multilevel truncation, $u_l\le u_{a_W}<p_m$ and $p_r\le p_m$, and the previously retained endpoint satisfies $p_z^+\le p_m^+$.
Thus $c_V\le p_m^+$.
This also proves that $c_V$ is nondecreasing along the chain.
At each covered node $Z$ we have $u_{l_Z}\le u_{a_W}<p_m$ and $p_{r_Z}\le p_{r_W}$, so $A_Z\le c_Z\le u$ throughout.
All $c_Z$ belong to $\cD_j$.
Consequently at every split point the actual residual on the left still avoids the first-round marks, and the actual residual on the right still lies in a single coarse cell.
The pairing and level-by-level recursion of Section~\ref{sec:monotonedepth} therefore apply directly.

\subsubsection{Computing the sum of squares}
In Proposition~\ref{deep:rec}, $G_V$ is the adjoint sum of the increments from $c_V$ to the actual lower endpoint of the corresponding child, or to $u$ at a leaf.
At an ordinary step with $c_V=A_V$, use \eqref{rightmono} on the right and defer the treatment of $D_V^{\rm e}$ on the left to Section~\ref{pw:start}.
Restriction to the actual selection set at each node does not affect the coding argument, since we can use the relative densities before restriction and the resulting logarithmic integrand is nonnegative.
If $c_V>A_V$ and the increment at an ordinary step is nonempty, then $(c_V,A_U]$ passes the extra lower endpoint retained earlier, so at the next node $c_U=A_U$.
Thus on the path of any point there are at most as many such steps as multilevel truncations.
At a given node, the extra lower endpoint $p_z^+$ comes from the enlarged lists of at most $O(L)$ ancestors.
Since $V$ lies in the left subtree of the corresponding entry, we have $j(x)\le r\le z$ and $Q_r(x)\subseteq Q_z(x)$.
Thus $p_z^+\in\cD_{j(x)}\subseteq\cD_r$, and on each $Q_r$ the number of possible values is bounded by a fixed power of $H$.
For the upper endpoint $A_U$, apply the list estimates at the respective scales of its two possible sources $u_{l_U}$ and $p_{r_U}$.
Each such contribution to the sum of squares is therefore at most $CL^3$ times the $\mu$-measure of the corresponding test set.
The same argument applies to leaves, whose total contribution is at most $CL^3\mu(E')$.

Finally, at each entry of a multilevel truncation, let $S$ consist of the points where the truncation actually starts and write the increment as
\[
 (c_V,p_m^+]\ \dot\cup\ (p_m^+,p_{r_W}] .
\]
Since $u_l<p_m^+\le u$, we have $u_l=\lfloor p_m^+\rfloor_l$.
If $c_V$ comes from $p_r$ or from a previously retained $p_z^+$, the corresponding ancestor lists are fixed on $Q_m$, and $j\le m$ ensures that these predecessors belong to $\cD_j\subset\cD_m$.
The union of at most $O(L)$ ancestor lists still has polynomial length, so the single-level estimate applies to the first interval.
Use \eqref{cl:jump} for the second.
Thus the contribution of this entry to the sum of squares is at most $CL^3\mu(S)$.
The intervening covered steps contribute zero.
At any point the tree depths of consecutive entries of multilevel truncations differ by at least $b+1$, so the number of such truncations is at most $C(1+L/b)$.
In sum, apart from the term deferred to Section~\ref{pw:start}, all steps together contribute at most $C(L^3+L^4/b)\mu(E')$ to the sum of squares.

\subsubsection{The common retained set and the amplitude block}\label{secextend}
The estimates in this section and Section~\ref{sec:monotonedepth} hold for any common retained set after the two rounds of marking.
We must also remove the exceptional set arising in the control of directional mass in Section~\ref{early:dir}.
First fix the first-round endpoint lists, then use them to determine the second-round marks and the directional masses for all prescribed sets of depths.
These steps involve only Lebesgue measure in tubes and counts of labels.
After choosing $F'$, use $h=\1_{F'}h_0$ and $d\mu=|h|^2dx$ to compute all densities and select the terminal windows.
Thus the masses at different nodes and in different generations are always restrictions of the same measure.

When $|F_0\setminus F'|\lesssim H^{-2D_1-5}|F_0|$, the upper and lower amplitude bounds give
\[
 \|\1_{F_0\setminus F'}h_0\|_2\lesssim H^{-5/2}\|h_0\|_2.
\]
For any grid selection $v$ we have the crude bound $\|P_v\|_{2\to2}\lesssim H$.
Indeed, expand $v$ in dyadic prefixes.
Apart from the fixed truncation at the endpoint $1$, the outputs corresponding to different selected values have disjoint supports at each level, and the corresponding frequency bands of the increments are also disjoint.
Thus each level has operator norm at most one.
Summing over levels and taking adjoints shows that replacing $\cP(u,\1_{F_0}h_0)$ by $\cP(u,h)$ on the right-hand side of \eqref{ndreview:block} adds only $O(H^{-3/2})\|h_0\|_2$.

\subsection{Subdividing and counting truncation intervals}\label{pw:start}
We retain the multilevel truncations of Section~\ref{sec:closure} and modify the estimate for ordinary left steps. Take $H=J+1,\ L=1+\log H$ and fix
\begin{equation}\label{pw:param}
 b=\left\lfloor L^{1/3}\right\rfloor,
 \qquad \lambda=L^{1/3},\qquad \rho=1/3 .
\end{equation}
From here through Section~\ref{gain:lightsec} we develop several local models for the sector estimates.
For each model we choose parameters that make explicit the dependence on the list length, the number of directional classes, and the subtree height.
The numerical choices apply only to the corresponding subsection and its summation argument.
The final proof begins in Section~\ref{ord:sec}, where we reset all parameters and use only the proofs of these local estimates.
Take the common retained set of Section~\ref{secextend} and use the same test function $h$ in every adjoint sum.

\subsubsection{Decomposing an entry interval into right steps}
Use the notation $V,U,W,l,m,r$ of Section~\ref{sec:delay} and write $c=\max(u_l,p_r)$ and $z=p_m$.
Let $N_H=\lceil1000\log_2 H\rceil$.\par Call an entry small if $|V|=r-l\le 2^{b+6}N_H$ and large otherwise.
Consider small entries first.
Each point encounters at most $O(1+b+\log L)$ such entries, so Lemma~\ref{list} bounds the sum of squares by $C(1+b+\log L)L^3\|h\|_2^2$.
Indeed, for a nonempty interval we have $p_r=\pi_r(z)$ and $u_l=\lfloor z\rfloor_l$, and closure under rounding up gives $p_r\in\cD_m$.
Thus both endpoints belong to a short list on $Q_m$.

A large entry has no leaves in the first $b$ generations.
We now decompose only at points of ordinary left steps where $c_V=A_V$ and $z=p_m\le u_{a_W}$.
In other words, we treat the restriction of the remaining term $D_V^{\rm e}$ to the actual selection set.
Along the chain from $U$ to $W$, whenever we turn right at the split point $s$ of $P=[a+1,r_P]$, take
\begin{equation}\label{pw:step}
 I(x)=(\max(c,\lfloor z\rfloor_a),\lfloor z\rfloor_s] .
\end{equation}
With empty intervals contributing zero, these intervals concatenate to give $(c,z]$.
Indeed, when the full interval is nonempty, initially $\lfloor z\rfloor_l=u_l\le c$.
A left turn leaves the index $a$ unchanged, whereas a right turn changes it from $a$ to $s$.
The successive steps therefore give precisely the increments of $\max(c,\lfloor z\rfloor_a)$.
At the last step $z\le u_{a_W}$, so $z=\pi_m(u_{a_W})\in\cD_{a_W}$ and the final value is $z$.
Fix the generation $d$ of $P$ below $U$, with $0\le d<b$, and call it the lag.
The windows $[a+1,s]$ for the corresponding nodes $P$ are pairwise disjoint and ordered, and each point encounters just one such $P$.
Since the entry has length greater than $2^{b+6}N_H$, each interval still has length at least $N_H$ after $b+1$ bisections.
Both the window length $s-a$ and the length $r_P-s$ of the right half of the same node are at least $N_H$.
In particular, $s,m-s\ge N_H$, and the left index $a'$ of a later window and the right index $s$ of an earlier window in the same generation satisfy $a'-s\ge N_H$.

For a nonempty interval we have the exact relations
\begin{equation}\label{pw:two}
 \lfloor z\rfloor_a=u_a,\qquad v:=\lfloor z\rfloor_s
 =\min(z,u_s)\in\{u_s,\pi_m(u_s)\},\qquad p_r\in\cD_s .
\end{equation}
If $z<u_a$, then $\lceil z\rceil_a\le u_a$ and closure under rounding up force $z=\lceil z\rceil_a$, so the interval is empty.
Thus $z\ge u_a$.
The same argument at $s$ gives the second relation.
Finally, $p_r<v\le u$ implies $\lceil p_r\rceil_s\le u$, proving the third.
In the level-$a$ cell $C=[u_a,u_a+2^{-a})$, group the intervals by $p_r$.
Within a group they have a common left endpoint $\max(u_a,p_r)$.
Intervals from different groups have disjoint interiors because $p_r=\pi_r(v)$.
The list of possible values of $z$ is fixed on each $M\in\cQ_m$, so the total number of candidate intervals is at most $H^{O(1)}$.

\subsubsection{Joint counting over entries and lags}
For each $P$, conditional on $u_a$ in $E_{P_R}\cap Q_s$, use $\mu$ to compute the relative density $p(y)$ of each value $y=u_s$.
Omit groups of measure zero.
The entropy summation in the proof of \eqref{rightmono} gives
\begin{equation}\label{pw:rightent}
 \sum_P\int_{E_{P_R}}\log(1/p(u_s))\,d\mu\lesssim L\|h\|_2^2 .
\end{equation}
We now assign a number $p_{V,P}\in(0,1]$ to each nonempty selection, treating two cases separately.

If $z\ge u_s$, take $p_{V,P}=p(u_s)$.
Then $v=u_s$ belongs to the original increment $(c,z]$.
For fixed $x,P$ this case occurs at most once among all possible entries.
Indeed, along the chain leading to $j(x)$, the original nonempty left increments at the various entries are disjoint.
Thus the total number of occurrences of this case at each point is at most $O(L)$, and \eqref{pw:rightent} controls the sum of the logarithmic integrals.

If $z<u_s$, then $p_r\le z<u_s\le u$ gives $v=z=\pi_m(u_s)$ and $p_r=\pi_r(u_s)$. Within the group used above to define $p(y)$, set
\begin{equation}\label{pw:jprob}
 p_{V,P}=
 \frac{\sum_{y:\,\pi_m(y)=\pi_m(u_s)}p(y)}
      {\sum_{y:\,\pi_r(y)=\pi_r(u_s)}p(y)} .
\end{equation}
All lists here are fixed on $Q_s$.
Since $y\in\cD_s$, for $s\le m\le r$ we have $\pi_r(y)=\pi_r(\pi_m(y))$ by \eqref{dl:proj} or directly by rounding up.
Thus the set in the numerator is contained in the set in the denominator.
For fixed $P$, the possible entries correspond to ancestors whose left subtrees contain $P$.
Listing them from top to bottom gives $r_1\ge m_1\ge r_2\ge m_2\ge\cdots\ge s$.
Hence the sum of the logarithms of the reciprocals in \eqref{pw:jprob} is at most $\log(1/p(u_s))$ pointwise.
This bound still holds for any subset of the entries.
On the other hand, for fixed $x,V$ the second case occurs at most once, since this step already reaches $z$.
Thus the total number of occurrences of this case at each point is also at most $O(L)$.

Let $B_{V,P}$ be the set of points with nonempty selections under consideration. Combining the two cases gives
\begin{equation}\label{pw:budget}
 \sum_{V,P}\int_{B_{V,P}}\big(1+\log(1/p_{V,P})\big)\,d\mu
 \lesssim L\|h\|_2^2 .
\end{equation}
For fixed $V,P,Q_s,C,p_r$ and a fixed case, $p_{V,P}$ is a function of the right endpoint $v$, and the numbers assigned to distinct right endpoints sum to at most one.
In the second case this uses the condition in the denominator.

If any nonempty interval in the decomposition at an entry satisfies $p_{V,P}<e^{-\lambda}$, separate off the entire interval $(c,z]$ at that point and entry and estimate it using the original list on $M$.
By \eqref{pw:budget} the total contribution of these terms to the sum of squares is at most
\begin{equation}\label{pw:rare}
 C L^3\lambda^{-1}\sum_{V,P}\int_{B_{V,P}}\log(1/p_{V,P})\,d\mu
 \lesssim L^4\lambda^{-1}\|h\|_2^2 .
\end{equation}
Each remaining group has at most $e^\lambda$ admissible right endpoints.
We first stratify by the number of marks on $M$, then code by these densities on $Q_s$.

\subsection{Relative lengths within a single endpoint list}\label{bc:sec}
Fix an entry $V$ and a lag $d$.
The time windows $[a+1,s]$ of the corresponding nodes $P$ are ordered and pairwise disjoint, and each test point belongs to just one $P$.
Again write $M=Q_m$.
Set
\[
 \ell(v)=10+\lceil\log_2(1/p_{V,P})\rceil,\qquad
 n_C=\#(L_m(M)\cap C),\qquad j_C=\lfloor\lambda^{-1}\log n_C\rfloor .
\]
Here $\ell(v)$ is defined within each group and case of Section~\ref{pw:start}.
After the exclusion in \eqref{pw:rare} we need consider only $\ell(v)\lesssim\lambda$.
The parent cell $C$ contains the label $z$, so $n_C\ge1$.
Write $B^*_{V,P}$ for the set of points with remaining selections, and put
\begin{equation}\label{pw:total}
 E_{V,d}^*=\sum_{P}\int_{B^*_{V,P}}\ell(v)\,d\mu,\qquad
 \sum_{V,d}E_{V,d}^*\lesssim L\|h\|_2^2 .
\end{equation}
The last estimate is precisely \eqref{pw:budget}.

\subsubsection{Two facts about ordered blocks}
Suppose each $M$ is assigned at most $H^{O(1)}$ frequency intervals $B$ with disjoint interiors, endpoints in $2^{-m}\Z$, and lying in the range $-1/4\le t(\xi)\le5/4$.
Then for test functions $h_{M,B}$ supported on $M$ we have
\begin{equation}\label{bc:pass}
 \left\|\sum_{M,B}P_B h_{M,B}\right\|_2
 \lesssim\sqrt L\left(\sum_{M,B}\|h_{M,B}\|_2^2\right)^{1/2}.
\end{equation}
Here $P_B$ has symbol $\1_B(t(\xi))$.
This is the estimate for a single block length in the proof of Lemma~\ref{list}, with the fixed angular width constant reduced slightly if necessary to accommodate the enlarged annulus.
In the same grid and frequency range, suppose each $M$ is assigned groups of endpoints whose convex hulls have pairwise disjoint interiors.
Assume that each group contains at most $N$ ordered endpoints and that the total number of endpoints is still at most $H^{O(1)}$.
At each point choose any two endpoints from one group to form an increment.
The resulting adjoint sum satisfies
\begin{equation}\label{bc:rm}
 \|T^*h\|_2\lesssim\sqrt L\,(1+\log N)\|h\|_2 .
\end{equation}
This follows by decomposing the indices dyadically within each group independently and then summing over the block lengths.

We will also use an ordered decomposition with continuous weights.
Assign the ordered endpoints $y$ positive weights $w_y$ and lay out consecutive half-open intervals of lengths $w_y$ on the real line in the same order.
Taking the value $y$ on each interval and extending by constants on either side gives a nondecreasing function $\Psi$.
Each dyadic interval $[u,u')$ corresponds to the frequency increment $(\Psi(u),\Psi(u')]$.
Distinct dyadic intervals of the same length yield increments with disjoint interiors, and the number of nonempty increments is at most the number of endpoints.
If $u_0,u_1$ are integer multiples of $2^p$, decompose $[u_0,u_1)$ into the maximal dyadic intervals it contains.
There are at most two of each length, with lengths between $2^p$ and $u_1-u_0$.
The corresponding frequency increments concatenate whether or not the jumps of $\Psi$ occur at dyadic numbers.

\subsubsection{Choosing the threshold from the actual length of each selection}
For a selection in \eqref{pw:step}, consider the cells in $C$ satisfying
\begin{equation}\label{bc:threshold}
 n_G\ge n_C\exp\big(-(\ell(v)+1)\lambda\big),\qquad |G|=2^{-s}
\end{equation}
We call these cells heavy, together with their immediate neighbors in $C$ and the first and final cells of $C$.
Different selections in the same $C$ may have different thresholds.
If the selected interval meets any heavy cells, take the interval from the left endpoint of the first such cell to the right endpoint of the last as the middle interval.
This leaves at most two light intervals, one on each side.
If there is no heavy cell, designate the whole interval as the first light interval.
Here frequency cells are closed on the left and open on the right, whereas their increments are open on the left and closed on the right.
We consider only interiors when discussing containment.
Each light interval lies in $C$ and remains in $C$ after extension by $2^{-s}/4$ at both ends.
Every cell at the same level met by the extended interval fails \eqref{bc:threshold}.
In particular, all such cells satisfy
\begin{equation}\label{bc:clear}
 n_G<\exp\big((j_C-\ell(v))\lambda\big).
\end{equation}
\begin{lem}\label{bc:first}
For fixed $V,d$, let $B^* h$ denote the adjoint sum over all middle intervals. Then
\begin{equation}\label{bc:middle}
 \|B^* h\|_2^2\lesssim L^2\lambda E_{V,d}^* .
\end{equation}
\end{lem}

\begin{proof}
For each $M$, put the following marks for all $P$ into a single list, adding weights at coincident points.
For each parent cell $C$ that occurs, assign weight $n_C$ to both endpoints of each of its first and final cells.
For every subcell with $n_G>0$, assign weight $n_G$ to both endpoints of that subcell and of each of its left and right neighbors in $C$.
The total weight for each $P$ is at most $10\,\# L_m(M)$, so both the total weight and the number of marks are at most $H^{O(1)}$.

Fix a middle interval $(y_0,y_1]\subset C$. Each endpoint has weight at least
\[
 w=\max\{1,n_C\exp(-(\ell(v)+1)\lambda)\}.
\]
The total weight strictly between the two endpoints is at most $10\cdot 2^b n_C$.
Indeed, all marks of an earlier $P'$ lie on the level-$a$ grid, so none can lie in the interior of $C$.
At the current level only the marks of $C$ count.
At each later level, any parent cell meeting the interior of $C$ lies in $C$, and parent cells at the same level have disjoint interiors.
Thus each level contributes at most $10n_C$.
It is essential to exclude the two endpoints themselves from this total weight estimate.

Form the nondecreasing map $\Psi$ above for this list.
Choose $2^p\in(w/8,w/4]$.
In the rightmost portion of length $w$ of the weight interval for $y_0$ and the leftmost portion of length $w$ of the weight interval for $y_1$, respectively, choose integer multiples $u_0,u_1$ of $2^p$, both strictly in the interior.
Then
\[
 \Psi(u_i)=y_i,\qquad
 u_1-u_0\le 2w+10\cdot2^b n_C .
\]
Hence the number of dyadic blocks used by this interval is $O(1+b+\log(n_C/w))=O(\lambda\ell(v))$.
Over all selections there are only $O(L)$ possible exponents for the block lengths, since $w\ge1$ and the total weight is polynomially bounded.
Separate blocks of the same length according to their left or right position and apply \eqref{bc:pass} to each family.
The actual number of blocks already controls the total multiplicity at each point.
Cauchy--Schwarz over the block lengths gives the squared bound $CL\cdot L\cdot\lambda E_{V,d}^*$, which is \eqref{bc:middle}.
\end{proof}

\subsubsection{The smoothing error over an entire lag}
Choose a nonnegative even function $\varphi\in C_c^\infty((-1/8,1/8))$ of integral one. For $v\in\cD_s$, let $D_{s,v}$ denote the multiplier
\[
 \1_{\{t(\xi)\le v\}}-
 \int \varphi(u)\,\1_{\{t(\xi)\le v+2^{-s}u\}}\,du .
\]
We may multiply all these symbols by $\1_{\{0<t(\xi)\le1\}}$, since this amounts to applying an orthogonal projection to the entire adjoint sum.

\begin{lem}\label{bc:tail}
Fix $V,d$ and take at most $\min(2^b,H)$ time windows $P$ with pairwise disjoint test sets.
Suppose $s_P\le m-1000\log_2 H$.
At points assigned to $P$ choose any endpoint $v(x)\in\cD_{s_P}$, requiring only that in each $M$ the total number of admissible pairs $(P,v)$ be at most $H^{O(1)}$.
Write $X_{P,v}$ for the corresponding selection sets.
Then
\begin{equation}\label{bc:tailsum}
 \left\|\sum_{P,v}D_{s_P,v}(\1_{X_{P,v}}h)\right\|_2
 \lesssim L\sqrt b\,\|h\|_2 .
\end{equation}
\end{lem}

\begin{proof}
In the integral representation, separate $u>0$ and $u<0$.
Fix one side, write $s=s_P$, and round the moving endpoint $v+2^{-s}u$ toward $v$ to the grid $2^{-m}\Z$.
Integrate in $u$ before estimating the rounding error.
Write $w_j=2^{-j}$.
For fixed $\xi$, an error can occur only when $|t(\xi)-v-w_su|\le w_m$, so the relevant set of $u$ has length at most $2w_m/w_s$.
Thus at the endpoint $v$ the averaged error symbol has modulus at most $Cw_m/w_s$ and is supported on $|t(\xi)-v|\le w_s/4$.
For fixed $P$ these bands are pairwise disjoint as $v$ varies.
By Plancherel's theorem, the total rounding error is at most
\[
 C\sum_P 2^{s_P-m}\|\1_{\cup_v X_{P,v}}h\|_2\lesssim H^{-100}\|h\|_2 .
\]
Here we used the bound $H$ on the number of windows $P$ and the assumed scale separation.

Now fix $u\ne0$.
The rounded increment lies in the single level-$s$ cell with endpoint $v$ extending in the direction of $\operatorname{sgn}(u)$.
Denote it by $G_{P,v}$.
For fixed $M$ collect all such admissible cells and place a label at the midpoint of each.
For any cell $G$ in this collection let $\nu_G$ be the number of labels it contains, and set $k=\lfloor b^{-1}\log\nu_G\rfloor$.
Since $\nu_G\ge1$, there are $O(L/b)$ classes.
In each class take the maximal cells as roots.
For a fixed root and a given $P$, the cells of that class under the root are pairwise disjoint and each contains at least $e^{bk}$ labels, so there are at most $e^b$ such cells.
There are at most $2^b$ distinct $P$, and each cell gives only one pair of inward-rounded endpoints.
Thus the endpoint list under a single root has length at most $2^{b+1}e^b$.
Distinct roots in the same class have disjoint interiors, so the convex hulls of the corresponding groups of endpoints also have disjoint interiors.
Even when $v=0,1$ and the cell lies on the outside, the rounding is toward $v$.
The endpoints actually used are at distance at most $2^{-s}/8$ from $v$ and thus still lie in the enlarged annulus allowed in \eqref{bc:pass}.

Write $h_k$ for the restriction of the test function to the given class on the side under consideration.
By \eqref{bc:rm} the adjoint sum for this class has norm at most $C b\sqrt L\|h_k\|_2$.
Using $\sum_k\|h_k\|_2^2\le\|h\|_2^2$ and applying Cauchy--Schwarz over the classes gives $CL\sqrt b\,\|h\|_2$.
This bound is independent of $u$, so integrating in $u$ and combining the two sides proves the result.
\end{proof}

If each point selects at most a constant number of increments, simply apply Lemma~\ref{bc:tail} separately to the two endpoints of each.
This estimates the error for the entire fixed lag at once, with no further factor for the number of classes in the first stratification.

\subsection{Propagation of the mass of local marks along sectors}\label{early:dir}
Directional mass measures how many radial labels one can encounter by moving in a given direction.
We retain the effective support $E=F_0$ and the endpoint lists $L_m$ of Section~\ref{sec:monotonedepth}.
These lists are constant on each level-$m$ spatial cube and satisfy
\begin{equation}\label{early:mass0}
 \int\#(L_m(x)\setminus\{0,1\})\,dx\le C H^{A}|E|,\qquad
 \sup_x\#L_m(x)\le CH^{A}.
\end{equation}
Here and below, polynomial degrees may depend on $n$ and the fixed amplitude parameter.
The first estimate follows from the integral bound for the first round of marking and the construction of the lists, since we round each initial label to at most $H$ different depths and the number of levels used is also at most $H$.
The second estimate uses the truncation of the initial lists.
To make the same list available for every direction and frequency depth, we first remove a common exceptional set, then compute densities on the retained set with respect to $d\mu=|h|^2dx$.

Fix $m$, write $D=2^{\lfloor m/2\rfloor}$, and denote level-$m$ spatial cubes by $M$.
Fix a nonempty set $\mathcal S\subset\{0,\ldots,m\}$ of frequency depths and write $T=\#\mathcal S\le H$.
Let $\mathcal G$ consist of all dyadic cells at these depths, closed on the left and open on the right.
Write $3C,5C$ for the intersections of the concentric threefold and fivefold dilates, respectively, with $[0,1)$.
We may prescribe at most $H^{O(1)}$ such choices of data in advance.
For example, taking the left endpoint indices and split points of all nodes in one generation below an entry gives $T\le 2^{b+1}$.

\subsubsection{A mass function on sets of directions on the sphere}\label{pw:nd}
For $C\in\mathcal G$ set $n_C(x)=\#(L_m(x)\cap C)$. For a set of directions $\theta\subset S^{n-1}$, take $U=H^{30}2^{m+10}$ and put
\[
 T(x,v,d,w)=\{x+tv+u:|t|\le d,\ u\perp v,\ |u|\le w\}.
\]
The cross section is a ball in $v^\perp$, so $|T(x,v,d,w)|\asymp_n d\,w^{n-1}$. For a nonnegative function $g$ and an integer $p\ge0$ set
\[
 A_{\theta,p}(g;M)=
 \sup_{\substack{x\in M,\ v\in\theta\\D\le d\le U}}
 \frac{1}{|T(x,v,2^p d,2^p D)|}\int_{T(x,v,2^p d,2^p D)}g .
\]
For any frequency set $G$ define
\begin{equation}\label{early:Ndef}
 N(M,\theta;G)=
 C_n\sum_{\substack{C\in\mathcal G\\ C\subset G}}\sum_{p\ge0}
 2^{-p}\big[A_{\theta,p}(n_C^{1/n};M)\big]^n .
\end{equation}
Here $C_n$ is a fixed normalization constant, and we take the supremum over the empty set of directions to be zero.
Taking the $n$th root before averaging allows us to obtain a first-moment bound for the label count directly from \eqref{hi:nik}.
The mass is nondecreasing as either $G$ or $\theta$ increases.
For any pairwise disjoint $G_i\subset G$ we have $\sum_i N(M,\theta;G_i)\le N(M,\theta;G)$.
If $G\in\mathcal G$ contains a label of $L_m$ on $M$, take $p=0,d=D$ and use the center of the cube.
The tube contains the inscribed ball of $M$, so $N(M,\theta;G)\ge1$ provided $C_n$ is sufficiently large and $\theta$ is nonempty.

For $C\in\mathcal G$ we use the convention $N^{[3]}(M,\theta;C)=\sum_{D'\in\mathcal G:\,|D'|=|C|,\ D'\subset 3C}N(M,\theta;D')$ when working with $3C$.
Thus the sum over the triple dilate includes only cells no coarser than $C$.
If $C'\in\mathcal G$ and $C'\subset C$, then $3C'\subset3C$ and consequently $N^{[3]}(M,\theta;C')\le N^{[3]}(M,\theta;C)$.

Given $A_0>0$, we can remove a single exceptional set of measure at most $H^{-A_0}|E|$ for all prescribed $m,\mathcal S$ so that, for some fixed $A_*$, every corresponding cube meeting the retained set satisfies
\begin{equation}\label{early:top}
 N(M,S^{n-1};[0,1))\le H^{A_*}.
\end{equation}
Indeed, first remove the constant label $0$ from $n_C$ and denote the remaining count by $\widetilde n_C$.
For fixed $p$ round $d/D$ up to a power of two.
Moving the center within the same cube and replacing the ball cross section by a cube require only a fixed dilation of each side of the tube.
For aspect ratio one use cube averages directly, and for the other aspect ratios apply \eqref{hi:nik}.
Since $U/D\le H^{30}2^{m/2+11}$, we may take $J'=J+\lceil60\log_2H\rceil+40$ in that estimate, with $1+J'\lesssim H$.
For each aspect ratio the basic transverse scale is fixed, so the maximal operator has $L^n$ norm at most $C_nH^2$, independently of $p$.
Bounding the $n$th power of the supremum by a sum of at most $O(H)$ terms gives
\[
 \int A_{S^{n-1},p}(\widetilde n_C^{1/n};Q_m(x))^n\,dx
 \lesssim_n H^{2n+1}\int\widetilde n_C .
\]
Sum with weights $2^{-p}$, then use $\sum_{C\in\mathcal G}\widetilde n_C\le T\#(L_m\setminus\{0,1\})$ and \eqref{early:mass0}.
Only one cell at each depth contains $0$.
By $(a+b)^n\le2^{n-1}(a^n+b^n)$, restoring that label merely multiplies the bound by a dimensional constant and adds $O_n(T)$ on each $M$.
Applying Chebyshev's inequality and taking a union over the polynomially many choices above gives \eqref{early:top} for sufficiently large $A_*$.
The same bound holds for masses defined by further restricting tube lengths in each cell.

To handle shorter endpoint lists first, put $R=\exp(L^\rho)$ with $0<\rho<1$.
For $C\in\mathcal G$ containing a local label and a nonempty set of directions $\theta$, define the class
\[
 k(M,\theta;C)=\lfloor\log_R N^{[3]}(M,\theta;C)\rfloor.
\]
It lies between zero and $A_* L/\log R$.
For class $k$ we have $\sum_{D'\subset 3C,\ |D'|=2^{-s}} N(M,\theta;D')< R^{k+1}$ whenever $s$ belongs to $\mathcal S$ and is at least the depth of $C$.

\subsubsection{A propagation estimate along sectors}
\begin{lem}\label{dir:propagate}
Suppose $\theta'\subset\theta$, $v\in\theta'$, $x\in M$, $0<\ell\le U$, and $\ell\,{\rm diam}(\theta')\le C_1D$.
If $G\in\mathcal G$, then for $\lambda\ge1/4$ and any fixed $A_1>0$,
\begin{equation}\label{early:propagation}
 \frac1{2\ell}\left|\left\{t\in[-\ell,\ell]:
 \sup_{|w|\le C_1D}N(Q_m(x+tv+w),\theta';G)>\lambda\right\}\right|
 \lesssim
 \left(\frac{T L^{n-1}N(M,\theta;G)}{\lambda}\right)^{1/n}+H^{-A_1}.
\end{equation}
\end{lem}

\begin{proof}
The implicit constant may depend on $C_1,n,A_1$.
It suffices to prove the estimate when the right-hand side is smaller than a sufficiently small constant.
Fix a large integer $p_0$ depending on $C_1,n$.
First consider tubes with $2^pd\ge\ell$.
Relative to any direction $v'$ in $\theta'$, translating the center by $tv$ changes the longitudinal coordinate by at most $2^pd$ and the transverse position by at most $C_1D$.
The additional displacements from the cube and from $w$ are only $O(D)$.
Thus a tube centered at $x$ with the same direction, the same $d$, and parameter $p+p_0$ covers the original tube.
For each $C,p$ the comparison of averages costs a factor of at most $2^{np_0}$, and the comparison of summation weights at most $2^{p_0}$.
Thus the long tubes contribute at most $C N(M,\theta;G)$, which we may assume is less than $\lambda/2$.

Next consider tubes with $2^pD\le 2^pd<\ell$.
Replace their direction by $v$.
Since $2^pd|v-v'|\le C_1D$, it suffices to enlarge their longitudinal and transverse dimensions by a fixed factor.
If $2^pD\ge\ell$, there are no short tubes, and we set $g_{p,C}=0$ for all $C$.
For the remaining $p$ write $W=2^p D$.
For $C\subset G$ with $C\in\mathcal G$ set
\[
 g_{p,C}(u)=\1_{\{|u|\le C_2\ell\}}W^{1-n}
 \int_{\substack{w\perp v\\|w|\le C_2 W}}n_C(x+uv+w)^{1/n}\,dw .
\]
The short-tube part of $A_{\theta',p}$ is then at most $C\mathcal M g_{p,C}(t)$, where $\mathcal M$ is the one-dimensional Hardy--Littlewood maximal operator and $C_2$ is fixed.
To control all $p,C$ simultaneously, we first prove the one-dimensional vector-valued maximal estimate
\[
 \left|\left\{t:\left(\sum_i |\mathcal M g_i(t)|^n\right)^{1/n}>a\right\}\right|
 \lesssim_n \frac1a\int\left(\sum_i |g_i|^n\right)^{1/n}.
\]
Apply a dyadic decomposition at height $a$ to the integrand on the right, replacing each $|g_i|$ on each bad interval by its average there.
The union of the triple dilates of the bad intervals already satisfies the desired measure bound.
Outside this union, the original maximal functions are bounded by a constant times the new ones, since a fixed dilation of any averaging interval meeting a bad interval contains that bad interval.
The $\ell^n$ norm of the new vector is at most $2a$ almost everywhere, and its integral does not increase.
Apply the scalar $L^n$ maximal estimate to each coordinate, sum, and use Chebyshev's inequality.

Take all $2^{-p/n}g_{p,C}$ as coordinates. By Minkowski's inequality and $\sum_{C\in\mathcal G:C\subset G} n_C\le T n_G$,
\[
 \frac1{2\ell}\int\left(\sum_{p,C}2^{-p}|g_{p,C}|^n\right)^{1/n}
 \lesssim_n T^{1/n}\!\sum_{p:\,2^pD\le\ell}2^{-p/n}
 A_{\theta,p+p_0}(n_G^{1/n};M).
\]
On the right we take $d=\ell/2^p$ and direction $v$, with $2^{p_0}>2C_2$.
Apply H\"older's inequality for $p\le C_3L$.
This part is bounded by $C_n(TL^{n-1}N(M,\theta;G))^{1/n}$ because $G\in\mathcal G$ and the term for the cell itself occurs in \eqref{early:Ndef}.
For the remaining part, $n_G\le H^{O(1)}$, $T\le H$, and the geometric decay of $2^{-p/n}$ allow us to choose $C_3$ sufficiently large to make the bound less than $H^{-A_1}$.
The $n$th power of the maximum of the two suprema over long and short tubes is at most the sum of their $n$th powers.
Thus applying the vector-valued maximal estimate above to the short tubes with $a=c_n\lambda^{1/n}$ proves the claim.
\end{proof}

\subsubsection{Sparsity within a class}
Suppose $\log(2T)=O(L^\rho)$ and take $0<\delta<1/4$ satisfying $\log(1/\delta)=O(L^\rho)$.
Let $\tau=c_1\delta^n/(T L^{n-1})$ with $c_1$ sufficiently small.
Suppose $C$ has class $k$ at $(M,\theta)$ and $s\in\mathcal S$ is at least the depth of $C$.
Designate as directionally heavy all level-$s$ cells $G$ in $3C$ satisfying $N(M,\theta;G)\ge\tau R^k$, together with their two nearest neighbors on either side.
There are at most $5R/\tau$ heavy cells.
If $G\subset C$ is one of the remaining level-$s$ cells and $s$ exceeds the depth of $C$ by at least two, then each cell of the same level in $5G$ has mass less than $\tau R^k$.
Suppose $\theta'$ is a level-$t$ sector or a fixed dilate thereof, contained in $\theta$, with $t\le m-1000\log_2 H$.
For any $v\in\theta'$, $x\in M$, and $0<\ell\le H^{20}2^t$, we have
\begin{equation}\label{early:sparse}
 \frac1{2\ell}\left|\left\{u\in[-\ell,\ell]:
 \begin{array}{l}
 \exists\, |w|\le C_1D,\ C'\in\mathcal G,\ C'\subset 3G,\ |C'|\le|G|,\\
 N^{[3]}(Q_m(x+uv+w),\theta';C')\ge R^k
 \end{array}\right\}\right|
 \le \delta .
\end{equation}
Indeed, $\ell\,{\rm diam}(\theta')\lesssim H^{20}2^{t/2}\lesssim D$.
Since $3C'\subset5G$ and $5G\subset 3C$ (here $s$ exceeds the depth of $C$ by at least two), at each such point some level-$s$ cell in $5G$ must have mass at least $R^k/3$ at the translated cube.
For each of these at most five cells, take $\lambda=R^k/4$ and apply \eqref{early:propagation}.
By the union bound the resulting proportion is at most $C(\tau TL^{n-1})^{1/n}+CH^{-A_1}$.
Fix $A_1=1$.
Since $\rho<1$, we have $H^{-1}=o(\delta)$.
Choosing $c_1$ sufficiently small now gives \eqref{early:sparse}.
In this case $5R/\tau=\exp(O(L^\rho))$.
In particular, for the parameters $b,\rho$ in \eqref{pw:param} we may take $\delta=\exp(-C b)$ for any fixed $C>0$.

\subsection{Off-support estimates for finite quadratic variation on the line}\label{eo:sec}
Write $e(u)=\exp(2\pi\mathrm i u)$. On the real line set
\[
 V_K f=\sup_{\{(\alpha_i,\beta_i]\}}
 \left(\sum_i |(C_{\beta_i}-C_{\alpha_i})f|^2\right)^{1/2},
\]
where the supremum is over at most $K$ pairwise disjoint nonempty intervals with arbitrary real endpoints.
Initially take Schwartz functions.
Since each increment depends continuously on both endpoints, we may first restrict to rational endpoints, then exhaust the rationals by increasing finite sets.
Filling in the gaps and applying Proposition~\ref{var} gives
\begin{equation}\label{eo:global}
 \|V_K f\|_2\lesssim\sqrt{1+\log K}\|f\|_2 .
\end{equation}
We use the same definition for general $L^2$ functions.
Increments over finite intervals remain continuous in the endpoints since $\wh f$ is locally integrable.
Write $\mathcal M$ for the one-dimensional uncentered Hardy--Littlewood maximal operator.

\begin{lem}\label{eo:osc}
Let $f\in L^2(\R)$ and let $J$ be a bounded nondegenerate interval. If $f$ vanishes almost everywhere on $3J$, then
\begin{equation}\label{eo:oscest}
 \sup_{x\in J} V_K f(x)\lesssim
 \inf_{x'\in J}\mathcal M(V_K f)(x')
\end{equation}
with a constant independent of $K$.
\end{lem}

\begin{proof}
Write $d=|J|$.
Suppose finitely many $L^2$ functions $g_i$ each have spectrum in an interval of length at most $w>0$, possibly with different centers.
For their continuous representatives we have
\begin{equation}\label{eo:rep}
 \sup_{x\in J}\|(g_i(x))\|_{\ell^2}
 \lesssim (1+wd)\inf_{x'\in J}\mathcal M\big(\|(g_i)\|_{\ell^2}\big)(x').
\end{equation}
Indeed, after modulating each term, use a reproducing formula at scale $1/w$ with a Schwartz function whose Fourier transform equals one on $[-1,1]$.
Taking absolute values and applying Minkowski's inequality reduces matters to estimating the convolution of a nonnegative function with the kernel $w(1+w|x-y|)^{-3}$.
Decompose $|x-y|$ into dyadic ranges of scale $2^j/w$.
The corresponding enlarged interval containing $x'$ has length at most $C(2^j/w+d)$, and summing gives the claim.

Fix a family of intervals.
For increments of length at most $1/d$ apply \eqref{eo:rep} directly.
For the remaining long intervals, treat the left and right endpoints separately.
On each side the endpoints $t_i$ are separated by at least $1/d$.
Choose a Schwartz function $\eta$ satisfying $\int\eta=1$ and $\supp\wh\eta\subset(-1/2,1/2)$, and set $\eta_d(v)=d\eta(d\,v)$.
For any finite interval $(a,b]$ and $x\in J$ we have
\[
 (C_b-C_a)f(x)
 =\int\eta_d(v)\big[(C_b-C_{b+v})f(x)-(C_a-C_{a+v})f(x)\big]\,dv .
\]
Indeed, the subtracted average has kernel $\wh\eta_d(-y)(e(by)-e(ay))/(2\pi\mathrm i y)$, supported on $[-d/2,d/2]$, so its output vanishes on $J$.
The translated kernels all have $L^2$ norm $\sqrt{b-a}$, so for $f\in L^2$ we may interchange integrals directly by Cauchy--Schwarz and Fubini's theorem.

For $v\ne0$, order the endpoints increasingly and group their indices modulo $1+\lceil d|v|\rceil$.
Within each group the intervals from $t_i$ to $t_i+v$ are disjoint, and there are at most $K$ of them.
Apply \eqref{eo:rep} to all the functions $(C_{t_i}-C_{t_i+v})f$.
The vector norm on the right is bounded pointwise by $C(1+d|v|)^{1/2}V_K f$.
By Minkowski's inequality the square root of the sum of squares for the endpoints on one side is at most
\[
 C\int|\eta_d(v)|(1+d|v|)^{3/2}\,dv\,
 \inf_{x'\in J}\mathcal M(V_K f)(x') .
\]
The integral is a fixed constant.
Combine the two sides and take the supremum over all families of intervals.
Here and below one may take essential infima throughout.
\end{proof}

\begin{lem}\label{eo:sparse}
Suppose $Y\subset\R$ is measurable, $0<\delta<1$, and at almost every point where $f\ne0$ we have
\[
 \frac{|Y\cap[x-\ell,x+\ell]|}{2\ell}\le\delta
 \qquad(0<\ell<\infty).
\]
Then
\begin{equation}\label{eo:sparseest}
 \|\1_Y V_K f\|_2\lesssim \sqrt{\delta(1+\log K)}\|f\|_2 .
\end{equation}
\end{lem}

\begin{proof}
By monotone convergence we may assume $|Y|<\infty$, and by \eqref{eo:global} we may assume $\delta<1/8$.
The open set $O=\{\mathcal M\1_Y>3\delta\}$ has finite measure and contains $Y$ up to a null set.
Moreover, $f=0$ almost everywhere on $O$, since any uncentered average is at most twice the centered maximal average.
Take the maximal dyadic intervals $J$ satisfying $3J\subset O$.
They are disjoint and cover $O$ up to a null set.
The triple dilate of the parent of $J$ meets $O^c$, so $|Y\cap J|\le18\delta|J|$.
Thus by \eqref{eo:oscest},
\[
 \int_Y |V_K f|^2
 \lesssim\delta\sum_J |J|\inf_J \mathcal M(V_K f)^2
 \le C\delta\|\mathcal M(V_K f)\|_2^2 .
\]
The $L^2$ boundedness of the maximal operator and \eqref{eo:global} complete the proof.
\end{proof}

\begin{cor}\label{eo:local}
Multiply the convolution kernel of each increment $(C_\beta-C_\alpha)f$ by the same function $\psi\in C_c^\infty(\R)$, where $\supp\psi\subset[-r,r]$ and $r>0$.
Write $V_K^\psi f$ for the resulting variation.
If the centered average condition of Lemma~\ref{eo:sparse} holds only for $0<\ell\le10r$, then
\begin{equation}\label{eo:localest}
 \|\1_Y V_K^\psi f\|_2
 \lesssim\|\wh\psi\|_1\sqrt{\delta(1+\log K)}\|f\|_2 .
\end{equation}
\end{cor}

\begin{proof}
Partition the real line into disjoint intervals $I$ of length $r$.
On $I$ use only $f_I=f\1_{3I}$ and replace the test set by $Y_I=Y\cap I$.
Wherever $f_I\ne0$, the centered interval of radius $10r$ already contains $I$, so the centered average bound for $Y_I$ holds at all radii.
By Fourier inversion, multiplication by $\psi$ amounts to integrating with weight $\wh\psi(v)$ after shifting both endpoints of the increment by $v$.
Thus $V_K^\psi f_I\le\|\wh\psi\|_1 V_K f_I$.
Apply \eqref{eo:sparseest} on each $I$ and use the bounded overlap of the intervals $3I$.
\end{proof}

\subsection{Sector estimates at coarse and fine scales}\label{pw:pass}
Here and below set $w_s=2^{-s},\ q_s=2^{s/2}$ and $\varphi_s(u)=w_s^{-1}\varphi(u/w_s)$, with $\varphi$ as in Lemma~\ref{bc:tail}.
Write $m_{s,I}(\xi)=(\varphi_s*\1_I)(t(\xi))$ and use the same notation for the Fourier multiplier.
We retain the nested spatial grids of Section~\ref{sec:monotonedepth}, so $Q_s$ has side length $2^{\lfloor s/2\rfloor}\asymp q_s$.
For the sectors use a smooth partition of unity $\chi_{s\theta}$ whose sum is one on $3/4\le|\xi|\le9/4$, with all terms supported in a slightly larger fixed compact annulus.
Take the central directions from a maximal $c/q_s$-separated net on $S^{n-1}$ and the angular radii of the supports at most $2c/q_s$.
Choose $c$ small enough that \eqref{sector} still applies after dilation by a fixed factor.
Counting separated points on the sphere gives bounded overlap of fixed dilates of spherical caps at the same scale.
Extend the constant one smoothly from each inner cap to a cutoff supported on the outer cap, then divide by the sum of these cutoffs.
The resulting partition has angular derivatives of order $j$ bounded by $O_{n,j}(q_s^j)$, and the radial cutoff is fixed.
Write $\Theta_{s\theta}$ for the concentric set of directions of angular radius $10c/q_s$.
If $t-s\ge1000\log_2 H$, intersecting multiplier supports imply $\Theta_{t\nu}\subset\Theta_{s\theta}$.
Each fine sector meets only a bounded number of coarse sectors.
Denote by $\omega_Q$ the polynomial weight of Section~\ref{single}, with integer degree parameter $d_0>n+10$.
We will also use a version that allows inputs supported beyond $Q$.
Suppose $q$ is comparable to the side length of $Q$, the multipliers $M_\theta$ have supports of bounded overlap, and the derivative bounds $|\partial^\beta M_\theta|\lesssim_\beta q^{|\beta|}$ hold through order $d_0$.
Then
\[
 \sum_\theta\int\omega_Q|M_\theta g|^2\lesssim\int\omega_Q|g|^2 .
\]
Translate $Q$ to the origin and apply the product rule to $\partial^\beta(M_\theta\wh g)$.
The scale factor in the weight cancels the factor $q$ from each derivative falling on the multiplier.
Plancherel's theorem and bounded overlap control the remaining terms.
If the derivative bounds hold through order $2d_0$, replacing $d_0$ by $2d_0$ gives the version with $\omega_Q^2$, since $1+t^{4d_0}\le(1+t^{2d_0})^2\le 2(1+t^{4d_0})$.

\subsubsection{Disjoint decomposition of the light intervals at the first level}
Fix $V,d$ and apply Lemma~\ref{bc:tail} once to both endpoints of the original light intervals.
We need only estimate the smoothed light intervals, so by linearity of convolution we may first split them into consecutive blocks.
Fix one of the cases in \eqref{pw:budget} and one side for the light intervals.
Fix $P,Q_s\subset M,C,p_r$.
Each admissible $v$ in this group produces at most one such light interval, since $v$ and the group data already determine both endpoints of the original interval and the threshold in \eqref{bc:threshold}.
Divide $p_{V,P}$ equally between the two endpoints of this light interval, adding weights at coincident endpoints and ignoring empty intervals.
By Section~\ref{pw:start} the total weight within the group is at most one.

In each group independently use the nondecreasing map of Section~\ref{bc:sec}, placing the endpoint weight intervals consecutively in $[0,1)$ and filling the remainder with the last value.
For each of the two endpoints associated with the selection $v$, choose an integer multiple of $2^{-\ell(v)}$ in the interior of its weight interval.
Such points exist since both weights are at least $p_{V,P}/2$.
Take the maximal dyadic blocks between the two points.
There are at most two blocks at each depth $i$, with $0\le i\le\ell(v)$.
Separate the two positions and assign to each block at depth $i$ the integer
\begin{equation}\label{pw:allocate}
 k_0=j_C-i .
\end{equation}
Write $I$ for the frequency interval of a block. This assignment has two properties.

\begin{enumerate}
\item For fixed $k_0$, the depth $i$ is unique for a given $C$ in the same $Q_s$.
Distinct blocks within a group have disjoint interiors, as do the convex hulls of the original intervals from different groups.
If a block is selected more than once, combine its test functions into one.

\item Each $I$ lies inside the actual light interval. By \eqref{bc:clear},
extending $I$ by $2^{-s}/4$ at each end leaves it inside $C$, and every level-$s$ cell $G$ it meets satisfies $n_G<\exp(k_0\lambda)$.
On the other hand, $n_C\ge\exp(k_0\lambda)$.
Thus for fixed $M,k_0$ all admissible enlarged intervals for distinct $P$ are disjoint.
Indeed, if a parent cell $C'$ of a later $P'$ met the interior of an earlier enlarged interval, then $C'$ would lie in one of the cells $G$ above, contradicting $n_{C'}\ge\exp(k_0\lambda)$.
\end{enumerate}

Fix $k_0$ and one of the boundedly many choices described above. This gives the data
\begin{equation}\label{pw:data}
 \mathcal I(P,Q_s),\qquad h_{Q_s,I}\ \ (I\in\mathcal I(P,Q_s)),\qquad
 A_P^2=\sum_{Q_s,I}\|h_{Q_s,I}\|_2^2,\quad A^2=\sum_P A_P^2 .
\end{equation}
Each list consists of intervals with disjoint interiors.
Each $I$ is a union of consecutive level-$s$ cells, and $h_{Q_s,I}$ is supported on $Q_s$.
In each $M$ the union of the endpoints used on all $Q_s$ has cardinality at most $H^{O(1)}$, since the two endpoints of the original interval come from the list on $M$ and the middle intervals have their endpoints in the single list of Lemma~\ref{bc:first}.
Write $A=A(k_0)$ and suppress the boundedly many auxiliary choices for now.
We allow $k_0<0$, in which case every cell met by an enlarged interval satisfies $n_G=0$ and the disjointness above still holds.
From $0\le j_C\lesssim L/\lambda$, $0\le i\lesssim\lambda$, and the bound on the number of blocks used at each point, we obtain
\begin{equation}\label{pw:cost}
 \#\{k_0\}\lesssim L/\lambda,\qquad \sum_{k_0}A(k_0)^2\lesssim E_{V,d}^* .
\end{equation}
Including the local tree depth in $k_0$ avoids a separate summation over tree depths or density ranges.

We will prove that each set of data in \eqref{pw:data} satisfies
\begin{equation}\label{pw:bulk}
 \left\|\sum_{P,Q_s,I}m_{s,I}h_{Q_s,I}\right\|_2\lesssim L^{5/6} A .
\end{equation}
We estimate the error before decomposing, so there is no factor for the number of block lengths.

\subsubsection{Two single-level square estimates}
Fix a level $s$. For each pair $Q_s,\theta$ and each $I$, choose a subinterval $J_{\theta,Q_s,I}\subset I$, possibly empty, with endpoints in $\cD_s$. Then
\begin{equation}\label{pw:pass1}
 \left\|\sum_{\theta,Q_s,I}\chi_{s\theta}m_{s,J_{\theta,Q_s,I}}h_{Q_s,I}\right\|_2
 \lesssim\sqrt L\, A_P .
\end{equation}
We may also assign a class to each $(\theta,Q_s,I)$, evaluate the left-hand side separately for each class, and take the square root of the sum of squares with the same bound.
Indeed, choose a smooth sector symbol $\widetilde\chi_{s\theta}$ of the same scale equal to one on the support of $\chi_{s\theta}$.
Insert this multiplier on the test function in the dual pairing.
Then
\begin{equation}\label{pw:weight}
 \sum_{\theta,Q_s,I}\int\omega_{Q_s}|\widetilde\chi_{s\theta}h_{Q_s,I}|^2
 \lesssim A_P^2 .
\end{equation}
For the other factor use \eqref{sector} and $\sum_{Q_s}\omega_{Q_s}^{-1}\lesssim1$ for each class and sector.
The smooth multiplier is an average over simultaneous translations of all the endpoints in the list by $w_s u$.
Translation preserves the grid spacing, so the proof of \eqref{sector} still applies.
Summing the squares over classes and sectors gives the claim.

We will also need to split a long interval into all its cells without a loss depending on their number. Write
\[
 h_{\theta,G}=\sum_{Q_s,I:\ G\subset J_{\theta,Q_s,I}} h_{Q_s,I},
 \qquad |G|=w_s ,
\]
ignoring endpoint conventions in the inclusion of cells in intervals. Then
\begin{equation}\label{pw:pass2}
 \sum_{\theta,G}\|\chi_{s\theta}m_{s,G}h_{\theta,G}\|_2^2\lesssim L A_P^2 .
\end{equation}
To verify this by duality, take arbitrary $F_{\theta,G}$ and write $B_{\theta,G}=\chi_{s\theta}m_{s,G}F_{\theta,G}$ and $B_\theta=\sum_G B_{\theta,G}$.
The frequency bands of the functions $B_{\theta,G}$ have bounded overlap.
The square of the other factor to be estimated is
\[
 \sum_{\theta,Q_s,I}\int\omega_{Q_s}^{-1}
 \left|\sum_{G\subset J_{\theta,Q_s,I}}B_{\theta,G}\right|^2 .
\]
Omit terms with empty $J_{\theta,Q_s,I}$.
Replace the inner sum by the sharp projection of $B_\theta$ onto the corresponding interval, and apply \eqref{sector} to the main term.
The difference involves only the one-sided truncations at each endpoint of the functions $B_{\theta,G}$ for the two cells immediately to its left and right.
Each cell has only a bounded number of such truncations, each repeated only a bounded number of times for fixed $Q_s,\theta$.
Summing the inverse weights over $Q_s$ first and then applying Plancherel's theorem bounds the error by $C\sum_{\theta,G}\|F_{\theta,G}\|_2^2$.
Combining this with \eqref{pw:weight} gives \eqref{pw:pass2}.

Note that the proofs of \eqref{pw:pass1} and \eqref{pw:pass2} require only the following conditions.
The test functions $h_{Q_s,I}$ are fixed before the directions are chosen.
Each $(Q_s,I,\theta)$ is assigned at most one grid interval, and for fixed $Q_s,\theta$ the assigned nonempty intervals have disjoint interiors and number at most $H^{O(1)}$.
Thus when $I$ serves only as a test function index, the assigned interval need not lie in the original $I$.
For two families of intervals satisfying these conditions separately, estimate each family first, then use the triangle inequality for their difference.

\subsubsection{Treating directionally heavy cells together on fine sectors}
For fixed $V,d$, in Section~\ref{early:dir} take $\mathcal S$ to be the set of all $a,s$, so $T\le2^{b+1}$.
Here $\rho=1/3$ and $b=\lfloor L^{1/3}\rfloor$, hence $\log(2T)=O(L^\rho)$.
Fix
\[
 B_*=\exp(10b),\qquad \delta=B_*^{-100}.
\]
For each $M,\theta,C$ determine the class $k$ using the direction set $\Theta_{s\theta}$, and further divide the cells into directionally heavy and directionally light cells by the rule preceding \eqref{early:sparse}.
We have $\log(R/\tau)\lesssim L^{1/3}$.
For each $I$ in \eqref{pw:data}, take the interval from the left endpoint of its first directionally heavy cell to the right endpoint of its last such cell as the middle interval $J$.
If there is no heavy cell, let the middle interval be empty.
This leaves at most two directionally light intervals, one on each side.
We will prove
\begin{equation}\label{pw:heavy}
 \left\|\sum_{P,Q_s,I,\theta}
 \chi_{s\theta}m_{s,J}h_{Q_s,I}\right\|_2
 \lesssim L^{1/2+\rho}A .
\end{equation}
In particular, we do not first sum separate bounds over $k$.

Fix $M,P,\theta$.
In each $C$ form a list of all endpoints of directionally heavy cells, of length at most $10R/\tau$.
All $Q_s$ in $M$ share this list.
In the sequence of elementary intervals between these endpoints, take the maximal aligned dyadic index blocks lying entirely in $J$.
There are $O(L^\rho)$ possible block lengths, with at most two blocks of each length.
Treat the left and right positions separately.
For fixed position and block length, write $B$ for the frequency interval of a block, and let $b_{M,P,\theta,B}$ be the sum of all $h_{Q_s,I}$ using that block.
For a given $\theta$ each $I$ uses at most one such block.
Thus $B\subset J\subset I$, and for a given $B$ each $Q_s$ contributes at most one $I$.

Restrict the dual input $F$ to $3/4\le|\xi|\le9/4$, an annulus containing the supports of all smoothed radial intervals.
Set $F_\gamma=\chi_{m\gamma}F$.
Then $F=\sum_\gamma F_\gamma$ and $\sum_\gamma\|F_\gamma\|_2^2\lesssim\|F\|_2^2$.
Write $\gamma\sim\theta$ if the two sectors meet, and apply $\widetilde\chi_{m\gamma}\chi_{s\theta}$ to $b_{M,P,\theta,B}$.
First we have
\begin{equation}\label{pw:fine}
 \sum_{M,P,\theta,B,\,\gamma\sim\theta}
 \int\omega_M|\widetilde\chi_{m\gamma}\chi_{s\theta} b_{M,P,\theta,B}|^2
 \lesssim A^2 .
\end{equation}
Sum over $\gamma$ by weighted Plancherel.
It remains to estimate $\sum_{M,P,\theta,B}\int\omega_M|\chi_{s\theta} b_{M,P,\theta,B}|^2$.
For each $B$ apply weighted Cauchy--Schwarz over $Q_s\subset M$.
Since $\omega_M\lesssim\omega_{Q_s}$ and $\sum_{Q_s}\omega_{Q_s}^{-1}\lesssim1$, the resulting bound is at most $C\sum_{P,Q_s,I,\theta}\int\omega_{Q_s}^2|\chi_{s\theta}h_{Q_s,I}|^2$.
The higher-degree version of \eqref{pw:weight} controls this sum.

For the other factor we must prove
\begin{equation}\label{pw:fine2}
 \sum_{M,\gamma}\int\omega_M^{-1}
   \sum_{P,\theta\sim\gamma,B}|m_{s,B}F_\gamma|^2
 \lesssim L\|F\|_2^2 .
\end{equation}
Fix $M,\gamma$.
For each $P$ only a bounded number of sectors $\theta$ occur.
Enumerate them and treat each index separately.
For each index and fixed $P$ the intervals $B$ have disjoint interiors.
By the second property following \eqref{pw:allocate}, blocks from distinct $P$ remain disjoint after extension by $w_s/4$ at each end.
The total number of blocks is at most $H^{O(1)}$, since the same bound holds for the numbers of parent cells, directionally heavy cells, and nodes $P$.
Translate both endpoints of $B$ simultaneously by $w_s u$, with $|u|\le1/8$, then round the translation toward zero to $w_m\Z$.
For fixed $u$ all these intervals remain disjoint.
For the rounded terms apply \eqref{sector} and $\sum_M\omega_M^{-1}\lesssim1$, then average over $u$.

For the averaged rounding error use the endpoint symbol bound of Lemma~\ref{bc:tail}.
With $P$ fixed, each endpoint occurs at most twice in each list, and the error symbol depends only on $s,v$.
Enlarge the sum to all $v\in\cD_s$, first sum the inverse weights over $M$, and then use disjointness of the endpoint bands and Plancherel's theorem.
The total squared error is at most $C\sum_P(w_m/w_s)^2\|F\|_2^2$.
This proves \eqref{pw:fine2}.
Combining with \eqref{pw:fine} and summing over block lengths gives \eqref{pw:heavy}.

\subsection{Cross terms between directionally light cells}\label{pw:cross}
Fix one side for the directionally light intervals and write $J_{\theta,Q_s,I}$ for the corresponding light interval.
If the directional middle interval is empty, assign all of $I$ to the first side.
Let $F_{P,k}$ denote the sum inside the norm on the left of \eqref{pw:pass1} restricted to class $k$.
We already know that
\begin{equation}\label{pw:diag}
 \sum_k\|F_{P,k}\|_2^2\lesssim L A_P^2 .
\end{equation}
We will show that if $P$ precedes $P'$ and their respective split points satisfy $s<t$, then
\begin{equation}\label{pw:off}
 |\langle F_{P,k},F_{P',k}\rangle|
 \lesssim B_*^{-2} L A_P A_{P'} .
\end{equation}
The proof has three steps.
We first localize the earlier cells in space, then apply the one-dimensional off-support estimate in the directions of the later sectors, and finally sum over sectors and spatial cubes.

\subsubsection{Spatial tails of the earlier cell projections}
Retain only the current class in the definition of $h_{\theta,G}$. If a level-$t$ sector $\nu$ meets $\theta$, set
\[
 g_{\theta,G,\nu}=\chi_{t\nu}\chi_{s\theta}m_{s,G}h_{\theta,G}.
\]
Let $X_{\theta,G}$ be the union of all $Q_s$ contributing to $h_{\theta,G}$.
In what follows we take closures of unions of cubes and their dilates only on the right-hand sides of support inclusions.
We continue to use the original half-open cubes to determine marks and classes.
Write $v=v_\nu$ for the central direction of $\nu$ and $v^\perp$ for its orthogonal complement.
By \eqref{pw:pass2}, $\sum_{\theta,G,\nu}\|g_{\theta,G,\nu}\|_2^2\lesssim L A_P^2$.
We also have a decomposition $g=g^0+e$ with
\begin{align}
 \supp g^0&\subset X_{\theta,G}+
  \{uv+z:z\in v^\perp,\ |u|\le C B_*(2^s+q_t),\ |z|\le C B_* q_t\},\label{pw:loc}\\
 \sum_{\theta,G,\nu}\|e_{\theta,G,\nu}\|_2^2
 &\lesssim_N B_*^{-N} L A_P^2\qquad(N\ge1).\label{pw:loctail}
\end{align}
Here $C B_*q_t<D/100$, so the axial $q_t$ term can be absorbed into a fixed dilation of the cube.
We prove the square estimate for the kernel tails directly by frequency translation.
Write $a_{\theta,G}=\chi_{s\theta}m_{s,G}$ and let $U_\theta$ have dilation factors $w_s,q_s^{-1}$ along $v_\theta$ and its orthogonal complement, respectively.
Choose a smooth cutoff $\psi$ supported in the unit ball and equal to one near the origin.
Multiply the convolution kernel of $a_{\theta,G}$ by $\psi(U_\theta x/B_*)$ and denote the discarded symbol by $r_{\theta,G}$.
Use frequency coordinates centered at $\xi_0=(1+\operatorname{mid}G)v_\theta$, with units $w_s,q_s^{-1}$ in the axial and the $n-1$ transverse directions, respectively.
In these coordinates the original symbol has uniformly bounded support and derivatives of every order.
Indeed, the angular width is $O(q_s^{-1})$, so within the sector the difference between the modulus and the axial component is $O(q_s^{-2})=O(w_s)$.
The first transverse derivatives of the modulus are $O(q_s^{-1})$ and the higher derivatives are bounded.
The derivative estimates now follow from the chain rule in these coordinates.
After removing the modulation at the carrier frequency $\xi_0$, the normalized kernel decays rapidly and uniformly in the dual coordinates.
The $L^1$ norms of the smoothly cut off tail and its derivatives of any fixed finite order are $O_N(B_*^{-N})$.
Writing $P_{v_\theta}^\perp$ for the orthogonal projection onto $v_\theta^\perp$, repeated integration by parts gives
\begin{equation}\label{pw:sch}
 |r_{\theta,G}(\xi)|\lesssim_{N,j} B_*^{-N}
 (1+w_s^{-1}|(\xi-\xi_0)\cdot v_\theta|+q_s|P_{v_\theta}^\perp\xi|)^{-j}.
\end{equation}
We must also prove, for inputs varying with $\theta,G$, that
\begin{equation}\label{nd:innertail}
 \sum_{\theta,G}\|\cF^{-1}(r_{\theta,G}\wh h_{\theta,G})\|_2^2
       \lesssim_{n,N} B_*^{-N} L A_P^2 .
\end{equation}
We first prove a translated square estimate.
Given $Y\ge1$, choose for each $\theta$ any vector $\delta_\theta$ satisfying $|\delta_\theta|\le Y/q_s$.
Let $E_{\theta,G}$ be the intersection of an enlarged sector with the radial band corresponding to $G$ and its immediate neighbors on either side.
Choose the enlarged sector to contain $\supp\chi_{s\theta}$ while still allowing the use of \eqref{sector}.
Then
\begin{equation}\label{nd:translated}
 \sum_{\theta,G}\int_{E_{\theta,G}+\delta_\theta}
          |\wh h_{\theta,G}(\xi)|^2\,d\xi
 \lesssim_n (1+Y)^{n-1} L A_P^2 .
\end{equation}
We need only consider $s$ large enough that all these radial cells lie in a fixed compact annulus.
For the remaining boundedly many values of $s$, the total number of sectors and cells is bounded.
For each $\theta,G$ the result follows from disjointness of the spatial cubes and the fact that each cube uses at most one original interval.

Indeed, fix $\theta$ and multiply every test function by the same phase $\exp(-2\pi\mathrm i x\cdot\delta_\theta)$.
Since the modulated Fourier transform is precisely $\wh h_{\theta,G}(\xi+\delta_\theta)$, it suffices to estimate the modulated inputs on the untranslated sets $E_{\theta,G}$.
Consider the sharp projections onto $G$ itself and onto its left and right neighbors separately.
For each choice use the duality argument of \eqref{pw:pass2}.
Shifting all radial intervals by the same number of cells preserves disjointness, and summing sharp cell projections introduces no endpoint errors.
Adding one cell at each end of $[0,1]$ and projecting onto the actual radial intervals, we still obtain the estimate for the dual input from \eqref{sector}.
On the test function side, moving the modulation outside the smooth enlarged sector gives the symbol $\widetilde\chi_{s\theta}(\xi-\delta_\theta)$ in \eqref{pw:weight}.
These symbols satisfy unchanged derivative bounds, and their supports have overlap at most $C_n(1+Y)^{n-1}$.
Indeed, when $Y/q_s$ is sufficiently small all possible directions lie in a spherical cap of radius $O((1+Y)/q_s)$.
Otherwise the total number of directions already satisfies this bound.
Weighted Plancherel for the translated symbols proves \eqref{nd:translated}.
Here different sectors may undergo different translations, but every cell in a given sector undergoes the same translation.

Now
\[
 r_{\theta,G}(\xi)=\int\wh\psi(y)
 \big[a_{\theta,G}(\xi)-a_{\theta,G}(\xi-U_\theta y/B_*)\big]\,dy .
\]
By the derivative bounds and support conditions above,
\[
 |(U_\theta y\cdot\nabla)^l a_{\theta,G}(\zeta)|
 \lesssim_l |y|^l\1_{E_{\theta,G}}(\zeta).
\]
Since all moments of positive order of $\wh\psi$ vanish, expand by Taylor's formula through order $l-1$ with integral remainder.
For fixed $y$ and remainder parameter $0\le u\le1$, take $\delta_\theta=u U_\theta y/B_*$ and $Y=1+|y|$.
By \eqref{nd:translated} and the integral triangle inequality in $L^2(\ell^2)$, the square root of the left-hand side of \eqref{nd:innertail} is at most
\[
 C_{n,l}B_*^{-l}\sqrt L\,A_P
 \int |\wh\psi(y)|\,|y|^l(2+|y|)^{(n-1)/2}\,dy .
\]
It suffices to take $2l\ge N$.
The normalized derivative bounds above remain valid if we also multiply by a common coarser sector cutoff before truncating the kernel.
For two families of signed intervals with disjoint interiors within each family, we can apply this estimate to the two terms separately, provided we first combine the test functions according to the original direction-independent list.

Next truncate the kernel of $\chi_{t\nu}$ to a ball of radius $O(B_* q_t)$.
The discarded symbols $r_\nu$ satisfy $\sup_\xi\sum_\nu |r_\nu(\xi)|^2\lesssim_N B_*^{-N}$.
Indeed, for a cutoff $\psi(x/(B_*q_t))$ with $\psi$ equal to one near the origin, the truncated symbol is $\int\wh\psi(y)\chi_{t\nu}(\xi-y/(B_*q_t))\,dy$.
Apply Taylor's formula to the vector $(\chi_{t\nu})_\nu$.
Each derivative of order $j$ has $\ell^2$ norm at most $C_j q_t^j$, and all moments of positive order of $\wh\psi$ vanish.
This proves the stated estimate.
Write the error in the product as the inner kernel error times the original outer symbol plus the truncated inner symbol times the outer kernel error.
For the first term use \eqref{nd:innertail} and bounded overlap of the original outer symbols.
For the second use the vector estimate above together with \eqref{pw:pass2} and \eqref{nd:innertail}.
This gives \eqref{pw:loctail}.
Since $2^s|v_\theta-v|\lesssim q_s$, adding the supports of the two kernels gives \eqref{pw:loc}.

\subsubsection{Directional sparsity on segments of bounded length}
Keep $\theta,G,\nu$ fixed and abbreviate $X=X_{\theta,G}$.
Let $Y_0$ be the union of the level-$m$ cubes $M'$ for which some later parent cell $C'\subset3G$ has class $k$ at $(M',\Theta_{t\nu})$.
Here the later parent cell comes from $P'$, so $|C'|\le|G|$.
Take the closed neighborhoods
\[
 Y=\{x:\dist(x,Y_0)\le3D\},\qquad X^+=\{x:\dist(x,X)\le D\},
\]
with the distance to the empty set taken to be $+\infty$. Choosing $C_1$ in \eqref{early:sparse} to be a sufficiently large dimensional constant gives
\begin{equation}\label{pw:line}
 \frac1{2\ell}\int_{-\ell}^\ell \1_Y(x+uv)\,du\le\delta
 \qquad(x\in X^+,\quad 0<\ell\le H^{20}2^t).
\end{equation}
Indeed, for $x\in X^+$ choose $x_0\in X$ with $|x-x_0|\le2D$.
For each point in $Y$ likewise choose a point in $Y_0$ at distance at most $4D$.
On the cube $M$ containing $x_0$, the cell $G$ is directionally light, and $\Theta_{t\nu}\subset\Theta_{s\theta}$.
The difference of the displacements introduced by the two enlargements can be absorbed entirely into $w$ in \eqref{early:sparse}.
This controls the whole union of later cubes without counting the cells $C'$.

For $g=g_{\theta,G,\nu}$ define
\[
 \mathcal A_t g=\sup_{\mathcal J}
       \left(\sum_{J'\in\mathcal J}|m_{t,J'}g|^2\right)^{1/2},
\]
where $\mathcal J$ consists of at most $H^{A_2}$ intervals with disjoint interiors and endpoints in $\cD_t$, and $A_2$ is a fixed constant large enough to accommodate every list.
By \eqref{sector} and averaging over translations, $\|\mathcal A_t g\|_2\lesssim\sqrt L\|g\|_2$.
We claim that
\begin{equation}\label{pw:small}
 \|\1_Y\mathcal A_t g\|_2
 \lesssim \sqrt L\,(B_*^{-4}\|g\|_2+\|e\|_2).
\end{equation}
\txt{The flat part}
Replace the radial variable by $\xi\cdot v-1$ and denote the resulting supremum by $\mathcal A_t^0$.
By \eqref{eo:global} its global $L^2$ operator norm is at most $C\sqrt L$.
For each interval the convolution acts only along $v$.
Its kernel is the corresponding sharp increment kernel, with both endpoints increased by one, multiplied by $\wh\varphi(-w_t u)$.
Set $r_*=B_*2^t$ and apply a further smooth cutoff to $|u|\le r_*$, equal to one on the concentric interval of half the length.
The one-dimensional Fourier transform of the discarded part of the kernel factor has $L^1$ norm $O_N(B_*^{-N})$, by the $L^1$ bounds on the rescaled Schwartz tail and its first two derivatives.
Thus by \eqref{eo:global} and simultaneous translation the discarded part has operator norm at most $C_N B_*^{-N}\sqrt L$.
The retained kernel factor has uniformly bounded Fourier $L^1$ norm.

Take $a_*=C_3 B_*2^s$ with $C_3$ sufficiently large, and set
\[
 Z=X^++[-2a_*,2a_*]v .
\]
By \eqref{pw:loc} and $B_*q_t\ll D$, the function $g^0$ is supported in $X^++[-a_*,a_*]v$.
From a point of this support, a line segment of radius at most $a_*$ misses $Y\setminus Z$.
For longer segments we may move the center back into $X^+$ and at most double the radius.
Since $20r_*\le H^{20}2^t$, it follows from \eqref{pw:line} that for radii up to $10r_*$ the centered averages of the indicator of $Y\setminus Z$ are at most $2\delta$.
Apply Corollary~\ref{eo:local} to $g^0$ on lines parallel to $v$, then integrate over $v^\perp$ and use the global bound for $e$.
This proves the flat version of \eqref{pw:small} on $Y\setminus Z$.

On $Y\cap Z$ use the original $g$.
On any line parallel to $v$, every interval of length $2^s$ meeting $Z$ lies in an interval on that line centered at a point of $X^+$ with radius $2a_*+2^s$.
Thus $Y\cap Z$ occupies at most a proportion $CB_*\delta$ of each such short interval.
The longitudinal spectrum of $g$ has width $O(w_s)$ since $\xi$ lies in a level-$t$ sector and $t(\xi)$ is at distance at most $w_s/8$ from $G$.
All its flat projections retain this property.
On each short interval apply \eqref{eo:rep} to each family of projections and then take the supremum.
This bounds the supremum of $\mathcal A_t^0 g$ on the interval by a constant times the infimum of its one-dimensional maximal function there.
Summing and using the one-dimensional maximal theorem bounds the norm by $C(B_*\delta L)^{1/2}\|g\|_2$.

\txt{The curvature error}
Insert a smooth sector cutoff $\widetilde\chi_{t\nu}$ equal to one on the support of $\chi_{t\nu}$.
Let $\Phi_t=\varphi_t*\1_{(-\infty,0]}$.
For each endpoint $\zeta\in\cD_t$ the error multiplier is
\[
 d_\zeta(\xi)=\widetilde\chi_{t\nu}(\xi)
 \big[\Phi_t(t(\xi)-\zeta)-\Phi_t(\xi\cdot v-1-\zeta)\big].
\]
It is supported in a fixed dilate of a rectangular box centered at $(1+\zeta)v$ with axial scale $w_t$ and scale $q_t^{-1}$ in each of the other $n-1$ directions.
After normalization these symbols form a bounded family in $C_c^\infty$.
The required error is bounded pointwise by $2(\sum_\zeta |d_\zeta g|^2)^{1/2}$.
The boxes have bounded overlap, so the global norm of the square function is at most $C\|g\|_2$.

Let $Z_t=X^++[-C_4 B_*2^t,C_4 B_*2^t]v$ with $C_4$ sufficiently large.
On $Y\cap Z_t$ repeat the preceding reproducing argument with short intervals of length $2^t$.
In \eqref{eo:rep} the modulation centers may differ from term to term.
This gives the bound $C(B_*\delta)^{1/2}\|g\|_2$.
Outside $Z_t$ use the global square estimate for $e$.
For $g^0$ truncate the kernels of the multipliers $d_\zeta$ to boxes with longitudinal and transverse scales $B_*2^t,B_* q_t$, respectively.
The truncated output is supported in $Z_t$ since the transverse displacements in \eqref{pw:loc} and in this truncation together are much smaller than $D$.
By the same estimate as in \eqref{pw:sch}, the sum of squares of the tail symbols is at most $C_N B_*^{-N}$, since their centers are equally spaced by $w_t$ along the longitudinal axis.
Hence the remaining norm is $O_N(B_*^{-N})\|g^0\|_2$.
Since $\delta=B_*^{-100}$, we obtain \eqref{pw:small}.

\subsubsection{Summing over the later test cubes}
Expand the inner product.
Write each earlier interval $J_{\theta,Q_s,I}$ as a sum of cells and move the later sector multiplier $\chi_{t\nu}$ to the earlier side.
This gives exactly $g_{\theta,G,\nu}$.
Since the two radial multipliers extend outward by only $w_s/8,w_t/8$, respectively, a later interval $J'\subset C'$ can contribute only if $C'\subset3G$.
Here $C'$ lies in a single full level-$s$ cell.
Thus for fixed later indices $\nu,Q_t,I'$ there are only a bounded number of relevant pairs $(\theta,G)$.
Insert $\widetilde\chi_{t\nu}$ on the later test function and apply Cauchy--Schwarz with weight $\omega_{Q_t}$.
By \eqref{pw:weight} the test function factor is at most $C A_{P'}$.
The square of the other factor is at most
\[
 C\sum_{\theta,G,\nu}\sum_{Q_t\subset Y_0}
 \int\omega_{Q_t}^{-1}\!
 \sum_{\substack{I'\in\mathcal I(P',Q_t)\\ C'\subset3G,\ \text{class}\ k}}
 |m_{t,J'}g_{\theta,G,\nu}|^2 .
\]
The inner sum is pointwise at most $(\mathcal A_t g_{\theta,G,\nu})^2$.
On $Y$ sum the inverse weights over $Q_t$ directly.
Outside $Y$, since $D/q_t\gtrsim H^{500}$ and $d_0>n+10$, their sum is at most $C_n(D/q_t)^{n-2d_0}\lesssim_n H^{-100}$.
Thus by \eqref{pw:small}, \eqref{pw:loctail}, and \eqref{pw:pass2} the preceding squared quantity is at most $C B_*^{-4} L^2 A_P^2$.
This proves \eqref{pw:off}.

The total number $K_1$ of directional classes is at most $CL^{1-\rho}$. By \eqref{pw:diag} and \eqref{pw:off},
\[
 \sum_k\left\|\sum_P F_{P,k}\right\|_2^2
 \lesssim L\sum_P A_P^2+
 K_1 B_*^{-2}L\left(\sum_P A_P\right)^2\lesssim L A^2 ,
\]
since there are at most $2^b$ nodes $P$, $B_*=e^{10b}$, and $b=\lfloor L^{1/3}\rfloor$.
By Cauchy--Schwarz over the directional classes, the total norm for the light intervals is at most $CL^{1-\rho/2}A$.
The middle intervals for the heavy cells are controlled by \eqref{pw:heavy}.
For $\rho=1/3$ both terms are bounded by $CL^{5/6}A$, proving \eqref{pw:bulk}.

\subsection{Restoring the common exceptional set and the amplitude blocks}\label{pw:sum}
Let $B(H)\|h\|_2^2$ be an upper bound for the sum of the squared norms of the adjoint sums for ordinary left steps with $c_V=A_V$.
At each node we may restrict the test function to the actual selection set while still using the densities before restriction.
By the estimates in Section~\ref{sec:closure} for ordinary right steps, leaves, multilevel truncations, and steps that pass an extra lower endpoint, followed by \eqref{monoreduce}, we have
\[
 \|\cP(u,h)\|_2^2
 \lesssim L\big(B(H)+L^3+L^4/b\big)\|h\|_2^2 .
\]
First substitute the parameters in \eqref{pw:param} to see what bound follows from estimating each lag separately.
Fix $V,d$.
The middle intervals are controlled by \eqref{bc:middle}.
For the errors at both endpoints of the light intervals, apply \eqref{bc:tailsum} before decomposing into blocks.
Since each point has only a bounded number of endpoints and $\ell(v)\ge1$, the contribution to the sum of squares is at most $CL^2 b E_{V,d}^*$.
For the smooth part use Cauchy--Schwarz over $k_0$.
By \eqref{pw:cost} and \eqref{pw:bulk} this gives a squared bound of $CL^{5/3}(L/\lambda)E_{V,d}^*$.
Each entry has at most $b$ lags, so by \eqref{pw:total}, adding the contributions from small entries and the parts separated off in \eqref{pw:rare}, we may take
\[
 B(H)\lesssim (1+b+\log L)L^3+\frac{L^4}{\lambda}
 + bL\left[L^2(\lambda+b)+L^{5/3}\frac{L}{\lambda}\right]
 \lesssim L^{11/3}.
\]
This yields $\|\cP(u,h)\|_2\lesssim L^{7/3}\|h\|_2$.
The purpose of combining different lags later is precisely to reduce the factor $b$ introduced above by estimating them separately and then summing.

The following argument for restoring the discarded set applies to general $B(H)$.
Taking $A_0>2D_1+5$ in \eqref{early:top} meets the requirement of Section~\ref{secextend} for the common exceptional set.
The lists of marks are fixed before the removal, and shrinking the test set preserves the original density upper bounds.
Restoring the discarded part as in that section and using \eqref{ndreview:block} to add back the remainder above the stopping level gives
\[
 \|P_{v_J}^*h_0\|_2^2\lesssim L\big(B(H)+L^3+L^4/b\big)\|h_0\|_2^2 .
\]
Thus if $L(B(H)+L^3+L^4/b)\lesssim_{n,D_1} A(H)^2$ for every fixed $D_1>0$, Proposition~\ref{hs:strong} combines the amplitude blocks to give a strong-type constant of $O_n(A(H))$ for the full grid.

\subsection{Common marks and errors at the two endpoints}\label{rc:sec}
We now place the separate intervals on a common endpoint list in several steps.
We first combine the marks for the middle intervals within each entry.
The pairing estimate in Section~\ref{dc:sec} then handles two groups of nodes whose split points form adjacent runs.
In Sections~\ref{gain:start} and~\ref{gain:lightsec} we use a single list for different lags.
The choices of $b,\lambda,\eta$ in each section apply only to the intermediate estimates in that section. For the final summation we use \eqref{lad:param}.
From now on we fix
\[
 K_n=200n,\qquad B_*=L^{100},\qquad C_5=10^4 n^2,\qquad \tau=L^{-C_5}.
\]
Here $B_*$ is the enlargement factor for spatial neighborhoods and kernel truncations, and $\tau$ determines the threshold for marking directionally heavy cells.
We may assume throughout that $H$ is sufficiently large, with a lower bound depending on $n$ and the prescribed amplitude block parameters.

We make two changes to the decomposition in Sections~\ref{pw:start}--\ref{pw:sum}.
First, we separate the density threshold in \eqref{pw:rare} from the mass threshold in \eqref{bc:threshold}.
Second, we defer the treatment of neighboring cells until after the middle interval estimate, so that only mass from within a cell contributes to the marks in its interior.
Take
\begin{equation}\label{rc:param}
 b=\lfloor L^{2/5}\rfloor,\qquad \eta=L^{2/5},\qquad \lambda=L^{3/5} .
\end{equation}
As in \eqref{pw:rare}, if any nonempty segment satisfies $p_{V,P}<e^{-\eta}$, we set aside the entire original increment at that point for this entry, at a cost of $CL^4\eta^{-1}\|h\|_2^2$.
Thereafter we have $10\le\ell(v)\lesssim\eta$. Set $E_V^*=\sum_{d<b}E_{V,d}^*$. By \eqref{pw:budget}, $\sum_V E_V^*\lesssim L\|h\|_2^2$.
We set aside small entries as in Section~\ref{pw:start}.

\subsubsection{Marking only the endpoints of the heavy cells themselves}
Fix an entry $V$ and consider simultaneously all $0\le d<b$ and the corresponding nodes $P$.
For a given $x$ and each node $P$, let $I_P(x)$ denote the nonempty segment \eqref{pw:step} actually used.
These intervals have pairwise disjoint interiors, as do any subintervals taken from them.
Within each $C$, we call a cell $G$ heavy only if it satisfies \eqref{bc:threshold}.
We add neither neighboring cells nor the first or final cell.
As before, we divide $I_P(x)$ into a middle interval and at most two light intervals.
Let $B_V^*h$ denote the sum of the adjoints for all middle intervals. Then
\begin{equation}\label{rc:mid}
 \|B_V^*h\|_2^2\lesssim L^2\lambda E_V^* .
\end{equation}

Indeed, for fixed $M$, put all these nodes $P$ on a single list.
For each $P$, take all level-$s_P$ cells with $n_G>0$ and place weight $n_G$ at both endpoints of each cell.
Since the number of nodes $P$ is at most $2^b-1$, the total weight and the number of endpoints are both still bounded by $H^{O(1)}$.
For a middle interval $(y_0,y_1]\subset C$, the weight at each endpoint is still at least
$w=\max(1,n_C\exp(-(\ell(v)+1)\lambda))$.
Even if the time windows of different nodes $P$ overlap, the total weight of the marks in $(y_0,y_1)$ is at most $2^{b+1}n_C$.
Indeed, if the interior of $C$ contains a level-$s'$ endpoint, then $s'>a$,
and the two level-$s'$ cells sharing this endpoint both lie in $C$.
Thus each $P'$ contributes at most $2n_C$. This is precisely why we have dropped the marks on neighboring cells.

Choose $u_0,u_1$ as in Lemma~\ref{bc:first} and decompose into aligned blocks according to relative length.
Each segment uses $O(b+\lambda\ell(v))=O(\lambda\ell(v))$ blocks, with $O(L)$ possible block length exponents in all.
For fixed $M$ and block length, distinct nonempty frequency blocks have disjoint interiors.
When several selections use the same block, we add the corresponding test functions.
The squared norm of their sum equals the sum of their squared norms, since distinct intervals $I_P(x)$ at the same point cannot contain a common nonempty block.
We thus apply \eqref{bc:pass} just once for all $P$. Cauchy--Schwarz in the block length now gives \eqref{rc:mid}.

\subsubsection{Removing one cell from each end of a light interval}
Remove one full level-$s$ cell from each end of every light interval, removing it only once if the segment consists of a single cell.
Write $I^\circ$ for the remaining interval when it is nonempty.
Even after enlargement by $w_s/4$ at both ends, it lies within the original light interval, hence within $C$, and every cell it meets still satisfies \eqref{bc:clear}.
Replace $I^\circ$ by $m_{s,I^\circ}$. Denote the sum of the adjoints for the removed pieces and the smoothing errors by $T_V^*h$. Then
\begin{equation}\label{rc:tail}
 \|T_V^*h\|_2^2\lesssim L^2 b E_V^* .
\end{equation}

To prove this, we distinguish finitely many cases according to the side of the light interval, the type of contribution (a removed cell or a smoothing error), and the endpoint (left or right).
For the smoothing error, first fix the sign of $u$ as in Lemma~\ref{bc:tail} and round the shift toward zero to a point of $2^{-m}\Z$.
For each $P$, the bound $C2^{s-m}\|\1_{B^*_{V,P}}h\|_2$ for the rounding error in that lemma still holds and is negligible after summation.
With $u$ fixed, each selection now corresponds to a short frequency interval contained in one level-$s$ cell. For a removed cell, take the whole cell.
Precisely because we removed a cell in advance, the error intervals from smoothing at either end lie in the original light interval.
Thus, at any given point, the intervals for all $P$ still have pairwise disjoint interiors.
For each $P$, each level-$s$ cell gives just one pair of endpoints for a fixed case and fixed $u$.
The total number of available cells for each $M$ is still at most $H^{O(1)}$, since their endpoints are obtained from the endpoints of the original or middle interval by fixed shifts of at most two cell lengths.

Pool the cells for all $P$ and use the midpoint labels of Lemma~\ref{bc:tail} and the classes $\lfloor b^{-1}\log\nu_G\rfloor$.
In each class take the maximal cells as roots.
Within each root the endpoint list for that class still has length at most $2^{b+1}e^b$, since the nodes $P$ number only $2^b-1$ in total.
For each short interval take the maximal aligned dyadic blocks of the corresponding range of elementary indices.
There are at most two of each length, and all lie within the selected interval.
Each class uses $O(b)$ block lengths, and there are $O(L/b)$ classes.
Nonempty blocks of a given class and length have disjoint interiors, and the test sets for repeated uses of a single block are also disjoint.
Applying \eqref{bc:pass} and then Cauchy--Schwarz over the $O(L)$ pairs of classes and block lengths, we bound the squared cost by
\[
 CL\cdot L\cdot b\sum_{P}\mu(B^*_{V,P})\lesssim L^2 b E_V^* .
\]
Integrating in $u$ and combining the finitely many cases proves \eqref{rc:tail}.

\subsection{Pairing two adjacent groups of split points}\label{dc:sec}
We retain the common marks and the trimming procedure within each entry from Section~\ref{rc:sec}, but now take
\[
 b=\lfloor L^{4/9}\rfloor,\qquad \eta=L^{4/9},\qquad
 \lambda=L^{5/9},\qquad R=\exp(L^{1/3}).
\]
In this section we require only $\#\mathcal S\le H$.
Since $b$ exceeds $\log R$, summing the estimates for individual pairs would incur too large a loss.
We pair the sums over the two groups of nodes directly.
Fix $V,d,k_0$ and allocate the blocks as in \eqref{pw:allocate}.
We now have $\ell(v)\lesssim\eta$, so $|k_0|\lesssim L/\lambda+\eta\lesssim L^{4/9}$.
Use the data in \eqref{pw:data} formed from the trimmed light intervals.
We continue to require both properties following \eqref{pw:allocate}.
In particular, within the same $M$, intervals from different time windows have disjoint interiors even after enlargement by a quarter of a cell at each end.
The parent cell $C$ of each interval contains the local label $z$. We prove that
\begin{equation}\label{dc:bulk}
 \left\|\sum_{P,Q_s,I}m_{s,I}h_{Q_s,I}\right\|_2\lesssim L^{5/6} A .
\end{equation}
The number of nodes $P$ in time order may be as large as $2^b$. Each $P$ has time window $[a+1,s]$.
All windows belong to the same generation, and small entries have been excluded.
Thus $s-a$, the gaps between successive windows, and $m-\max s$ are all at least $1000\log_2 H$.
We continue to write $\mathcal S=\{a,s\}_P$ and $D=2^{\lfloor m/2\rfloor}$ and retain $K_n,B_*,C_5,\tau$ from Section~\ref{rc:sec}.

\subsubsection{Restricting tube lengths at different frequency depths}
In \eqref{early:Ndef}, for a cell $C$ of depth $j$, restrict the base half-length in the tube average $A_{\Theta,p}$ by
\begin{equation}\label{dc:len}
 \max(D,H^{20}2^j)\le d\le U .
\end{equation}
Denote the restricted supremum by $A^{(j)}_{\Theta,p}$, retain $D=2^{\lfloor m/2\rfloor}$, and define
\begin{equation}\label{high:mass}
 N_*(M,\Theta;G)=C_n\sum_{\substack{C\in\mathcal G\\ C\subset G}}
 \sum_{p\ge0}2^{-p}
 \big[A^{(j(C))}_{\Theta,p}(n_C^{1/n};M)\big]^n,
 \qquad |C|=2^{-j(C)} .
\end{equation}
As before, define $N_*^{[3]}$ by summing over cells of the same level.
The length restriction preserves monotonicity in the direction set and superadditivity on disjoint radial cells.
Since $N_*\le N$, the upper bound in \eqref{early:top} still applies.
For a union of direction sets we can use the bound for the whole sphere.
For each $P,Q_s,I,\theta$, let $C$ be the corresponding level-$a$ parent cell, let $M=Q_m(Q_s)$ denote the cube containing $Q_s$ at level $m$, and put $N_C^*=N_*^{[3]}(M,\Theta_{s\theta};C)$.
First set aside the part with $N_C^*<H^{-K_n}$.
We show that even a direct application of the triangle inequality over $P$ costs only $O_n(H^{-10})A$ for this part.

Fix a time window, a parent cell $C$, and a small cap $\theta$.
The following estimate holds for any direction set $\Theta$ containing $v_\theta$. Here we take $\Theta=\Theta_{s\theta}$.
Let $Z$ be the union of all cubes $M$ satisfying $n_C(M)\ge1$ and $N_*^{[3]}(M,\Theta;C)<H^{-K_n}$.
If $D\ge H^{20}2^a$, take $d=D,p=0$ at the center of $M$. The tube contains the inscribed ball of radius $D/2$, so $Z$ is empty.
Otherwise, set $d=H^{20}2^a$.
Parametrize any line segment parallel to $v_\theta$ of length $2^a$ by arc length, and enlarge $Z$ to its closed $2D$-neighborhood $Z^+$.
Denote the set of parameters for which the segment meets this neighborhood by $E_0$.
If $E_0$ is nonempty, the integral of $n_C^{1/n}$ over the ball of radius $C_nD$ about each such point is at least $D^n$.
Indeed, for $C_n>3+\sqrt n$ the ball contains an entire cube contributing to $Z$.
Centering a tube at a point in one of the cubes encountered and taking direction $v_\theta$, we can enclose all these balls in a single tube by choosing, in terms of $n$ alone, a sufficiently large fixed value of $p$.
For each spatial point the set of parameters whose balls contain it has length at most $C_n D$. Fubini's theorem and \eqref{high:mass} give
\[
 D^n |E_0| \lesssim_n D\,(dD^{n-1}) H^{-K_n/n},
 \qquad |E_0|/2^a\lesssim_n H^{20-K_n/n}=H^{-180}.
\]
In the duality argument for \eqref{pw:pass1}, first restrict the input to the sector $\theta$ and to the band obtained by enlarging the parent cell $C$ by $w_s/4$ at both ends.
Since $0\le |\xi|-\xi\cdot v_\theta\lesssim_n q_s^{-2}=w_s$ in the sector, the bandwidth in the direction $v_\theta$ is $O_n(2^{-a})$.
On this band let $V_C$ be the pointwise supremum of the square root of the sum of squares of smooth increments over families of at most $H^{O(1)}$ intervals with disjoint interiors and endpoints on the level-$s$ grid.
Each family of smooth increments is obtained by averaging sharp increments against the given smooth probability density, with a common translation of all endpoints.
Applying \eqref{sector} for each translation and then integrating, we see that $V_C$ has $L^2$ norm at most $C_n\sqrt L$ times the input norm on this band.
Apply \eqref{eo:rep} to each family of radial projections before taking the supremum.
Since the product of the bandwidth and the segment length is bounded, on every parallel segment $I$ of length $2^a$ we have
$\sup_I V_C\lesssim_n\inf_I\mathcal M_{v_\theta}V_C$, where $\mathcal M_{v_\theta}$ is the one-dimensional maximal operator along $v_\theta$.
Partitioning each line into segments of this length and integrating over the transverse parameters gives
\begin{equation}\label{ndj:small}
 \int_{Z^{+}}|V_C|^2
 \lesssim_n H^{-180}\int_{\R^n}|\mathcal M_{v_\theta}V_C|^2
 \lesssim_n H^{-180}\|V_C\|_2^2 .
\end{equation}
Outside $Z^+$, the sum of the reciprocal weights of the cubes $Q_s$ in use is $O_n((D/q_s)^{n-2d_0})=O_n(H^{-100})$.
Here we take $d_0>n+10$ and use $m-s\ge1000\log_2 H$. The enlarged bands for parents of the same depth have bounded overlap, as do the sectors.
By \eqref{sector} and \eqref{pw:weight}, summing squares over parents and sectors gives a cost of at most $C_n H^{-50}\sqrt L\,A_P$ per window.
This suffices to absorb the sum over at most $H$ windows and $O(L)$ block lengths per window.

For the remaining terms take $k=\lfloor\log_R N_C^*\rfloor$.
By \eqref{early:top} and the low-mass threshold we have $|k|\lesssim_n L^{2/3}$, allowing negative classes.
Within $3C$, mark all cells satisfying $N_*(M,\Theta_{s\theta};G)\ge\tau R^k$ at level $s$, together with their two neighbors on each side, as directionally heavy.
There are at most $5R/\tau$ such cells in total.
Since $\log(R/\tau)\lesssim L^{1/3}$, the proof of \eqref{pw:heavy} applies term by term at a cost of at most $CL^{5/6}A$.
Separate the directionally light intervals by side as in Section~\ref{pw:cross} and denote the class-$k$ sum on one side by $F_{P,k}$.
We still have \eqref{pw:diag}. In what follows we fix $k$.

\subsubsection{Simultaneous control along lines for all sufficiently late cubes}
Divide a consecutive run of nodes $P$ into two nonempty groups $\mathcal U,\mathcal V$, in that order.
Write $s$ for a split point in the earlier group and $t$ for one in the later group, and set
\[
 j=\min_{P'\in\mathcal V} a_{P'} .
\]
Then $j-s,t-j\ge 1000\log_2 H$. Fix a level-$j$ cell $B$ and a level-$m$ sector $\gamma$, and write $v=v_\gamma$.
For each earlier window, consider only the cubes $Q_s$ that actually use a directionally light cell $G$ of class $k$.
Let $X$ be the union of these cubes over all earlier windows, subject to the following conditions on $G$ and the corresponding sector $\theta$.
\[
 \dist(G,B)\le w_s/3,\qquad
 |v-v_\theta|\le 4c/q_s .
\]
For each split point in the later group, let $Y_t^0$ be the union of all cubes $M'$ with the following property.
Writing $P'$ for the later window with split point $t$, there is a level-$a_{P'}$ parent cell $C'$ and a level-$t$ sector $\nu$ such that
\[
 \dist(C',B)\le 3w_j,\quad |v-v_\nu|\le 4c/q_t,\quad
 N_*^{[3]}(M',\Theta_{t\nu};C')\ge R^k .
\]
Let $X^+,Y_t$ be the closed neighborhoods of $X,Y_t^0$, respectively, of radius $C_{\rm loc} B_*D$, where $C_{\rm loc}$ is a sufficiently large dimensional constant.
The following density bound holds simultaneously for all $t$.
\begin{equation}\label{dc:density}
 \frac1{2r}\int_{-r}^r
 \1_{\bigcup_{t:\ H^{20}2^t\ge r}Y_t}(x+uv)\,du\le L^{-2000}
 \qquad (x\in X^+,\ r>0).
\end{equation}

If $X$ is empty, there is nothing to prove. Otherwise fix $x\in X^+$ and $r>0$, choose $x_0\in X$ with
$|x-x_0|\le 2C_{\rm loc}B_*D$, and fix the earlier window, cube $M$, small cap $\theta$, and light cell $G$ giving rise to $x_0$.
Write $\Theta=\Theta_{s\theta}$ and $a_k=R^k$. The argument below uses only $\log R\le L/2$, so that $a_k\ge H^{-K_n}e^{-L/2}\ge H^{-K_n-1}$.
If $x+uv\in Y_t$ and $|u|\le r\le H^{20}2^t$, the corresponding tube center for the later window can be written as $x_0+uv+w$, where $|w|\lesssim_n B_*D$.
The bounds on the distances from $G,C'$ to $B$, together with $w_j\ll w_s$, imply $3C'\subset 5G$.
Let $G_1$ be any of the at most five level-$s$ cells in $5G$, intersecting with $[0,1)$ at the endpoints.
Since $s\in\mathcal S$, the cell $G_1$ itself belongs to $\mathcal G$.
Moreover, $G$ is directionally light and $5G\subset3C$, so the rule for neighboring cells gives $N_*(M,\Theta;G_1)<\tau a_k$.
The bounds on the angular distances for the small caps and the inequalities $t-s,m-t\ge 1000\log_2H$ give
\[
 v\in\Theta_{t\nu}\subset\Theta,\qquad
 r\,\operatorname{diam}(\Theta_{t\nu})\lesssim_n H^{20}q_t\ll D .
\]
In the supremum for each cell and each $p$ in the later window, separate the long tubes $2^pd\ge r$ from the short tubes $2^pd<r$.
The $n$th power of the larger of the two suprema is bounded by the sum of their $n$th powers.

\txt{Long tubes}
Take $2^{p_0}\asymp_n B_*$ with a sufficiently large implicit constant.
Keep the original direction and base half-length $d$, move the center back to $x_0$, and replace $p$ by $p+p_0$.
The longitudinal displacement of the center is at most $r+C_nB_*D$ and its transverse displacement is at most $r\operatorname{diam}(\Theta_{t\nu})+C_nB_*D$.
Thus the enlarged tube contains the original one.
The volume ratio is $2^{np_0}$. Accounting for the $n$th power and the summation weight, we bound the contribution of the long tubes by
\[
 C_n2^{(n^2+1)p_0}\tau a_k\lesssim_n B_*^{n^2+1}\tau a_k .
\]
Indeed, each cell in the sum for the later window lies in some $G_1$, and the lower bound for the half-length in \eqref{dc:len} is the same on both sides when comparing the same cell.
Thus we can sum directly using the mass for the earlier window with the original cell and index $p+p_0$.

\txt{Short tubes}
Since $2^p d<r\le H^{20}2^t$, \eqref{dc:len} implies that the cell depth is less than $t$.
Windows in a single family have pairwise disjoint interiors, and $\mathcal S$ has no member in the open interval $(a_{P'},t)$ of the later window.
Thus only the at most three cells in $3C'$ at the depth of the later parent occur.
The count for each is bounded by that of the corresponding $G_1$.
For each $G_1$ take $W=2^pD$ and set
\[
 g_p(u)=\1_{\{|u|\le C_nB_*r\}}W^{1-n}
 \int_{\substack{z\in v^\perp\\ |z|\le C_n B_*W}}
 n_{G_1}(x_0+uv+z)^{1/n}\,dz .
\]
On writing the short tube in coordinates along $v$, the transverse displacement is at most $C_n B_*W$ and the axial parameter lies in the interval centered at $u$ of half-length $C_nB_*2^pd$.
Since $|u|\le r$ and $2^pd<r$, the axial coordinate in the original tube is also bounded in absolute value by $C_nB_*r$.
Division by the original tube volume cancels the transverse factor $W^{n-1}$, so the original average is at most $C_nB_*\,\mathcal M g_p(u)$.
Every $p$ for which short tubes occur satisfies $\max(D,H^{20}2^s)\le r/2^p\le U$.
For the earlier window we may choose $d=r/2^p$ and direction $v$. Taking $2^{p_0}/B_*$ sufficiently large gives
\[
 (2r)^{-1}\int g_p
 \lesssim_n B_*^n A^{(s)}_{\Theta,p+p_0}(n_{G_1}^{1/n};M).
\]
The bound on the list length gives $n_C\le H^{a_0}$, where $a_0$ is independent of the later window.
For a given later window, short tubes involve at most three cells, so those with $p>C'_nL$ contribute at most $C_n H^{a_0}2^{-C'_nL}$.
Once $a_0$ is fixed, we can make this quantity at most $a_k/100$ by choosing $C'_n$ large enough.
Retain only the terms with $p\le C_n'L$ and $\max(D,H^{20}2^s)\le r/2^p\le U$, setting all other $g_p$ to zero.
These restrictions are independent of $u$ and of the later window. Write $G_0=(\sum_p2^{-p}|g_p|^n)^{1/n}$.
The triangle inequality, H\"older's inequality, and the term for $G_1$ itself in \eqref{high:mass} give
\[
 \frac1{2r}\int G_0
 \le\sum_p 2^{-p/n}\frac1{2r}\int g_p
 \lesssim_n B_*^n L^{1-1/n}(2^{p_0}\tau a_k)^{1/n}.
\]
We need only the weak $(1,1)$ estimate for the one-dimensional scalar maximal operator.
Since $2^{-p/n}g_p\le G_0$, we have pointwise
\[
 \left(\sum_p 2^{-p}|\mathcal M g_p|^n\right)^{1/n}
 \le (1+C'_nL)^{1/n}\mathcal M G_0 .
\]
Consequently, if the short tubes for some later window contribute at least $a_k/2$, then for some $G_1$ we have
$\mathcal M G_0(u)\ge c_n B_*^{-1}L^{-1/n}a_k^{1/n}$.
Each $G_0$ is common to all later windows.
Taking the union over at most five cells $G_1$, we find that the proportion of such parameters in $[-r,r]$ is at most
\[
 C_n B_*^{n+1+1/n} L\tau^{1/n}.
\]
Substituting the values of $B_*,\tau$ into the coefficient for the long tubes and the proportion bound for the short tubes gives the respective exponents of $L$
\[
 100(n^2+1)-10^4n^2,\qquad 100(n+1+1/n)+1-10^4n .
\]
Both are less than $-2000$ for every $n\ge2$.
Thus the long tubes contribute less than $a_k/2$ and the proportion for the short tubes is at most $L^{-2000}$, proving \eqref{dc:density}.
The argument requires no summation over the later time windows.

\subsubsection{Localizing the earlier group as a whole}
Set $A_{\mathcal U}^2=\sum_{P\in\mathcal U}A_P^2$ and
$F_{\mathcal U}=\sum_{P\in\mathcal U}F_{P,k}$, with analogous notation for the later group.
Use the smooth partition of unity $\Pi_{\gamma,B}=\chi_{m\gamma}m_{j,B}$ formed from the level-$m$ sectors and level-$j$ radial cells, adding two radial cells at each end of $[0,1]$.
Set $g_{\gamma,B}=\Pi_{\gamma,B}F_{\mathcal U}$. Then
$\sum_{\gamma,B}\|g_{\gamma,B}\|_2^2\lesssim\|F_{\mathcal U}\|_2^2$,
and we can decompose $g=g^0+e$ so that
\begin{align}
 \supp g^0&\subset X^++[-C B_*2^j,C B_*2^j]v,\label{dc:loc}\\
 \sum_{\gamma,B}\|e_{\gamma,B}\|_2^2
 &\lesssim L^{-1000}(\|F_{\mathcal U}\|_2^2+A_{\mathcal U}^2).
 \label{dc:tail}
\end{align}

To see why the localization error incurs no factor proportional to the size of the earlier group,
write $f_{s,\theta,G}=\chi_{s\theta}m_{s,G}h_{\theta,G}$ and decompose $F_{\mathcal U}$ as a sum of these terms as in \eqref{pw:pass2}.
The sum of their squared norms is at most $CL A_{\mathcal U}^2$.
Given $\gamma,B$, first retain only the terms satisfying the two distance conditions in the definition of $X$, and denote their sum by $F^{\gamma,B}$.
In coordinates centered at $(1+\operatorname{mid}B)v$ with longitudinal and transverse units $w_j,q_m^{-1}$, respectively, we have
$\wh F^{\gamma,B}=\wh F_{\mathcal U}$ within radius $H^{10}$.
Indeed, in this region $\xi\cdot v$ is bounded away from zero, so
\[
 \left|\frac{\xi}{|\xi|}-v\right|\lesssim H^{10}/q_m,\qquad
 |t(\xi)-\operatorname{mid}B|
 \lesssim H^{10}w_j+H^{20}q_m^{-2}.
\]
Since $j-s\ge1000\log_2 H$ and $m\ge j$, the two right-hand sides are less than $c/q_s$ and $w_s/8$, respectively, for sufficiently large $H$.
If $\wh f_{s,\theta,G}$ is nonzero there, the sector radius $2c/q_s$ and the radial enlargement by $w_s/8$ ensure that
$|v-v_\theta|\le4c/q_s$ and $\dist(G,B)\le w_s/3$.
In particular, $g=\Pi_{\gamma,B}F^{\gamma,B}$.

When truncating the kernel simultaneously in the axial and $n-1$ transverse directions, we must control the sum of squared errors over all $(\gamma,B)$.
For the outer multiplier a single kernel truncation suffices.
Let $q=q_m$, $\rho=\min(w_j,q^{-1})$, and let $P_v^\perp$ denote orthogonal projection onto $v^\perp$. Set
\[
 U_v y=\rho(y\cdot v)v+q^{-1}P_v^\perp y,\qquad
 Z=1+w_j^{-1}|\xi\cdot v-1-\operatorname{mid}B|
              +q|P_v^\perp\xi|.
\]
Fix a smooth cutoff $\psi$ equal to one near the origin and supported in the unit ball.
Multiply the convolution kernel of $\Pi_{\gamma,B}$ by $\psi(U_v x/B_*)$ and denote the resulting symbol by $\Pi_{\gamma,B}^0$ and the difference by $r_{\gamma,B}$.
For any integer $N\ge1$ we have
\begin{equation}\label{nd:onecut}
 \sup_\xi\sum_{\gamma,B}|\Pi_{\gamma,B}^0(\xi)|^2\lesssim_n1,\qquad
 \sup_\xi\sum_{\gamma,B:\,Z>R}|r_{\gamma,B}(\xi)|^2
       \lesssim_{n,N} B_*^{-N}(1+R)^{-N}\quad(R\ge0).
\end{equation}

Indeed, the derivatives of $y\mapsto\Pi_{\gamma,B}(\xi+U_v y)$ of each order are uniformly bounded.
For the sector multiplier it suffices to use $\|U_v\|\le q^{-1}$.
For the radial multiplier, on the sector support relevant to differentiation the variable $\zeta=\xi+U_v y$ satisfies $|P_v^\perp\zeta|\lesssim q^{-1}$.
Hence the first derivatives of the rescaled radial coordinate are $O(\rho+q^{-2})=O(w_j)$, and all derivatives of order two or higher are $O(q^{-2})$.
Here $j\le m$ and the frequencies stay away from the origin. The desired bounds follow by the chain rule.
Write
\[
 \Pi_{\gamma,B}^0(\xi)=\int\wh\psi(y)\,
           \Pi_{\gamma,B}(\xi-U_vy/B_*)\,dy.
\]
Since $\int\wh\psi=1$ and all moments of positive order vanish, termwise Taylor expansion yields
$|r_{\gamma,B}(\xi)|\lesssim_{n,N} B_*^{-N}$. Also write
\[
 d_{\gamma,B}(\xi)=
 \inf_{\zeta\in\supp\Pi_{\gamma,B}}\left|U_v^{-1}(\xi-\zeta)\right| .
\]
If this distance exceeds one, the original symbol vanishes and only $|y|\ge B_*d_{\gamma,B}(\xi)$ contributes to the integral.
Combining the two cases gives
$|r_{\gamma,B}(\xi)|\lesssim_{n,N} B_*^{-N}(1+d_{\gamma,B}(\xi))^{-N}$.

Fix $\xi$. For $a\ge1$ there are at most $C_na^n$ index pairs with $d_{\gamma,B}(\xi)\le a$.
Indeed, $\xi$ lies within distance $a/q$ of the corresponding support.
If $a$ is less than a sufficiently small fixed multiple of $q$, the direction of $\xi$ is determined to within $O(a/q)$.
By separation on the sphere there are then $O_n(a^{n-1})$ choices for $\gamma$.
Otherwise even the total number of points in the spherical net satisfies this bound.
For fixed $\gamma$ we have $|\xi\cdot v-1-\operatorname{mid}B|\lesssim w_j+a\rho$,
so there are only $O(a)$ choices for $B$.
Using also $q|P_v^\perp\xi|\lesssim1+a$ and taking $a=\max(1,d_{\gamma,B}(\xi))$ gives $Z\lesssim1+d_{\gamma,B}(\xi)$.
Choose a sufficiently high order of decay in the preceding tail bound and sum over dyadic ranges of $1+d_{\gamma,B}(\xi)$ to obtain the second estimate in \eqref{nd:onecut}.
The first follows from the second and the bounded overlap of the original symbols.
Taking $R=0,H^{10}$ gives the full tail bound and the far-field bound, respectively.
The choice $\rho\le q^{-1}$ also ensures that the count remains valid when $\xi$ is near the origin.

In the region $Z\le H^{10}$, determined separately for each $\gamma,B$, first replace $\wh F^{\gamma,B}$ by $\wh F_{\mathcal U}$ and then apply the second estimate in \eqref{nd:onecut} with $R=0$.
In the far region, $F^{\gamma,B}$ involves only a bounded number of pairs $(\theta,G)$ for each $s$, so pointwise
\[
 \sum_{\gamma,B:\,Z>H^{10}}|r_{\gamma,B}\wh F^{\gamma,B}|^2
 \le CH\!\left(\sum_{\gamma,B:\,Z>H^{10}} |r_{\gamma,B}|^2\right)
       \sum_{s,\theta,G}|\wh f_{s,\theta,G}|^2 .
\]
Here we first apply Cauchy--Schwarz within each $F^{\gamma,B}$ and then enlarge the nonnegative sum of squares to include all indices in the earlier group.
Integrating with the aid of \eqref{nd:onecut} and \eqref{pw:pass2} gives
$O_{n,N}(HL B_*^{-N}H^{-10N})A_{\mathcal U}^2$.

To specify the remainder, let $\mathcal I_{\gamma,B}$ denote the index set retained in $F^{\gamma,B}$.
Truncate the convolution kernel defining $f_{s,\theta,G}$ at longitudinal and transverse scales $H^5 2^s,H^5 q_s$, respectively, as in \eqref{nd:innertail}, and denote the resulting output by $f^0_{s,\theta,G}$.
Using the same notation for multipliers and their operators, set
\[
 g^0_{\gamma,B}=\Pi^0_{\gamma,B}\sum_{\mathcal I_{\gamma,B}} f^0_{s,\theta,G}.
\]
Then
\[
 e_{\gamma,B}=r_{\gamma,B}F^{\gamma,B}
  +\Pi^0_{\gamma,B}\sum_{\mathcal I_{\gamma,B}}
    (f_{s,\theta,G}-f^0_{s,\theta,G}).
\]
We have already estimated the first term.
By \eqref{nd:innertail}, the sum over all $s,\theta,G$ of the squared norms of the inner kernel errors is at most $C_N H^{-N} A_{\mathcal U}^2$.
For the second term, apply Cauchy--Schwarz over at most $CH$ terms and use the square sum bound for $\Pi_{\gamma,B}^0$ to obtain \eqref{dc:tail}.
Specifically, in the near region for the outer kernel, $N=10$ gives $B_*^{-N}=L^{-1000}$.
For the terms involving $H^{-N}$, increase the order of decay before summing.

Finally we verify the spatial support condition.
Relative to $v$, the inner kernel has axial displacement $O(H^5 2^s)$ and transverse displacement $O(H^5q_s)$, the latter by $|v-v_\theta|\lesssim q_s^{-1}$.
The outer kernel has transverse radius at most $B_*q_m$ and axial half-length at most $B_*/\rho=B_*\max(2^j,q_m)$.
Since $q_m\le\sqrt2D$ and $j-s\ge1000\log_2 H$, choosing $C_{\rm loc}$ sufficiently large accommodates both the transverse displacement and the additional axial displacement $B_*q_m$ within a neighborhood of radius $C_{\rm loc} B_*D/2$.
The remaining axial displacement is $O_n(B_*2^j)$, so \eqref{dc:loc} holds even for the closed support.

\subsubsection{Different propagation lengths in the later group}
For fixed $\gamma,B$, define $\mathcal A g$ as the supremum of the square root of the sum of squares over the following families.
Each family consists of at most $K=\lceil H^{A_3}\rceil$ intervals $J'$.
We take the constant $A_3$ sufficiently large after fixing the exponents in the list counts.
Specifically, if $N_C^*\ge H^{-K_n}$ and $\log R\le L/2$, the mass over all directions of each cell that triggers a mark is at least
$\tau R^k\ge \tau H^{-K_n-1}\ge H^{-K_n-2}$.
By \eqref{early:top} and superadditivity, there are at most $H^{A_*+K_n+2}$ such cells at this level in each window.
Adding neighbors and pooling the endpoints across windows still gives only polynomially many elements, so $A_3$ can be chosen independently of $H$.
The label $t$ ranges only over the split depths of the later group, and all families share the same upper bound $K$.
The endpoints lie in $\cD_t$.
Intervals with the same $t$ have disjoint interiors, and intervals with different $t$ remain disjoint after each is enlarged by its own $w_t/4$ at both ends.
Each term is $\1_{Y_t}m_{t,J'}g$. Then
\begin{equation}\label{dc:sel}
 \|\mathcal A g\|_2\lesssim\sqrt L(L^{-100}\|g\|_2+\|e\|_2).
\end{equation}
Without $\1_{Y_t}$, the bound is $C\sqrt L\|g\|_2$ for $g$ with Fourier support still in the original level-$m$ sector.
Below we lift this support restriction only for flat truncations.

First replace radial truncations by flat truncations in the coordinate $\xi\cdot v-1$.
On the level-$m$ sector we have $0\le|\xi|-\xi\cdot v\lesssim_n q_m^{-2}$.
Thus at depth $t$ the difference of the multipliers for each smoothed endpoint is at most $C_n2^{t-m}$ and is supported in the corresponding band of width $O(w_t)$.
Each list uses a given endpoint at most twice.
Enlarging the sum of squared errors to all level-$t$ endpoints, we use bounded overlap of these bands and Plancherel's identity to bound the cost of summing over $t$ by
$C_n\sum_t2^{t-m}\|g\|_2\lesssim_n H^{-100}\|g\|_2$.
The smooth flat increments are averages of sharp increments under simultaneous translations by $w_t u$, with $u$ common to all $t$.
Translation preserves disjointness for the same $t$, and the quarter-cell margin ensures disjointness for different $t$.
Thus the square root of the sum of squares of these increments is bounded pointwise by the one-dimensional $V_K$ along $v$.
This step requires no spectral restriction.

Set $Z_0=X^++[-2a_*,2a_*]v$, taking $a_*=CB_*2^j$ large enough to cover the axial displacement in \eqref{dc:loc}.
To estimate the integral over $Z_0$, partition each line parallel to $v$ into intervals of length $2^j$.
Any interval meeting $Z_0$ lies in a segment on the same line centered at a point of $X^+$ and of radius $2a_*+2^j$.
Since $t-j\ge1000\log_2H$, this radius is at most $H^{20}2^t$ for every later window.
By \eqref{dc:density}, the proportion of the interval occupied by $\bigcup_tY_t$ is at most $C_n B_*L^{-2000}$.
The original $g$ has longitudinal bandwidth $O_n(2^{-j})$.
Apply \eqref{eo:rep} to each family of flat increments and then take the supremum.
The one-dimensional maximal theorem and \eqref{eo:global} give the norm bound
$O_n((B_*L^{-2000})^{1/2}\sqrt L)\|g\|_2$.

Outside $Z_0$, still using flat truncations, apply the global one-dimensional variation bound to $e$.
On each line in the given direction, take a Whitney decomposition of the complement of the support of $g^0$ into maximal dyadic intervals $J$ whose concentric triples still lie in the complement.
By \eqref{dc:loc} and Fubini's theorem, on almost every line the closed essential support lies in $X^++[-a_*,a_*]v$.
Lines on which the input vanishes need no further consideration.
If $J$ meets $Z_0^c$, any point of intersection is at distance at least $a_*$ from the support along the line.
The triple of the parent of $J$ meets the support, so $|J|\gtrsim a_*$, and the axial distance from $J$ to $X^+$ is at most $C|J|$.
For $t$ with $H^{10}2^t\ge |J|$, apply \eqref{dc:density} with radius $C|J|\le H^{20}2^t$, centered at a point of $X^+$ on the same line within distance $C|J|$ of $J$.
Increasing the constant in the radius if necessary gives
\[
 \left|J\cap\bigcup_{t:\ H^{10}2^t\ge |J|}Y_t\right|
 \lesssim L^{-2000}|J| .
\]
Since the square root of the sum of squares of the smooth flat increments is bounded by $V_Kg^0$, it suffices for this part to apply \eqref{eo:oscest} and sum over $J$.
For the remaining $t$ we have $R_t=H^{10}2^t<|J|$, and $3J$ misses the support.
Fix $\eta\in C_c^\infty((-1,1))$ equal to one on $[-1/2,1/2]$.
On $J$ we can replace the corresponding factor in the flat convolution kernel by
\[
 \psi_t(u)=\wh\varphi(-w_tu)\big(1-\eta(u/R_t)\big).
\]
Since $w_t R_t=H^{10}$, Schwartz decay implies that after rescaling, the $L^1$ norms of this function and its first two derivatives are all $O_N(H^{-N})$.
Hence $\|\wh\psi_t\|_1\lesssim_N H^{-N}$.
This truncation depends only on $t$. We can bound the corresponding square root of the sum of squares pointwise by
$\sum_t V_K^{\psi_t}g^0$, where the variation with the extra kernel factor is defined as in Corollary~\ref{eo:local}.
Although $\psi_t$ need not have compact support, we use only Fourier inversion from the proof of that corollary, for which it suffices that $\psi_t$ be a Schwartz function.
By Fourier inversion each term is bounded by $\|\wh\psi_t\|_1 V_Kg^0$.
Thus we need only sum over at most $H$ values of $t$, with no factor for the number of intervals $J$.
Outside the support, neither $g^0$ nor $e$ requires a sector support condition.
Finally, integrating in the $n-1$ transverse variables in $v^\perp$ and using $\|g^0\|_2\le\|g\|_2+\|e\|_2$ gives \eqref{dc:sel}.

\subsubsection{Binary merging}
\begin{lem}[Pairing adjacent groups]\label{pairing}
Fix a directional class $k$.
Under the length restrictions and marking conditions of this section, any two groups $\mathcal U,\mathcal V$ adjacent in the order of their split points satisfy
\begin{equation}\label{dc:between}
 |\langle F_{\mathcal U},F_{\mathcal V}\rangle|
 \lesssim L^{-20}(\|F_{\mathcal U}\|_2+A_{\mathcal U}) A_{\mathcal V}.
\end{equation}
\end{lem}
\begin{proof}
In the pairing with the later group we may replace the earlier group by $\sum_{\gamma,B}g_{\gamma,B}$.
Indeed, the spectrum of the later group satisfies $-w_j/8\le t(\xi)\le1+w_j/8$.
On this range the smoothed indicators obtained by convolving the level-$j$ cell indicators sum to one, as do the sector cutoffs.
For the directionally light intervals used by the later group for each $M',t,\nu,C'$, the union of their endpoints within a fixed $M'$ has cardinality at most $H^{O(1)}$.
This bound holds for the original interval endpoints and for the additional endpoints of directionally heavy cells.
Fix $M',t,\nu$, pool the endpoints in all relevant $C'$ on a single list, and take the maximal aligned dyadic index blocks contained in the directionally light intervals actually used.
Separating by length and by at most two positions gives $O(L)$ pieces in all.
In each piece, each $Q_t,I'$ uses at most one block $J'$.
Sum the corresponding functions $h_{Q_t,I'}$ for the same block and denote the result by $b_{M',t,\nu,J'}$.

Fix one such piece.
Since $J'\subset C'$ and $|C'|\le w_j$, each later block meets only a bounded number of earlier radial cells $B$, even after the blocks and cells are enlarged by $w_t/8,w_j/8$, respectively.
For given $\gamma,t$, only a bounded number of sectors $\nu$ meet the given sector. Separate them by index.
Keep only pairings with intersecting frequency supports, insert $\widetilde\chi_{m\gamma}\chi_{t\nu}$ in the test factor, and apply Cauchy--Schwarz with weight $\omega_{M'}$.
As in \eqref{pw:fine}, the test factor is at most $CA_{\mathcal V}$.
Indeed, each $Q_t$ uses only one $I'$ for fixed $J'$, and each $I'$ uses only one $J'$ for each $\nu$.
These are precisely the two counting conditions in the weighted Plancherel argument for that estimate.
First use the bounded multiplicity of $B$ and then apply weighted Plancherel in $\gamma$.
Thus there is no additional factor for the number of fine sectors meeting a fixed $\nu$.

The square of the other factor is at most
\[
 C\sum_{\gamma,B,M'}\int\omega_{M'}^{-1}
     \sum_{t,\nu,J'} |m_{t,J'}g_{\gamma,B}|^2 ,
\]
where the inner sum includes only intersecting blocks, so $M'\subset Y_t^0$.
For given $M',\gamma,B$ and sector index, these blocks meet the list requirements of \eqref{dc:sel}.
Indeed, for the same $t$ the list consists of aligned blocks with disjoint interiors, while for different $t$ the blocks lie in intervals separated by the second property following \eqref{pw:allocate}.
Within the $C_{\rm loc} B_*D$-neighborhood of $M'$, first use the pointwise supremum in \eqref{dc:sel} and then sum the reciprocal weights.
Elsewhere use the version without the indicator. There the reciprocal weights sum to $O_n(B_*^{n-2d_0})\lesssim_n L^{-400}$, since $d_0>n+10$.
Combining this with \eqref{dc:tail} and $\sum_{\gamma,B}\|g_{\gamma,B}\|_2^2
\lesssim\|F_{\mathcal U}\|_2^2$ and then summing over the $O(L)$ pieces proves \eqref{dc:between}.
\end{proof}

Form a balanced binary tree on the sequence of nodes $P$ in split point order, carrying leaves reached early down to the last level.
At each level, sum $F_{P,k}$ within each node and let $X_l$ denote the square root of the sum of the squared norms over the nodes at that level.
The root is at level zero.
By \eqref{dc:between} and Cauchy--Schwarz,
\[
 X_l^2\le X_{l+1}^2+C L^{-20}(X_{l+1}+A)A,
 \qquad X_l\le X_{l+1}+CL^{-10}A .
\]
There are at most $b+1$ levels, so
\[
 \left\|\sum_P F_{P,k}\right\|_2
 \le \left(\sum_P\|F_{P,k}\|_2^2\right)^{1/2}+CL^{-8}A .
\]
Applying \eqref{pw:diag} in $k$ and then Cauchy--Schwarz over the $O(L^{2/3})$ classes, we bound the cost of the directionally light intervals by $CL^{5/6} A$.
Adding the directionally heavy cells and the low-mass terms proves \eqref{dc:bulk}.

\subsection{A common endpoint list for different lags}\label{gain:start}
We now construct a common endpoint list for all prefixes of ordinary left steps.
Take $b=\lfloor\sqrt L\rfloor$ and $\lambda=\eta=\sqrt L$.
We consider only the ordinary steps remaining after small entries and low-density selections have been set aside.

Retain the notation $v=\lfloor z\rfloor_s$ and the left endpoint $c_P=\max(u_a,p_r)$.
At each selection we may replace $(c_P,v]$ by $(c_P,\widetilde v]$, where
$c_P\le\widetilde v\le v$ and $\widetilde v\in\cD_s$.
Assume that once $V,P,Q_s,C,p_r$ and the type of selection are fixed, $\widetilde v$ is a function of $v$, and that the union of all possible endpoints on each $M$ still has polynomial cardinality.
The test sets may be reduced arbitrarily. Denote the adjoint sum for these prefixes by $D_V(\widetilde v)$.
\begin{prop}[Prefix estimate for a common endpoint list]\label{pref:prop}
Under the preceding assumptions, the following estimate holds simultaneously for all entries.
\begin{equation}\label{gain:prefix}
 \sum_V\|D_V(\widetilde v)\|_2^2\lesssim L^{7/2}\|h\|_2^2 .
\end{equation}
\end{prop}
We give the decomposition in this section and complete the proof at the end of Section~\ref{gain:lightsec}.
Taking $\widetilde v=v$ gives the bound for ordinary left steps with the present parameters.
For simplicity, in the marking and encoding procedures below we continue to denote the shifted right endpoint by $v$.
The density, $\ell$, and $z$ are always computed from the original data.
The shifted intervals lie within the original intervals, so the selections at the same point still have disjoint interiors.

\subsubsection{A joint endpoint list for different frequency depths}\label{gap:table}
In this subsection we use only the first round of lists.
Fix an entry $V$ and retain $0\le d<b$ for large entries as in Section~\ref{pw:start}.
Let $\mathcal S_V$ be the set of all $a,s$ arising from these nodes $P$.
All depths enter simultaneously, and $\#\mathcal S_V\le 2^{b+1}$.
Using $\eta$ for the low-density threshold, we have $\ell=\ell(v)\lesssim\eta$ throughout.
Assume also that $1\le b\lesssim\lambda$. Write $E_V^*=\sum_d E_{V,d}^*$.
First fix one of the types in \eqref{pw:budget}.

On $M\in\cQ_m$, adjoin $0,1$ to $L_r\cap\cD_m$ and arrange the points in increasing order.
Successive points delimit half-open intervals $A$, closed on the left.
By \eqref{pw:two}, for each nonempty selection, $p_r$ is one of these left endpoints and $p_r<v\le z\le u$.
The right endpoint of this $A$ exceeds $u$, since $p_r=\pi_r(u)$ and we have set aside $u=1$.
Thus both $v,z$ belong to $A$.
Here $L_r$ is the list for the level-$r$ cube containing $M$.
Retain $C=[u_a,u_a+2^{-a})$ and set
\[
 C_A=C\cap A,\qquad n(B)=\#(L_m(M)\cap B).
\]
Since $\lfloor z\rfloor_a=u_a$ and $z\in A$, we have $z\in C_A$ and hence $n(C_A)\ge1$.
The shifted selection is precisely $(\inf C_A,v]$. Choose a dyadic number $T$ such that $T\le\ell<2T$.
If several original right endpoints coincide after shifting, first merge those with the same $T$.
This can only reduce the number of candidates.
In this section we use $J_0$ for the color to avoid confusion with the grid depth $J$. Set
\begin{equation}\label{gap:color}
 J_0=\left\lfloor\frac{\log n(C_A)}{T\lambda}\right\rfloor,
 \qquad w=\exp\big((J_0-1)T\lambda\big),\qquad
 0\le J_0\lesssim \frac{L}{T\lambda}.
\end{equation}

For each $A$, each $t\in\mathcal S_V$, and each level-$t$ dyadic cell $B$ with $n(B\cap A)>0$, place one mark at each end of $B\cap A$, each of weight $n(B\cap A)$.
The total weight is at most $2\#\mathcal S_V\cdot\# L_m(M)=H^{O(1)}$.
Add coincident weights for the ordered decomposition, but use only individual weights to decide whether a threshold has been reached.
For fixed $T,J_0$, the locations of all marks of individual weight at least $w$, together with the endpoints of $A$, divide $A$ into gaps.
We take the gaps to be open intervals and write $G=(g_-,g_+)$.

In $[\inf C_A,v]$ take the rightmost position $y$ bearing a mark of individual weight at least $w$.
Such a position exists because the left endpoint of $C_A$ carries a mark of weight $n(C_A)\ge w$.
Moreover, $y\in\cD_s$.
Indeed, if a qualifying mark comes from a cell of depth $t>s$, its level-$s$ ancestor still has mass at least $w$ after intersection with $A$.
When the mark lies strictly to the left of $v$, the right endpoint of that ancestor is at most $v$, since $v\in\cD_s$.
Thus it suffices to consider cells of depth at most $s$.
The only new endpoint that intersection with $A$ can produce in the range under consideration is $p_r\in\cD_s$.
If the mark is at $v$, no replacement is needed.

Take $(\inf C_A,y]$ as the middle interval and $(y,v]$ as the remainder.
The adjoint sum $B_V^*h$ for all middle intervals satisfies
\begin{equation}\label{gap:mid}
 \|B_V^*h\|_2^2\lesssim L^2\lambda E_V^* .
\end{equation}
Indeed, use the same list for all $T,J_0,d$.
Both endpoints of the middle interval have weight at least $w'=\max(1,w)$, while the total weight strictly inside it is at most $2\#\mathcal S_V\,n(C_A)$.
Every mark in the interior of $C_A$ must come from the same $A$ and have depth greater than $a$.
Hence the intersection with $A$ of the cell giving rise to the mark lies in $C_A$.
As in Lemma~\ref{bc:first}, take a weight interval of length $w'$ at each endpoint on the side facing the interior of the selected interval, and use a dyadic decomposition according to relative length.
The number of blocks per selection is at most
\[
 C\big(1+b+\log(n(C_A)/w')\big)\lesssim\lambda T
\]
and there are $O(L)$ possible block length exponents in all.
For fixed length, all nonempty blocks have disjoint interiors.
The test sets for repeated uses of the same block are disjoint because the original selections at the same point have disjoint interiors.
Applying \eqref{bc:pass} and then Cauchy--Schwarz in the length gives \eqref{gap:mid}.

\subsubsection{A single chain of candidate nodes for each gap}\label{gap:chain}
If the remainder is nonempty, $v$ is neither a mark meeting the threshold nor an endpoint of $A$.
Hence $v\in G$, $y=g_-$, and $G\subset C_A$, the last inclusion holding because both endpoints of $C_A$ meet the threshold.
For every level-$s$ cell $B$ whose interior meets $G$, we have
\begin{equation}\label{gap:low}
 n(B\cap A)<w .
\end{equation}
Otherwise both endpoints of $B\cap A$ would be marked, forcing $G$ to lie in its interior, even though $G$ contains the level-$s$ grid point $v$.
Here we use only the existence of a level-$s$ grid point in the gap. The shifted endpoint need no longer be the rounding down of $z$.

Fix $M,T,J_0,G$ and choose $\xi_G\in G$ off all dyadic grids.
Let $B_t(\xi_G)$ be the level-$t$ cell containing it and define
\[
 t_G=\min\{t\in\mathcal S_V:n(B_t(\xi_G)\cap A)<w\}.
\]
If some $P$ has a nonempty remainder here, then $G\subset C_A$ and \eqref{gap:low} give
\begin{equation}\label{gap:path}
 a_P<t_G\le s_P .
\end{equation}
Thus all such $P$ lie on the same chain leading to the depth index $t_G$, and the chain turns left at each such $P$.
For each $d$ there is at most one such $P$, so there are at most $b$ in total.
Given $P$, the cell $C$ is also uniquely determined by $\xi_G$.
If the same test point gave two such nodes $P$, then at the earlier node it would have to turn right to produce \eqref{pw:step} and left to reach the other node, a contradiction.
Thus for fixed $M,T,J_0,G$ the actual selections are also pairwise disjoint in the test space.

We retain the entire original remainder
\begin{equation}\label{gap:R}
 R_{P,v}=(g_-,v],\qquad v\in G,\qquad g_-\in\cD_s .
\end{equation}
Here $g_-$ is common to all candidate nodes $P$ for the same $M,T,J_0,G$.
For fixed $d,M,T,J_0$, distinct nodes $P$ can use only distinct gaps.
For fixed $P,M,T$, even after combining all $J_0$, the sets $C_A$ have disjoint interiors, each $C_A$ has a single color $J_0$, and distinct gaps $G$ within it have disjoint interiors.
These disjointness statements apply only to the actual intervals. Smoothing requires separate treatment of the errors near their endpoints.

\subsubsection{Pooling endpoints along a candidate chain in smaller cubes}\label{gap:code}
Here we state only the combinatorial properties of the encoding.
We may first take any segment of the chain above or divide it into a bounded number of pieces by a fixed rule.
For the chosen piece, let $s_*$ be at most the smallest $s_P$ in the piece.
Within each $Q_*\in\cQ_{s_*}$ with $Q_*\subset M$, consider all selections from this piece simultaneously.
For each $P$, the cube $Q_*$ lies in a unique $Q_s$, and $C,p_r$ are determined.
By the within-group density properties surrounding \eqref{pw:budget}, there are at most $2^{2T}$ possible values of $v$ for fixed $P$.
Indeed, before shifting, each $v$ has weight at least $2^{-2T}$ and the total weight is at most one. Neither shifting nor merging increases the count. Set
\[
 h_{Q_*,P,v}=\1_{Q_*\cap\{\text{the selection uses }(P,v,G,T,J_0)\}}h .
\]
These functions have pairwise disjoint supports.
For all $(P,v)$ in $Q_*$ put the distinct right endpoints $v$ on one ordered list and prepend the common starting point $g_-$.
Each list has at most $1+b\,2^{2T}$ endpoints, and the union of the endpoints of all these lists on each $M$ still has cardinality at most $H^{O(1)}$.

Decompose the prefix determined by each right endpoint $v$ into maximal aligned dyadic index blocks contained in it.
There is at most one block of each length, and the number of possible block length exponents is at most
\begin{equation}\label{gap:depth}
 C D_T,\qquad D_T=T+\log(2b).
\end{equation}
For a fixed block length exponent, the nonempty blocks $I$ have disjoint interiors.
All functions $h_{Q_*,P,v}$ using the same block $I$ may first be combined into $h_{Q_*,I}$.
Its squared norm is the sum of their squared norms.
This merging requires no knowledge of the sector.
In particular, if we subsequently transform all endpoints in the list by a common nondecreasing function for each sector, the transformed blocks still have disjoint interiors, and the transformed increment for each original selection is precisely the sum of the corresponding transformed blocks.
Let $\mu_{V,T,J_0}$ denote the total test mass of all actual selections for a fixed entry, size, and color, counted with multiplicity.
For fixed block length, including all $M,G,Q_*,I$, we have $\sum\|h_{Q_*,I}\|_2^2\le\mu_{V,T,J_0}$.
The sum over all block lengths is at most $C D_T\mu_{V,T,J_0}$. Moreover,
\begin{equation}\label{gap:budget}
 \sum_{T,J_0}T\mu_{V,T,J_0}\le E_V^*,\qquad
 \#\{J_0\}\lesssim 1+L/(T\lambda).
\end{equation}

\subsubsection{Choosing common directions}
Starting at the entry $U$, repeatedly take the right child.
Denote the internal nodes along this path by $R_i=[a_i+1,m]$, their split points by $t_i$, and their left subtrees by $L_i$.
Use only the split points above with $d<b$.
We estimate selections at the nodes $R_i$ and selections within the subtrees $L_i$ as two separate types.
By \eqref{gap:path}, given $M,T,J_0,G$, the left subtrees of all candidate nodes $P$ contain $t_G$.
Thus at most one $R_i$ occurs in the first type, and all selections of the second type lie in the same $L_i$.
For the first type choose the sector depth $z_i=t_i$ separately for each $R_i$.
For the second type use a common depth for the entire subtree $L_i$, given by
\[
 z_i=\min\{s_P:P\subseteq L_i,\ d_P<b\},
\]
where $d_P$ is the generation relative to $U$. Omit empty families.
The depth $z_i$ used for each $P$ then satisfies
\begin{equation}\label{gain:width}
 z_i\le s=s_P,\qquad  H^{20}2^s/q_{z_i}\ll D=2^{\lfloor m/2\rfloor}.
\end{equation}
For the first type this follows from $m-s\ge1000\log_2 H$.
For the second it follows from $2s-z_i\le2t_i-z_i\le m+a_i+1-z_i$ and $z_i-a_i\ge1000\log_2 H$.
For two successive groups of the same type, the depth $z_{i'}$ of the later group exceeds every $s$ in the earlier group by at least $1000\log_2 H$.

Use the smooth sectors $\chi_{z_i\omega}$ of depth $z_i$ on $S^{n-1}$ from Section~\ref{pw:pass}.
Let $\Theta_\omega$ be the concentric direction set of angular radius $100c/q_{z_i}$.
Within each group assign distinct colors to any two sectors whose centers are less than $1000c/q_{z_i}$ apart.
Since the points of the spherical net are $c/q_{z_i}$-separated, each center has at most $O_n(1)$ such neighbors.
Choosing in turn a color unused by the neighbors therefore requires only $O_n(1)$ colors.
Estimate the two types and the colors separately.
When treating directionally light intervals, multiply also by the depth-$s$ sectors $\chi_{s\theta}$ and sum.
Since $z_i\le s$, for given $s,\theta$ at most one $\omega$ of each color is relevant.
For later comparisons of sectors, note the following fact.
If $s<t$ and the centers of the two relevant small sectors are within $4c/q_s,4c/q_t$, respectively, of the same direction $v_0$, then
\begin{equation}\label{gain:cone}
 v_0\in\Theta_{\omega'},\qquad \Theta_{\omega'}\subset\Theta_\omega .
\end{equation}
Here $\omega,\omega'$ denote the corresponding common sectors.
Within a group both common centers lie within $8c/q_{z_i}$ of $v_0$, so sectors of the same color must be the same cap.
For different groups we have $z_{i'}-s\ge1000\log_2H$, and the stated inclusion follows by the spherical triangle inequality.
Estimate \eqref{gain:width} controls the entire transverse displacement in $v_0^\perp$ during propagation along $v_0$.
Since $q_{z_i}\le q_s$, the normalized derivatives of the multiplier $\chi_{s\theta}\chi_{z_i\omega}$ at level $s$ are uniformly bounded.

\subsubsection{A common nondecreasing truncation}
First remove the final cell $(v-w_s,v]$ from \eqref{gap:R} and set $y=v-w_s$.
When $y=g_-$ the remainder is empty. The final cell depends only on the original selection.
Here we can improve the estimate for removed cells in \eqref{rc:tail}.
For fixed $d,T,J_0,M$, distinct nodes $P$ use disjoint gaps.
The distinct final cells used by a single $P$ are disjoint level-$s$ cells.
At each point the same cell is used at most once.
Merging by cell and applying \eqref{bc:pass} directly, we bound the squared cost for fixed $d,T,J_0$ by $CL\mu_{V,d,T,J_0}$,
where $\mu_{V,d,T,J_0}$ is the portion of $\mu_{V,T,J_0}$ corresponding to the given $d$.
Cauchy--Schwarz with weights $T$ bounds the squared cost of the final cells for the entire entry by
\begin{equation}\label{gain:edgecell}
 CLb\sum_{T\ {\rm dyadic}}\frac{1+L/(T\lambda)}{T}\,E_V^*
 \lesssim L^2 E_V^* .
\end{equation}
This saves a factor of $L^{1/2}$ over a direct application of \eqref{rc:tail}.
Henceforth we use only $y\in G$, replacing $v$ by $y$ in the common list accordingly.

Fix a dyadic number $T$ and set
\begin{equation}\label{gain:rate}
 X=\sqrt{bT},\qquad R=\exp X,\qquad \tau=L^{-C_5}.
\end{equation}
For each $d$ separately, use the directional mass $N_*$ of Section~\ref{dc:sec}, taking as the depth set $\mathcal S_d$ only the values of $a,s$ for this $d$.
In the definition of mass, $n_B$ still counts the entire frequency cell $B$ without restriction to $A$.
Retain the length restriction \eqref{dc:len} and the uniform upper bound \eqref{early:top}.
For the actual parent cell $C$ of $P$, let
\[
 N_C^*=N_*^{[3]}(M,\Theta_\omega;C).
\]
If $N_C^*\ge H^{-K_n}$, set $k=\lfloor\log_R N_C^*\rfloor$.
Following Section~\ref{dc:sec}, declare the level-$s$ cells in $3C$ satisfying $N_*(M,\Theta_\omega;B)\ge\tau R^k$, together with their two neighbors on each side, to be directionally heavy.
There are at most $5R/\tau$ such cells.
If $N_C^*<H^{-K_n}$, this node supplies no heavy cells, but we still use the common list below.

Given $M,T,J_0,G$, the type, and the sector $\omega$, take the union of the right endpoints in $G$ of directionally heavy cells from all candidate nodes $P$, and adjoin $g_-$.
Then round upward to all candidate depths $s$.
Of the new positions, keep only points in $G$, always retaining the original $g_-$.
The composition of upward roundings to several levels is just rounding upward to the coarsest of them.
Thus the resulting list $\mathcal D_\omega(G)$ has length at most $C b^2(1+R/\tau)$, whose logarithm is $O(X)$.
Set
\[
 \sigma_\omega(y)=\max\{a\in\mathcal D_\omega(G):a\le y\}.
\]
This nondecreasing function is common to all relevant $P$ and satisfies $\sigma_\omega(g_-)=g_-$.
Since $y\in\cD_s$, rounding $\sigma_\omega(y)$ upward to $\cD_s$ gives a point still at most $y$.
Thus $\sigma_\omega(y)\in\cD_s$. We split the interval into
\begin{equation}\label{gain:parts}
 (g_-,\sigma_\omega(y)]\quad\text{and}\quad(\sigma_\omega(y),y].
\end{equation}
Whenever a class has been assigned, every level-$s$ cell in the second segment is directionally light.
Otherwise its right endpoint would be on the list and strictly greater than $\sigma_\omega(y)$.
Endpoints added by other candidate nodes can only shorten the second segment.

\subsubsection{Combining the new directional middle intervals}
Let $B_{V,T,J_0}$ be the adjoint sum for the first interval in \eqref{gain:parts}, including the sector multiplier $\chi_{z_i\omega}$ and using sharp radial projections.
We prove that
\begin{equation}\label{gain:heavy}
 \|B_{V,T,J_0}\|_2\lesssim \sqrt L\, X D_T\sqrt{\mu_{V,T,J_0}} .
\end{equation}
We use two dyadic decompositions by index. Their order is important.
On $Q_*=Q_{z_i}$, encode $y$ as in Section~\ref{gap:code} and fix one block length to obtain $I$ and $h_{Q_*,I}$.
Combine the test functions according to $I$ before applying $\sigma_\omega$, independently of $\omega$.
Only now do we map both endpoints of $I$ by $\sigma_\omega$.
For each $\omega$ the images have disjoint interiors for the same $Q_*,G$.
Their endpoints belong to a common list for $M,G,\omega$ of length at most $\exp(C X)$.
Decompose the images again into maximal aligned dyadic index blocks on this list, and fix the block length and the left or right position.
Write $B$ for a nonempty block selected in this way.
Each $Q_*,I,\omega$ uses at most one $B$, and each $Q_*,\omega,B$ comes from at most one $I$.
Add the test functions for the same $B$ on $M$ to obtain $b_{M,G,\omega,B}$.

Expand the dual input $F$ in fine level-$m$ sectors $\gamma$. As in \eqref{pw:fine}, we have
\[
 \sum_{M,G,\omega,B,\,\gamma\sim\omega}
 \int\omega_M|\widetilde\chi_{m\gamma}\chi_{z_i\omega}b_{M,G,\omega,B}|^2
 \lesssim \mu_{V,T,J_0}.
\]
Specifically, first apply weighted Plancherel in $\gamma$.
For fixed $M,G,\omega,B$, use Cauchy--Schwarz over $Q_*\subset M$ and the bound $\sum_{Q_*}\omega_{Q_*}^{-1}\lesssim1$.
By the two uniqueness properties, it then suffices to bound
$\sum_{M,G,Q_*,I,\omega}\int\omega_{Q_*}^2|\chi_{z_i\omega}h_{Q_*,I}|^2$.
Here $h_{Q_*,I}=\1_{Q_*}h_{Q_*,I}$, so the weighted multiplier estimate of Section~\ref{pw:pass} with derivative order $2d_0$ controls the squared weight $\omega_{Q_*}^2$.
We sum separately for each $G$ in this step, allowing $z_i$ to vary with $G$.
The sector enters only in the selection of the image intervals. The combined function $h_{Q_*,I}$ is independent of the sector.

The square of the other factor in the duality argument is at most
\[
 C\sum_{M,\gamma}\int\omega_M^{-1}\sum_{G,\omega,B}|P_B F_\gamma|^2 .
\]
For fixed $M,\gamma$, only a bounded number of sectors $\omega$ are relevant to each $G$.
Blocks for the same $\omega$ have disjoint interiors, as do distinct gaps $G$.
There are at most $H^{O(1)}$ nonempty blocks, with endpoints in $\cD_m$.
By \eqref{sector} and summation of the reciprocal weights, we obtain the bound $CL\|F\|_2^2$.
The two decompositions give $O(D_T X)$ pairs of lengths in all, proving \eqref{gain:heavy}.

\subsubsection{Smoothing by rightward translations only}
From this subsection onward, take $\varphi$ to be a nonnegative smooth function supported in $(0,1/8)$ with integral one.
We use the convention that $m_{s,I}$ is the average of the sharp projections onto $I+w_s u$ against $\varphi(u)\,du$.
The corresponding factor in the flat convolution kernel is $\wh\varphi(-w_s u)$, where $u$ now denotes the spatial variable.
The estimates in Sections~\ref{pw:pass}--\ref{pw:sum} and Section~\ref{dc:sec} use only common translation, support, and Schwartz decay, so they still apply.
Use the smooth projection for the second segment in \eqref{gain:parts}.
Since the final cell has been removed, the translation intervals at both endpoints lie in $G$.
Fix $V,d,T,J_0$ and denote the corresponding test mass by $\mu_{V,d,T,J_0}$.
Its sum over $d$ is $\mu_{V,T,J_0}$. The smoothing error $E_{V,d,T,J_0}$ satisfies
\begin{equation}\label{gain:edge}
 \|E_{V,d,T,J_0}\|_2\lesssim \sqrt L\,T\,\sqrt{\mu_{V,d,T,J_0}} .
\end{equation}
Fix $u$. Each endpoint $\zeta=\sigma_\omega(y)$ or $y$ gives an interval $(\zeta,\zeta+w_s u]$.
For fixed $M,G$ there is only one $P$, and for each type of endpoint these short intervals have disjoint interiors once duplicates are removed.
On $Q_s$ first order all $y$ in a list of length at most $2^{2T}$.
In the prefix decompositions here and in the next section, we retain a row even if $\sigma_\omega(y)=y$ for some direction, so that the original list and the test functions for its blocks remain independent of direction.
These empty segments cancel in the difference of the two endpoint contributions.
The preimage of each $\zeta$ is a consecutive range of indices. Decompose it into maximal aligned dyadic blocks.
Fix the length and position, first combine the functions $h$ using the same preimage block according to that block alone, and then assign the sums to the corresponding $\omega,\zeta$.
More precisely, for every possible preimage block, define in advance the sum of the test functions for all $y$ in the block.
Only after fixing $\omega$ do we select some of these blocks.
Blocks of the same length are disjoint, each block is used at most once for each $\omega$, and each $\zeta$ uses at most one block within the same $Q_s$.
Thus the weighted square estimate of the preceding subsection still holds.
Here we use the common sector $\chi_{z_i\omega}$, whose derivative scale $q_{z_i}\le q_s$ allows the weight for $Q_s$.
For the other factor, round to $w_m\Z$ as in \eqref{pw:fine2} and then apply \eqref{sector}.
The rounding error after averaging is at most $Cw_m/w_s$ at each endpoint.
For fixed $s$ the error bands are disjoint, so it suffices to sum the reciprocal weights over $M$ and then sum over at most $H$ values of $s$.
Summing over $O(T)$ lengths and a bounded number of positions gives \eqref{gain:edge}.

\subsection{Combining the new directionally light intervals by lag}\label{gain:lightsec}
Write $\mu_{V,d,T}=\sum_{J_0}\mu_{V,d,T,J_0}$ and let $F_{V,d,T}$ denote the adjoint sum for the smoothed second segment in \eqref{gain:parts}, including all $J_0$.
In this section we prove that
\begin{equation}\label{gain:light}
 \|F_{V,d,T}\|_2\lesssim T L X^{-1/2}\sqrt{\mu_{V,d,T}} .
\end{equation}
Fix $V,d,T$ and the type and sector color from Section~\ref{gain:start}.
Decompose $\mu_{V,d,T}$ by $P$ into contributions $A_P^2$, and set $A^2=\sum_P A_P^2$.
We use $B$ for a level-$s$ cell to avoid confusion with the gap $G$.
For the same $P$, the sets $C_A$ within $M$ have disjoint interiors, and each $C_A$ has a unique color $J_0$.
Thus there is no need to separate the colors $J_0$.
Write $J_\omega(y)=(\sigma_\omega(y),y]$ for the interval used in the smooth projection.
We first identify where the actual intervals must be preserved.

\subsubsection{Single-level estimates and support on the actual intervals}
Fix $P,Q_s,C_A,G$ and decompose the prefixes of the ordered list of $y$, with $g_-$ adjoined on the left.
There are $O(T)$ block lengths. For each index block, replace the indicator of its frequency interval $(a',b']$ by
\begin{equation}\label{gain:difference}
 \1_{(a',b']}-\1_{(\sigma_\omega(a'),\sigma_\omega(b')]} .
\end{equation}
Summing over all blocks of a prefix gives exactly $\1_{J_\omega(y)}$.
For fixed block length, the positive intervals have disjoint interiors, and so do the negative intervals.
A negative interval need not lie in the corresponding positive interval.
We apply the single-level argument separately to the two families.
This relies on disjointness within each family for the same $Q_s$ and sector, and on the fact that each test block is used at most once per sector.
For the negative terms, the first property follows from the monotonicity of $\sigma_\omega$ and the disjointness of distinct gaps.
Test functions are combined by block using only the original list of $y$, independently of $\omega$.
The level $k$, or the determination that the mass lies below $H^{-K_n}$, is fixed once $M,P,C,\omega$ are given.
Thus, applying the arguments for \eqref{pw:pass1} and \eqref{pw:pass2} separately to the two terms and summing over $O(T)$ block lengths, we obtain
\begin{align}
 \sum_k\|F_{P,k}\|_2^2 &\lesssim T^2 L A_P^2,\label{gain:diag}\\
 \sum_{\theta,B}\|\chi_{s\theta}\chi_{z_i\omega}m_{s,B} h_{\theta,B}\|_2^2
 &\lesssim T^2 L A_P^2 .\label{gain:cells}
\end{align}
Here $F_{P,k}$ is the smooth sum at level $k$, and the second estimate is for fixed $k$.
The sector $\omega$ is uniquely determined by $P,\theta$ and the color, with the term taken as zero if no common cap intersects.
The function $h_{\theta,B}$ is the sum of the actual test functions of level $k$ for which $B\subset J_\omega(y)$.
In both estimates the additional common direction multiplier changes only a fixed constant in the kernel estimate for the level-$s$ sector.
To verify the support in \eqref{gain:cells}, let $\mathcal B(y)$ be the blocks used by the prefix ending at $y$.
For each full level-$s$ cell $B$ we have
\[
 \sum_{(a',b']\in\mathcal B(y)}
 \big(\1_{\{B\subset (a',b']\}}
 -\1_{\{B\subset(\sigma_\omega(a'),\sigma_\omega(b')]\}}\big)
 =\1_{\{B\subset J_\omega(y)\}} .
\]
As before, inclusion is determined by interiors.
The identity holds because the two sequences of endpoints lie in $\cD_s$, each sequence gives consecutive intervals, and both start at $g_-$.
Multiplying by the test function for the selection of $y$ and summing recovers the actual $h_{\theta,B}$, since the multiplier for a given cell is unchanged in the subtraction.
Thus we may estimate the sums of squares separately for the two terms and then localize the combined input in space.
Apply \eqref{nd:innertail} to each term in \eqref{gain:difference}.
In \eqref{nd:translated}, all cells for given $\theta$ use the same modulation, and passing to neighboring cells on the same side preserves disjointness in each family.
The coarser sector $\omega$ is still determined by the original $\theta$ and the color and does not change under translation.

For the low-mass part, fix $P,\theta,C$ and use the line segment count in \eqref{ndj:small} of Section~\ref{dc:sec}.
The direction $v_\theta$ belongs to $\Theta_\omega$, and $C$ contains the local label $z$.
The sector bandwidth and the sum of the reciprocal weights are unchanged.
Within $C$, apply the reproducing formula for band-limited functions and \eqref{sector} separately to the terms in \eqref{gain:difference}.
This costs an extra factor $O(T)$, so even after summing over all $P$ the norm is at most $CH^{-8}A$.
Henceforth we consider only the part assigned a class, for which $|k|\lesssim L/X$.

\subsubsection{A joint estimate for different split points}
Fix $k$. Divide any consecutive run of nodes into earlier and later groups $\mathcal U,\mathcal V$ and use the notation of \eqref{dc:between}.
We have
\begin{equation}\label{gain:cross}
 |\langle F_{\mathcal U},F_{\mathcal V}\rangle|
 \lesssim L^{-15}(\|F_{\mathcal U}\|_2+A_{\mathcal U})A_{\mathcal V}.
\end{equation}
We check the conditions used in Section~\ref{dc:sec} in turn, paying particular attention to separation once the restriction on $J_0$ is removed.

\txt{Disjointness on a single cube}
Fix $M$ and a fine level-$m$ sector $\gamma$.
Consider only the level-$s$ sectors meeting it.
Suppose $s<t$ and a cell $B$ of an actual level-$s$ light interval meets an actual level-$t$ light interval after the two are enlarged by $w_s/4,w_t/4$, respectively.
Then the actual parent cell $C'$ on the later side lies in $3B$.
Here we use $a_{P'}-s\ge1000\log_2 H$, so $3C'\subset 5B$.
On the earlier side, each level-$s$ cell $B'$ in $5B$ has directional mass less than $\tau R^k$.
By \eqref{gain:cone} and superadditivity for the same $\mathcal S_d$, we obtain
\[
 R^k\le N_*^{[3]}(M,\Theta_{\omega'};C')
 \le\sum_{B'\subset 5B,\ |B'|=w_s}N_*(M,\Theta_\omega;B')
 <5\tau R^k ,
\]
a contradiction.
This step uses only the directional class. The two gaps may come from different colors $J_0$.

\txt{Density and localization of the earlier group}
In \eqref{dc:density}, select the cubes $Q_s$ for the earlier group according to the actual $h_{\theta,B}$.
For the later group continue to use the lower bound for the class of the parent cell $C'$, replacing the direction sets by $\Theta_\omega,\Theta_{\omega'}$.
The inclusion still holds by \eqref{gain:cone}, and for $r\le H^{20}2^t$ we have
\[
 r\,\operatorname{diam}(\Theta_{\omega'}\cup\{v_\gamma\})
 \lesssim H^{20}2^t/q_{z_{i'}}\ll D
\]
by \eqref{gain:width}.
Short tubes still involve only the depth of the later parent cell, since the directional mass uses a fixed $d$ throughout and $\mathcal S_d$ has been kept separate from $\mathcal S_V$.
The comparison for long tubes and the one-dimensional weak-type estimate proceed as in \eqref{dc:density}.
Here $X=\sqrt{bT}\lesssim\sqrt L$, so for sufficiently large $H$ we have $X\le L/2$,
$|\log R^k|\lesssim_n L$, and $R^k\ge H^{-K_n-1}$, as required by the lower mass bound in that density estimate.
For localization of the earlier group in \eqref{dc:loc} and \eqref{dc:tail}, use \eqref{gain:cells}.
The extra factor $T^2$ multiplies only the inner kernel truncation error and the outer tail away from the center, both of which contain $H^{-N}$.
Increasing $N$ absorbs the factor.
Near the center the outer tail symbol still multiplies the Fourier transform of the entire earlier group.
Thus \eqref{dc:sel} applies unchanged.

\txt{Listing the actual subintervals of the later group}
Here we avoid using the two long intervals in \eqref{gain:difference} directly.
For fixed $M',t,\nu$ in the later group, list both endpoints of every actual light interval and decompose each actual light interval by index.
The list has polynomial length because the original endpoints on $M'$ are polynomially many, each directional list has length $\exp(O(X))$, and there are only polynomially many possible $C_A,G$ and nodes.
Separate the $O(L)$ block lengths, and at each length distinguish left and right children of the parent block.
Append dummy indices so that the total length is a power of two strictly greater than the original length, ensuring that every block used has a parent.
No actual interval contains a parent block with a dummy index.
Fix a length, a child position, and an actual index block $B'$.
Given $Q_t,C_A,G$, the condition that the selected interval $(\sigma_\omega(y),y]$ contain $B'$ but not its parent picks out a consecutive range in the ordered list of $y$, possibly empty.
Indeed, containment of $B'$ requires $\sigma_\omega(y)$ to be at most its left endpoint and $y$ to be at least its right endpoint.
For a left child $B'$ we also require $y$ to be less than the right endpoint of the parent, and for a right child we require $\sigma_\omega(y)$ to exceed the left endpoint of the parent.
The condition on the parent applies only when it contains no dummy index.
All these conditions are monotone one-sided restrictions.
Moreover, since $t$ is fixed, the interior of a given $B'$ can belong to only one pair $C_A,G$.

Decompose this consecutive preimage range again into maximal aligned dyadic blocks in the original list of $y$ on $Q_t$.
Separate the $O(T)$ lengths and two positions.
For each combination, a given $Q_t,B',\nu$ uses only one preimage block.
Conversely, for a given length and child position in the first decomposition, each $y$ uses only one $B'$.
Thus for each $\nu$ the same nonempty preimage block is assigned to at most one $B'$.
More explicitly, in each list of $y$ before any directional selection, first sum the test functions for all $y$ in each aligned block of a given length.
These blocks are disjoint in the list, and each test point occurs at most once in each later window.
Hence the squared norms of the resulting functions sum over the windows to at most $A_{\mathcal V}^2$.
Once $\nu$ is fixed we select only entire blocks.
The class is determined by $M',P',C',\omega'$ and is independent of $y$ within a given list.
Thus the selection requires no change in the test functions within a block.
This recovers the two uniqueness properties in \eqref{pw:fine}, with angular multiplier
$\chi_{t\nu}\chi_{z_{i'}\omega'}$, whose derivatives are still controlled at the level-$t$ scale.
For the other factor use \eqref{dc:sel} in a neighborhood of $M'$ and the tail bound for reciprocal weights outside.
The index blocks from the first decomposition all lie in actual light intervals, and we have just established separation across different $t$.
Thus the list is indeed admissible in \eqref{dc:sel}.
The small factor $L^{-100}$ absorbs the extra sum over $O(T)$ choices. This proves \eqref{gain:cross}.

The binary merging argument at the end of Section~\ref{dc:sec} now gives, for each $k$,
\[
 \left\|\sum_P F_{P,k}\right\|_2
 \le\left(\sum_P\|F_{P,k}\|_2^2\right)^{1/2}+CL^{-6} A .
\]
Applying Cauchy--Schwarz over the $O(L/X)$ classes and then \eqref{gain:diag} gives \eqref{gain:light}.

\subsubsection{Summation by density without an extra triple logarithm}
Write $D_T=T+\log(2b)$ and $X=\sqrt{bT}$.
In each of \eqref{gain:heavy}, \eqref{gain:edge}, and \eqref{gain:light}, apply weighted Cauchy--Schwarz once over all indices still to be combined.
In each case the square of the second factor is $\sum_{d,T,J_0} T\mu_{V,d,T,J_0}\le E_V^*$.
Using $T\lesssim b$ and $\#\{J_0\}\lesssim b/T$, we bound the squares of the three first factors, respectively, by
\begin{align}
 C\sum_T\frac bT\frac{L X^2 D_T^2}{T}
 &=CLb^2\sum_T\frac{D_T^2}{T}\lesssim L b^3,\label{gain:sum1}\\
 C\sum_T b\frac bT\frac{L T^2}{T}
 &\lesssim L b^2\log(2b),\label{gain:sum2}\\
 C\sum_T b\frac{L^2 T^2}{XT}
 &=C bL^2\sum_T\sqrt{T/b}\lesssim bL^2.\label{gain:sum3}
\end{align}
All three sums run only over dyadic $T$.
In particular, in the first estimate we have $\sum_T D_T^2/T\lesssim b+\log^2(2b)\lesssim b$.
The dependence of $X$ on $T$ removes the potential extra logarithm in both the first and the third estimates.
Adding \eqref{gap:mid} and the contribution of the final cells gives the required squared bound $CL^{5/2}E_V^*$ for fixed $V$.
Summing over $V$ by \eqref{pw:budget} proves \eqref{gain:prefix}.

\clearpage
\paperpart{Proofs of the theorems}{mainproofs}
We first prove Theorem~\ref{gridtheorem} in Euclidean space.
By Proposition~\ref{hs:strong}, it suffices to estimate the adjoint of the linearized operator uniformly on an arbitrary amplitude block.
By Proposition~\ref{deep:rec}, the key is to bound the sum of the squared norms of the node increments by $O_{n,D_1}(L^3\Lambda^{3/2})\|h\|_2^2$.
To this end, in Sections~\ref{ord:sec}--\ref{lad:sec} we successively select terminal windows, combine middle intervals, treat truncation errors, and estimate directionally light intervals.
These estimates use the same test function throughout, so we can combine them node by node in Section~\ref{lad:end}.

\subsection{Square sums over nodes and the choice of terminal generations}\label{ord:sec}
From here through Section~\ref{lad:end}, fix a single amplitude block, linearization, and set of parameters.
The proof below uses only the single-level estimates and the proof of the pairing estimate for adjacent groups.
We do not substitute the exponent in \eqref{gain:prefix} into the recursion.
We first clarify the relations among the scales to distinguish radial depth, generation in the tree, and level in the directional list.
\[
\begin{array}{c@{\quad}l}
 j,m,s & \text{Radial grid depths. The radial step at depth $s$ is $2^{-s}$.}\\
 \ell_V & \text{Generation of $V$ in the full tree, with the root at generation zero.}\\
 d_D & \text{Generation of $D$ from the root of the left subtree of this entry.}\\
 E,F & \text{Dyadic levels controlling the number of candidate right endpoints}\\
  & \text{and the batch count in the exterior case, respectively.}\\
 i & \text{Number of refinements of a terminal window's directional list.}
\end{array}
\]

\subsubsection{Parameters and node increments}\label{lad:parameters}
Retain $v_J,h_0,u,F_0$ from Section~\ref{sec:monotonedepth} and $h$ and $\mu$ from Section~\ref{secextend}.
As before, let $H=1+J,\ L=1+\log H,\ \Lambda=\log(2L)$.
We consider only sufficiently large $L$, since finite sum estimates cover the bounded case. Take
\begin{equation}\label{lad:param}
 \lambda=\Lambda^{3/2},\quad
 b=2^{\lfloor\log_2(L/\lambda)\rfloor},\quad
 \eta=b,\quad D_0=16,\quad
 X_0=C_0\Lambda,\quad Y_E=E+\Lambda ,
\end{equation}
where $C_0=100(1+C_5)$.
Retain $K_n=200n$, $C_5=10^4 n^2$, and $\tau=L^{-C_5}$ from Section~\ref{rc:sec}.
Here $C_0$ is used only in $X_0$ and is independent of the enlargement factor for tube neighborhoods.
Keep $B_*=L^{100}$ from Section~\ref{dc:sec}, the length restriction \eqref{dc:len}, and the low-mass threshold $H^{-K_n}$.
In this and subsequent sections $n(B)$ denotes the number of labels, $\mu$ denotes test mass, and $\#B$ denotes the cardinality of a finite set.
Write $h_V=\1_{E_V}h$.
Choose the actual lower endpoint $c_V$ by the rule in Section~\ref{sec:closure}, using the generation bound given below, and define
\[
 R_V=\cP(u,h_V)-\cP(c_V,h_V),\qquad
 G_V=R_V-R_{V_L}-R_{V_R}.
\]
For a leaf, take both child terms to be zero.
At an internal node split the increment into $G_V^{\rm L},G_V^{\rm R}$ according to whether the actual test point goes left or right.
The left part includes the entire increment when multilevel truncation starts.
Let $\ell_V$ denote the generation of the node.

\txt{Fixing the common retained set first}
Fix an entry $V$ and its left subtree.
In the subdivision below all time windows are nodes of depth at most $b$ in this subtree.
In each generation divide all nodes into odd and even classes according to their original indices from left to right.
For each class put the depths $a_D,s_D$ of all possible windows $D=[a_D+1,s_D]$ into a single depth set in advance.
We may list all windows in the generation, retaining both depths even for windows that will subsequently be unused.
Distinct windows of a given generation have disjoint interiors, so this introduces no new depths in $(a_D,s_D)$.
Each set contains at most $H$ depths, and all entries together yield at most $O(HL)$ sets.
Take $A_0=2D_1+6$ in \eqref{early:top} and remove a common exceptional set for these predetermined depth sets in one step.
Together with the two rounds of marking in Section~\ref{secextend}, this gives a common retained set $F'\subset F_0$ satisfying
\[
 |F_0\setminus F'|\lesssim_n H^{-2D_1-5}|F_0| .
\]
Henceforth fix $h=\1_{F'}h_0$ and $d\mu=|h|^2\,dx$.
Only after this step do we determine the densities used to choose terminal windows and the residues common to the levels.
The length restriction \eqref{dc:len} can only decrease the mass, so there is no need to remove another exceptional set after choosing the terminal windows.
In what follows, polynomial exponents and implicit constants may depend on $n,D_1$.
First determine $A_*$ from \eqref{early:top} and then choose $A_3$ in \eqref{dc:sel} according to the list length bound.
These choices are independent of $H$, the test point, and the directions actually used.

\subsubsection{Shortening the multilevel truncation near the leaves}\label{sv:end}
Write $N_H=\lceil1000\log_2 H\rceil$.
For each internal node $V=[l+1,r]$, first prescribe an integer $b_V$ as the generation limit for the truncation by setting
\[
 b_V=\max\left(\{j\in\{1,\dots,b\}: |V|>2^{j+6}N_H\}\cup\{0\}\right),
\]
where $|V|$ is the number of indices.
If $b_V=0$, use only the standard update and do not start a multilevel truncation.
Otherwise replace $b$ for this entry in Section~\ref{sec:closure} by $b_V$.
The second marking depends only on $m,I$ and the full collection of geometric scales, so this replacement leaves the lists already fixed unchanged.
Here $b_V$ depends only on the node, while the decision to start a truncation is still made pointwise.
More precisely, for an uncovered point going to the left child $U=V_L=[l+1,m]$, if $b_V\ge1$, take the descendant $W\in\mathcal W_{b_V}(U)$ containing $j(x)$.
Start the truncation if and only if $z=p_m>u_{a_W}$.
When it starts, use $\max(p_m^+,p_{r_W})$ throughout the path from $U$ to $W$.
For the other uncovered steps from $V$ to a child $Z$, take $c_Z=\max(c_V,A_Z)$.
When $b_V\ge1$, the inequality $|V|>2^{b_V+6}N_H$ ensures that all $W$ used are internal nodes of the original tree.
Thus by the convention of Section~\ref{sec:delay}, $a_W$ is one less than the leftmost index of $W$.
If $0<b_V<b$ and a truncation starts here, the length of the node at which it ends is at most
\[
 \left\lceil |V|/2^{b_V+1}\right\rceil\le 2^6 N_H .
\]
Hence every node below it has generation limit zero, and on the chain for any point at most one such shortened truncation can start.
There are still at most $CL/b$ starts with length parameter $b$.
Monotonicity of the lower endpoints, comparison with the standard lower endpoints during coverage, and \eqref{cl:jump} involve only the nodes traversed in a single truncation, so they apply to each truncation in turn.

All counts either use $b$ as an upper bound within an entry or accumulate along the actual path.
Thus no additional sum over the possible values of $b_V$ is needed.

The nodes with $b_V=0$ occupy only $O(1+\log L)$ generations.
By the list estimate, the sum of squares for their ordinary left steps is at most $CL^3(1+\log L)\|h\|_2^2$.

When discussing original steps below, we always assume $b_V\ge1$.
Since $|V|>2^{b_V+6}N_H$, all time nodes from $U$ through generation $b_V$ have length greater than $N_H$.
For an ordinary left step at which no truncation starts, if $c_V=A_V=c=\max(u_l,p_r)$ and $c<z$, then $z\le u_{a_W}$.
The concatenation argument in Section~\ref{pw:start} applies with $b_V$.
The right turns from $U$ to $W$ give precisely \eqref{pw:step}, involving only $d_P<b_V$.
Neither this step nor the proof of \eqref{pw:budget} requires the same generation limit for all entries.
Indeed, for fixed $P$ the count for the first type is still controlled by disjointness of the original left increments.
For the second type we merely delete some terms from the original sequence of ancestors, so the sum of the logarithms of the conditional densities is still controlled by \eqref{pw:rightent}.

By \eqref{cl:jump} and the count following it, the total squared cost of starting truncations and crossing the additional lower endpoints is at most $CL^4 b^{-1}\|h\|_2^2$.
Among the remaining ordinary left steps, if any nonempty original step has $p_{V,P}<e^{-b}$, set aside the entire left step at that point for this entry.
By \eqref{pw:rare}, its squared cost is again at most $CL^4 b^{-1}\|h\|_2^2$.
The parameter in \eqref{pw:rare} is the present $b$, since the deletion criterion is $\log(1/p_{V,P})>b$.
As $b\asymp L/\lambda$, the two contributions sum to $O(L^3\lambda)\|h\|_2^2$.
For ordinary right steps use \eqref{rightmono}.
Together with the leaves and the ordinary left steps with $b_V=0$, these cost at most $CL^3(1+\Lambda)\|h\|_2^2$.

\txt{From the sum of squares over nodes to the grid norm}
It now suffices to prove on the common retained set that
\begin{equation}\label{sv:all}
 \sum_V\|G_V\|_2^2+\sum_{V\ {\rm internal}}\|G_V^{\rm L}\|_2^2
 \lesssim L^3\lambda\|h\|_2^2.
\end{equation}
Indeed, the actual lower endpoints are nondecreasing along each chain, vanish at the root, and satisfy $A_Z\le c_Z\le u$.
For a standard update this follows by taking the maximum. During coverage it follows from
$u_{l_Z}\le u_{a_W}<p_m\le p_m^+$ and $p_{r_Z}\le p_{r_W}$.
At the split point $m$, if the test point goes to the left child then $j(x)\le m$, so $c_{V_L}\ge A_{V_L}\ge p_m$.
The rounding rule of Section~\ref{sec:closure} also gives $c_{V_L}\in\cD_{j(x)}\subset\cD_m$.
On the right the lower endpoint satisfies $u_m\le c_{V_R}\le u<u_m+2^{-m}$.
These are precisely the hypotheses of Proposition~\ref{deep:rec}, so we can apply \eqref{monoreduce} directly on the same $F'$.

\subsubsection{Determining the stopping generation from local information}\label{sv:sec}
In this subsection we consider only the original, unshifted right endpoint $v=\lfloor z\rfloor_s$.
In the setting of Section~\ref{pw:start}, fix $V$ and its left subtree $U$.
The original node $P=[a+1,r_P]$ has split point $s$, and $d_P$ is its generation below $U$.
The original time window is precisely the node $P_L=[a+1,s]$.
The test point for a nonempty selection lies in $P_R$.
Below we subdivide only its frequency increment, leaving the position of the test point in the original tree unchanged.
We still distinguish the two types in \eqref{pw:budget} when computing the original densities and merge them afterward.

Starting at $P_L$, repeatedly split the time nodes into their two subtrees, stopping no later than generation $b_V$ below $U$.
For a node $D=[a_D+1,s_D]$ reached in this process, let $d_D$ denote its generation below $U$.
We call the nodes at which we stop terminal windows. The stopping rule is given in Section~\ref{lt:sec}.
\txt{Actual increments on terminal windows}
Given $D$, set $v_D=\lfloor v\rfloor_{s_D}=\lfloor z\rfloor_{s_D}$.
On $D$ use
\begin{equation}\label{sv:interval}
 I_D=(\max(c,\lfloor z\rfloor_{a_D}),v_D],\qquad c=\max(u_l,p_r).
\end{equation}
Take the interval to be empty if the endpoints are reversed.
The terminal windows are consecutive in time.
By compatibility of downward rounding on successive grids, the intervals in \eqref{sv:interval} concatenate end to end to give the original interval in \eqref{pw:step}.
In particular, all actual nonempty increments at the same test point still have disjoint interiors.
Retain the predecessor interval $A$ and counting function $n(\cdot)$ of Section~\ref{gap:table}.
Write $C_D=B_{a_D}(z)$, where $B_t(z)$ denotes the level-$t$ half-open cell containing $z$.
When $I_D$ is nonempty we have
\begin{equation}\label{sv:geometry}
 z,v_D\in C_D\cap A,\qquad
 \inf I_D=\inf(C_D\cap A),\qquad p_r\in\cD_{s_D}.
\end{equation}
Indeed, $a_D\ge a\ge l$ and $\lfloor z\rfloor_l=u_l$.
Also, $p_r<v_D\le z$, and $z$ belongs to the interval $A$ with left endpoint $p_r$.
Rounding $p_r$ upward to $\cD_{s_D}$ still gives a value at most $v_D\le u$.
Closure of the ancestor list under upward rounding and maximality of the predecessor imply that rounding leaves $p_r$ unchanged.
Here we use the convention $p_r=0$ when $r=J$.

For a test point in a fixed entry, the left subtrees of all original right steps are pairwise disjoint in time.
Indeed, after the right turn at the earlier $P$, all subsequent nodes lie in its right subtree.
The terminal windows under the same $P$ are also pairwise disjoint.
Thus a given time window is used at most once at that point, and at most one candidate on any nested chain is used.
On the other hand, given $V,M$, the values of $z$ for all original steps lie on the same list $L_m(M)$.
There is only one downward rounding at each time depth, so even over all smaller cubes within $M$ and all time windows, the union of the right endpoints $v_D$ has only $H^{O(1)}$ values.

\txt{Separation of time scales and common sectors}
Use $D=[a_D+1,s_D]$ itself as the new time window and its rightmost index $s_D$ as the frequency depth.
For fixed $d_D$, separate the windows by the parity of their original indices from left to right in that generation.
Distinct windows in the same class are separated by at least one entire time node of the same generation.
By the choice of $b_V$ in Section~\ref{sv:end}, the length $s_D-a_D$, the gap between successive windows in use, and $m-s_D$ are all at least $1000\log_2 H$.
The last assertion also uses $D\subseteq P_L$, whence $s_D\le s_P<m$.
For each fixed generation and parity class, take in advance all $a_D,s_D$ for possible windows as the depth set for the directional mass.
The open interval $(a_D,s_D)$ of any window used contains no other member of this depth set, preserving the condition for short tubes in \eqref{dc:density}.

Starting at $U$, repeatedly take right children. Write $R_i=[a_i+1,m]$ and denote the split points by $t_i$ and the left subtrees by $L_i$.
Each $D$ lies within some $L_i$, since it is contained in an original left subtree $P_L$.
Candidate windows sharing a time index must lie in the same $L_i$.
For $L_i$ take as the common sector depth $z_i$ the smallest rightmost index among all possible new windows within it.
Before determining the terminal generations we include all nodes with $d_D\le b_V$ contained in some $P_L$, omitting subtrees $L_i$ with no such nodes.
This depth is independent of $M$, $E$, $F$, and the directional mass.
Since $z_i-a_i\ge1000\log_2 H$ and $s_D\le t_i$,
\[
 z_i\le s_D,\qquad 2s_D-z_i\le 2t_i-z_i\le m+a_i+1-z_i,
 \qquad H^{20}2^{s_D}/q_{z_i}\le 2H^{-480}2^{\lfloor m/2\rfloor}.
\]
The subtrees $L_i$ are ordered in time. The depth $z_i$ of a later group exceeds every $s_D$ in an earlier group by at least $1000\log_2 H$.
At each common depth $z_i$, color the separated net on $S^{n-1}$ by the rule of Section~\ref{gain:start}.
By separation on the sphere, each center conflicts with only $O_n(1)$ other centers, so $O_n(1)$ colors suffice.
For a fixed color, at most one common cap meets a given small level-$s_D$ cap.
Within the same $L_i$, common caps of the same color near the same fine cap must coincide.
For distinct $L_i$, the depth separation above and the triangle inequality on the sphere give \eqref{gain:cone}.
The preceding display also gives \eqref{gain:width}, with the transverse displacement measured by the Euclidean norm of its $n-1$ components.

\subsubsection{Separating terminal windows by the position of the predecessor in the parent cell}\label{intmid:sec}

For a dyadic endpoint $v$, write $\kappa(v)=\min\{t\ge0:v\in\cD_t\}$.
In particular, $\kappa(0)=0$.
Using \eqref{sv:interval}, we classify only nonempty terminal windows.
We call $p_r>\inf C_D$ the interior case and all other instances the exterior case, where $C_D=B_{a_D}(z)$.
\txt{Location in the interior case}
In the interior case we have
\[
 \lfloor z\rfloor_{a_D}<p_r<v_D\le z,\qquad
 c=p_r,\qquad a_D<\kappa(p_r)\le s_D .
\]
Indeed, $u_l=\lfloor z\rfloor_l\le\lfloor z\rfloor_{a_D}$, and \eqref{sv:geometry} gives $p_r\in\cD_{s_D}$, while $p_r$ lies strictly inside $C_D$.
The right endpoints of all earlier windows are at most $\lfloor z\rfloor_{a_D}<c$.
Thus $D$ is the first nonempty terminal window of this entry and comes from the first nonempty original right step.
There is at most one such selection per point in each entry.

\txt{Uniqueness of the predecessor in the exterior case}
Fix $V,D,M,C_D$ and write $a=a_D$, $s=s_D$, and $c_D=\inf C_D$.
Every selection in the exterior case satisfies
\begin{equation}\label{intmid:pred}
 p_r=\pi_r(c_D).
\end{equation}
Indeed, $p_r\le c_D\le z\le u$ and $p_r=\pi_r(u)$, so taking the predecessor at $c_D$ can neither miss $p_r$ nor give a larger value.
When $r=J$ both sides are zero. In particular, equality $p_r=c_D$ belongs to the exterior case.
Thus $A$ is determined.
The intersection $C_D\cap A$ may be shortened on the right, so we continue to use the intersection when computing the color $J_0$ below.

\subsubsection{Combining densities and determining the terminal generations}\label{lt:sec}

For every retained nonempty original step choose $T\le10+\lceil\log_2(1/p_{V,P})\rceil<2T$ with $T$ a power of two, so $T\lesssim b$.
Retain the geometric notation of Section~\ref{sv:sec} and fix $D_0=16$ as in \eqref{lad:param}.
Use the following rule to determine the terminal windows and information levels.
Our aim is to obtain simultaneously
\begin{equation}\label{lt:levels}
 \#\{d_D:D\text{ terminal at level }E\}\lesssim b/E,
 \qquad
 \#\{v_D:\text{given }V,D,Q_{s_D},C_D,A,E\}\le\exp(CE).
\end{equation}
The first count is taken within each entry, and the second includes only actual right endpoints of nonempty terminal windows.
Counting separately for each source and then combining would introduce a factor equal to the number of sources when $E$ is small.
We therefore construct a common density list for all possible sources before deciding whether to subdivide.

\txt{Initial distribution for each original step}
Fix $V$ with left child $U$ and consider all time nodes $D=[a_D+1,s_D]$ below $U$ through generation $b_V$, including $U$ itself.
For each $D$, fix a spatial cube $Q_{s_D}$, a level-$a_D$ cell $C_D$, and a predecessor interval $A$.
All distributions are on $C_D\cap\cD_{s_D}$, and their supports need not lie entirely in $A$.
Since $Q_{s_D}$ determines $M$, the left endpoint of $A$ gives $p_r$.
All the distributions below are fixed before the terminal generations are specified.

If $D=P_L$ for $P$ equal to $U$ or one of its descendants, then $s_D=s_P$, and $C_D$ is the level-$a_P$ parent cell of the original step.
For each type assign weight $p_{V,P}(v)$ to each distinct original right endpoint $v$ by the rule preceding \eqref{pw:budget}.
Include only candidates for which the original step is nonempty, counting coincident right endpoints only once within a type.
Here we combine all $T$ for the given type.
By \eqref{pw:two}, for a nonempty original step $u_{a_P}$ must equal $\inf C_D$.
Hence the weights $p(y)$ used in a given list come from the same conditional distribution.
For the first type the weight is $p(v)$.
For the second type it is given by \eqref{pw:jprob}, with denominator $\sum_{\pi_r(y)=\inf A}p(y)$ independent of $v$.
The numerator index sets $\{y:\pi_m(y)=v\}$ are disjoint for distinct $v$.
By the identity $\pi_r\circ\pi_m=\pi_r$ on $\cD_{s_D}$, they are all contained in the index set of the denominator.
If the denominator vanishes, omit this type.
Thus, given $Q_{s_D},C_D,A$, the weights for each type sum to at most one.
Multiply the weights for each type by $1/2$ and add, merging the weights at coincident positions.
Place any mass needed to reach one at $\inf C_D$ and denote the resulting distribution by $\nu_D$.
Then every actual original right endpoint satisfies
\[
 \nu_{P_L}(v)\ge \tfrac12 p_{V,P}(v).
\]
This step uses only the original densities, which are not recomputed when the test sets are subsequently restricted.

\txt{Passing a distribution down the time tree}
For each node define an incoming distribution $\beta_D$ and a distribution $q_D$ to be used at the node.
At $U$ take $\beta_U$ to be the unit mass at $\inf C_U$.
When $\nu_D$ from the preceding paragraph is available, set $q_D=(\beta_D+\nu_D)/2$.
At all other nodes set $q_D=\beta_D$.
If $d_D<b_V$, let $t$ be the split point of $D$ and denote its left and right children by $D^-,D^+$, respectively.
The distribution $\beta_{D^-}$ passed to the left child is the pushforward of $q_D$ under $y\mapsto\lfloor y\rfloor_t$.
For the right child, $C_{D^+}$ is the specified level-$t$ cell in $C_D$.
Obtain $\beta_{D^+}$ by restricting $q_D$ to $C_{D^+}$ and dividing by $q_D(C_{D^+})$.
If the denominator is zero, place unit mass at $\inf C_{D^+}$.

This recursion can be performed independently with the data of each child.
Indeed, given $Q_{s_D},C_D,A$, the spatial cube $Q_{s_R}$ of any ancestor $R$ contains $Q_{s_D}$, and its frequency cell $C_R$ contains $C_D$.
Thus both are determined.
The level-$t$ cell needed for each transfer to the right is also an ancestor of $C_D$.
For a transfer to the left, the cube $Q_{s_D}$ containing $Q_t$ is unique, while for a transfer to the right the spatial cube is unchanged.
The predecessor interval $A$ is fixed on the same $M$.
For a left child with no local candidates we still use the rule for completing the mass.
Hence $q_D$ is independent of the actual source $P$ of the selection and requires no knowledge of the position of $z$ within $C_D$.
The list is common to all sources even when their values of $T$ or their actual stopping rules differ.

\txt{Additional cost of subdivision}
Fix one retained nonempty original step $P$.
At $P_L$ and all its descendants take $C_D=B_{a_D}(z)$ and $v_D=\lfloor z\rfloor_{s_D}$, and use the same $A$ throughout, even when the corresponding actual frequency increment is empty.
Initially $q_{P_L}(v)\ge p_{V,P}(v)/4$.
When $q_D(v_D)>0$, the endpoint $v_D$ belongs to $C_{D^+}$, and we have $v_{D^-}=\lfloor v_D\rfloor_t$, and $v_{D^+}=v_D$.
Hence
\[
 q_{D^-}(v_{D^-})\ge\tfrac12 q_D(C_{D^+}),\qquad
 q_{D^+}(v_{D^+})=\frac{q_D(v_D)}{q_D(C_{D^+})}.
\]
The second relation is an equality because a right child cannot also be the left child of another original window.
Thus all values actually used have positive mass. Set
\[
 e'_D=1+\log\frac1{q_D(v_D)},\qquad C_*=1+\log 2 .
\]
Then
\begin{equation}\label{lt:split}
 e'_{P_L}\lesssim T,\qquad
 e'_{D^-}+e'_{D^+}\le e'_D+C_*,\qquad e'_D\ge1 .
\end{equation}
Introducing a new source may slightly increase $e'$ at an individual child.
To make the levels nonincreasing along paths, define
\[
 m'_D=\min_{P_L\supseteq R\supseteq D} e'_R,
 \qquad E_D=2^{\lfloor\log_2 m'_D\rfloor}.
\]
The minimum starts only at $P_L$ for the present original step and may vary with that step.
We then have $1\le E_D\lesssim T\lesssim b$.

\txt{Stopping generations common to the entire tree}
We first specify the order of the choices.
For each entry, generation, and parity class, include the endpoint indices of all possible windows $D\subseteq P_L,\ d_D\le b_V$ in advance in the definition of directional mass, and fix the common sectors.
Remove a common exceptional set for these $H^{O(1)}$ collections of data, then compute the densities of the original steps and set aside the low-density part.
Let $B_{V,P}^*$ be the set of remaining nonempty original selections.
For each selection $(V,P,x)$, list the entire tree from $P_L$ through generation $b_V$ and determine $e'_D,m'_D,E_D$ at every node as above.
These quantities and the sets and measure used for integration are all independent of the stopping rule below.

For each possible power of two $E\ge D_0$, put $h_E=E/D_0$ and choose one residue $\sigma_E$ from $0,\ldots,h_E-1$ for all entries, original steps, and test points.
Starting at $P_L$, whenever we reach a node $D$, if
\[
 E_D<D_0,\qquad\text{or}\qquad d_D=b_V,\qquad\text{or}\qquad
 E_D\ge D_0\ \text{and}\ d_D\equiv\sigma_{E_D}\pmod{h_{E_D}},
\]
we take $D$ as a terminal window of level $E_D$.
Otherwise we visit both children.
Here $d_D$ is always measured from $U$, and empty frequency increments are included in the subdivision and the count.

We first verify that any choice of common residues gives \eqref{lt:levels}.
Fix an entry. If $E<D_0$, there are only $b_V\le b$ possible generations.
If $E\ge D_0$, apart from generation $b_V$ only one residue class is available, so at most $2+b/h_E$ generations are possible.
Since $E\lesssim b$, both counts are $O(b/E)$.
The levels are nonincreasing along every path.
On first reaching level $E$ we have $e'_D<2E$, since either $D=P_L$ or the running minimum has just fallen below $2E$.
The nodes at this level are consecutive on the path.
If $E<D_0$ we stop immediately, and if $E\ge D_0$ we visit at most $h_E$ nodes at this level.
By \eqref{lt:split}, $e'$ increases by at most $C_*$ along each edge, so every visited node satisfies
\[
 E_D\le e'_D\le (2+C_*)E_D.
\]
Given $V,D,Q_{s_D},C_D,A,E$, each actual candidate right endpoint has mass at least $\exp(-(2+C_*)E)$ in the same distribution $q_D$.
Thus the total number of right endpoints is at most $\exp((2+C_*)E)$.
In the exterior case we can further use \eqref{intmid:pred} to drop the condition on $A$.

\txt{Choosing the residues in decreasing order of level}
For a quantity $u$ depending on the original selection, write
\[
 \langle u\rangle_*=\sum_{V,P}\int_{B_{V,P}^*}u(V,P,x)\,d\mu(x).
\]
Consider a level $E\ge D_0$ and suppose that the residues for all higher levels have been chosen.
On each path that has not yet stopped, take the first node $R$ to reach level $E$.
All strict ancestors of $R$, starting from the current $P_L$, have levels greater than $E$, so these entry nodes are already determined.
A path that skips $E$ and enters a lower level cannot return to $E$.

For each original selection, temporarily disregard the residue for this level.
For each such $R$, list all nodes among $R$ and its descendants satisfying
\[
 E_D=E,\qquad 0\le d_D-d_R<h_E,\qquad d_D\le b_V
\]
and denote the union of these lists by $\mathcal C_E$.
Partition the nodes into sets $\mathcal C_E(j)$ according to the residue $j$ of $d_D$ modulo $h_E$.
If we choose residue $j$ at this level, let $I_E(j),Z_E(j)$ denote the numbers of internal nodes and terminal windows, respectively, actually visited at this level.
Both counts are independent of the choices still to be made at lower levels.
For each selection we have
\[
 I_E(j)+Z_E(j)\le\#\mathcal C_E,\qquad
 Z_E(j)\ge\#\mathcal C_E(j).
\]
Indeed, in $h_E$ consecutive generations starting at $R$ we necessarily encounter the prescribed residue once, so no node of this level outside the set can be visited.
Conversely, if $D\in\mathcal C_E(j)$, then all strict ancestors of $D$ starting at the entry node have this same level.
Their generation differences from $D$ lie between $1$ and $h_E-1$, so none can cause an earlier stop.
Thus $D$ is necessarily visited and is terminal. Even if $d_D=b_V$, it is counted only once.

Let $\sigma_E$ be the smallest residue maximizing $\langle\#\mathcal C_E(j)\rangle_*$, and abbreviate the two counts for this choice by $I_E,Z_E$.
By the preceding partition,
\[
 \langle I_E+Z_E\rangle_*
 \le \langle\#\mathcal C_E\rangle_*
 \le h_E\langle\#\mathcal C_E(\sigma_E)\rangle_*
 \le h_E\langle Z_E\rangle_* .
\]
Thus as soon as the choice at this level has been made, we have
\begin{equation}\label{lt:average}
 D_0\langle I_E\rangle_*\le (E-D_0)\langle Z_E\rangle_* .
\end{equation}
Proceeding in the same way at lower levels leaves all the preceding inequalities unchanged.

For each actual subdivision let $I$ be the total number of internal nodes, $\mathcal D$ the family of terminal windows, and $N$ the total number of nodes visited.
There are no internal nodes at levels below $D_0$.
Thus summing \eqref{lt:average} and then summing \eqref{lt:split} over each actual subdivision tree gives
\[
 D_0\langle I\rangle_*
 \le\Big\langle\sum_{D\in\mathcal D}E_D\Big\rangle_*
 \le\Big\langle\sum_{D\in\mathcal D}e'_D\Big\rangle_*
 \le\langle e'_{P_L}\rangle_*+C_*\langle I\rangle_*.
\]
Since $D_0>C_*$, we can absorb the last term.
Also $N=2I+1$ and $e'_{P_L}\ge1$, so
$\langle N+\sum_{D\in\mathcal D}E_D\rangle_*\lesssim\langle e'_{P_L}\rangle_*$.
Finally, using $e'_{P_L}\lesssim T\lesssim 1+\log(1/p_{V,P})$ and \eqref{pw:budget}, we obtain
\begin{equation}\label{lt:budget}
 \sum_{V,P}\int_{B_{V,P}^*}
 \left(N+\sum_{D\in\mathcal D}E_D\right)d\mu
 \lesssim L\|h\|_2^2 .
\end{equation}
We need only this integrated estimate. No pointwise bound $N\lesssim T$ is required.

\subsection{Traversing the original steps and marking by batches}\label{R:sec}

\subsubsection{Combining the middle intervals of terminal windows at successive halvings of the label count}\label{nm:sec}

We use the parameters in \eqref{lad:param} and the time windows of Section~\ref{sv:sec}.
We work with a single amplitude block and write $d\mu=|h|^2\,dx$.
We may restrict the test set further at each entry, but we still separate points of low density for the entry as a whole.
In this subsection we estimate the actual intervals \eqref{sv:interval} without moving their right endpoints.
To combine the middle intervals we use the estimates for both density classes together.

Fix $V,M$.
Keep the notation $A,n$ of Section~\ref{gap:table} and denote by $B_t(\zeta)$ the left-closed, right-open cell containing $\zeta$ at level~$t$.
At a point with a nonempty original step, $p_r\in\cD_m$, $p_r=\pi_r(z)$, and $u_l=\lfloor z\rfloor_l$.
Thus the interval containing $z$, denoted by $A$, has left endpoint $p_r$, and $c=\max(u_l,p_r)$ is the left endpoint of the intersection of $A$ with the cell containing $z$ at level~$l$.
For $r=J$ we take $p_r=0$.
For each nonempty terminal window write $C_{D,A}=B_{a_D}(z)\cap A$.
By \eqref{sv:geometry} we have $I_D=(\inf C_{D,A},v_D]$ and $c\in\cD_{s_D}$.

\txt{From the span of the original right steps to the tree distance between terminal windows}
Fix $x$ and omit entries with no nonempty original steps.
Count only the ordinary entries that were not set aside as a whole in \eqref{pw:rare}.
At each such entry let $P_1,\ldots,P_q$ be all the right steps between the first and last nonempty original right steps, inclusive, retaining even the empty steps.
Write $\delta_V(x)=d_{P_q}-d_{P_1}$.
The original left increments $(c,z]$ at the different entries at this point occur in order along the descending chain and have disjoint interiors.
Indeed, the usual lower endpoint $\max(u_l,p_r)$ is monotone along the chain, and immediately after a nonempty left increment it is exactly $z$.
The last nonempty original step of one entry satisfies $u_{a_{P_q}}<z$, whereas the first nonempty original step of the next satisfies $u_{s_{P'_1}}>c'\ge z$.
If the latter strictly preceded the former in the full tree, we would have $s_{P'_1}\le a_{P_q}$, a contradiction.
The intervals of generations in the full tree spanned by the first and last such steps at different entries can therefore meet only at their endpoints.
Since $q\le 1+\delta_V(x)$, the length of the path gives
\begin{equation}\label{nm:span}
 \sum_{V:\,q\ge1}\big(1+\delta_V(x)+q\big)\lesssim L .
\end{equation}
Replace each nonempty original step $P_j$ by all the terminal windows of its subdivision tree, including those with empty increments.
For each intervening empty original step $P_j$, insert just one dummy window $(P_j)_L$ with $E=1$, viewing it as a subdivision tree consisting only of its root.
A dummy window has neither a middle interval nor a remainder.
List these windows in chronological order.
Consecutive windows have a common time endpoint.
Within an original step this follows from binary subdivision.
Between original steps it follows because consecutive right turns on the original chain are separated only by left turns.
Let the $j$th subdivision tree have $N_j$ nodes in all.

In the binary tree rooted at $U$, give each edge length one and denote the undirected tree distance by $\operatorname{dist}_{U}$.
Follow the original chain through $P_1,\ldots,P_q$ in order.
At each $P_j$ go first to its left child, traverse the subdivision tree there in left-to-right order, and return to $P_j$.
This excursion has length $2N_j$ and visits all the terminal windows in chronological order.
Hence there is a walk through the entire list of windows in order, of length
\[
 \mathcal L_V(x)=\delta_V(x)+2\sum_{j=1}^q N_j .
\]
Apply \eqref{nm:span} to the dummy windows and \eqref{lt:budget}, with the common residue already chosen, to the actual subdivision trees.
Since the round trip through each tree has length at most $2N_j$, we obtain
\begin{equation}\label{nm:walk}
 \sum_V\int_{\{q\ge1\}}\left(\mathcal L_V(x)+
                 \sum_{\text{all windows }D}E_D\right)\,d\mu(x)
 \lesssim L\|h\|_2^2 .
\end{equation}
Here $E_D$ denotes the level of this occurrence of the window and may depend on the test point.

\txt{Weights on marked points and the undirected tree distance}
On $M$, for each label $\zeta\in L_m(M)\cap[0,1)$ let $A$ be its predecessor interval and set
\[
 \nu_t(\zeta)=n(B_t(\zeta)\cap A),\qquad
 c(\zeta)=\max(\inf A,\lfloor\zeta\rfloor_l).
\]
We call a time node $D$ a root of $\zeta$ if it satisfies either of the following conditions, restricting attention to nodes with $1\le d_D\le b_V$.
\begin{equation}\label{nm:root}
 \nu_{s_D}(\zeta)<\tfrac12\nu_{a_D}(\zeta)
 \qquad\text{or}\qquad
 \lfloor\zeta\rfloor_{a_D}\le c(\zeta)<\lfloor\zeta\rfloor_{s_D}.
\end{equation}
Within each generation the windows $(a_D,s_D]$ are disjoint, and $\nu_t(\zeta)$ is nonincreasing in $t$ and lies between one and $H^{O(1)}$.
Thus each generation has $O(L)$ roots of the first kind and at most one of the second.
Each label has only $O(bL)$ roots in all.

We assign weights in a single list for all of $M$, adding the weights at coincident positions.
Each label contributes unit weight at $c(\zeta)$ and, for each of its roots $D'$, unit weight at the left endpoint of $B_{s_{D'}}(\zeta)\cap A$.

In Section~\ref{R:mark} we will add weights at cell endpoints of the same kind.
Each label will still contribute at most $CL^{C_1}$ in all.
For any $C_*=B_{a_*}(z)\cap A$ with $a_*\ge l$, the total weight strictly inside $C_*$ is at most
\begin{equation}\label{nm:inside}
 C L^{C_1} n(C_*) .
\end{equation}
Indeed, the cell producing an interior point must have depth greater than $a_*$ and come from the same $A$, so the label contributing that weight belongs to $C_*$.
Both the total weight and the number of endpoints in the full list are bounded by $H^{O(1)}$.

\txt{Combining successive windows up to the next halving}
There may be empty windows with $\lfloor z\rfloor_{s_D}\le c$ before the first nonempty terminal window in the list.
They are counted in \eqref{nm:walk} and contribute no frequency increment.
Starting with the first nonempty terminal window, we combine the middle intervals.
Denote the windows from there to the end by $D_1,\ldots,D_{q'}$, retaining all empty and dummy windows.
Write $a_i=a_{D_i}$, $s_i=s_{D_i}$, $E_i=E_{D_i}$, $C_i=B_{a_i}(z)\cap A$, and $v_i=\lfloor z\rfloor_{s_i}$.
We have $a_{i+1}=s_i$, $\inf C_1=c$, and $v_i>c$.
Thus for $i<q'$ we have $\inf C_{i+1}=v_i$.
On empty and dummy windows put $y_{D_i}=\inf C_i=v_i$.
An actual terminal window retains its original $E_i$ even if it is empty.

End a batch after every window for which $\nu_{s_i}(z)<\nu_{a_i}(z)/2$, and always end the last batch after the last window.
In a batch of consecutive indices $i_0\le i\le i_1$, only the last window can satisfy the halving condition.
For each earlier window use the entire increment.
For the last window take an initial interval ending at $y_D$, to be determined by the marks below.
The middle intervals in this batch then concatenate to give the single interval
\[
 (e_0,e_1]=(\inf C_{i_0},y_{D_{i_1}}] .
\]
Omit it if it is empty. Put $r_*=i_1-i_0+1$, $D=D_{i_1}$, $a=a_{i_1}$, $s=s_{i_1}$, $E=E_{i_1}$, and $C_*=C_{i_0}$. Multiplying the successive bounds gives
\begin{equation}\label{nm:ratio}
 n(C_*)\le 2^{r_*-1} n(C_{i_1}) .
\end{equation}
For the first batch we take $C_1$ from the first nonempty terminal window.
No comparability of masses is required before that window.
Thereafter, even an empty window must be checked for halving despite having no increment, since otherwise \eqref{nm:ratio} could fail.

\subsubsection{Distances to the first windows at successive entries}\label{sp:sec}

\txt{Locating the resolution of the left endpoint in the time tree}
Use the notation of Section~\ref{intmid:sec} for $\kappa$.
Fix an entry $V=[l+1,r]$ and let $U=V_L=[l+1,m]$.
If $\kappa(c)\in U$, let $\mathcal A_U(c)$ be the path from $U$ to the leaf containing the index $\kappa(c)$.
Otherwise put $\mathcal A_U(c)=\{U\}$.
For an original right-step node $P$ write
\[
 \rho(P;c)=\min_{Z\in\mathcal A_U(c)}\operatorname{dist}_U(P,Z).
\]
This number is determined by $V,c,P$.

Fix $x$.
List in descending order along its chain just the entries $V_1,\ldots,V_N$ with at least one nonempty original step.
Write $U_i=(V_i)_L$ and denote by $c_i,z_i$ the endpoints of the original left increments at these entries.
Let $P_i$ be the first nonempty original right step at entry~$i$ and $D_i$ the first nonempty terminal window in its subdivision.
By the concatenation in \eqref{sv:interval}, $D_i$ is also the first nonempty terminal window of the entire entry.
In particular, $D_i\subseteq(P_i)_L$ and $c_i\in\cD_{s_{D_i}}$, so $\kappa(c_i)\le s_{D_i}\le s_{P_i}$.
By the ordering argument for \eqref{nm:span}, $P_i$ is either $P_{i-1}$ itself or a descendant of it.
For $i\ge2$ we have
\[
 u_{a_{P_{i-1}}}<z_{i-1}\le c_i\le u .
\]
If $\kappa(c_i)\le a_{P_{i-1}}$, then $c_i$ is a grid point at that level which does not exceed $u$.
This forces $c_i\le u_{a_{P_{i-1}}}$, a contradiction.
Hence
\begin{equation}\label{sp:locate}
 a_{P_{i-1}}<\kappa(c_i)\le s_{P_i}\le r_{P_{i-1}},
\end{equation}
Thus the index $\kappa(c_i)$ belongs to the time node $P_{i-1}$.

Let $\ell_Z$ denote the generation of $Z$ in the full tree.
Both $P_{i-1}$ and $U_i$ contain $j(x)$.
If $P_{i-1}\subseteq U_i$, then \eqref{sp:locate} gives $P_{i-1}\in\mathcal A_{U_i}(c_i)$.
If $P_{i-1}$ strictly contains $U_i$, we use only $U_i\in\mathcal A_{U_i}(c_i)$, which holds even when $\kappa(c_i)$ does not belong to $U_i$.
Both cases give
\[
 \rho(P_i;c_i)\le\ell_{P_i}-\ell_{P_{i-1}}\qquad(i\ge2).
\]
The first term is at most $\ell_{P_1}$. Summing yields the pointwise estimate
\begin{equation}\label{sp:rho}
 \sum_{i=1}^N \rho(P_i;c_i)\lesssim L .
\end{equation}
\subsubsection{Last windows of batches and admissible depths for marking}\label{R:mark}

For the full list at an entry, its first nonempty window, and the order within a batch, see Section~\ref{nm:sec}.
First remove the entire interior window, if present, for separate treatment below.
This window, when present, is the first nonempty terminal window, and we impose a break immediately after it.
In the rest of the list break after every strict halving of the original count and at the end.
If there is no interior window, start as usual at the first nonempty terminal window.
Discard empty windows before that point and retain all those that follow.
The remaining batches contain only exterior windows, empty windows, and dummy windows.

\txt{An additional tree distance at the end of each batch}
Let $D$ be the last window of the batch and write $E=E_D$, still taking the value one for a dummy window.
If the batch follows the interior window just removed or another batch, let $D'$ be the window immediately preceding this batch and put $\Delta=\operatorname{dist}_U(D',D)$.
If the first batch starts at the first nonempty window $D_1$ of the full list, let $P_1$ be its original right step and set
\[
 \Delta=\rho(P_1;c)+(d_{D_1}-d_{P_1})+\operatorname{dist}_U(D_1,D).
\]
For each batch take the unique power of two $F$ such that $F\le E+\Delta<2F$.
Since $E$ is also a power of two, $E\le F\lesssim b$.
Here $\rho(P_1;c)\le d_{P_1}$ because the reference path contains $U$.
Summing over the last windows of the batches gives
\begin{equation}\label{R:mass}
 \mathcal F_V=\int\sum_{\text{batches at this entry}} F\,d\mu,\qquad
 \sum_V\mathcal F_V\lesssim L\|h\|_2^2 .
\end{equation}
Indeed, in the traversal used for \eqref{nm:walk}, mark the first visit to the last window of each batch and, if present, the first visit to the interior window.
The length of the walk between successive marks is at least the tree distance between the corresponding windows.
When there is no interior window the walk from $P_1$ through $D_1$ to the end of the first batch controls both $d_{D_1}-d_{P_1}$ and $\operatorname{dist}_U(D_1,D)$.
These portions of the walk have disjoint interiors.
Estimate \eqref{sp:rho} still applies to the first nonempty original step at each entry, since its proof used only $c\in\cD_{s_{D_1}}$ and the order of successive entries.
Use \eqref{lt:budget} for the levels and \eqref{nm:span} for the total number of dummy windows.
All these decisions may first be made on the original tests for ordinary entries and then restricted to the points actually retained.

\txt{Admissible depths for individual labels}
Fix $V,M$.
For each label $\zeta\in L_m(M)\cap[0,1)$ use its own $A,c(\zeta)$ and its roots from \eqref{nm:root}.
Consider a node $R_0$ in the first $b_V$ generations below $U$.
If the tree distance from this node to one of the roots is at most $2F$, or if its distance to the reference path $\mathcal A_U(c(\zeta))$ is at most $2F$, allow the label to generate marks at the two depths $t=a_{R_0},s_{R_0}$.
Count each depth only once.
Since there are $O(bL)$ roots and the path has length $O(L)$, counting in a binary tree shows that for each label and fixed $F$ there are at most $CL^2 2^{2F}$ admissible depths.

The key observation is that at the end $D$ of any actual batch, \emph{every} label in $C_{D,A}=B_{a_D}(z)\cap A$ is admissible at $a_D,s_D$.
If the batch starts at the first nonempty window of the full list, these labels satisfy $c(\zeta)=c$ and the distance from $D$ to the corresponding reference path is at most $\Delta$.
If the preceding window $D'$ is a halving window, then $s_{D'}\le a_D$.
At both ends of $D'$ these labels round down to the same values as $z$, so they undergo the same halving.
If $D'$ is the interior window removed earlier, then these labels also satisfy $\lfloor\zeta\rfloor_{a_{D'}}\le c<\lfloor\zeta\rfloor_{s_{D'}}$.
Thus $D'$ is again a root in the sense of \eqref{nm:root}.
This reasoning also covers an empty last window.

\txt{A common partition into gaps}
For a nonempty last window put
\begin{equation}\label{R:color}
 J_0=\left\lfloor\frac{\log n(C_{D,A})}{\lambda F}\right\rfloor,\qquad
 w=\exp((J_0-1)\lambda F).
\end{equation}
Given $A,F,J_0$, proceed at each depth $t$ and for each level-$t$ cell $B$ as follows.
If $B\cap A$ contains at least $w$ labels admissible at this depth, mark both endpoints of $B\cap A$.
Add the endpoints of $A$ and denote a gap between consecutive marks by $G=(g_-,g_+)$.
This partition is independent of $E$ and the generation.
In $[\inf C_{D,A},v_D]$ take the last mark as $y_D$.
For windows other than the last in a batch, and for empty windows, simply put $y_D=v_D$.
The middle interval of each batch is still $(\inf C_*,y_D]$, where $C_*$ is the intersection of the parent cell of the first window of the batch with $A$.
For an empty last window we have $v_D=\inf C_{D,A}$, including the dummy windows under our convention.
Indeed, the right endpoint of the preceding nonempty window has already passed $c$ and the subsequent windows concatenate.

For any nonempty last window both endpoints of $C_{D,A}$ are marked.
For a level-$s_D$ cell inside $C_{D,A}$, the original label count alone determines whether it meets the threshold.
Thus if $y_D>\inf C_{D,A}$, some cell witnessing the mark satisfies
\begin{equation}\label{nm:witness}
 a_D<t\le s_D,\quad B\text{ a level-}t\text{ cell},\quad
 B\cap A\subset C_{D,A},\quad y_D\in\partial(B\cap A),
\end{equation}
and at least $w$ labels in $B\cap A$ are admissible at depth $t$.
Indeed, cells of depth at most $a_D$ cannot produce an interior endpoint.
If the original witness lies deeper than $s_D$, pass to its level-$s_D$ ancestor.
This ancestor lies in $C_D$, and all labels in its intersection with $A$ are admissible at $s_D$.
When $y_D<v_D$, the right endpoint of the ancestor is at most $v_D$ and hence, by the choice of the last mark, equals $y_D$.
When $y_D=v_D$, the grid condition $v_D\in\cD_{s_D}$ implies that the level-$s_D$ ancestor of the original cell on one side of this point still has the point as an endpoint.
Here we used $\inf A\le\inf C_{D,A}<y_D\le v_D<\sup A$, which ensures that the interior mark $y_D$ can only be a cell endpoint.
By \eqref{sv:geometry}, even when $y_D=\inf C_{D,A}$ we have $y_D\in\cD_{s_D}$.
If the remainder $(y_D,v_D]$ is nonempty, $v_D$ is unmarked, so it lies in some gap $G\subset C_{D,A}$ and $y_D=g_-$.
Every level-$s_D$ cell $B$ whose interior meets $G$ lies in $C_D$.
If $n(B\cap A)\ge w$, both endpoints would be marked and $G$ would lie in the interior of $B\cap A$.
This contradicts $v_D\in G\cap\cD_{s_D}$.
Fix any nondyadic point $\xi\in G$ and let $t_G$ be the least nonnegative depth at which $n(B_t(\xi)\cap A)<w$.
For every candidate we then have
\begin{equation}\label{R:path}
 a_D<t_G\le s_D .
\end{equation}
Consequently, once $M,A,F,J_0,G$ are fixed, we can use the same $\xi$ for all candidates.
Their time windows all contain $t_G$ and hence lie on a single chain, with the same $L_i,z_i$.
If $w\le1$, the cell containing $z$ at level~$s_D$ already ensures that $v_D$ is marked, so there is no remainder.
Thus a nonempty remainder requires $F\lesssim L/\lambda$, and for fixed $F$ only $O(L/(\lambda F))$ values of $J_0$ are needed.

\txt{Weights at the new marks}
Retain the unit weights assigned by each $\zeta$ at $c(\zeta)$ and at the left endpoint of the intersection of the level-$s$ cell of each root with $A$.
In addition, for every possible power of two $1\le F\le Cb$ and every corresponding admissible depth $t$, assign to each endpoint of $B_t(\zeta)\cap A$ a weight of $2^{-4F}$.
The total added weight per label is bounded by $CL^2\sum_{F\ {\rm dyadic}}2^{-2F}\lesssim L^2$, so \eqref{nm:inside} still holds.
All endpoints belong to $\cD_m$, and there are at most $H^{O(1)}$ of them since $2^{O(b)}=H^{o(1)}$.
If the first batch starts with the first nonempty window of the list, each label in $C_*$ lies with $z$ in the same level-$l$ cell and the same $A$.
Hence $c(\zeta)=c=\inf C_*$ and each label contributes unit weight there.
For a batch following a halving window, $C_*=B_{s_{D'}}(z)\cap A$, so each label in this intersection undergoes the same halving at $D'$.
Thus in either case the weight at the left endpoint is at least $n(C_*)$.
After a forced break at an interior window, that window is also a root for every label in $C_*$, giving the same lower bound.
If the right endpoint $y_D$ for a nonempty last window is interior to $C_{D,A}$, its admissible witness contributes weight at least $2^{-4F}\max(1,w)$.
If the endpoint equals $\inf C_{D,A}$, including the case of an empty last window, all labels are admissible at $a_D$ and the weight is at least $2^{-4F}n(C_{D,A})$.

For a batch of $r_*$ windows, \eqref{nm:ratio} still gives $n(C_*)\le2^{r_*-1}n(C_{D,A})$.
The decomposition by relative length in Lemma~\ref{bc:first} therefore requires only $O(\Lambda+r_*+\lambda F)$ blocks per batch.
Multiplying all weights by $2^{C'b}$ makes each positive weight at least one while keeping the total weight bounded by $H^{O(1)}$.
Thus the whole list uses only $O(L)$ distinct block lengths.
To verify the count per batch, observe that before rescaling, \eqref{nm:inside} bounds the total interior weight by $CL^{C_1}n(C_*)$.
For a nonempty last window we have $n(C_{D,A})<e^{2\lambda F}w$, so the ratio of the total interior weight to the smaller endpoint weight is at most $CL^{C_1}2^{r_*+4F}e^{2\lambda F}$.
For an empty last window use the right endpoint weight $2^{-4F} n(C_{D,A})$ directly.
Taking logarithms proves the count.
For fixed block length and left or right position, the frequency intervals from distinct blocks on each $M$ have disjoint interiors.
For a given block we may first combine the tests on disjoint sets, since the middle intervals of different batches at a point have disjoint interiors.
By \eqref{bc:pass} the squared norm is bounded by $CL$ times the corresponding mass.
Cauchy--Schwarz over the $O(L)$ lengths gives an overall bound of $CL^2$ times the integral of the sum of $O(\Lambda+r_*+\lambda F)$ over the batches.
By \eqref{R:mass} and \eqref{nm:walk} the sum of squares for all exterior middle intervals is at most
\begin{equation}\label{R:mid}
 CL^3(\lambda+\Lambda)\|h\|_2^2 .
\end{equation}
Write $\mu_{V,E}^{\rm in}$ for the test mass at entry $V$ selecting an interior window of level $E$, and put $\mathcal E_V^{\rm in}=\sum_E E\mu_{V,E}^{\rm in}$.
There is at most one such selection per entry at any point, and its level has already been counted in \eqref{lt:budget}.
Combining \eqref{R:mass} and \eqref{R:mid} with $\lambda\ge\Lambda$ gives
\begin{equation}\label{lad:budget}
 \sum_V(\mathcal F_V+\mathcal E_V^{\rm in})\lesssim L\|h\|_2^2,\qquad
 \sum_V\|\text{exterior middle intervals}_V\|_2^2\lesssim L^3\lambda\|h\|_2^2
\end{equation}
In the second estimate the expression indexed by $V$ denotes the adjoint sum over the middle intervals of all exterior batches at this entry.
Each exterior remainder satisfies $E\le F\lesssim L/\lambda$.
For fixed $F$ there are at most $CL/(\lambda F)$ colors $J_0$.
All lists below are determined before filtering the tests by direction.
We use the directional masses and the common exceptional set from \eqref{early:top} and \eqref{dc:len}.
Neither a change in directional class nor a change in the translation parameter affects the masses.

\subsection{Common directional lists and translation errors}\label{R:out}

Fix an entry $V$ and the parameters $E,F,J_0$ for the last window of an exterior batch.
Denote by $\mu_{V,E,F,d,J_0}$ the corresponding test mass with nonempty remainder and $d_D=d$, and put $\mu_{V,E,F,J_0}=\sum_d\mu_{V,E,F,d,J_0}$.
We count the test mass with the multiplicity of the actual selections, integrating $d\mu$ over the set of points for each selection and summing, without counting directions repeatedly.
Let $X\ge C_0\Lambda$ be a logarithmic scale with $X\le L/2$, and set $R=e^X$.
At the first level all candidate windows in the same gap use a common directional list.
Subsequent marks are added only within individual windows.
Take $\tau=L^{-C_5}$ with $C_5$ as in Section~\ref{dc:sec}.
For each terminal window $D=[a_D+1,s_D]$ abbreviate $a=a_D,\ s=s_D$, and from now on write $v$ as $v_D$.
For fixed $E,F,J_0$ and each gap $G$, the remainder is $(g_-,v_D]$ with $g_-,v_D\in\cD_s$.
Remove $(v_D-w_s,v_D]$ and put $y=v_D-w_s$.
Here $y$ is the left endpoint of the final cell, whereas in Section~\ref{R:mark} the point $y_D=g_-$ is the left endpoint of the remainder.
If $y>g_-$, split the remaining interval as in \eqref{gain:parts} into
\[
 (g_-,\sigma_\omega(y)]\quad\text{and}\quad(\sigma_\omega(y),y].
\]
More precisely, fix the terminal generation $d_D$ and the parity class.
For the directional mass, take as the depth set the indices of both ends of all possible time windows of this generation and parity.
Fix the full set in advance, independently of the retained points.
Put $N_C^*=N_*^{[3]}(M,\Theta_\omega;C_D)$.
When $N_C^*\ge H^{-K_n}$, take $k=\lfloor\log_R N_C^*\rfloor$.
List as directionally heavy the cells in $3C_D$ of mass at least $\tau R^k$ at level~$s$, together with their two neighbors on either side.
Below the threshold for a class, list no cells.
Fix $M,F,J_0,G$.
Take as candidates all last windows of batches that can give a nonempty remainder in $G$, combining all $E\le F$ before filtering by direction.
By \eqref{R:path}, for each candidate $D$ the cell $C_D$ is the unique cell containing $G$ at level~$a_D$.
Pool the right endpoints of the directionally heavy cells of all candidates and adjoin $g_-$.
Round in both directions to each candidate depth $s_D$, keeping the points in $G$ and the point $g_-$.
Retain all the original points in $G$ as well.
Denote this list by $\mathcal D_\omega(G)$ and its predecessor function by $\sigma_\omega$.
Then $\sigma_\omega(y)\in\cD_s$, and the second interval consists only of directionally light cells or belongs to the low-mass case.
The list has length $O(b^2(1+R/\tau))$.

By \eqref{R:path}, all candidate windows in the gap contain $t_G$.
Use $z_i$ and the coloring prescribed in Section~\ref{sv:sec}.
The system of caps is the same for all candidate windows in the gap.
Compute the directional mass with the depth set fixed in advance in Section~\ref{lad:parameters}.

\subsubsection{Pairing two lists}\label{ord:sub}

Fix a sector color.
Select a subcollection of tests from the relevant pairs $M,G$ and denote its total mass by $\mu_0$.
Make the selection before specifying the sector $\omega$.
For the heavy intervals below we use sharp radial projections with angular multiplier $\chi_{z_i\omega}$, where $i$ is determined by the time index $t_G$ common to the gap.

\txt{The original list of right endpoints and the directional list}
Fix $M,G$ and let $Q$ denote the cube $Q_*=Q_{z_i}$ used there.
On $Q$ combine all tests with the same $y$, writing $h_{Q,y}$ for the result and $Y_Q$ for the list of candidate right endpoints.
By \eqref{R:path} and the time disjointness in Section~\ref{sv:sec}, these tests have disjoint supports for each pair $Q,G$.
The inclusion $Q\subset Q_{s_D}$, together with \eqref{lt:levels} and \eqref{intmid:pred}, gives $\#Y_Q\le b\exp(CE)$, and the sum of the squared norms of all the tests is at most $\mu_0$.
For each direction $\omega$ list the distinct endpoints of $\mathcal D_\omega(G)$ as
\[
 g_-=t_0<t_1<\cdots<t_{n_\omega},\qquad Z_\omega=\{t_1,\ldots,t_{n_\omega}\}.
\]
Associate to $t_j$ the frequency interval $(t_{j-1},t_j]$.
The directionally heavy interval in use is exactly the union of these frequency intervals for $t_j\le y$, and $1+\log(1+n_\omega)\lesssim X$.
We may discard empty lists on either side.

We must bound the cardinality of the union over all $\omega$.
For each candidate $D$, every level-$s$ cell $B$ that gives rise to a heavy cell in any direction satisfies
\[
 N_*(M,S^{n-1};B)\ge \tau R^k\ge \tau H^{-K_n}e^{-X}\ge H^{-K_n-2}
\]
for $H$ sufficiently large.
Here $N_*$ uses the depths of the terminal generation and parity class of $D$.
At a given depth the distinct cells $B$ are disjoint.
By superadditivity and \eqref{early:top} the union therefore contains at most $H^{A_*+K_n+2}$ cells.
Adjoining neighbors costs only a constant factor.
There are at most $b$ candidate windows, and rounding both ways costs at most a further factor of $2b+1$.
On the other hand, $v_D$ is obtained by rounding down a label in $L_m(M)$.
For fixed $s$ the value $y=v_D-w_s$ involves a single translation.
Hence $\#\big(\bigcup_Q Y_Q\cup\bigcup_\omega Z_\omega\big)\le H^{O(1)}$.
This bound is independent of the number of sectors and of the number of cubes $Q$.

\txt{Two multiplicities for a pairing}
We first describe the weighted square estimate used below.
Allow additional indices $\beta$.
For each index and each $Q$, partition in advance a portion or all of the list of $y$ values into disjoint subsets $I$.
The associated tests $h_{Q,I}=\sum_{y\in I}h_{Q,y}$ are independent of the sector.
Each $\omega$ also has a list of frequency intervals formed from consecutive indices in $Z_\omega$.
Denote such an interval by $J$.
This list is independent of $Q$.
For fixed $Q,\omega,\beta$ the pairing between $I$ and $J$ is one-to-one on its domain, with unpaired elements allowed.
Suppose each actual $y$ occurs over all $\beta$ in at most $A_1$ sets $I$, and each actual $t$ occurs over all $\beta$ for the corresponding direction in at most $A_2$ frequency intervals.
Then the norm of the full adjoint sum of these pairings is bounded by
\begin{equation}\label{ord:pass}
 C\sqrt{L A_1 A_2}\,\sqrt{\mu_0}.
\end{equation}
Both counts are taken within the corresponding pair $M,G$.
Here and below, on each $M$ the lists for a fixed fine sector have at most $H^{O(1)}$ terms, counted with multiplicity.

Indeed, for each $\omega,\beta,J$ take the tests with the corresponding $I$ and sum over $Q$ to obtain $b_{\omega,\beta,J}$, suppressing $M,G$ in the notation.
As in \eqref{pw:fine}, apply weighted Plancherel first to the fine sectors $\gamma$ and then weighted Cauchy--Schwarz over $Q\subset M$ to obtain
\begin{align*}
 &\sum_{M,G,\omega,\beta,J,\gamma\sim\omega}
  \int\omega_M|\widetilde\chi_{m\gamma}\chi_{z_i\omega}b_{\omega,\beta,J}|^2\\
 &\hspace{1em}\lesssim
 \sum_{M,G,Q,\beta,I,\omega}\int\omega_Q^2|\chi_{z_i\omega}h_{Q,I}|^2
 \lesssim A_1\mu_0 .
\end{align*}
For the first step fix $G$ and use uniqueness on both sides of the pairing together with $\sum_{Q\subset M}\omega_Q^{-1}\lesssim_n1$ and $\omega_M\lesssim_n\omega_Q$.
For the second, use the independence of $I$ from $\omega$ and the identity $h_{Q,I}=\1_Qh_{Q,I}$.
Since the weight is squared, in \eqref{pw:weight} use $2d_0$ in place of $d_0$ and apply $(1+t^{2d_0})^2\le 2(1+t^{4d_0})$.
We estimate the gaps separately and sum against the original test masses, so the common depth $z_i$ may vary with the gap.
On the dual input side, fix $M,\gamma$.
For each $G$ only a bounded number of sectors $\omega$ occur.
For each direction the frequency intervals overlap at most $A_2$ times, since each is a union of whole intervals $(t_{j-1},t_j]$.
Distinct gaps $G$ have disjoint interiors.
Order the nonempty frequency intervals by increasing left endpoint and place each in the first group in which its interior meets no other interior.
At most $O(A_2)$ groups are needed.
The lists used below have at most $H^{O(1)}$ terms in total and all endpoints lie in $\mathcal D_m$.
Thus \eqref{sector} and $\sum_M\omega_M^{-1}\lesssim1$ give
\[
 \sum_{M,\gamma}\int\omega_M^{-1}
   \sum_{G,\omega\sim\gamma,\beta,J}|P_J F_\gamma|^2
 \lesssim L A_2\|F\|_2^2.
\]
This proves \eqref{ord:pass}.
We used the fact that each $J$ appearing in the pairing is a single interval.
This holds automatically when $J$ is formed by concatenating adjacent elementary intervals.
With this requirement one may also replace the elementary intervals associated with $Z_\omega$ by any sequence of elementary frequency intervals in $G$ with disjoint interiors and endpoints in $\cD_m$, provided the frequency list is still independent of $Q$ and satisfies the same polynomial bound.
We use precisely this form to estimate translation errors below.

\subsubsection{Rounding and endpoint errors}\label{plus:dir}

All endpoints are in $\cD_m$.
Any sequence of upward and downward roundings yields either the upward or the downward rounding of the original endpoint on the coarsest grid used.
Indeed, rounding to a finer grid cannot cross the two adjacent points of the coarser grid bracketing the initial endpoint.
Once rounding to the coarsest grid has occurred, finer grids leave the result unchanged.
We therefore need not enlarge the list repeatedly.
Each directional list has length at most $(1+b)^{C}(1+R/\tau)$, whose logarithm is $O(X)$.
For $y\in\cD_s$ in the present group, the predecessor $\sigma_\omega(y)$ still lies in $\cD_s$.
Otherwise its upward rounding would be strictly larger and still at most $y$, a contradiction.
If the predecessor is $g_-$, we can directly use $g_-\in\cD_s$.
Since the enlarged list contains the original one, the actual light interval to be smoothed can only shorten.

\txt{Rounding the translation}
For directionally light intervals use the average of right translates preceding \eqref{gain:edge}.
Fix $0<u<1/8$ and round $u w_s$ down to $w_m\Z$, denoting the result by $\delta_s$.
All indices $s$ in use satisfy $m-s\ge1000\log_2 H$.
Write $\zeta=\sigma_\omega(y)$ and count the two endpoints only when $\zeta<y$.
For $J=(\zeta,y]$ we have
\[
 \1_J-\1_{J+u w_s}=\1_{(\zeta,\zeta+u w_s]}-\1_{(y,y+u w_s]} .
\]
Keep the continuous translation $uw_s$ in the smooth radial projection and use $\delta_s$ only in the two terms on the right.
Integrate in $u$ against a smooth probability density $\varphi$ supported in $(0,1/8)$.
At any fixed radial position the rounding of each endpoint affects only an interval of parameter values of length at most $w_m/w_s$.
The error multiplier at each endpoint is therefore bounded by $Cw_m/w_s$ and supported within distance $w_s/4$ to its right.
To sum these small errors, first fix $s,D,E,F,J_0$.
Using the list of $y$-values on $Q_s$, encode the preimage of each endpoint in at most $CE$ levels.
Work separately in each gap $G$, using \eqref{lt:levels} and \eqref{intmid:pred}.
If $\zeta$ is the lower endpoint, the preimage is given by $\zeta<y<\zeta^+$, where $\zeta^+$ is the next point of the list, taken to be $g_+$ at the end.
If $\zeta$ is the upper endpoint, its preimage is a singleton or empty.
Both types of preimage are thus consecutive ranges.
Once the coding depth and the left or right position are fixed, the pairing is still one-to-one for fixed $Q_s,\omega$.
On the test side apply \eqref{pw:fine}.
On the dual input side enlarge to all endpoints in $\cD_s$, sum first over the inverse weights for $M$, and then use disjointness of the endpoint frequency bands and Plancherel.
The norm is at most $CE(w_m/w_s)$ times the square root of the corresponding test mass.
There are at most $2^{b+1}$ time nodes and $L^{O(1)}$ combinations of other indices.
Since $E\lesssim b$, $w_m/w_s\le H^{-1000}$, and $2^b=H^{o(1)}$, Cauchy--Schwarz in these indices bounds the norm of the total rounding error by $H^{-10}\sqrt{\mathcal F_V}$.
Here the test masses sum to at most $\mathcal F_V$.
The same argument gives $H^{-10}\sqrt{\mathcal E_V^{\rm in}}$ in the interior case.
Below we bound the rounded sums uniformly in $u$.

\txt{The final cell and the upper endpoint}
For fixed $d=d_D,E,F,J_0,M$, the distinct final cells removed above have disjoint interiors, since at most one window of that generation occurs in each $G$.
The upper endpoint error occurs only for $\sigma_\omega(y)<y$ and has frequency interval $(y,y+\delta_s]$.
Again fix $d,E,F,J_0$ and on each $Q_s$ first combine the tests with the same endpoint $y$.
The sector only determines whether to keep the combined test.
For fixed $\omega$ the intervals associated with distinct $y$ in the same gap are disjoint.
Thus in the proof of \eqref{ord:pass} both multiplicities are one.
We may use $Q_s$ in place of $Q_*$, since $z_i\le s$ and for each required derivative order $|\beta|$ of the angular multiplier the factor $q_{z_i}^{|\beta|}$ is at most $q_s^{|\beta|}$.
Hence the weighted bound with $\omega_{Q_s}$ remains valid.
No further encoding of the preimages of $y$ is needed.
For one generation and fixed discrete parameters this gives
\begin{equation}\label{sv:edgeup}
 \|\text{final cell term}\|_2^2+\|\text{upper endpoint term}\|_2^2\lesssim L\mu_{V,E,F,d,J_0}.
\end{equation}
\txt{Nesting of the lower endpoint errors across generations}
Now fix only $E,F,J_0$, leaving the terminal generation free. For given $M,G,\omega$ write $\zeta=\sigma_\omega(y)<y$. Since $\zeta,y\in\cD_s$, we have
\begin{equation}\label{sv:nested}
 (\zeta,\zeta+\delta_s]\subset(\zeta,y],\qquad
 \zeta+w_s\le y<\zeta^+ ,
\end{equation}
where $\zeta^+$ is the next point of the directional list, taken to be $g_+$ at the end.
Thus the error intervals for distinct $\zeta$ have disjoint interiors.
For a given $\zeta$ the error intervals shrink as $s$ increases.

Order the distinct indices $s$ of all candidate windows for this gap by nondecreasing $\delta_s$, breaking ties by index.
There are at most $b$ of them.
Starting at each $\zeta$, take initial intervals of these lengths, truncating any interval that passes $\zeta^+$ at $\zeta^+$.
This changes only lengths that cannot be selected.
For a fixed $\zeta$ write the nested intervals as initial unions of consecutive differences.
Use the common index tree to decompose each such union into maximal complete subtrees, with at most $C\log(2b)$ block lengths.
For a given length each $s$ selects at most one index block, determined solely by the rank of $s$.
We keep the indices of zero differences, so before specifying $\omega$ we may classify the tests on $Q_*$ by these index blocks.

First partition the tests by $(s,y)$.
For a fixed block length in this first decomposition, each pair $(s,y)$ is assigned to at most one index block.
The tests for a given $Q_*,G$ have pairwise disjoint supports.
Thus even when the same $y$ occurs for different $s$, the sum of squared norms after combining the tests within each block is at most the original test mass.
For a given index block the union of the differences depends only on that block and $\zeta$.
We may therefore combine equal values of $y$ within the block and order the resulting list by $y$.
All partitions and combinations so far are independent of $\omega$.
The condition for selecting $\zeta$ is precisely $\zeta<y<\zeta^+$, a consecutive range of indices.
Decompose it into maximal aligned dyadic blocks, with $O(Y_E)$ possible lengths and at most two positions for each length.
Fix both lengths and the position.
For each $Q_*,\omega$ a test block is paired with at most one frequency interval, and each frequency interval receives at most one test block from that $Q_*$.
Indeed, at a fixed first length the unions of differences from different index blocks are disjoint, distinct $\zeta$ are separated by \eqref{sv:nested}, and at a fixed second length the preimage blocks are disjoint.
All endpoints lie in $\cD_m$, and the number of frequency intervals is still polynomial.
As in the proof of \eqref{ord:pass} the norm for fixed $E,F,J_0$ is at most
\[
 C \sqrt{L\mu_{V,E,F,J_0}}\ \log(2b)Y_E .
\]
If the last point uses $g_+$, this is an endpoint of a cell intersected with $A$ and hence also lies in $\cD_m$.

If there are at most $B$ candidate windows and the number of endpoints on $Q_*$ is at most $e^{Y}$, the same reasoning gives
\begin{equation}\label{sv:edgelo}
 \|\text{lower endpoint term}\|_2\lesssim \sqrt{L\mu_0}\,(1+\log B)Y\qquad(Y\ge1).
\end{equation}
\subsubsection{A common directional list and sharp projections in the interior case}\label{int:dir}

In this case first take $X=X_0$ and $R=\exp X_0$, and decompose the entire interval $I_D$ directly.

\txt{Working on the full predecessor interval}
Fix $V,M,E$ and the interval $A$ with left endpoint $p_r$.
By Section~\ref{intmid:sec} all candidates $D$ contain $\kappa(p_r)$.
They form a chain of length at most $b$.
For a given $D$ we necessarily have $C_D=B_{a_D}(p_r)$.
Each candidate lies in some original left subtree $P_L$.
They must therefore all lie in a single interval from the end of Section~\ref{sv:sec}, denoted by $L_i$, and use the same $z_i$ and sector system.
Omit intervals $A$ without candidates.
On each $M$ the number of intervals $A$ with candidates is $H^{O(1)}$, since each such interval contains a label from $L_m(M)$, namely $z$.

Remove the final cell $(y,v_D]$, where $y=v_D-w_s,\ s=s_D$, so $y\ge p_r$.
On each common sector $\omega$ and for every candidate window, use the directional mass for its own generation and parity.
Select heavy cells in $3C_D$ and add neighbors by the rule at the beginning of this section.
Collect their right endpoints lying in $A$ together with the common starting point $p_r$.
Round upward at all candidate depths $s_D$ and retain the points in $A$.
Let $\sigma_\omega$ be the predecessor function for the resulting directional list.
Since $y\in\cD_s\cap A$, its predecessor also lies in $\cD_s$ by closure under upward rounding.
When $y>p_r$ the two intervals to estimate are exactly
\begin{equation}\label{int:parts}
 (p_r,\sigma_\omega(y)],\qquad(\sigma_\omega(y),y] .
\end{equation}
For fixed $\omega$ the directional list has length at most $C(1+b)^2(1+R/\tau)$.
Within $Q_*=Q_{z_i}$ the total number of values of $y$ contributed by the windows is at most $b\exp(CE)$.
The union over all $Q_*$ and $\omega$ still satisfies the polynomial bound of Section~\ref{ord:sub}, since the lower mass bound underlying each relevant heavy cell is still $H^{-K_n-2}$.
In the interior case each entry is selected at most once per point, so tests combined in the same list have disjoint supports.

Denote the test mass in this case by $\mu^{\rm in}_{V,E}$ and put $\mathcal E_V^{\rm in}=\sum_E E\mu^{\rm in}_{V,E}$.

\txt{The final cell and the two endpoint errors from smoothing}
Average the right translates of the second interval as in Section~\ref{plus:dir}.
The estimate for rounding to $w_m\Z$ uses only $m-s\ge 1000\log_2 H$, the local list length, and $2^{b+1}=H^{o(1)}$, so it applies unchanged.
For fixed $E,d_D,M$ each $A$ has just one $D$ whenever it contributes.
Within this $A$ the distinct final cells are disjoint.
Each translated upper endpoint interval lies in the final cell.
For each $y$ we can first combine the tests and then use $\omega$ to decide whether to retain the result.
By the counts preceding \eqref{sv:edgeup}, for fixed $E,d_D$ each term has squared norm bounded by $CL$ times the test mass.
Apply Cauchy--Schwarz with weight $E$ to combine at most $b$ generations.
Since $\sum_E E^{-1}\lesssim1$, we obtain $CLb\,\mathcal E_V^{\rm in}$.

Within each $A$ the common predecessor list determines the lower endpoint.
Estimate \eqref{sv:nested} still holds with $\sup A$ as the successor of the final point.
Apply directly the two decompositions by length and preimage preceding \eqref{sv:edgelo}.
There is no group index and no $J_0$ here, so the squared norm for the lower endpoint is at most
\begin{equation}\label{int:edge}
 CL\mathcal E_V^{\rm in}\sum_E\frac{\log^2(2b)Y_E^2}{E}
 \lesssim CL\Lambda^2(b+\Lambda^2)\mathcal E_V^{\rm in}
 \lesssim CL^2\lambda\mathcal E_V^{\rm in}.
\end{equation}
All bounds are uniform in the translation parameter.

\subsubsection{Smoothed directionally light intervals in the interior case}\label{int:lightsec}

\txt{Location of the intervals}
In this case $p_r\in C_D$.
By \eqref{sv:geometry}, $p_r\in\cD_s$ and $a_D<\kappa(p_r)\le s=s_D$.
Thus for fixed $M,A$ each candidate $D$ has parent cell $C_D$ equal to $B_{a_D}(p_r)$.
There is at most one candidate window per generation, and all candidates use sectors associated with the same $L_i$.
Put $y=v_D-w_s$ and consider only $y>p_r$.
Taking the entire interval $A$ as a gap, we have the following inclusions for the actual light interval and its right translates.
\begin{equation}\label{int:inside}
 J_\omega(y)=(\sigma_\omega(y),y],\qquad
 J_\omega(y)+u w_s\subset (p_r,v_D]\subset C_D\cap A
 \quad(0\le u<1/8).
\end{equation}
Indeed, the list contains $p_r$ and $\sigma_\omega(y)\in\cD_s$.
In deciding which original cells are heavy we still use all of $3C_D$ and two neighbors on each side.
We restrict to $A$ only when entering right endpoints in the common list.
Thus in $J_\omega(y)$ each cell $B$ has right endpoint strictly greater than $\sigma_\omega(y)$ and at most $y$.
This cell must be directionally light whenever the window has a directional class.
We do not require all of $A$ to lie in $C_D$.

\txt{Cross terms}
The time separation, \eqref{gain:cone}, and \eqref{gain:width} still follow from equality of generation and parity.
Fix a directional class $k$ and a sector color.
Suppose that on the same $M$ the earlier and later small sectors meet the same fine sector, and that the earlier actual light cell $B$ and the later actual light interval meet after enlargement by a quarter of their respective cell lengths on each side.
Then the triple dilate of the later parent cell lies in $5B$.
Since $5B\subset 3C_D$ (with all intervals restricted to $[0,1)$), the neighbor rule and \eqref{int:inside} imply that every level-$s$ cell there has mass less than $\tau R^k$, contradicting the later lower bound $R^k$.
The depth set defining directional mass is unchanged, so short and long tubes can still be compared as in \eqref{dc:density}.
When we list both endpoints of the actual light intervals in the later group, the number of intervals $A$ carrying tests and the number of original right endpoints are polynomial.
Each directional list has length at most $\exp(O(X_0))$.
Every nonempty block in use determines $A$ uniquely, hence also $C_{D'}=B_{a_{D'}}(p_r)$.
Both endpoints are nondecreasing, so containment of a given block in the actual light interval amounts to two monotone inequalities.
For a left child, failure of containment of the parent restricts only the right endpoint.
For a right child it restricts only the left endpoint.
The preimage is therefore still a consecutive range.
Both uniqueness assertions and the localization argument for \eqref{gain:cross} apply.

\subsection{Refining directional lists and estimating light intervals}\label{lad:sec}

At the first level all candidate windows share the endpoints.
At each later level the additional points need only be adapted to a single window.
All the square estimates below use the common residue already chosen and the same parameters \eqref{lad:param}.

\subsubsection{Counting candidate windows in a gap and estimating the first level}\label{lad:first}

In the exterior case fix an entry $V$, a cube $M$, the parameters $F,J_0$, and the interval $A$.
The marks and gaps of Section~\ref{R:mark} are independent of $E$, so we may pool the candidates for all $E\le F$.
For a given gap $G$ take as candidates all last windows of batches that can give a nonempty remainder in $G$ under the rules of that section.
Form the full list before any directional selection, counting repeated choices of the same window only once.

\begin{lem}\label{lad:chain}

The number of candidates in any one gap $G$ is at most
\[
 B_F=\min\{b,\lceil 20(1+\lambda F^2)\rceil\}.
\]
\end{lem}

\begin{proof}

In $G$ fix a nondyadic point $\xi$.
By \eqref{R:path} all candidates lie on one chain leading to $t_G$, so there are at most $b$ of them.
For any candidate $D$ and any selection witnessing it we have $G\subset C_D\cap A$, whence
\[
 C_D=B_{a_D}(\xi),\quad
 c=\max(\inf A,\lfloor\xi\rfloor_l),
\quad \nu(t)=n(B_t(\xi)\cap A),
\]
\[
 J_0\lambda F\le\log\nu(a_D)<(J_0+1)\lambda F .
\]
In particular, $c$ is constant along the chain.
By \eqref{intmid:pred} and closure of the ancestor list under upward rounding, $p_r=\pi_r(\inf C_D)\in\cD_{a_D}$.
Indeed, rounding up to $\cD_{a_D}$ still gives a value at most $\inf C_D$, so maximality of the predecessor leaves it unchanged.
Hence $\kappa(c)\le a_D$.

Count first the candidates whose distance to $\mathcal A_U(c)$ is at most $2F$.
If $\kappa(c)\notin U$, the reference path consists only of $U$.
Otherwise no candidate contains $\kappa(c)$, so each occurs only after the chain leading to $t_G$ separates from the reference path.
There are at most $2F+1$ such candidates.
If the first batch starts with the first nonempty window of the full list, then by the definition of $\Delta$ and the triangle inequality, its last window $D$ has distance at most $\Delta<2F$ from the reference path.
If the batch immediately follows the interior window $D'$ set aside earlier, then $c=p_r$ and $\kappa(c)\in D'$, and we have $\operatorname{dist}_U(D',D)=\Delta<2F$.
This case is therefore also counted.

For each remaining candidate $D$ there must be a preceding halving window $D'$ with $\operatorname{dist}_U(D',D)<2F$.
Suppose $D_1,D_2$ are two remaining candidates with $d_{D_2}-d_{D_1}>2F$.
Since $D_1$ is an ancestor of $D_2$, the halving window for $D_2$, denoted by $D'_2$, must lie inside $D_1$.
Hence
\[
 a_{D_1}\le a_{D'_2}<s_{D'_2}\le a_{D_2}.
\]
The label witnessing $D_2$ and the point $\xi$ have the same downward roundings through depth $a_{D_2}$, so the halving for that selection gives
\[
 \nu(a_{D_2})\le\nu(s_{D'_2})<\tfrac12\nu(a_{D'_2})
 \le\tfrac12\nu(a_{D_1}).
\]
Here we count all original labels in each cell.
The two windows may be witnessed by different labels, but the common point $\xi$ in the gap makes every term a value of the same nonincreasing function.
At each stage take the shallowest uncounted candidate and count it together with those at most $2F$ generations below it.
The logarithmic count at the successive starting points drops by at least $\log 2$, so there are at most $1+\lambda F/\log 2$ stages.
Each counts at most $2F+1$ windows.
Adding the first group proves the lemma.

\end{proof}

\txt{The two lists at the first level}
Put $r_F=1+\log B_F$ and $Y'_{E,F}=E+r_F$.
Construct the first common directional list as in Section~\ref{R:out} with $X=X_0=C_0\Lambda$ and denote its predecessor function by $\sigma_0$.
In detail, determine the directionally heavy cells for each candidate using its own generation and parity.
For all candidates in the same $G$ pool the right endpoints of the heavy cells, add $g_-$, round both ways at each candidate depth, and retain only points in $G$ and the endpoint $g_-$.
For each direction the list has length at most $C(1+B_F)^2(1+e^{X_0}/\tau)\le \exp(C'X_0)$.
The union over all directions still has size $H^{O(1)}$, by the argument in Section~\ref{ord:sub} with threshold $H^{-K_n-2}$.
On $Q_*$ separate the tests by $E$.
Count for each window using \eqref{lt:levels} and \eqref{intmid:pred} and sum over candidate windows.
The number of distinct values of $y=v_D-w_s$ is at most $B_F\exp(CE)\le \exp(C'Y'_{E,F})$.
Tests in the same gap still have disjoint supports, since terminal windows at a point are disjoint in time whereas different candidates are nested in time.

Again denote the test mass for the corresponding selections by $\mu_{V,E,F,J_0}$.
For the first sharp interval $(g_-,\sigma_0(y)]$ the two index decompositions in \eqref{gain:heavy} bound the squared norm by $CL X_0^2(Y'_{E,F})^2\mu_{V,E,F,J_0}$.
Only when $\sigma_0(y)<y$ do we apply a common average of right translates to $(\sigma_0(y),y]$.
As in the argument preceding \eqref{sv:edgeup} use $\delta_s=w_m\lfloor u w_s/w_m\rfloor$ to compute the two translation errors.
We absorb the rounding error as before using $2^{b+1}=H^{o(1)}$ and $m-s\ge1000\log_2 H$.
For the lower endpoint use \eqref{sv:nested}.
The error intervals of distinct predecessors have disjoint interiors, and after any one predecessor there are at most $B_F$ lengths to order.
The two decompositions preceding \eqref{sv:edgelo} therefore have $O(r_F)$ and $O(Y'_{E,F})$ possible block lengths, respectively.
The squared norm for the lower endpoint is at most $CL r_F^2(Y'_{E,F})^2\mu_{V,E,F,J_0}$.

Use $\sum_{E,F,J_0} F\mu_{V,E,F,J_0}\le\mathcal F_V$ and apply Cauchy--Schwarz with weight $F$.
Write $F=2^j$.
By Lemma~\ref{lad:chain} we have $r_F\lesssim 1+\log(2\lambda)+j\lesssim\Lambda$.
Since also $\sum_{E\le F}E^2\lesssim F^2$, we obtain
\[
 \sum_{E\le F\lesssim L/\lambda}\frac{(Y'_{E,F})^2}{F^2}
 \lesssim \Lambda+\sum_{j\ge0}(j+1)4^{-j}\big(1+\log(2\lambda)+j\big)^2
 \lesssim \Lambda ,
\]
For the full entry the first sharp interval and the lower endpoint error each have squared norm at most
\begin{equation}\label{lad:heavy}
 C\frac{L^2\Lambda^2}{\lambda}
    \sum_{E\le F\lesssim L/\lambda}\frac{(Y'_{E,F})^2}{F^2}\,\mathcal F_V
 \lesssim L^2\lambda\mathcal F_V .
\end{equation}
Here we used $\lambda=\Lambda^{3/2}$.

\txt{Combining the final cells and upper endpoint errors by candidate index}
Fix $F,J_0$.
Within each $M,G$ order the candidates by increasing generation and number them consecutively starting at one.
First fix the index.
Each gap then uses at most one window, and the distinct final cells $(y,v_D]$ have disjoint interiors.
We may combine all $E\le F$ since the gap, the candidate index, and the first common list are independent of $E$.
First combine tests corresponding to the same final cell.
For the upper endpoint error, then use $\omega$ to decide whether $\sigma_0(y)<y$.
Each retained interval $(y,y+\delta_s]$ still lies in the corresponding final cell.
By the proof preceding \eqref{sv:edgeup}, for each of the two terms we need only one application of \eqref{ord:pass} with both multiplicities one.
The depth $s$ may vary with $G$ because each gap uses only its own $Q_*$ and sector system, and the frequency intervals used on a fine sector of $M$ have disjoint interiors across gaps.
For each index the squared norm is thus bounded by $CL$ times the test mass for that index.

Apply Cauchy--Schwarz first over at most $B_F$ indices and then with weight $F$.
By Lemma~\ref{lad:chain} the contributions of the final cells and the upper endpoint errors for the whole entry each have squared norm at most
\begin{equation}\label{lad:edges}
 C\frac{L^2}{\lambda}
   \sum_{F\lesssim L/\lambda}\frac{B_F}{F^2}\,\mathcal F_V
 \lesssim L^2\Lambda\,\mathcal F_V
 \lesssim L^2\lambda\,\mathcal F_V .
\end{equation}
The bounds are uniform in $u$ and hence apply to the average of translates.

\subsubsection{Successive increments and the last light interval in the exterior case}\label{ll:sec}

Fix $V,E,F,d=d_D$, a time parity class, and a sector color.
Combine all $J_0$.
Consider only exterior batches with a remainder in the last window as in Section~\ref{R:out}.
Denote by $z(D)$ the common sector depth assigned in Section~\ref{sv:sec} to $D$, and write $a=a_D,s=s_D,C=C_D$.
Once $M,C$ are fixed, \eqref{intmid:pred} and \eqref{R:color} determine $A,J_0$.
In particular, for fixed $C$ we can count all gaps $G$ together.

\txt{A common list followed by separate refinements}
Take $X_0=C_0\Lambda$, $X_i=2^iX_0$, and $R_i=\exp X_i$, and let $I_E$ be the least nonnegative integer such that $X_{I_E}\ge E$.
Since $E\lesssim b=o(L)$, we have $X_{I_E}\le\max(X_0,2E)\le L/2$.
Thus the union bound of Section~\ref{ord:sub} applies at every refinement.
Take $\tau=L^{-C_5}$ as before.
The depth set for the directional mass still consists of both endpoint indices of every window of the fixed generation and parity.
Given $D,M,C,\omega$ let $N_C^*=N_*^{[3]}(M,\Theta_\omega;C)$.
When $N_C^*\ge H^{-K_n}$, for $0\le i\le I_E$ set
\[
 k_i=\left\lfloor\frac{\log N_C^*}{X_i}\right\rfloor .
\]
At refinement~$i$ declare heavy every level-$s$ cell $B$ in $3C$ satisfying $N_*(M,\Theta_\omega;B)\ge \tau R_i^{k_i}$, together with its two neighbors on either side.
Denote their right endpoints by $\mathcal T_i(D,M,C,\omega)$.
By superadditivity and $N_C^*<R_i^{k_i+1}$ we have
\begin{equation}\label{ll:new}
 \#\mathcal T_i(D,M,C,\omega)\le 5R_i/\tau\le\exp(C'X_i).
\end{equation}
If $N_C^*<H^{-K_n}$, each $\mathcal T_i$ is empty and no class is assigned.
The common list may still contain points from other windows, but only the last increment can be nonempty in this window.

Denote by $\mathcal P_0(G,\omega)$ the common list constructed in Section~\ref{lad:first} with $X_0$.
It contains $g_-$, the points obtained by rounding in both directions, and the set $\mathcal T_0(D,M,C,\omega)\cap G$ for this window.
For each window separately define recursively
\[
 \mathcal P_i(G,\omega)=\mathcal P_{i-1}(G,\omega)
              \cup\big(\mathcal T_i(D,M,C,\omega)\cap G\big),\qquad
 1\le i\le I_E .
\]
We suppress the dependence of the lists on $D,M,C$.
Set $\sigma_i(y)=\max\{\xi\in\mathcal P_i(G,\omega):\xi\le y\}$ and put $\sigma_{I_E+1}(y)=y$.
All the functions $\sigma_i$ are nondecreasing and fix $g_-$.
Since $\sigma_0(y)\in\cD_s$ and each added point already lies on $\cD_s$, whenever $y=v_D-w_s\ge g_-$ all values $\sigma_i(y)$ belong to $\cD_s$.
After removing the final cell we have the disjoint decomposition
\begin{equation}\label{ll:part}
 (g_-,y]=(g_-,\sigma_0(y)]\ \dot\cup\
 \mathop{\dot{\bigcup}}_{i=1}^{I_E+1} J_i(y),\qquad
 J_i(y)=(\sigma_{i-1}(y),\sigma_i(y)] .
\end{equation}
Here $\dot{\bigcup}$ denotes disjoint union.
Each $J_i(y)$ lies in $(\sigma_{i-1}(y),y]$.
Thus, whenever a class is assigned, each level-$s$ cell in it is light at refinement~$i-1$.
Using the same translation $w_s u$ for all increments and then averaging gives $\sum_i m_{s,J_i(y)}=m_{s,(\sigma_0(y),y]}$.
We therefore need only the original two endpoint errors and only when $\sigma_0(y)<y$.

\txt{The estimate for one window}
Let $A_D^2$ denote the test mass for this window, with no multiplicity for directions or increments.
When a class is assigned, the inequalities $H^{-K_n}\le N_C^*\le H^{A_*}$ and $X_j\le L/2$ give
\[
 H^{-K_n-1}\le e^{-X_j}N_C^*<R_j^{k_j}\le H^{A_*},\qquad
 \#\{k_j\}\lesssim_{n,D_1} L/X_j .
\]
Here and below take $H$ sufficiently large. The class index may be negative. For $1\le i\le I_E+1$ put
\[
 Z_i=\begin{cases}X_i,&i\le I_E,\\ E,&i=I_E+1.\end{cases}
 \qquad Z_i\le 2X_{i-1}.
\]
Let $P_{D,i,k}$ denote the adjoint sum for $m_{s,J_i(y)}$ at refinement $i-1$ in directional class $k=k_{i-1}$, with angular multiplier $\chi_{s\theta}\chi_{z(D)\omega}$.
Then
\begin{equation}\label{ll:diag}
 \sum_k\|P_{D,i,k}\|_2^2\lesssim E^2 Z_i A_D^2 .
\end{equation}
Fix $Q_s,C$.
In each gap order the actual values $y>g_-$ and adjoin $g_-$ on the left.
When $y=g_-$ all smooth increments vanish, so we may omit this case at the outset.
Decompose each prefix into aligned dyadic blocks.
By \eqref{lt:levels} and \eqref{intmid:pred} there are only $O(E)$ block lengths.
Before selecting the sector and the class, combine all tests using a given index block.
At a fixed length each prefix uses at most one block, so the sum of the squared norms of the tests for that length is at most $A_D^2$.
Retain the corresponding $y$ even when an increment is empty in a given direction, keeping the ordering independent of direction.
For the block representing $(a',b']$ use
\begin{equation}\label{ll:diff}
 \1_{(\sigma_i(a'),\sigma_i(b')]}
     -\1_{(\sigma_{i-1}(a'),\sigma_{i-1}(b')]} .
\end{equation}
Summing over a prefix gives exactly $\1_{J_i(y)}$. For a fixed block length the positive terms have disjoint interiors, as do the negative terms.

The key to the count is to discard first those blocks on which the two terms of \eqref{ll:diff} coincide.
Fix a level-$s$ sector $\theta$ and a color.
There is at most one $\omega$.
If $i\le I_E$ and any block remains in a gap, some block endpoint $v'$ satisfies $\sigma_i(v')>\sigma_{i-1}(v')$.
Then $\sigma_i(v')$ must belong to $\mathcal T_i(D,M,C,\omega)\cap G$ and strictly exceed $g_-$.
Since the gaps have disjoint interiors, \eqref{ll:new} bounds the number of such gaps by $\exp(C'X_i)$.
On the other hand, within each gap we have
\[
 \#\mathcal P_i(G,\omega)\le\exp(C'X_0)+
       \sum_{j=1}^i 5R_j/\tau \le \exp(C''X_i).
\]
The first term uses the length of the common list.
No other candidate windows enter the subsequent terms.
Each nonempty image interval has its right endpoint in this list, and two nonempty image intervals of the same sign cannot have the same right endpoint.
Thus, after combining all gaps for fixed $Q_s,C$, each term still involves at most $\exp(C'''X_i)$ nonempty image intervals.
Discarding an entire block here simply sets the corresponding angular multiplier to zero and leaves the previously combined test unchanged.
For $i=I_E+1$ use \eqref{lt:levels} and \eqref{intmid:pred} directly for the same $Q_s,C$ to count the actual values of $y$ over all gaps.
There are at most $\exp(C'E)$ blocks of each length.

For each term we may therefore use \eqref{sector} with $\mathcal W(\lceil\exp(C' Z_i)\rceil)\lesssim\sqrt{Z_i}$.
More explicitly, take an independent dual input for each class.
Within a level-$s$ sector first restrict to the frequency band obtained by enlarging $C$ by $w_s/4$ on either side.
The translation is less than $w_s/8$ and these bands overlap a bounded number of times for fixed $a$.
For each translation the endpoints lie on a common translated grid.
Sum the inverse weights of $Q_s$ and take square sums over parent cells, sectors, and classes.
On the test side we still have \eqref{pw:weight}, since the preimage blocks of a given length are disjoint and the derivatives of the product of the angular multipliers are controlled at the scale of level~$s$.
For fixed $Q_s,C$ and a small sector $\theta$, the color allows at most one $\omega$, and that $\omega$ has at most one class $k$.
Thus the test-side square sum incurs no factor for the number of classes.
The triangle inequality over $O(E)$ block lengths proves \eqref{ll:diag}.

\txt{The last increment when no class is assigned}
If $N_C^*<H^{-K_n}$, this window contributes no new points.
Thus $J_1(y),\dots,J_{I_E}(y)$ are all empty, and only $J_{I_E+1}(y)=(\sigma_0(y),y]$ can be nonempty.
Points in the common list contributed by other windows are retained.
Denote this part of the smoothed sum by $P_D^{\rm low}$.
Given $D,\theta$ and the sector color, any intersecting common cap $\omega$ is unique and $v_\theta\in\Theta_\omega$.
For fixed parent cell $C$ all the cubes $Q_s$ used here lie in
\[
 Z_{C,\theta}=\bigcup\{M:n_C(M)\ge1,\quad
          N_*^{[3]}(M,\Theta_\omega;C)<H^{-K_n}\},
\]
since $z\in L_m(M)\cap C$.
In each of the two terms of \eqref{ll:diff} fix a block length.
Let $V_{C,\theta}$ denote the supremum of the square function of smooth increments on the corresponding frequency band in \eqref{ndj:small}.
For fixed $Q_s,C,\theta$ the intervals in each term have disjoint interiors, so the integral on the dual input side is bounded by
\[
 \int V_{C,\theta}^2\sum_{Q_s\subset Z_{C,\theta}}\omega_{Q_s}^{-1}
 \lesssim (H^{-180}+H^{-100})\|V_{C,\theta}\|_2^2 .
\]
For the first term apply \eqref{ndj:small} to control the closed neighborhood of $Z_{C,\theta}$ of radius $2\cdot 2^{\lfloor m/2\rfloor}$.
For the second use the tail bound for the inverse weights outside this neighborhood.
Take square sums over parent cells and small sectors using \eqref{sector} and \eqref{pw:weight}, then combine the $O(E)$ block lengths to obtain
\[
 \|P_D^{\rm low}\|_2\lesssim H^{-50}E\sqrt L\,A_D,\qquad
 \sum_D\|P_D^{\rm low}\|_2\lesssim H^{-8}\Big(\sum_D A_D^2\Big)^{1/2}.
\]
The last step only uses the bound of $H$ on the number of windows and $E\lesssim b$. No separation property of light cells is needed for this contribution.

\txt{Cross terms for two monotone endpoints}
Fix $i,k$.
Split a consecutive family of time windows into an earlier and a later group $\mathcal U,\mathcal V$.
Write $P_{\mathcal U}=\sum_{D\in\mathcal U}P_{D,i,k}$ and $A_{\mathcal U}^2=\sum_{D\in\mathcal U}A_D^2$, with analogous definitions for the later group.
Then
\begin{equation}\label{ll:cross}
 |\langle P_{\mathcal U},P_{\mathcal V}\rangle|
 \lesssim L^{-15}(\|P_{\mathcal U}\|_2+A_{\mathcal U})A_{\mathcal V}.
\end{equation}
To justify the use of \eqref{gain:cross}, treat the two terms of \eqref{ll:diff} separately by \eqref{pw:pass2} and combine them cell by cell at level~$s$.
This gives \eqref{gain:cells} with right-hand side $CE^2 L A_D^2$.
For each term of \eqref{ll:diff} apply the inner tail bound \eqref{nd:innertail}.
The modulation is fixed in each direction, and taking neighbors on the same side preserves disjointness within each family.
Thus the truncated kernel error estimate \eqref{dc:tail} is unchanged.
In the cellwise identity following \eqref{gain:cells} replace the identity map and $\sigma_\omega$ by $\sigma_i$ and $\sigma_{i-1}$, respectively.
Both fix $g_-$.
Hence after subtraction on a given cell the support of the test is still determined by the actual condition $B\subset J_i(y)$.

Since $s-a\ge1000\log_2 H$, the dilate $5B$ restricted to $[0,1)$ lies in $3C$.
Every level-$s$ cell in this dilate has mass less than $\tau R_{i-1}^k$.
Otherwise the neighbor rule would put the right endpoint of $B$ in the predecessor list, yet that endpoint lies in $(\sigma_{i-1}(y),y]\subset G$, contradicting the definition of the predecessor.
Now fix a common cube $M$ and a fine sector $\gamma$.
Compare only earlier and later terms of the same color whose respective small sectors both meet $\gamma$.
Denote their depths by $s<t$, their common caps by $\omega,\omega'$, and the later parent cell by $C'$.
If the earlier cell $B$ meets the later actual interval after the respective enlargements by $w_s/4,w_t/4$, then $|C'|/w_s\le H^{-1000}$ implies $3C'\subset5B$.
The centers of the small sectors have distances from $v_\gamma$ at most $4c/q_s,4c/q_t$, respectively, so \eqref{gain:cone} gives $\Theta_{\omega'}\subset\Theta_\omega$.
The directional masses for a fixed generation and parity use the same depth set.
By superadditivity,
\[
 R_{i-1}^k
 \le N_*^{[3]}(M,\Theta_{\omega'};C')
 \le \sum_{\substack{G'\subset 5B\\|G'|=|B|}}N_*(M,\Theta_\omega;G')
 <5\tau R_{i-1}^k .
\]
This is impossible since $5\tau<1$.
For different cubes choose the earlier actual light cell and the later parent cell satisfying the class lower bound as in \eqref{dc:density}.
In the definitions of $X$ and $Y_t^0$ require that the small sector meet the corresponding common cap of the given color.
Even the preceding distance condition alone on the small sector centers relative to $v_\gamma$ suffices for \eqref{gain:cone}.
If the later window is $D'$, then for $r\le H^{20}2^t$ we have
\[
 r\operatorname{diam}(\Theta_{\omega'}\cup\{v_\gamma\})
 \lesssim H^{20}2^t/q_{z(D')}\lesssim H^{-480}2^{\lfloor m/2\rfloor}.
\]
Hence the transverse displacements from recentering the long tubes and changing the direction of the short tubes are still admissible.
Each refinement changes only the mass threshold and adds no depth to the directional mass.
By \eqref{dc:len} the short tubes for the later window can arise only from cells of depth less than $t$.
There are no preassigned depths in $(a_{D'},t)$, so we still use at most three parent cells in $3C'$.
Taking $a_k=R_{i-1}^k\ge H^{-K_n-1}$ in the proof of \eqref{dc:density} therefore gives the same density bound.

For the later group form the lists from the actual intervals $J_i(y)$.
For fixed later cube, depth, and sector the total length of the lists is still $H^{O(1)}$, since we add at most $\exp(O(\Lambda+b))$ points per gap and both the number of original test endpoints and the number of gaps are polynomial.
Decompose the actual intervals into maximal aligned blocks and fix a length and a left or right child position.
The condition for a block $(l',r']$ to be contained in the interval is
\[
 \sigma_{i-1}(y)\le l',\qquad \sigma_i(y)\ge r'.
\]
For a left child require also that $\sigma_i(y)$ be less than the right endpoint of the parent.
For a right child require that $\sigma_{i-1}(y)$ exceed the left endpoint of the parent.
A parent containing a dummy index automatically fails containment.
By monotonicity of both endpoints these conditions still give a consecutive range in the original $y$ list, possibly empty.
Each nonempty block lies in just one parent cell and one gap.
Decompose the preimage range in turn into maximal aligned blocks.
Fix the lengths and child positions in both decompositions.
The preimage decomposition uses, on $Q_s$, the full list of $y$ for the given gap.
Direction and class only determine which blocks to select.
Each frequency block corresponds to at most one preimage block on a spatial cube.
Conversely, take any $y$ in the preimage block.
Its actual interval selects at most one frequency block of the specified length and child position.
Both uniqueness properties at the end of the proof of \eqref{gain:cross} persist and the tests combined in advance are independent of direction.
With both lengths and positions fixed, frequency blocks within the same window have disjoint interiors.
Separation of blocks in distinct windows follows from the exclusion property for actual light cells.
Hence \eqref{dc:sel} applies.
The two decompositions give at most $O(LE)$ pairs of lengths, which are still absorbed by the factor $L^{-100}$.
This proves \eqref{ll:cross}.

\txt{Combining all increments}
Write $\mu_{V,E,F,d}=\sum_D A_D^2$ and let $P_{V,E,F,d,i}$ denote the full sum for this increment, including the low-mass terms.
Apply \eqref{ll:cross} and then the binary merging argument of Section~\ref{dc:sec}.
The norm for each class is at most $(\sum_D\|P_{D,i,k}\|_2^2)^{1/2}+CL^{-6}\sqrt{\mu_{V,E,F,d}}$.
By Cauchy--Schwarz over $O(L/X_{i-1})$ classes and \eqref{ll:diag},
\begin{equation}\label{ll:one}
 \|P_{V,E,F,d,i}\|_2^2
 \lesssim L E^2\frac{Z_i}{X_{i-1}}\,\mu_{V,E,F,d}
 \lesssim L E^2\mu_{V,E,F,d}.
\end{equation}
For each $E$ there are at most $O(\Lambda)$ increments.
First use the triangle inequality and then combine the estimates with weight $F$, denoting the full exterior smoothed sum by $P_{V,\mathrm{out}}$.
Each last window contributes its test mass only once.
For each parity class we have $\sum_{E,F,d}F\mu_{V,E,F,d}\le\mathcal F_V$.
For fixed $E$ the generations used by all $F$ belong to the same residue class together with the forced stopping generation (all generations are allowed when $E<D_0$).
Their union therefore has cardinality at most $Cb\min(1,D_0/E)$.
Before applying Cauchy--Schwarz in $F$ we have already combined all $J_0$, so no factor counting $J_0$ is needed here.
Using \eqref{lt:levels} and the dyadic sum $\sum_{F\ge E}F^{-1}\lesssim E^{-1}$, and combining the bounded number of colors and parity classes, gives
\begin{align}
 \|P_{V,\mathrm{out}}\|_2^2
 &\lesssim b L\Lambda^2\sum_E
     \min(1,D_0/E)\sum_{F\ge E}\frac{E^2}{F}\,\mathcal F_V
 \notag\\
 &\lesssim b L D_0\Lambda^3\,\mathcal F_V .
 \label{ll:sum}
\end{align}
\subsubsection{From the predecessor to the right endpoint in the interior case}\label{lad:inner}

Here we consider only nonempty terminal windows with $p_r>\inf C_D$ and estimate $(p_r,v_D]$ directly.
Write $\mu^{\rm in}_{V,E,d}$ for the test mass of level $E$ and generation $d=d_D$, let $\mu^{\rm in}_{V,E}=\sum_d\mu^{\rm in}_{V,E,d}$, and set $\mathcal E_V^{\rm in}=\sum_E E\mu^{\rm in}_{V,E}$.
By \eqref{lt:budget} we have $\sum_V\mathcal E_V^{\rm in}\lesssim L\|h\|_2^2$.
Take $X_0=C_0\Lambda$ and $Y_E=E+\Lambda$, again with $\tau=L^{-C_5}$.

\txt{A common list on the full predecessor interval}
Given $V,M,E,A$, proceed as in Section~\ref{int:dir} with $R_0=\exp X_0$ to construct a common list $\mathcal P_0(A,\omega)$ with predecessor function $\sigma_0$.
All candidate windows contain $\kappa(p_r)$, with at most one per generation.
They share the same sector system and have parent cells $B_{a_D}(p_r)$.
After removing the final cell we have $y=v_D-w_s\ge p_r$, and closure under upward rounding gives $\sigma_0(p_r)=p_r$ and $\sigma_0(y)\in\cD_s$.
The list has length at most $C(1+b)^2(1+R_0/\tau)\le\exp(CX_0)$.
By \eqref{lt:levels}, in each $Q_*$ there are at most $b\exp(CE)\le\exp(CY_E)$ values of $y$.
At each point there is at most one interior window for this entry.

For $(p_r,\sigma_0(y)]$ apply \eqref{gain:heavy} with $A$ in place of a gap.
On $Q_*$ first list the values of $y$ and then decompose the image intervals in the common directional list.
The two decompositions involve $O(Y_E)$ and $O(X_0)$ lengths, respectively.
The distinct intervals $A$ have disjoint interiors, so for fixed $E$ the squared norm is at most $CL X_0^2Y_E^2\mu^{\rm in}_{V,E}$.
Average the common right translates of $(\sigma_0(y),y]$.
For the lower endpoint error use \eqref{int:edge}, retaining only the case $\sigma_0(y)<y$.
Combining the estimates for each term separately with weight $E$, we bound the sum of the two squared norms by
\[
 CL\Lambda^2\mathcal E_V^{\rm in}\sum_E Y_E^2/E
 \lesssim L\Lambda^2(b+\Lambda^2)\mathcal E_V^{\rm in}.
\]
Here for dyadic $1\le E\lesssim b$ we used $Y_E^2/E\le 2E+2\Lambda^2/E$.
For the final cell and upper endpoint estimates of Section~\ref{int:dir}, once $E,d,M$ are fixed each $A$ uses at most one window.
Together these terms cost at most $CLb\,\mathcal E_V^{\rm in}$ in squared norm.
Rounding occurs only once at the two endpoints of the original interval, so we can still absorb $2^{b+1}=H^{o(1)}$.

\txt{Adding points to the directional list within the current parent cell}
Let $X_i=2^iX_0$, $R_i=\exp X_i$, and take the largest $I$ with $X_I\le L/2$.
For sufficiently large $L$ we have $L/4<X_I\le L/2$.
Fix the current window and parameters $D,M,C=C_D,\omega$.
Following Section~\ref{ll:sec}, when $N_C^*\ge H^{-K_n}$ take $k_i=\lfloor\log N_C^*/X_i\rfloor$.
For $0\le i\le I$ use the cells in $3C$ of mass at least $\tau R_i^{k_i}$ at level~$s$ and their two neighbors on each side to obtain $\mathcal T_i(D,M,C,\omega)$.
For low mass take the empty list as before.
At every level \eqref{ll:new} holds and, whenever a class is assigned, $R_i^{k_i}> N_C^*e^{-X_i}\ge H^{-K_n-1}$.
For a given $A$ start with the common list and add points according to
\[
 \mathcal P_i(A,\omega)=\mathcal P_{i-1}(A,\omega)
   \cup\big(\mathcal T_i(D,M,C,\omega)\cap A\big),
 \qquad 1\le i\le I .
\]
We do not pool the new points over other candidates.
Denote the predecessor functions by $\sigma_i$ and finally set $\sigma_{I+1}(y)=y$.
These functions are nondecreasing and fix $p_r$.
For every value $y$ in the current window, all $\sigma_i(y)$ lie in $\cD_s$.
Thus the intervals $J_i(y)=(\sigma_{i-1}(y),\sigma_i(y)]$, $1\le i\le I+1$, partition $(\sigma_0(y),y]$ disjointly.
When a class is assigned, each nonempty increment consists of cells that are light at refinement~$i-1$.
With no class only the last increment can be nonempty.
We estimate it separately by counting line segments.
Using the same translation for all increments recovers the original smoothed interval upon summation and averaging.
By \eqref{int:inside} both the increments and their translates lie in $C\cap A$.

\txt{Counting image intervals across predecessor intervals}
Fix $V,E,d$, a time parity class, and a sector color.
Set $Z_i=X_i$ for $1\le i\le I$ and put $Z_{I+1}=L$, so $Z_i\le 4X_{i-1}$.
Write $P^{\rm in}_{D,i,k}$ for the adjoint sum of the $i$th smoothed increment in class $k=k_{i-1}$, and $A_D^2$ for the actual test mass of this window.
Then
\begin{equation}\label{lad:indiag}
 \sum_k\|P^{\rm in}_{D,i,k}\|_2^2\lesssim E^2 Z_i A_D^2 .
\end{equation}
Follow the proof of \eqref{ll:diag}, using each $A$ in place of $G$ and $p_r$ in place of $g_-$.
For fixed $Q_s,C,A$ the bound \eqref{lt:levels} still gives only $O(E)$ possible lengths of prefix blocks.
The key is to count across the different intervals $A$ in two cases.

\begin{itemize}

\item If $i\le I$, discard the blocks for which the two terms in \eqref{ll:diff} coincide. Each contributing interval $A$
must contain a point strictly greater than $p_r$ added by this window.
Fixing the small sector and its color fixes $\omega$, and $\mathcal T_i(D,M,C,\omega)$ is determined by the whole of $3C$ independently of $A$.
The witnessing points for different $A$ are distinct, so by \eqref{ll:new} at most $\exp(O(X_i))$ intervals $A$ occur.
Each list satisfies the same bound on its length, and nonempty image intervals of the same sign have distinct right endpoints.

\item If $i=I+1$, we no longer count locally over $A$. Indeed, $v_D$ is obtained by rounding down an original label on $M$,
and $p_r=\pi_r(v_D)$, so it determines $A$ uniquely. The total number of blocks of a fixed length is at most $H^{O(1)}=\exp(O(L))$.

\end{itemize}

Both cases yield a variation factor of $O(\sqrt{Z_i})$.
For the frequency restriction use \eqref{int:inside} and for the test-side estimate use the proof of \eqref{ll:diag}.
This gives \eqref{lad:indiag}.

\txt{Cross terms and the sum of the increments}
For fixed $i,k$ the estimate \eqref{ll:cross} remains valid.
Indeed, at refinement $i-1$ the actual increment uses only light cells.
We still test directional mass on the whole of $3C$, adding neighbors before restricting to $A$.
Thus separation on the same cube and the short-tube condition for \eqref{dc:density} follow as in Section~\ref{int:lightsec}, and the bound in \eqref{gain:cells} can still be taken to be $CE^2 L A_D^2$.
In the later group form the lists of both endpoints of the actual increments.
Any nonempty block used in a given window belongs to just one $A$ and therefore determines $C=B_{a_D}(p_r)$.
Both endpoints are nondecreasing, so the condition that the interval contain this block but not its parent still gives a consecutive preimage.
Both uniqueness properties and the localization estimate of Section~\ref{ll:sec} therefore apply.
Although $X_i$ may now reach $L/2$, the directional threshold is still at least $\tau H^{-K_n-1}$, the total number of list elements and added points is still $H^{O(1)}$, and the depth set has not grown.
For the part with no assigned class, in the proof for the last increment in Section~\ref{ll:sec} replace $G$ by $A$.
For fixed $Q_s,C,\theta$ the image intervals of the same sign in different $A$ still have disjoint interiors.
They lie in $C$ and their total number is $H^{O(1)}$.
All these $A$ share the same $Z_{C,\theta}$, so the line segment count still gives $CH^{-8}(\sum_D A_D^2)^{1/2}$ without a separate bound for the number of intervals $A$.

Merge the time windows in pairs along the binary tree and apply Cauchy--Schwarz over $O(L/X_{i-1})$ classes.
By \eqref{lad:indiag} the squared norm for fixed $E,d,i$ is at most
\[
 CL E^2(Z_i/X_{i-1})\mu^{\rm in}_{V,E,d}
 \lesssim L E^2\mu^{\rm in}_{V,E,d}.
\]
There are $O(\Lambda)$ increments.
Combine them by the triangle inequality, and then combine the levels and generations with weight $E$.
By \eqref{lt:levels} the squared norm of the sum of the smooth increments is at most
\[
 CL\Lambda^2\mathcal E_V^{\rm in}\sum_E (b/E)E
 \lesssim bL\Lambda^3\mathcal E_V^{\rm in}.
\]
For entry $V$ denote the adjoint sum over all interior intervals from $p_r$ to $v_D$ by $T_V^{\rm in}h$.
Since $b\gtrsim\Lambda^2$, adding the initial interval from the common list, the final cell, and both endpoint errors gives
\begin{equation}\label{lad:insum}
 \|T_V^{\rm in}h\|_2^2\lesssim bL\Lambda^3\mathcal E_V^{\rm in}.
\end{equation}
\subsection{Proof of Theorem~\ref*{gridtheorem}. The Euclidean finite-grid estimate}\label{lad:end}

Let $G_V$ be the actual node increment defined in Section~\ref{ord:sec}.
For a leaf use the remainder from the actual lower endpoint to $u$.
The table sums the squared norms over entries, omitting constants and the common factor $\|h\|_2^2$.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{@{}lcl@{}}
 \text{Contribution}&\text{Squared bound}&\text{Reference}\\ \hline
 \text{Multilevel cutoff, extra lower endpoints, low density}& L^4/b
      &\eqref{cl:jump},\ \eqref{pw:rare}\\
 \text{Ordinary right steps, bottom nodes and leaves}& L^3(1+\Lambda)
      &\eqref{rightmono},\ \eqref{li}\\
 \text{Exterior middle intervals}&L^3(\lambda+\Lambda)&\eqref{R:mid}\\
 \text{Exterior initial intervals and lower endpoints}& L^3\Lambda^3/\lambda &\eqref{lad:heavy}\\
 \text{Exterior final cells and upper endpoints}&L^3\Lambda&\eqref{lad:edges}\\
 \text{Interior initial intervals and edge terms}&L^2\Lambda^2(b+\Lambda^2)&
      \text{Section~\ref{lad:inner}}\\
 \text{Smoothed increments in both cases}& bL^2\Lambda^3&\eqref{ll:sum},\ \eqref{lad:insum}
\end{array}
\]}
Every term is estimated for the same $h$.
Sum the test masses over entries as in \eqref{lad:budget}, first bounding the square of the sum within each node by a constant times the sum of squares of its finitely many terms.
This gives
\begin{align*}
 &\sum_V\|G_V\|_2^2+\sum_{V\ {\rm internal}}\|G_V^{\rm L}\|_2^2\\
 &\quad\lesssim_{n,D_1}
 \left[
 \frac{L^4}b +L^3(1+\Lambda+\lambda)
 +\frac{L^3\Lambda^3}{\lambda}
 +L^2\Lambda^2(b+\Lambda^2)+bL^2\Lambda^3
 \right]\|h\|_2^2 .
\end{align*}
Since $b\asymp L/\lambda$ and $\lambda=\Lambda^{3/2}$, the first, third, and last terms are all $O(L^3\Lambda^{3/2})$.
The two parts of the fourth term are $O(L^3\Lambda^{1/2})$ and $O(L^2\Lambda^4)$, respectively.
As $\Lambda=\log(2L)$, we have $\Lambda^{5/2}\lesssim L$, so the latter is also at most $CL^3\Lambda^{3/2}$.
Thus
\begin{equation}\label{lad:all}
 \sum_V\|G_V\|_2^2+\sum_{V\ {\rm internal}}\|G_V^{\rm L}\|_2^2
 \lesssim_{n,D_1} L^3\Lambda^{3/2}\|h\|_2^2 .
\end{equation}
We now use the first term on the left of \eqref{lad:all}.
The hypotheses of Proposition~\ref{deep:rec} were verified in Section~\ref{sv:end}.
By \eqref{monoreduce} summing over the generations costs only a factor $\sqrt L$ in front of the square root of the node sum.
It follows that
\[
 \|\cP(u,h)\|_2
 \lesssim_n L\|h\|_2+\sqrt L\left(\sum_V\|G_V\|_2^2\right)^{1/2}
 \lesssim_{n,D_1}L^2\Lambda^{3/4}\|h\|_2 .
\]
By Section~\ref{secextend} restoring the tests on $F_0\setminus F'$ costs only $O(H^{-3/2})\|h_0\|_2$. Substitution into \eqref{ndreview:block} yields
\begin{equation}\label{lad:mesh}
 \|P_{v_J}^*h_0\|_2\lesssim_{n,D_1}L^2\Lambda^{3/4}\|h_0\|_2 .
\end{equation}
For each fixed $D_1>0$ this bound holds uniformly over single amplitude blocks with amplitude ratio at most $H^{D_1}$ and over all measurable selections.
Proposition~\ref{hs:strong} now gives \eqref{sharpgrid}.\hfill$\square$

\subsection{Proof of Theorem~\ref*{target}. Maximal estimates and convergence on the torus}\label{allradii}

We transfer the finite-grid estimate of Theorem~\ref{gridtheorem} from the Euclidean unit annulus to $\T^n$.
The argument is the same under $(G_n)$ for all $n\ge2$.
On each dyadic annulus we treat all the spectral radii present there simultaneously.

\txt{Frequency contraction and truncation endpoints}
For an integer $m\ge0$ write $D=2^m$ and put
\[
 f_m=(S_{2D}-S_D)f,\qquad
 U_m f=\sup_{D\le R\le 2D}|(S_R-S_D)f|,\qquad
 J=2m+4,\qquad \Delta=D2^{-J}=\frac1{16D}.
\]
In $[D,2D]$ any two distinct lattice lengths $r<r'$ satisfy $r'-r=(r'^2-r^2)/(r'+r)\ge1/(4D)=4\Delta$ because their squares are integers.
This lower bound also applies to the distance from the left endpoint $D$ to the next spectral radius.
Set
\[
 \gamma=1-\frac{\Delta}{4D},\qquad
 R_r=D+\Delta\left\lceil\frac{r-D}{\Delta}\right\rceil,\qquad
 u_r=\frac{R_r}{D}-1\in\cD_J .
\]
A single contraction decreases each length in the annulus by an amount between $\Delta/4$ and $\Delta/2$.
For any spectral radius $r\in(D,2D]$ and any $D<|k|\le 2D$ we have
\[
 \begin{aligned}
 |k|\le r&\quad\Longrightarrow\quad D+2\Delta<\gamma|k|\le R_r-\Delta/4,\\
 |k|> r&\quad\Longrightarrow\quad \gamma|k|>R_r+2\Delta .
 \end{aligned}
\]
We used $0\le R_r-r<\Delta$.
In particular, in the second line $\gamma|k|-R_r\ge4\Delta-\Delta/2-(R_r-r)>2\Delta$.
The first line includes the case $|k|=r$, so all lattice points on a given sphere always lie on the same side of the cutoff.

\txt{Localization and comparison of norms}
Choose a nonzero Schwartz function $\phi$ with $\supp\wh\phi\subset B(0,1)$. Extend $U\in L^2(\T^n)$ periodically. For $a>2$ we have
\begin{equation}\label{winid}
 \|\phi(\cdot/a)U\|_{L^2(\R^n)}^2
       =a^n\|\phi\|_{L^2(\R^n)}^2\|U\|_{L^2(\T^n)}^2 .
\end{equation}
Indeed, the Fourier transform of $|\phi(\cdot/a)|^2$ is supported in the ball of radius $2/a<1$.
Thus all nonconstant Fourier coefficients of its periodization vanish and the constant term is $a^n\|\phi\|_2^2$.
Splitting the left-hand integral into unit cubes therefore reduces it to the integral of this constant times $|U|^2$ over a fundamental domain.
The identity also applies to the maximum of finitely many absolute values of partial sums used below.

Put $T=16D/\Delta$ and $F(x)=\phi(x/T) f_m(\gamma x/D)$.
Each frequency packet is centered at $\gamma k/D$ and has radius at most $1/T=\Delta/(16D)$.
The separation estimates above give, simultaneously for all the spectral radii,
\[
 P_{u_r}F(x)=\phi(x/T)[(S_r-S_D)f](\gamma x/D) .
\]
Write $\mathcal R_m=\{|k|:k\in\Z^n,\ D<|k|\le2D\}$.
The increment vanishes before the first jump, and thereafter the sum changes only at radii in $\mathcal R_m$.
Hence
\[
 |\phi(x/T)|\,U_m f(\gamma x/D)
 =\max_{r\in\mathcal R_m}|P_{u_r}F(x)|\le M_J F(x).
\]
Change variables by $z=\gamma x/D$ and apply \eqref{winid} with $a=\gamma T/D>2$ to $U_m f$ and $f_m$ separately.
After canceling the common factor, Theorem~\ref{gridtheorem} yields
\begin{equation}\label{tor}
 \|U_m f\|_{L^2(\T^n)}\lesssim_n L^2\Lambda^{3/4}\|f_m\|_{L^2(\T^n)} .
\end{equation}
When $D<|k|\le2D$ we have $H=2m+5\asymp L_1(|k|)$, $L\asymp L_2(|k|)$, and $\Lambda\asymp L_3(|k|)$. The frequency annuli are pairwise disjoint, so
\begin{equation}\label{disttor}
 \left\|\left(\sum_{m\ge0}|U_m f|^2\right)^{1/2}\right\|_2^2
 \lesssim_n \sum_{k\in\Z^n}|\wh f(k)|^2 L_2(|k|)^4L_3(|k|)^{3/2}.
\end{equation}
If the right-hand side is finite, then $U_m f\to0$ almost everywhere.

\txt{From dyadic radii to all positive radii}
Take $\psi\in C_c^\infty(\R^n)$ equal to one on the closed unit ball and zero outside the ball of radius $2$.
Let $V_m$ denote the periodic multiplier with symbol $\psi(2^{-m}k)$.
By periodizing the Schwartz kernel we see that the kernel of $V_m$ has integral one and is bounded in absolute value by $C_n2^{nm}(1+2^m d(x,0))^{-n-2}$, where $d$ denotes distance on the torus.
Thus $\sup_{m\ge0}|V_m f|\lesssim_n M_{\rm HL}f$ and $V_m f$ converges to $f$ at every Lebesgue point.
The symbol of $S_{2^m}-V_m$ can be nonzero only on the $m$th frequency annulus.
Parseval's identity gives
\[
 \sum_{m\ge0}\|(S_{2^m}-V_m)f\|_2^2
 \le\|\psi\|_\infty^2\sum_{m\ge0}\|f_m\|_2^2\lesssim\|f\|_2^2 .
\]
Thus $\|\sup_{m\ge0}|S_{2^m}f|\|_2\lesssim_n\|f\|_2$ and $S_{2^m}f\to f$ almost everywhere.
When the right-hand side of \eqref{disttor} is finite, take a set of full measure on which both $S_{2^m}f\to f$ and $U_m f\to0$ hold.
For $0<R<1$ we have $S_R f=\wh f(0)$.
For $2^m\le R\le 2^{m+1}$,
\[
 |S_R f|\le |S_{2^m}f|+U_m f,\qquad
 |S_R f-f|\le |S_{2^m}f-f|+U_m f .
\]
Together with \eqref{disttor} the first inequality proves \eqref{finaleq}, while the second gives almost everywhere convergence through all positive real radii.\hfill$\square$

\subsection{Proof of Theorem~\ref*{plane:thm}. Disk sums in the plane}\label{plane:proof}

Lemma~\ref{lemma:plane} gives the reverse square function estimate for spherical caps at $p=4$ and proves the required rectangle maximal estimate on $L^2(\R^2)$.
Thus $(G_2)$ holds.
Applying Theorem~\ref{target} with $n=2$ yields the weighted maximal estimate for disk sums in the plane and almost everywhere convergence through all positive radii whenever the weighted sum of squares is finite.

For $\alpha>2$ we have $2\alpha-4>0$. For $x\ge1$ the inequality $(1+\log x)^{3/2}\lesssim_\alpha x^{2\alpha-4}$ holds. Taking $x=L_2(t)$ gives
\[
 w(t)=L_2(t)^4 L_3(t)^{3/2}\lesssim_\alpha L_2(t)^{2\alpha}.
\]
Thus for $f\in X_{2,\alpha}(\T^2)$ the right-hand side of \eqref{finaleq} is bounded by $C_\alpha\|f\|_{X_{2,\alpha}}^2$, which proves both the asserted maximal estimate and the convergence statement.\hfill$\square$

\par\bigskip
\phantomsection\addcontentsline{toc}{section}{Acknowledgments and declaration of AI use}
\noindent{\bfseries Acknowledgments}\par\nobreak\smallskip
J.
Chen and D.
Fan were partially supported by the National Natural Science Foundation of China under Grant No.~12571109 (J.
Chen and D.
Fan) and Grant No.~12371105 (D.
Fan).
Additional support was provided by the National Key R\&D Program of China under Grant No.~2022YFA1005703.

\par\medskip
\noindent{\bfseries Declaration of AI use}\par\nobreak\smallskip
During the preparation of this manuscript, the authors used ChatGPT to assist with mathematical computations, checking of parts of the proofs, and language editing.
The authors take full responsibility for the mathematical arguments and the final content of the manuscript.

\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{.34em}\setlength{\parskip}{0pt}\raggedright
\small
\bibitem{Ash} R. Ashurov, Generalized localization for spherical partial sums of multiple Fourier series, \emph{J. Fourier Anal. Appl.} \textbf{25} (2019), 3174--3183. \href{https://doi.org/10.1007/s00041-019-09697-7}{doi:10.1007/s00041-019-09697-7}.

\bibitem{AshSurvey} R. R. Ashurov, Generalized localization and summability almost everywhere of multiple Fourier series and integrals, \emph{Contemp. Math. Fundam. Dir.} \textbf{67} (2021), no.~4, 634--653 (Russian). \href{https://doi.org/10.22363/2413-3639-2021-67-4-634-653}{doi:10.22363/2413-3639-2021-67-4-634-653}.

\bibitem{Carb} A. Carbery, Littlewood, Paley and almost-orthogonality: a theory well ahead of its time, \emph{J. Lond. Math. Soc.} (2) \textbf{113} (2026), no.~5, e70528. \href{https://doi.org/10.1112/jlms.70528}{doi:10.1112/jlms.70528}.

\bibitem{CGMT} A. Carbery, D. Gorges, G. Marletta and C. Thiele, Convergence almost everywhere of certain partial sums of Fourier integrals, \emph{Bull. London Math. Soc.} \textbf{35} (2003), no.~2, 225--228. \href{https://doi.org/10.1112/S0024609302001728}{doi:10.1112/S0024609302001728}.

\bibitem{CS} A. Carbery and F. Soria, Almost-everywhere convergence of Fourier integrals for functions in Sobolev spaces, and an $L^2$-localisation principle, \emph{Rev. Mat. Iberoam.} \textbf{4} (1988), 319--337. \href{https://doi.org/10.4171/RMI/76}{doi:10.4171/RMI/76}.

\bibitem{Car} L. Carleson, On convergence and growth of partial sums of Fourier series, \emph{Acta Math.} \textbf{116} (1966), 135--157. \href{https://doi.org/10.1007/BF02392815}{doi:10.1007/BF02392815}.

\bibitem{Feff} C. Fefferman, The multiplier problem for the ball, \emph{Ann. of Math.} (2) \textbf{94} (1971), no.~2, 330--336. \href{https://doi.org/10.2307/1970864}{doi:10.2307/1970864}.

\bibitem{Hunt} R. A. Hunt, On the convergence of Fourier series, in \emph{Orthogonal Expansions and Their Continuous Analogues}, D. T. Haimo (ed.), Southern Illinois University Press, Carbondale, IL, 1968, 235--255.

\bibitem{Lus15} N. N. Luzin, \emph{Integral i trigonometricheskii ryad} [Integral and Trigonometric Series], dissertation, Moscow, 1915 (Russian).

\bibitem{Men} D. Menchoff, Sur les s\'eries de fonctions orthogonales, \emph{Fund. Math.} \textbf{4} (1923), 82--105. \href{https://doi.org/10.4064/fm-4-1-82-105}{doi:10.4064/fm-4-1-82-105}.

\bibitem{O} R. Oberlin, A. Seeger, T. Tao, C. Thiele and J. Wright, A variation norm Carleson theorem, \emph{J. Eur. Math. Soc.} \textbf{14} (2012), 421--464. \href{https://doi.org/10.4171/JEMS/307}{doi:10.4171/JEMS/307}. \href{https://arxiv.org/abs/0910.1555}{arXiv:0910.1555}.

\bibitem{OAI} OpenAI, Local smoothing for the Euclidean wave equation, \href{https://github.com/openai/math/blob/7ef5c0cc5ca4b0e072b7a050fca09ab24bc6fa3a/preprints/Local-smoothing-for-the-Euclidean-wave-equation-October-25-2026/paper.pdf}{preprint of October 25, 2026}.

\bibitem{P} Y. Peng, H. Tang and Z. Zheng, An improved logarithmic condition for almost everywhere convergence of planar spherical Fourier integrals, \href{https://hexagonmath.org/pdf/2612.02412v2}{Hexagon 2612.02412v2}, preprint, 2026.

\bibitem{Rad} H. Rademacher, Einige S\"atze \"uber Reihen von allgemeinen Orthogonalfunktionen, \emph{Math. Ann.} \textbf{87} (1922), 112--138. \href{https://doi.org/10.1007/BF01458040}{doi:10.1007/BF01458040}.

\bibitem{Sjo} P. Sj\"olin, Convergence almost everywhere of certain singular integrals and multiple Fourier series, \emph{Ark. Mat.} \textbf{9} (1971), 65--90. \href{https://doi.org/10.1007/BF02383638}{doi:10.1007/BF02383638}.

\bibitem{Temur} F. Temur, The square function estimates for cones in arbitrary dimensions and elliptic quadrics, \href{https://arxiv.org/abs/2611.07085v1}{arXiv:2611.07085v1}, 2026.

\bibitem{Tev} N. R. Tevzadze, On the convergence of the double Fourier series of a square summable function, \emph{Soobshch. Akad. Nauk Gruzin. SSR} \textbf{58} (1970), no.~2, 277--279 (Russian).
\end{thebibliography}
\end{document}